\documentclass[11pt]{article}
\PassOptionsToPackage{hypertexnames=false,hidelinks}{hyperref}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage[margin=2.5cm]{geometry}
\usepackage{hyperref}
\theoremstyle{plain}
\newtheorem*{namedthm*}{\cftthmname}
\newcommand{\cftthmname}{}
\makeatletter
\def\cft@short#1 =#2\@nil{#1}
\newcommand{\cft@setlabel}[1]{\phantomsection\protected@edef\@currentlabel{\expandafter\cft@short#1 =\@nil}}
\newenvironment{result}[2][]{\renewcommand{\cftthmname}{#2}\cft@setlabel{#2}\begin{namedthm*}[#1]}{\end{namedthm*}}
\theoremstyle{definition}
\newtheorem*{namedrem*}{\cftremname}
\newcommand{\cftremname}{}
\newenvironment{remarkx}[2][]{\renewcommand{\cftremname}{#2}\cft@setlabel{#2}\begin{namedrem*}[#1]}{\end{namedrem*}}
\makeatother
\makeatletter
\newcommand{\partref}[2]{\@ifundefined{r@#1}{#2}{\ref{#1}}}
\newcommand{\plainpartref}[2]{\@ifundefined{r@#1}{#2}{\ref*{#1}}}
\makeatother
\makeatletter
\newcommand{\cftExternalLabels}[2][]{%
  \begingroup
  \let\bibcite\@gobbletwo
  \let\cft@localnewlabel\newlabel
  \def\newlabel##1##2{%
    \global\@namedef{cft@external@##1}{}%
    \cft@localnewlabel{##1}{##2}}%
  \externaldocument[#1]{#2}%
  \endgroup
}
\makeatother
\makeatletter
\newcommand{\textlabel}[2]{\phantomsection\protected@edef\@currentlabel{#2}\label{#1}}
\makeatother
\newcommand{\tagitem}[2]{\item[\textlabel{#1}{#2}\textup{#2}]}

\newcommand{\Ai}{\operatorname{Ai}}

\newcommand{\Asign}{\mathbf{A}}
\newcommand{\Wwin}{\mathfrak{W}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Bi}{\operatorname{Bi}}
\providecommand{\PhiMel}{\Phi_{\mathrm{Mel}}}
\providecommand{\PhiPh}{\Phi}

\newcommand{\cftAirySubheading}[2][]{%
  \ifdefined\cftPaperLayout\subsubsection{#2}\if\relax\detokenize{#1}\relax\else\label{#1}\fi\else\subsection*{#2}\fi}
\newcommand{\cfttag}[1]{\tag{#1}}

\usepackage{lmodern,microtype,booktabs,longtable,xr,enumitem}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\def\cft@kind#1 #2\@nil{#1}
\@namedef{cft@env@Theorem}{theorem}
\@namedef{cft@env@Proposition}{proposition}
\@namedef{cft@env@Lemma}{lemma}
\@namedef{cft@env@Corollary}{corollary}
\@namedef{cft@env@Remark}{remark}
\@namedef{cft@env@Example}{example}
\@namedef{cft@env@Definition}{definition}
\@namedef{cft@env@Claim}{claim}
\newcommand{\cft@numbered}[3]{%
  \def\cft@env{#1}%
  \begin{#1}[#2]%
  \protected@edef\@currentlabel{\csname cft@name@#1\endcsname~\@currentlabel}%
  \def\cft@alias{#3}%
  \edef\cft@generic{\csname cft@name@#1\endcsname}%
  \ifx\cft@alias\cft@generic\else
  \fi
}
\@namedef{cft@name@theorem}{Theorem}
\@namedef{cft@name@proposition}{Proposition}
\@namedef{cft@name@lemma}{Lemma}
\@namedef{cft@name@corollary}{Corollary}
\@namedef{cft@name@remark}{Remark}
\@namedef{cft@name@example}{Example}
\@namedef{cft@name@definition}{Definition}
\@namedef{cft@name@claim}{Claim}
\renewenvironment{result}[2][]{%
  \edef\cft@type{\expandafter\cft@kind #2 \@nil}%
  \@ifundefined{cft@env@\cft@type}{\cft@numbered{proposition}{#1}{#2}}{%
    \edef\cft@next{\noexpand\cft@numbered{\csname cft@env@\cft@type\endcsname}}%
    \cft@next{#1}{#2}}%
}{\expandafter\end\expandafter{\cft@env}}
\renewenvironment{remarkx}[2][]{\cft@numbered{remark}{#1}{#2}}{%
  \expandafter\end\expandafter{\cft@env}}
\renewcommand{\cft@setlabel}[1]{%
}
\makeatother
\newcommand{\Sussex}{Department of Physics \& Astronomy, University of Sussex, Brighton BN1 9QH, UK}
\newcommand{\PaperIAuthor}{\href{https://orcid.org/0000-0001-5927-6667}{Antony Lewis}\\[2pt]{\small\normalfont \Sussex}}
\renewcommand{\cfttag}[1]{}
\makeatletter
\newcommand{\suppsection}[1]{\@ifundefined{r@S-#1}{the supplement}{Section~\ref*{S-#1}}}
\makeatother

\providecommand{\Rp}{\mathrm{Re}\,}
\providecommand{\Ipp}{\mathrm{Im}\,}
\providecommand{\Rm}{\mathrm{Re}}
\providecommand{\gG}{\mathcal{G}}
\providecommand{\gA}{\mathcal{A}}
\providecommand{\vep}{\varepsilon}
\providecommand{\dsh}{d_{\mathrm{s}}}

\providecommand{\tPs}{\tilde\Psi_c}
\providecommand{\tu}{\tilde u}
\providecommand{\tx}{\tilde x}
\providecommand{\tf}{\tfrac}
\providecommand{\pa}{\psi_\alpha}
\providecommand{\PW}{\mathrm{PW}}
\providecommand{\Mt}{\tilde M}

\providecommand{\al}{\alpha}
\providecommand{\oo}{\infty}
\renewcommand{\PhiMel}{\Pi_{\mathrm{M}}}
\renewcommand{\PhiPh}{\Pi}
\providecommand{\PhiPhL}{\Pi_L}
\providecommand{\PhiMod}{\Pi_0}

\def\cftHasPaperI{}\def\cftPaperLayout{}
\title{Soft-edge extremal theory for Fourier sign uncertainty and the Cohn--Elkies bound}
\author{\PaperIAuthor}
\date{}

\makeatletter
\expandafter\gdef\csname r@S-fct:sec1\endcsname{{S9}{111}{}{}{}}
\expandafter\gdef\csname r@S-sec:airy-lp-proofs\endcsname{{S5}{45}{}{}{}}
\expandafter\gdef\csname r@S-sec:ce-airy-lp\endcsname{{S4.3}{27}{}{}{}}
\expandafter\gdef\csname r@S-sec:ce-lift-proofs\endcsname{{S4.8}{39}{}{}{}}
\expandafter\gdef\csname r@S-sec:ct-proofs\endcsname{{S7}{67}{}{}{}}
\expandafter\gdef\csname r@S-sec:hb-node-squares-supp\endcsname{{S4.4}{33}{}{}{}}
\expandafter\gdef\csname r@S-sec:proof-band-estimates\endcsname{{S1.3}{11}{}{}{}}
\expandafter\gdef\csname r@S-sec:proof-rational-lift\endcsname{{S1.2}{5}{}{}{}}
\expandafter\gdef\csname r@S-sec:proof-symbol-transfer\endcsname{{S1.1}{1}{}{}{}}
\expandafter\gdef\csname r@S-sec:shells-supp\endcsname{{S4}{24}{}{}{}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
The two Fourier sign-uncertainty radii and the optimal Cohn--Elkies
radius have the same first two terms in high dimension. For each
radius $r(d)$, we prove
$r(d)^2/2=d/(2\pi^2)+A(d/2)^{1/3}+O(1)$, where
$A=|a_1|/(\pi^2\sqrt3)^{2/3}$ and $a_1$ is the largest Airy zero.
We determine three further terms of $r(d)^2/2$, with errors $O(d^{-1})$
below and $O(d^{-3/4})$ above. The positive-eigenvalue constant term is
$1/\pi$ smaller than the negative-eigenvalue one. The Cohn--Elkies
and negative-eigenvalue expansions agree through all five terms,
giving the prefactor and first two decaying corrections to the
packing-density bound.

The Airy term comes from a cubic turning point in Mellin inversion.
We identify the full integrable Airy growth class with the product
space of the Airy de Branges space. Positive quadrature gives sharp
Fourier sign-uncertainty thresholds with prescribed
Hermite--Biehler shells, up to a bounded remainder, and a unique
limiting profile for near-extremizers. For Cohn--Elkies a Laplace
positivity condition determines whether the same threshold is
retained up to a bounded remainder. The condition fails at every
even number of levels and can hold or fail at every odd number
greater than one. More generally, the Airy-order coefficient is
bounded by two cutoffs of a limiting linear program, obtained with
weak and strict signs at the prescribed sites. The cutoffs agree
for Hermite--Biehler configurations with at most five levels and
whenever the weak cutoff lies within two node gaps of the canonical
cutoff. At a canonical endpoint, inserting a shell just inside
the finite-dimensional optimum shifts the threshold by one Airy
node spacing at leading order.
\end{abstract}

\section{Introduction}\label{sec:intro}

How small can a ball be if a function and its Fourier transform must
each have a fixed sign outside it, subject to a sign constraint at
the origin? Bourgain, Clozel and Kahane \cite{BCK2010} proved a
positive lower bound when both exterior signs are nonnegative and
both origin values are nonpositive. Gon\c{c}alves, Oliveira e Silva
and Steinerberger \cite{GOSS2017} improved the one-dimensional
bounds and proved that extremizers exist. AI-driven searches have
since explored the one-dimensional problem \cite{GGTW2025} and
improved its upper bound \cite{CDW2026}, and Tomar \cite{Tomar2026}
proved that the one-dimensional constant $\Asign_+(1)$ lies in $(0.5502,0.5509]$ in
the normalization used below. Cohn and Gon\c{c}alves
\cite{CG2019} studied opposite exterior signs, related that problem
to sphere packing, and found the exact radius for the original
problem in dimension twelve; Lee \cite{Lee2026} obtained upper bounds
for the original problem from quasimodular forms in every dimension
divisible by four.
Gon\c{c}alves, Oliveira e Silva and Ramos
\cite{GOR2021} established equivalent formulations and studied the
distribution of mass in near-minimizers, and extended sign
uncertainty to other transforms and operators \cite{GOR2023}.
Edwin \cite{Edwin2026} improved the high-dimensional lower bound for the original
sign-uncertainty problem,
and Cohn, Dong and Gon\c{c}alves \cite{CDG2024} showed that Gaussians
times polynomials of degree sublinear in the dimension cannot improve
asymptotically on those of degree at most three.

We use the Fourier kernel $e^{-2\pi i x\cdot y}$. In the
eigenfunction formulation, $\Asign_\pm(d)$ is the infimum of the
radii $r$ for which there is a real nonzero continuous integrable
$f$ with $\widehat f=\pm f$ and $f(x)\ge0$ for $|x|\ge r$.
At the origin we require $f(0)\le0$ for the positive eigenvalue
and $f(0)=0$ for the negative eigenvalue.

The Cohn--Elkies linear program \cite{CE2003}, found independently
by Gorbachev \cite{Gorbachev2000}, uses an auxiliary
function $h$ that is nonpositive for $|x|\ge r$ and has
$\widehat h\ge0$ everywhere. When $h$ is dilated so that
$h(0)=\widehat h(0)>0$, the volume of the ball of radius $r/2$
bounds the packing density from above. Write $r_{\rm CE}(d)$
for the infimum of $r$ in this normalization. Viazovska
\cite{Viazovska2017} and Cohn, Kumar, Miller, Radchenko and
Viazovska \cite{CKMRV2017} found auxiliary functions giving sharp
packing bounds in dimensions eight and twenty-four; Hales
\cite{Hales2026} constructed the same functions by a different route,
solving a countable linear system for the prescribed zeros.

Radial averaging preserves the Cohn--Elkies conditions and the
normalization. For a normalized radial pair, $f=\widehat h-h$
has negative Fourier eigenvalue, vanishes at the origin and is
nonnegative wherever $h\le0$. This gives
$\Asign_-(d)\le r_{\rm CE}(d)$.
Cohn and Elkies conjectured that the radii agree and that each
optimal negative eigenfunction can be obtained from a Cohn--Elkies
pair at the same radius \cite[Conjecture~7.2]{CE2003}.
See also \cite[Section~1]{CG2019}.
We quantify the agreement in high dimension and ask how it changes
when both problems are given additional signs at specified radii.
The latter is a constrained version of the question, not a
counterexample to the original conjecture.

The same radial transform appears in the $U(1)^c$ modular
bootstrap, where its Hankel parameter $c=d/2$ can be treated as
real. Using this connection, Afkhami-Jeddi, Cohn, Hartman, de Laat
and Tajdini conjectured the leading high-dimensional behaviour
\cite{ACHLT2020}. The leading radius, $\sqrt d/\pi$ in our normalization, was proved
for all three problems in \cite[Chapter~1]{OpenAI2026}. The corresponding
exponential rate of the Cohn--Elkies density bound is
$(e/(2\pi))^{d/2}=2^{-(0.6044\ldots)d}$, compared with
$2^{-(0.5990\ldots+o(1))d}$ in the classical bound of
Kabatiansky and Levenshtein \cite{KL1978}; Cohn and Zhao
\cite{CohnZhao2014} showed that the Cohn--Elkies bound is always at
least as strong as that bound. The spherical-code bounds of
\cite[Chapter~2]{OpenAI2026} recover the same exponent in the limit
of maximal inner product $s\to1$, and Salmon \cite{Salmon2026} proved
the analogue for binary codes, determining the asymptotics of both
Krawtchouk sign-uncertainty radii. Our two-sided bounds
give an independent proof of the leading radius and determine the
corrections that this exponential rate leaves unspecified.

We work in the squared-radius coordinate $\Delta=|x|^2/2$ and use
$c=d/2$ throughout. Let $a_1>a_2>\cdots$ be the zeros of the
Airy function $\Ai$ and put
\begin{equation}\label{eq:intro-constants}
 \beta_1=(\pi^2\sqrt3)^{2/3},\qquad A=\frac{|a_1|}{\beta_1}.
\end{equation}
We write $\varepsilon\in\{+1,-1\}$ for the Fourier eigenvalue
and $\varsigma=c^{-1/3}$ for the small parameter in the Airy
rescaling. The Hankel problems for real $c>1/2$ have optimal
thresholds $T_c^\varepsilon$ and $T_c^{\rm CE}$
(Section~\ref{sec:fourier-mellin}). For integer $d=2c\ge2$ these
are the corresponding squared radii divided by two
(\ref{gt:7.9b}, \ref{thm:ct-upper}).
Without prescribed shells all three thresholds are
$c/\pi^2+Ac^{1/3}+O(1)$ (\ref{thm:unconditioned-airy}).
The additional Fourier positivity required by Cohn--Elkies
can change the coefficient of $c^{1/3}$ at prescribed shells,
even though the unconstrained expansions agree through five
terms for Cohn--Elkies and the negative eigenvalue.
\paragraph{Airy extremals and the Fourier-positivity obstruction.}
An Airy coordinate $u$ specifies the half squared radius
$\Delta=c/\pi^2-(u/\beta_1)c^{1/3}$, so larger $u$ corresponds
to smaller radius. A family of positive quadrature rules supplies
the shell coordinates we study. Fix real polynomials $P,Q$ such
that $Q+iP$ is a nonzero constant or has all its zeros in the open
lower half-plane. Write $t_1>t_2>\cdots$ for the simple zeros of
$N=P\Ai+Q\Ai'$ and put $m=\max(2\deg P+1,2\deg Q+2)$, with
$\deg0=-\infty$. At one level we can take $(P,Q)=(1,0)$.
For either Hankel eigenvalue, prescribe nonnegativity at the first
$m-1$ nodes, allowing uniformly bounded offsets $r_{j,c}$ in
$\Delta$. The optimal terminal threshold is
\begin{equation}
 T_{m,c}^{\mathrm{opt},\varepsilon}
 =\frac{c}{\pi^2}-\frac{t_m}{\beta_1}c^{1/3}+O(1),
\end{equation}
even if $f(0)=0$ is imposed (\ref{thm:hb-thresholds}).
The limiting extremal $G_N$ and the normalized Laplace transform
$\mathscr L_y$ on the Airy growth class are
\begin{equation}\label{eq:intro-GN}
 G_N(u)=\frac{N(u)^2}{\prod_{j=1}^m(t_j-u)},\qquad
 \mathscr L_y(F)=e^{-y^3/12}\int_{\mathbb R}F(u)e^{yu}\,du .
\end{equation}
We write $G_{\Ai}$ for the one-level profile.
For feasible eigenfunctions with thresholds within $o(c^{1/3})$
of this optimum, the rescaled signed densities
$\Psi_{f,c}/M[f]$ of Section~\ref{sec:fourier-mellin} converge
locally uniformly and in $L^1(\mathbb R)$ to the profile
$G_N/\|G_N\|_1$ (\ref{thm:radial-rigidity}).

For Cohn--Elkies we prescribe $h\le0$ at the same shells.
Write $R_{2c}^{\rm CE}$ for the infimal terminal radius, defined
for real $c$ as the square root of twice the Hankel threshold
with these constraints. Its squared radius divided by two agrees
with the Hankel eigenfunction threshold up to $O(1)$ precisely when
$\mathscr L_y(-G_N)\ge0$ for every $y>0$
(\ref{thm:ce-canonical-iff}). Tangencies are allowed, with at most
$m-1$ positive zeros counted with multiplicity. The condition fails
for every even $m$ and can hold or fail at every odd $m>1$
(\ref{thm:ce-odd-family}, \ref{thm:ce-laplace-zeros}). Failure forces
a strict Airy-order gap, even for offsets $o(c^{1/3})$.
In integer dimensions the bounded-remainder criterion applies to
both continuous integrable and Schwartz pairs.
For Cohn--Elkies pairs approaching the canonical cutoff at Airy
order, the profiles of $h$ and $\widehat h$, both normalized by
$M[h]$, converge to $-G_N/\|G_N\|_1$ and zero, respectively,
locally uniformly and in $L^1$ (\ref{thm:ce-shell-gap}).
Fourier positivity survives in the limit through Mellin reflection,
which imposes the Laplace inequality on the physical profile.

More generally, suppose the shell sets in Airy coordinates converge
in Hausdorff distance to a compact set $S$ for which the limiting
Airy linear program is feasible. Feasibility is automatic for finite
$S$.
A weak witness at cutoff $v$ is a nonzero member $H$ of the Airy
growth class (Section~\ref{sec:fourier-mellin}) with $H\le0$ on
$(-\infty,v]\cup S$ and $\mathscr L_y(H)\ge0$ for $y\ge0$.
The weak cutoff $u_{\rm LP}(S)$ is the largest such $v$;
the strict-site cutoff $u_{\rm sh}(S)$ is the supremum when
$H<0$ is additionally required on $S$.
The lower and upper limits of the normalized squared-radius
coefficient $c^{-1/3}((R_{2c}^{\rm CE})^2/2-c/\pi^2)$ lie in
$[-u_{\rm LP}/\beta_1,-u_{\rm sh}/\beta_1]$
({Theorem\nobreakspace  {}S4.4}).
For Hermite--Biehler configurations the cutoffs coincide whenever
$m\le5$ or $u_{\rm LP}\ge t_{m+2}$ (\ref{thm:ce-canonical-iff}).
For arbitrary feasible compact shell sets, the supplement recovers
the dual spatial measure from an optimizer and the multipliers at
the active Laplace constraints. At a canonical endpoint this measure
is uniquely given by the ordinary Hermite--Biehler quadrature.
The supplement also treats mass rigidity at weak endpoints and the
two-level and Neumann thresholds (\suppsection{sec:shells-supp}).

\paragraph{Discontinuous response to an added shell.}
Start at a canonical Hermite--Biehler threshold and insert one
shell whose Airy coordinate tends to $t_m$. In the continuous
integrable class, the weak optimum is unchanged if the shell is
at or outside the actual finite-$c$ threshold. Any inward
displacement, however small, moves the leading cutoff to $t_{m+1}$.
Requiring a strict sign at the added shell produces the full jump whenever
the shell lies at or inside the original finite-$c$ threshold, with the
original prescribed constraints retained; for a shell outside the threshold,
strictness produces no jump.
This holds for both eigenvalues and for Cohn--Elkies when the
canonical Laplace condition holds (\ref{thm:terminal-shell-jump}).
The increase in $\Delta$ is
$(t_m-t_{m+1})c^{1/3}/\beta_1+o(c^{1/3})$.
In particular a single shell just inside the unconstrained
Cohn--Elkies radius moves the cutoff from $a_1$ to $a_2$ at Airy
order. The associated packing bound grows by a factor exponential
in $c^{1/3}$.

\paragraph{Unconstrained thresholds.}
In the absence of prescribed shells, the canonical Cohn--Elkies
criterion follows directly from the Airy extremal. The function
$-G_{\Ai}$ has zero integral and the sign of $u-a_1$ away from its
zeros. Subtracting the constant $e^{ya_1}$ from the Laplace weight
makes the integrand nonnegative and positive off the zeros for
$y>0$. The one-level lifts therefore give a bounded remainder in
all three problems, independently of the finer expansion.

The first three corrections beyond Airy order are the constant
term and two terms that decay with dimension. Let
$I_0=0.2430339\ldots$ be the integral \eqref{eq:ct-I0} and put
\begin{equation}\label{eq:intro-kappa}
 c_0^{-}=\frac{-3\log2+I_0}{\pi^2}=-0.186066\ldots,\qquad
 c_0^{+}=c_0^{-}-\frac1\pi=-0.504376\ldots
\end{equation}
\ref{thm:ct-upper} compares $T_c^\varepsilon$ and, with
$\varepsilon=-1$, $T_c^{\rm CE}$ to
\begin{equation}\label{eq:intro-five-term}
 \Delta_5^\varepsilon(c)=\frac{c}{\pi^2}+Ac^{1/3}+c_0^{\varepsilon}
 +\frac{9\pi^2A^2}{25}c^{-1/3}
 +A\Bigl(\pi^2c_0^{\varepsilon}+\frac{12}{\pi^2}\theta_3^\varepsilon\Bigr)c^{-2/3},
\end{equation}
where $\theta_3^\varepsilon$ is explicit in \eqref{eq:ct-theta3}.
The lower error is $O(c^{-1})$ and the upper error $O(c^{-3/4})$;
the implied constants and the range of $c$ are not effective.
In particular $T_c^{+1}-T_c^{-1}=-\frac1\pi+\pi Ac^{-2/3}+O(c^{-3/4})$,
and $0\le r_{\rm CE}(d)-\Asign_-(d)=O(d^{-5/4})$.
The Cohn--Elkies density bound is
\begin{equation}\label{eq:intro-density}
 \operatorname{vol}B_{r_{\rm CE}(d)/2}
 =\frac{e^{I_0}}{8\sqrt{\pi d}}\Bigl(\frac{e}{2\pi}\Bigr)^{d/2}
 \exp\Bigl(\pi^2Ac^{1/3}-\frac{7\pi^4A^2}{50}c^{-1/3}
 +12A\theta_3^-c^{-2/3}+O(c^{-3/4})\Bigr)
\end{equation}
(\ref{cor:ce-density}). This is an asymptotic statement about the
bound, not a lower bound on the actual packing density.
The constant-order splitting has a further consequence: adding one shell
at $c/\pi^2+Ac^{1/3}+r$, with $c_0^{+}<r<c_0^{-}$, leaves the
weak positive-eigenvalue optimum unchanged but shifts both other optima
to the second Airy zero at leading Airy order
(\ref{thm:terminal-shell-jump}).
Both Hankel thresholds are attained with $f(0)=0$, and $T_c^+<T_c^-$
for every real $c>1/2$ (\ref{gt:7.9a}, \ref{gt:7.9b}).
In integer dimensions this extends the strict ordering of the Fourier
sign-uncertainty radii \cite[Chapter~1, Appendix~A]{OpenAI2026}.
Continuous-integrable Cohn--Elkies Hankel pairs also attain their optimum
throughout this real-parameter range (\ref{prop:ce-finite-attainment}).

\paragraph{Proof ideas.}
In Mellin coordinates the Fourier eigenvalue equation becomes
reflection across a strip. The strip majorant and the Gamma factor
in Mellin inversion give a cubic turning point at $\Delta=c/\pi^2$.
Balancing a shift in $\Delta$ against the cubic term yields the
$c^{1/3}$ window. Compactness in this window reduces the sign problem
to real entire functions of Airy growth.

The limiting problem has an exact positive quadrature on the
zeros of $N$ (Airy, Clark or Hermite--Biehler nodes). If the ray
and site constraints cover the nodes and the integral is
nonpositive, positive quadrature forces every node value to
vanish, and at nodes inside the ray the sign forces double zeros.
The growth bound then leaves only a scalar multiple of $G_N$ at
the optimal cutoff. Levin and Lubinsky
\cite{LevinLubinsky2009} established the Airy reproducing-kernel
space, its sampling series and product quadrature. We show that
every integrable function of the specified Airy growth belongs
to the product space, using the de Branges viewpoint on sign
uncertainty \cite{deBranges1968,CIR2024}; de Branges spaces entered
radial extremal problems in Euclidean space through the work of
Holt and Vaaler \cite{HoltVaaler1996}.

To obtain a bounded remainder we retain the error in finite-contour
quadrature. The strip Poisson kernel relates the contour envelope
to mass in the exterior band, while quadrature controls that mass
in terms of the envelope. Together the estimates bound the envelope
uniformly. The nonzero slope at the last node then converts the
quadrature error into a bound on the displacement of the threshold.
For the upper bounds, we smooth an Airy extremal and lift it by
Mellin inversion with the required reflection. For Cohn--Elkies
we add to the lift a positive source, a superposition of
left-translated Airy squares spread over a moving scale. It
supplies a Fourier contribution of the same order as the
reflected stationary wave, allowing a uniform sign on the whole
half-line.

For the five-term lower bound, an exact Mellin-strip identity
gives a test kernel whose boundary phase determines the correction
to the first Airy node. In the upper construction the numerator
of the multiplier vanishes at the first node in the exact
turning-point (Langer) coordinate, while a nonnegative Airy-square
contribution and a positive floor remain at the later nodes.
\paragraph{Organization.}
Section~\ref{sec:fourier-mellin} sets up the Mellin coordinates and
the Airy window, and Section~\ref{sec:airy-model} solves the limiting
Airy extremal problem. Section~\ref{ft:sec} states the lower-bound
and rigidity arguments in a form that applies to other kernels with
the same cubic turning-point estimates; the companion article
\cite{ModularCompanion} uses this framework for modular crossing
problems with additional constraints. Section~\ref{sec:thresholds}
proves the threshold theorems for the Hankel problems, and
Section~\ref{sec:ce-main} treats the Cohn--Elkies radius and
prescribed shells. The appendices contain the Airy quadrature
(Appendix~\ref{app:airy}), the Mellin and Langer estimates
(Appendices~\ref{mat:sec}--\ref{app:langer}), the two-edge bootstrap
(Appendix~\ref{teb:sec}), the Mellin lifts (Appendix~\ref{sec:u1c}), the
positive Fourier source and the transfer estimates behind the
Cohn--Elkies lift (Appendices~\ref{ceo:sec}--\ref{cegt:sec}), further
Cohn--Elkies profile information (Appendix~\ref{sec:ce-projection-mass}),
and the dual-measure window pairing and weight recovery used in
Section~\ref{ft:sec} (Appendix~\ref{ft:dual}).
Several proofs are given in the supplement \cite{SoftEdgeSupplement}:
the uniform symbol and lift estimates used by the upper
constructions, the Cohn--Elkies lift at Hermite--Biehler levels
(used for the Cohn--Elkies upper bound in \ref{thm:unconditioned-airy}), most
proofs for the prescribed-shell Airy program of
Section~\ref{sec:ce-main}, and the proof of the five-term expansion
(\ref{thm:ct-upper}). Results from the supplement are cited with
the prefix S.
The repository of the supplement also contains the programs behind the exact
and interval certificates, and a Lean~4 formalisation of \ref{thm:intro-hb},
\ref{thm:intro-gap} and \ref{thm:intro-radii} (the shell results in integer
dimension) and of fold-tip universality (\ref{ft:FT}); the proofs given here
do not rely on it.

\section{Fourier and Mellin coordinates}\label{sec:fourier-mellin}

The radial Fourier transform gives a Hankel sign problem whose
dimension parameter can be varied continuously. In Mellin
coordinates the transform is a reflection, and a bound on the
edges of the strip gives the Airy scaling in the interior.

For a radial function write $f(\Delta)$ for its value at $|x|=\sqrt{2\Delta}$.
For real $c>1/2$ we use the normalized Hankel transform
\begin{equation}\label{eq:hankel}
  \widehat f(\Delta)=\int_0^\infty f(s)K^{(c)}(\Delta,s)\rho_0(s)\,ds,\qquad
  \rho_0(s)=\frac{(2\pi)^c}{\Gamma(c)}s^{c-1},
\end{equation}
where $K^{(c)}(\Delta,s)=\Gamma(c)(2\pi\sqrt{\Delta s})^{1-c}
J_{c-1}(4\pi\sqrt{\Delta s})$. For $d=2c$ integral this is the radial Fourier
transform with kernel $e^{-2\pi i x\cdot y}$. The integral representation
of $J_{c-1}$ gives $|K^{(c)}|\le1$ for $c>1/2$.
The strip majorant and Airy estimates below are stated for $c\ge1$;
Mellin reflection and the finite-parameter arguments of
Section~\ref{sec:thresholds} hold for all $c>1/2$. Write $M[f]=\int_0^\infty |f|\rho_0$
and let $\mathcal A_c^\varepsilon$ consist of real continuous functions of
finite $M[f]$ with $\widehat f=\varepsilon f$. A nonzero member is feasible
at $T$ if $f\ge0$ on $[T,\infty)$ and $\varepsilon f(0)=\int f\rho_0\le0$.
Write $T_c^\varepsilon$ for the infimum of feasible thresholds.
This uses the relaxed origin inequality for both eigenvalues;
imposing $f(0)=0$ instead gives the same infimum by
\ref{gt:7.9b}.
For the same real $c>1/2$, write $T_c^{\rm CE}$ for the infimum of $T$
over real continuous mutual Hankel transforms $h,g$ of finite
$M[h],M[g]$ such that $h(0)=g(0)>0$, $g\ge0$ on $[0,\infty)$ and $h\le0$ on $[T,\infty)$.
This is a Hankel sign problem; its Euclidean Cohn--Elkies interpretation
requires integer $d=2c$.

For every such pair the difference $f=g-h$ satisfies
$\widehat f=-f$, $f(0)=0$, and $f\ge g\ge0$ wherever $h\le0$.
It is nonzero: if $f=0$, then $h=g\ge0$ has compact support, and its
Hankel transform is entire in $\Delta$ by the normalized Bessel power
series, locally uniform for the integration variable in a compact
interval. Since $\widehat h=h$ vanishes on a ray, it is identically zero,
contradicting $h(0)>0$. Thus $T_c^-\le T_c^{\rm CE}$, and the same
comparison holds with additional signs at any prescribed positive sites.

Write
\begin{equation}
 \Mt_f(z)=\frac{(2\pi)^z}{\Gamma(z)}
             \int_0^\infty f(\Delta)\Delta^{z-1}\,d\Delta
 \qquad (0<\operatorname{Re}z<c).
\end{equation}
Reflection gives equal bounds on the two edges of this strip for
an eigenfunction, as detailed in \ref{gt:7.4} below. Combining the strip majorant
with the Gamma factor in Mellin inversion gives the exponential
factor $\exp(c\Pi_{\mathrm M}(\zeta;\xi))$, with $\zeta=1-z/c$
and $\xi=\Delta/c$ (\ref{mat:T2}).
\begin{equation}
 \Pi_{\mathrm M}(\zeta;\xi)=\zeta\log(\pi^2\xi)+
 \int_0^\zeta\log\frac{\tan(\pi t/2)}{\pi t/2}\,dt
 =\zeta\log(\pi^2\xi)+\frac{\pi^2}{36}\zeta^3+O(\zeta^5).
\end{equation}
At $\xi=1/\pi^2$ the linear term vanishes, leaving a cubic
turning point. To keep both terms of order one in the exponent
as $c\to\infty$, put $\zeta=(3/\pi^2)^{1/3}c^{-1/3}w$ and
$\xi=1/\pi^2-(u/\beta_1)c^{-2/3}$, with $\beta_1$ as in
\eqref{eq:intro-constants}. Then
\begin{equation}
 c\Pi_{\mathrm M}(\zeta;\xi)=\frac{w^3}{12}-uw+O(c^{-2/3})
\end{equation}
uniformly for bounded $u,w$. This explains the $c^{1/3}$ scale
in $\Delta$ and the cubic Airy phase in
Appendix~\ref{app:mellin-proofs}. For a radial function $f$, define
its signed density in the Airy coordinate by
\begin{equation}\label{eq:window-profile}
 \Psi_{f,c}(u)=\frac{c^{1/3}}{\beta_1}(f\rho_0)
       \left(\frac{c}{\pi^2}-\frac{u}{\beta_1}c^{1/3}\right),
\end{equation}
extended by zero outside the physical interval.
The change of variables gives
\begin{equation}
 \|\Psi_{f,c}\|_1=M[f],\qquad
 \int_{\mathbb R}\Psi_{f,c}(u)\,du=\int_0^\infty f\rho_0.
\end{equation}
For an eigenfunction the signed integral is $\varepsilon f(0)$.
The variable $u$ increases towards the origin: the terminal sign
$f\ge0$ for $\Delta\ge T$ becomes $\Psi_{f,c}\ge0$ for
$u\le\beta_1(c/\pi^2-T)c^{-1/3}$.
For the quantitative argument, the exact Langer
coordinate $\widetilde u$ makes the saddle phase $-4\widetilde u^{3/2}/3$.
On bounded windows it equals $u+O(c^{-2/3})$ by \ref{gt:7.7b}.

The following lemma records the reflection symmetry and the exponential
bound on the whole strip. Its proof is in Appendix~\ref{app:mellin-proofs}.
\begin{result}[Mellin strip and its majorant]{Lemma}\label{gt:7.4}\label{lem:mellin-reflection}
\begin{enumerate}
\item For $c>1/2$, let $f,g$ be continuous mutual Hankel transforms with
$M[f],M[g]<\infty$. Their normalized Mellin transforms are holomorphic
on $0<\Rp z<c$, extend continuously to the closed strip with
$\Mt_f(0)=f(0)$ and $\Mt_g(0)=g(0)$, and satisfy
\begin{equation}\label{eq:hankel-mellin-pair}
 \Mt_g(z)=\Mt_f(c-z).
\end{equation}
In particular, if $g=\varepsilon f$ with $\varepsilon=\pm1$, then
$\Mt_f(c-z)=\varepsilon\Mt_f(z)$ and
$|\Mt_f(c+ic\nu)|=|\Mt_f(-ic\nu)|\le\Gamma(c)M[f]/|\Gamma(c(1+i\nu))|$.
\item Assume $c\ge1$ and $f\in\gA_c^\varepsilon$. Let $\mathcal{H}(\zeta):=\int_0^\zeta\log[(1-z)\tan(\pi z/2)/z]\,dz$. Then $\Rp\mathcal{H}$ is the harmonic function of linear growth on $0\le\Rp\zeta\le 1$ with boundary values $h_B(\nu)=\nu\arctan\nu-\tf12\log(1+\nu^2)$ on both edges $\zeta=-i\nu$ and $\zeta=1-i\nu$, and
\begin{equation}\label{eq:mellin-majorant}
|\Mt_f(c(1-\zeta))|\le M[f]\,|1+\zeta|^{1/2}\exp(c\,\Rp\mathcal{H}(\zeta)+1/(6c)).
\end{equation}
\end{enumerate}
\end{result}

For bounded-mass sequences of eigenfunctions the window profiles
have subsequential limits in the class defined below. The cubic
phase $w^3/12-uw$ has a saddle at $w=2\sqrt u$, with value
$-4u^{3/2}/3$ on the principal branch. This gives the envelope
\begin{equation}\label{eq:airy-envelope}
 e(z)=\exp\!\left(-\tfrac43\operatorname{Re}z^{3/2}\right)
\end{equation}
where we take the principal branch. The Airy growth class
$\mathcal G$ consists of real entire functions $F$ in
$L^1(\mathbb R)$ that satisfy
\begin{equation}\label{eq:airy-class}
 |F(z)|\le C(1+|z|)^n e(z)
\end{equation}
for some $C$ and $n$.

We reserve $\Phi$ for Airy translates and $\Psi$ for rescaled
densities (of unit mass in absolute value when $M[f]=1$).
The Mellin, imaginary-edge and cubic model phases are denoted by
$\Pi_{\mathrm M}$, $\Pi$ and $\Pi_0$ respectively
(Appendix~\ref{mat:sec}), where the strip exponent $\Upsilon$
is also defined. In the quantitative estimates the Airy window
is the disc $|u|\le\mathfrak W_c^2$, with
$\mathfrak W_c\asymp c^{1/3}$, and $\upsilon_c$ is the envelope
slope of \ref{ft:H2}. The rational Airy seeds
$\mathcal R_{\Ai}$ are defined in Appendix~\ref{sec:u1c}.
Auxiliary estimates may use local notation where explicitly defined.

\begin{result}[Compactness in the Airy window]{Lemma}\label{lem:radial-compactness}
Let $f_c\in\mathcal A_c^\varepsilon$ with $M[f_c]\le M_0$. There are
absolute constants $C,\kappa>0$ such that for $c$ sufficiently large and
$1\le r\le c^{2/3}/48$,
\begin{equation}\label{eq:deep-lobe}
 \left|(f_c\rho_0)(c/\pi^2-rc^{1/3})\right|
 \le CM_0c^{-1/3}r^{-1/4}e^{-5r^{3/2}}.
\end{equation}
For $R\ge1$ the absolute mass below $c/\pi^2-Rc^{1/3}$ is at most
$CM_0(e^{-5R^{3/2}}+e^{-\kappa c})$.
On every sequence $c\to\infty$ a subsequence of $\Psi_{f_c,c}$ converges
locally uniformly on $\mathbb R$, together with its first derivative,
to the restriction of an entire, real-on-real function $F\in\mathcal G$.
The limit satisfies $\|F\|_1\le\liminf M[f_c]$ along that subsequence.
\end{result}

The proof, in Appendix~\ref{app:mellin-proofs}, inverts the Mellin transform on a vertical line close to the edge, bounds the integrand by the majorant of \ref{gt:7.4}, and passes to the limit after the Airy rescaling.
The deep-lobe mass bound gives uniform tightness as $u\to+\infty$.

Geometrically, the Airy coordinate reverses the radial half-line
about the turning point $\Delta=c/\pi^2$, where $u=0$. The interior
$\Delta<c/\pi^2$ becomes the lobe $u>0$, where the rescaled density
decays like the envelope $e(u)$ of \eqref{eq:airy-envelope}; the
exterior becomes the band $u<0$, where Airy functions oscillate.
Thresholds at Airy scale lie in the band, and the exterior sign
condition becomes a sign condition on a left half-line
$u\le u_T$. The origin condition makes the integral of the limit
nonpositive. The limiting problem is therefore a sign problem for
functions in $\mathcal G$ on the real line.
In the next section we combine it with the ray sign and
\ref{lem:qual-compact} to rule out a zero limit and preserve the
signed-integral inequality.

\section{The Airy extremal problem}\label{sec:airy-model}

By \ref{lem:radial-compactness}, rescaled Hankel eigenfunctions
of bounded mass have subsequential limits in the Airy class
$\mathcal G$ of \eqref{eq:airy-class}. For normalized feasible
profiles with convergent rescaled cutoffs (and convergent prescribed
site coordinates), the ray and site signs pass by local uniform
convergence. The negative parts vanish on a common left ray and
are tight on the right by the deep-lobe estimate.
Thus \ref{lem:qual-compact} below gives a nonzero limit with
nonpositive integral, despite possible escape of positive mass.
At one level the limiting
problem therefore asks how far the ray $(-\infty,u_1]$ can extend
if a nonzero $F\in\mathcal G$ is nonnegative there and
$\int_{\mathbb R}F\le0$. Positive quadrature answers this question
by testing the sign at its nodes. It also identifies which node
sets the cutoff when extra signs are prescribed. The proofs of
the Airy results are in Appendix~\ref{app:airy}.

\paragraph{The Airy product space.}
The full integrable growth class, not just a selected family of
test functions, is the finite real span of products
of members of the Airy de Branges space
$\mathrm{PW}=H(\sqrt\pi(\Ai+i\Ai'))$ that are real on the real
axis. This identification lets us apply the sampling theory of
$\mathrm{PW}$ to every limiting profile. Its reproducing kernel is
\begin{equation}
 K(u,v)=\int_0^\infty\Ai(u+t)\Ai(v+t)\,dt
 \qquad(u,v\in\mathbb R).
\end{equation}
The Airy transform $\varphi\mapsto\int_0^\infty
\Ai(u+t)\varphi(t)\,dt$ identifies $L^2(0,\infty)$ isometrically
with this space equipped with the Lebesgue $L^2(\mathbb R)$ norm
(\ref{lam:Q2}).
By \ref{thm:airy-product}, every nonnegative member of $\mathcal G$ is $qq^\#$,
$q\in\mathrm{PW}$, where $q^\#(z)=\overline{q(\bar z)}$, and every
signed member $F$ is a difference of two such squares. The
projective product norm of $F$ is the minimum of $\int M$ over
$M\in\mathcal G$ majorizing $|F|$ on $\mathbb R$. The minimum is
attained, and this norm is equivalent to the $L^1$ mass of $F$
on the negative half-axis and on the whole line.
Consequently every isometric sampling measure for $\mathrm{PW}$
is an exact positive quadrature on all of $\mathcal G$.
The proof constructs a majorant from normalized Airy kernel squares
on both sides of the turning point and then factors the nonnegative
functions.

\paragraph{Airy quadrature.}
Let $a_1>a_2>\cdots$ be the zeros of $\Ai$. Every $F\in\mathcal G$ satisfies
\begin{equation}\label{eq:airy-quadrature-intro}
 \int_{\mathbb R}F(u)\,du=\sum_{n\ge1}\frac{F(a_n)}{\Ai'(a_n)^2}.
\end{equation}
The series converges absolutely, with
$\sum_n|F(a_n)|/\Ai'(a_n)^2\le C\int_{-\infty}^0|F|$
(\ref{ap:thmQ}). To control the error at finite radius, unfold
the negative real axis by $u=-z^2$. The function
$zF(-z^2)e^{4iz^3/3}$ has polynomial growth in the upper half-plane
and integrable boundary values on $\mathbb R$.
Hardy-space estimates, in particular the Fej\'er--Riesz inequality,
bound $\oint_{|u|=r}|F(u)|/e(u)\,|du|$ by the $L^1$ norm of $F$
on the negative half-axis and show that the contour integral tends
to zero as $r\to\infty$. Along radii where the Airy denominator has a
uniform lower bound relative to its asymptotic envelope, the contour
integral controls the quadrature error in \ref{ap:thmD}.
The same method gives finite-radius defect estimates for every
Clark angle and polynomial Hermite--Biehler configuration (below).
These quantitative estimates are needed for transfer beyond the
limiting space.

\paragraph{Hermite--Biehler configurations and rigidity.}
Let $P,Q$ be real polynomials such that $Q+iP$ is either a nonzero
constant or has all its zeros in the open lower half-plane.
Then $N=P\Ai+Q\Ai'$ has only real simple zeros $t_1>t_2>\cdots$.
The quadrature \eqref{eq:airy-quadrature-intro} extends to these nodes,
with $\Ai'(a_n)^2$ replaced by $w_n^*=N'(t_n)^2/D(t_n)>0$, where
$D=P(P+Q')-Q(P'+uQ)$ (\ref{gt:1.0pp}).
Put $m=\max(2\deg P+1,2\deg Q+2)$ (with $\deg0=-\infty$) and
\begin{equation}\label{eq:hb-extremal-intro}
 G_N(u)=\frac{N(u)^2}{\prod_{j=1}^m(t_j-u)}\in\mathcal G.
\end{equation}
The key rigidity statement (\ref{lem:hb-uniqueness}, with signs
reversed) is that $F\in\mathcal G$ with $\int F\le0$, $F(t_n)\ge0$
at every node and $F'(t_n)=0$ outside a finite set $J$ of indices
must be of the form
\begin{equation}
 F(u)=\frac{N(u)^2R(u)}{\prod_{j\in J}(t_j-u)},\qquad
 \deg R\le |J|-m,\quad R\in\mathbb R[u].
\end{equation}
Positive quadrature forces $\int F=0$ and all the node values to vanish.
Dividing out the forced zeros gives an entire function; the Airy-growth
contour bound and Cauchy's estimates then bound its degree.
Conversely, all the indicated polynomial quotients have zero integral
and the required node contacts. A negative degree bound permits only
$R=0$, so fewer than $m$ exceptional nodes force $F=0$.
If $F(t_j)\ge0$ for $j<m$ and $F\ge0$ on $(-\infty,t_m]$,
the nodes below $t_m$ are local minima and we can take $J=\{1,\ldots,m\}$.
Then $F=bG_N$ with $b\ge0$.
The simple terminal zero excludes any larger cutoff for a nonzero
multiple. The function $G_N$ itself has zero integral by quadrature
and is nonnegative on the left ray, so it attains the cutoff $t_m$.

\paragraph{One and two levels.}
For $(P,Q)=(1,0)$ the terminal index is $1$ and
$G_{\Ai}=\Ai^2/(a_1-u)$, with a simple zero at $a_1$ and double
zeros at $a_n$ for $n\ge2$. Hence a nonzero $F\in\mathcal G$
with $\int F\le0$ and $F\ge0$ on $(-\infty,u_1]$ has
$u_1\le a_1$; equality forces a positive multiple of $G_{\Ai}$
(\ref{ap:thmB}). Applying this to $G_N$ gives $t_m\le a_1$.

The constant polynomial pairs $(P,Q)=(\cos\alpha,-\sin\alpha)$,
$\alpha\in(-\pi/2,\pi/2]$, have level $m=2$ when $\alpha\ne0$
and give the Clark rules (cf.\ Clark's one-dimensional perturbations
of restricted shifts~\cite{clark})
$\psi_\alpha=\cos\alpha\,\Ai-\sin\alpha\,\Ai'$ with real simple
zeros $z_1(\alpha)>z_2(\alpha)>\cdots$ and $z_n(0)=a_n$.
For every $F\in\mathcal G$,
\begin{equation}\label{eq:clark-intro}
 \int_{\mathbb R}F=\sum_n
 \frac{F(z_n(\alpha))}{\Ai'(z_n(\alpha))^2-z_n(\alpha)\Ai(z_n(\alpha))^2}
\end{equation}
(\ref{gt:1.1}). Given $u_1>a_1$ there is a unique $\alpha\ne0$
with $z_1(\alpha)=u_1$. If a nonzero $F\in\mathcal G$ has
$\int F\le0$, $F(u_1)\ge0$ and $F\ge0$ on $(-\infty,u_2]$,
the terminal index $m=2$ gives $u_2\le z_2(\alpha)$.
At equality the feasible functions are exactly the positive multiples
of $\psi_\alpha^2/((u-z_1)(u-z_2))$ (\ref{gt:1.2}).
Thus prescribing one sign above the first Dirichlet zero moves
the extremal cutoff to the second Clark zero for the angle selected
by that site. As a function of $u_1$,
each later Clark node increases with derivative strictly between $0$
and $1$ (\ref{lem:clark-node-motion}). Indeed, the nodes solve
$r(z_n)=r(u_1)$ for $r=\Ai'/\Ai$; since
$r'(u)=u-r(u)^2<0$ between consecutive poles, implicit
differentiation gives
\begin{equation}
 \frac{dz_n}{du_1}=
 \frac{u_1-r(u_1)^2}{z_n-r(u_1)^2}\in(0,1)
 \qquad(n\ge2).
\end{equation}
Thus the terminal squared-radius coefficient $-z_2/\beta_1$
is a strictly increasing, $1$-Lipschitz function of the prescribed
shell coefficient $-u_1/\beta_1$.

\paragraph{Characterization of the class.}
For the one-dimensional transform in the Airy variable we use
angular frequency: $\widehat F(\xi)=\int_{\mathbb R}F(u)e^{-i\xi u}\,du$.
A real $F\in L^1(\mathbb R)$ is almost everywhere equal to a member
of $\mathcal G$ if and only if the twisted transform
$k\,e^{-i\xi^3/12}\widehat F(\xi)$, $k=2^{2/3}$, is the boundary
function of a bounded analytic function in the upper half-plane.
Equivalently, $F=\int\Phi_\tau\,d\mu(\tau)$ in the sense of tempered
distributions, with $\mu$ supported in $[0,\infty)$ and
$\Phi_\tau(u)=\Ai(k(u+\tau))$ (\ref{gt:3.1}).
The twist turns each translate into the plane wave $e^{i\xi\tau}$;
the one-sided support of the distribution is the Airy analogue of
the Paley--Wiener condition. At imaginary arguments $\zeta=iy$,
$y>0$, the twisted transform is $k\,\mathscr L_y(F)$, where
$\mathscr L_y$ is the normalized Laplace transform of
Section~\ref{sec:ce-shells}.

\paragraph{Qualitative mass transfer.}
For unit total variation and nonpositive signed mass, at least
half the mass is negative. Tightness of the negative parts keeps
that mass in the limit. If the limit has zero integral, it must
also retain all the positive mass. This is the compactness step
used in \ref{ft:L2}, \ref{thm:ce-physical-profile} and
\ref{prop:ce-one-profile}.

\begin{result}[Qualitative mass transfer under local convergence]{Lemma}\label{lem:qual-compact}
Let $F_j$ be real integrable functions on a locally compact,
$\sigma$-compact metric space $X$ with a locally finite positive
measure $\mu$. Assume $\|F_j\|_1=1$, $\limsup_j\int F_j\le0$ and
$F_j\to F$ in $L^1$ on compact subsets. If the negative parts $(F_j)_-$ are tight, in the sense that for
every $\eta>0$ there is a compact $K$ with
$\limsup_j\int_{K^c}(F_j)_-\,d\mu<\eta$, then $F\in L^1(\mu)$ and
\begin{equation}
 \|F\|_1\le1,\qquad \int F\le0,\qquad \int F_-\ge\tfrac12.
\end{equation}
If $\int F=0$, then $\|F\|_1=1$ and $F_j\to F$ in $L^1$.
In particular, on $\mathbb R$ with Lebesgue measure the tightness
hypothesis follows from $F_j\ge0$ a.e.\ on $(-\infty,v_j]$,
$v_j\to v\in\mathbb R$, and
\begin{equation}\label{eq:qual-compact-tight}
 \lim_{R\to\infty}\limsup_{j\to\infty}\int_R^\infty |F_j(u)|\,du=0.
\end{equation}
If $F$ is continuous, the ray sign passes to $F$ and
$\int_v^\infty F_-\ge\tfrac12$.
\end{result}
\begin{proof}
On compact sets the positive and negative parts converge in $L^1$,
since taking either part is $1$-Lipschitz. Exhaustion by compact sets
and negative-part tightness give
$\int(F_j)_-\to\int F_-\ge1/2$, since
$\int(F_j)_-=(1-\int F_j)/2$.
Exhaustion likewise gives
$\int F_+\le\liminf_j\int(F_j)_+=1-\int F_-\le\int F_-$.
Thus $\|F\|_1\le1$ and $\int F\le0$.
If $\int F=0$, both limiting masses equal $1/2$, so the integrals
of both parts converge and local $L^1$ convergence upgrades to global
$L^1$ convergence by exhaustion. In the ray setting the negative parts
vanish to the left of the bounded cutoffs, so the displayed tail bound
gives their tightness. The limiting ray sign follows by local $L^1$
convergence and continuity, hence $\int_v^\infty F_-=\int F_-$.
\end{proof}

\newcommand{\fthyp}[2]{\textlabel{#1}{#2}\textbf{#2}}

\section{Fold universality}\label{ft:sec}

The Airy lower bound uses a signed-mass inequality and a
holomorphic estimate near a cubic turning point. We state these
inputs separately so that the argument applies to Hankel
eigenfunctions, the negative projection of Cohn--Elkies pairs,
and modular crossing tests \cite{ModularCompanion}. Sections~\ref{ft:hyp}--\ref{ft:thmsec} treat competitor
compactness, universality of the Airy coefficient and the limiting
profile, and finite-disc lower remainders; Appendix~\ref{ft:dual}
separates the dual-measure pairing and weight-recovery lemmas (used
in~\cite{ModularCompanion}); and Section~\ref{sec:ft-twoedge}
upgrades the lower remainder to $O(1)$ when global two-edge feedback
is available.

A reader interested only in the problems of this paper may keep the
Hankel case in mind throughout: there $\tilde c=c$, $\xi_*=\pi^{-2}$,
$\beta=\beta_1$, and the envelope perturbation $\upsilon_c$ and the
origin slack $\eta_{\mathrm{vac}}$ vanish (Section~\ref{sec:thresholds}).
The hypotheses \ref{ft:H2hol}, \ref{ft:H4a} and \ref{ft:H4b} and the
conclusions \ref{ft:C5b} and \ref{ft:C5c} are not used for the Hankel
or Cohn--Elkies thresholds and may be skipped on a first reading.

\subsection{Competitor hypotheses and Airy inputs}\label{ft:hyp}
Consider a family of sign problems indexed by $c$, with effective
large parameter $\tilde c=\tilde c(c)\to\infty$. For each $c$,
let $\rho_c>0$ be a weight on the positive real axis and let
the problem specify its class of admissible real functions $g$,
including the origin condition. For $0<M[g]:=\int|g|\rho_c<\infty$,
write $\Psi_g=g\rho_c/M[g]$ for the normalized signed density
in the physical variable $x=\tilde c\,\xi$. An admissible nonzero
$g$ is \emph{feasible at $T$} if $g\ge0$ on $[T,\infty)$.
The origin condition is used below only through \ref{ft:H1}. Increasing $T$ preserves feasibility; we refer to this
monotonicity as \textlabel{ft:M}{(M)}\textup{(M)}. The \emph{threshold} $T_c$
is the infimum of the $T$ at which a feasible $g$ exists,
with $T_c=+\infty$ if there is no such $T$.

The Airy envelope is the weight $e(u)=\exp(-\tfrac43\operatorname{Re}u^{3/2})$ of Appendix~\ref{app:airy}, the Airy
extremal is $f_*(u)=\Ai(u)^2/(a_1-u)$, and $L_*:=\|f_*\|_1/2$.
Since $\int f_*=0$, both its positive and negative masses are $L_*$. The
structure of the problem enters through two constants, a leading slope
$\xi_*>0$ and a fold coefficient $K_\xi>0$. Put
$\beta:=(3K_\xi/4)^{2/3}$ and
\begin{equation}
  A:=\frac{|a_1|}{\beta}=|a_1|\Bigl(\frac{4}{3K_\xi}\Bigr)^{2/3}.
\end{equation}

\medskip
\noindent\fthyp{ft:H1}{H1} (band positivity and origin sign). There is $\eta_{\mathrm{vac}}(c)\ge0$ with $\eta_{\mathrm{vac}}(c)\to0$ such that every $g$ feasible at $T$ has $\int\Psi_g\le\eta_{\mathrm{vac}}(c)$ (and, by definition, $\Psi_g\ge 0$ a.e.\ on $[T,\infty)$). (The quantity $\eta_{\mathrm{vac}}$ is the slack allowed in the origin condition, called the vacuum defect in the modular application. The exact origin condition gives $\eta_{\mathrm{vac}}\equiv0$ for the Hankel and scalar modular problems; in the continuous-spin modular bootstrap (see \cite{ModularCompanion}) the calibrated defect is $O(\tilde c^{-2/3}(\log\tilde c)^{2/3})$.) No further property of the origin condition is used in the
competitor conclusions, which is why the same lower-bound argument
applies to both Hankel eigenvalue signs.

\medskip
\noindent\fthyp{ft:H2}{H2} (holomorphic Airy envelope around a cubic fold). There are $c_0$, $r_0>0$, $a_0>0$, $C_0$, $\kappa>0$, $N_0\ge 0$, $q\ge 0$ and $\upsilon_c\ge 0$ with $\upsilon_c\to 0$, such that for every $c\ge c_0$:
\begin{itemize}
\item (chart) $u_c(\xi)=\tilde c^{2/3}u_\infty(\xi)$, where $u_\infty$
is holomorphic and injective on $D(\xi_*,r_0)$, real on its real
diameter, and satisfies
$u_\infty(\xi)=\beta(\xi_*-\xi)(1+O(\xi-\xi_*))$.
Put $\Wwin_c=a_0\tilde c^{1/3}$ and take $a_0$ small enough that
$D_c=\{|u|\le\Wwin_c^2\}$ lies in the image of the chart. For its
inverse $\xi_c=u_c^{-1}$ we require
$\xi_c([-\Wwin_c^2,\Wwin_c^2])\subset(0,\infty)$, which is automatic
if $r_0<\xi_*$. The change of variables gives the real rescaled
density
\begin{equation}
 \tilde\Psi_g(u)=\Psi_g(\tilde c\,\xi_c(u))\,\tilde c|\xi_c'(u)|
 \qquad (-\Wwin_c^2\le u\le\Wwin_c^2).
\end{equation}
It preserves signed mass and total variation on this interval.
The chart reverses orientation. The decaying lobe is $u>0$ and the
oscillatory band is $u<0$.
\item (envelope) for every $K>0$ (the constants below depend on $K$) and every $g$ feasible at some $T\le\xi_*\tilde c+K\tilde c^{1/3}$ --- by \ref{ft:M} these are the $g$ feasible at $\xi_*\tilde c+K\tilde c^{1/3}$ --- one has $\tilde\Psi_g=\tilde\Psi_g^h+r_g$ on $[-\Wwin_c^2,\Wwin_c^2]$, where $\|r_g\|_\infty\le C_0e^{-\kappa\tilde c}$ and $\tilde\Psi_g^h$ is holomorphic on $D_c$, real on $\R$, with, off the cut $(-\infty,0]$,
\begin{equation}
|\tilde\Psi_g^h(u)|\le C_0\,e(u)\exp(\upsilon_c\operatorname{Re}\sqrt u)\,(1+|u|)^{N_0}\,(\operatorname{Re}\sqrt u)^{-q};
\end{equation}
\item (far lobe) $\int_{u_c(x/\tilde c)>\Wwin_c^2}|\Psi_g|\,dx\le\delta_{\mathrm{lobe}}(c)\to 0$, for the same $g$ (for this mass notation, points outside the chart to its left
count as $u_c=+\infty$, and points outside it to its right
as $u_c=-\infty$).
\end{itemize}
The constant $C_0$ may depend on $K$ and is uniform in $c$ and $g$.
Here the bound on $r_g$ is pointwise on the real interval, so it
also applies at each prescribed site. Shrinking $a_0$ preserves
the hypotheses, with at most an exponentially small addition to
$\delta_{\mathrm{lobe}}$. Indeed, on the removed part of the lobe,
$u$ is positive and of order $\tilde c^{2/3}$. The Airy envelope
and the bound on $r_g$ give total variation $O(e^{-\kappa'\tilde c})$
there for some $\kappa'>0$, even after integration over an interval
of length $O(\tilde c^{2/3})$. This preserves the rate in
\ref{ft:H2plus}. Exact holomorphy ($r_g\equiv 0$) is called \textlabel{ft:H2hol}{H2-hol}\textup{(H2-hol)}.

\medskip
\noindent\fthyp{ft:H2plus}{H2+} (rates). $\upsilon_c=O(\tilde c^{-1/3}\log\tilde c)$ and $\eta_{\mathrm{vac}}+\delta_{\mathrm{lobe}}=O(\tilde c^{-1/3}\log\tilde c)$. (The Hankel, Cohn--Elkies and modular rows of Table~\ref{tab:ft-instances} have $\delta_{\mathrm{lobe}}=O(e^{-\kappa\tilde c})$; the Virasoro and $\mathcal N=1$ instances (see \cite{ModularCompanion}) have $\upsilon_c=C_1\tilde c^{-1/3}\log\tilde c$, and the $U(1)^c$ instance has $\upsilon_c=0$.)

\medskip
\noindent\fthyp{ft:H3}{H3} (matching construction). There is $R^+(c)=o(\tilde c^{1/3})$ such that some $g$ is feasible at $\xi_*\tilde c+A\tilde c^{1/3}+R^+(c)$ for all large $c$.

\medskip
\noindent\fthyp{ft:H4}{H4} (rigidity inputs). This has two parts: \textlabel{ft:H4a}{H4a}\emph{H4a} (analyticity of the weight), requiring that \ref{ft:H2hol} holds and $W_c(u):=\tilde c\,\rho_c(\tilde c\,\xi_c(u))\,\xi_c'(u)$ is holomorphic and zero-free on each compact set for large $c$; and \ref{ft:H4b} (dual-measure designs, stated in Appendix~\ref{ft:dual}).

\medskip
Hypotheses \ref{ft:H1} and \ref{ft:H2} are the basic ones. The others are
used only where \ref{ft:FT} below says so: \ref{ft:H2plus} for the
logarithmic form of the lower remainder (conclusion~\ref{ft:C3}) and of the rate for
fixed prescribed levels (conclusion~\ref{ft:C5d}; without \ref{ft:H2plus} the lower remainder \eqref{ft:param-remainder}, stated in terms of $\upsilon_c$, $\eta_{\mathrm{vac}}$ and $\delta_{\mathrm{lobe}}$, holds), \ref{ft:H3} for the upper
bound and the sharp Airy coefficient (conclusions~\ref{ft:C4} and~\ref{ft:C2}),
and \ref{ft:H4a} for the zero convergence in \ref{ft:C5b}.
The dual-measure conclusion \ref{ft:C5c} is independent of the
competitor hypotheses and uses only \ref{ft:H4b}.

The content of \ref{ft:H2} is that the envelope exponent is exactly
$-(4/3)\operatorname{Re}u^{3/2}$. Bounded $\upsilon_c$ suffices for the slope localization~\ref{ft:C1}.
For the sharp Airy coefficient~\ref{ft:C2}, its convergence to zero matters:
the Airy-model translate $f_*(u-\delta)$ satisfies an envelope of
type \ref{ft:H2} with $N_0=q=0$ and $\upsilon_c=2\delta$ for a fixed
$\delta>0$, but has cutoff $a_1+\delta$.

\paragraph{Airy inputs.}\label{ft:airy}
The proof of \ref{ft:FT} uses the Airy quadrature and extremal results of Section~\ref{sec:airy-model} and Appendix~\ref{app:airy}: finite-disc contour quadrature for $\Ai$ (\ref{ap:thmD}) and for $\psi_\alpha$ and polynomial Hermite--Biehler data (\ref{gt:1.0}, \ref{gt:1.0pp}(2)); global quadrature on $\mathcal G$ (\ref{ap:thmQ}, \ref{gt:1.1}, \ref{gt:1.0pp}(3)); and the one-level, two-level, and general Hermite--Biehler extremal theorems (\ref{ap:thmB}, \ref{gt:1.2}, \ref{lem:hb-uniqueness}).
The value of the Airy coefficient has a simple explanation: $f_*$ is the last-node Gauss/Clark extremal of the Airy de Branges space $\mathcal H(E)$~\cite{deBranges1968}, $E=\sqrt\pi(\Ai+i\Ai')$, vanishing simply at $a_1$ and doubly at $a_n$ ($n\ge 2$), so $\int f_*=0$ by quadrature and the $\tilde c^{1/3}$ coefficient is $|a_1|$ times the Airy scale of the fold.

\subsection{The fold-tip theorem and competitor compactness}\label{ft:thmsec}

The theorem first locates the threshold in the Airy window.
Near the optimal coefficient, the limiting quadrature then
identifies the profile and its node contacts. Matching upper
bounds require a construction for the kernel at hand
(\ref{ft:H3}); they are not a consequence of the local fold
envelope. The statement about dual measures uses the
pairing hypotheses of Appendix~\ref{ft:dual}.

\begin{result}[Fold-tip universality]{Theorem}\label{ft:FT}\label{thm:fold-tip}
The competitor conclusions below assume \ref{ft:H1} and \ref{ft:H2};
when $T/\tilde c$ is in the chart, write $u_1:=u_c(T/\tilde c)$
for the threshold coordinate of a feasible $g$. The dual-measure conclusion \ref{ft:C5c} instead assumes
only \ref{ft:H4b}.
\begin{enumerate}[label=\textbf{(C\arabic*)},ref=C\arabic*,leftmargin=3em,align=left]
\item\label{ft:C1} \textbf{Slope.} Every $g$ feasible at some $T$ has $T\ge\xi_*\tilde c-C\tilde c^{1/3}$ for $c\ge c_1$, for some $c_1\ge c_0$; in particular $T_c\ge\xi_*\tilde c-C\tilde c^{1/3}$.
\item\label{ft:C2} \textbf{Airy coefficient.} $\liminf_{c\to\infty}(T_c-\xi_*\tilde c)\tilde c^{-1/3}\ge A$. Under \ref{ft:H3}, $T_c=\xi_*\tilde c+A\tilde c^{1/3}+o(\tilde c^{1/3})$.
\item\label{ft:C3} \textbf{Lower remainder.} Under \ref{ft:H2plus}, every feasible $g$ has $T\ge\xi_*\tilde c+A\tilde c^{1/3}-C\log\tilde c$ for $c\ge c_1$ ($C$, $c_1$ ineffective, by compactness). This order cannot in general be improved using the local envelope alone (see \ref{u1cl:rem}). Without \ref{ft:H2plus} the same bound holds with the parameter-dependent remainder $C(\log\tilde c+\tilde c^{1/3}[\upsilon_c+\eta_{\mathrm{vac}}+\delta_{\mathrm{lobe}}]+\tilde c^{-1/3})$, the case $m=1$, $D_{\mathrm{off}}=0$ of \eqref{ft:param-remainder}.
\item\label{ft:C4} \textbf{Conditional recovery.} The upper estimate
$T_c\le\xi_*\tilde c+A\tilde c^{1/3}+R^+(c)$ is precisely the
construction supplied by \ref{ft:H3}; it is recorded here to
distinguish the two sides of the sharp coefficient in \ref{ft:C2}.
\item\label{ft:C5} \textbf{Rigidity and prescribed levels.} For (a)--(b), let $g_c$ be feasible at a threshold $T(g_c)\le\xi_*\tilde c+A\tilde c^{1/3}+o(\tilde c^{1/3})$ (in particular, approximate minimizers at this scale whenever
\ref{ft:H3} holds). The dual-measure assertion (c) has independent hypotheses, and (d) concerns arbitrary fixed Hermite--Biehler levels.
\begin{enumerate}[label=(\alph*),ref=C5(\alph*),leftmargin=2.5em]
\item\label{ft:C5a} The profile and mass conclusions of \ref{ft:C5d}
hold with $N=\Ai$, so the normalized limit is $f_*/(2L_*)$.
\item\label{ft:C5b} Under \ref{ft:H4a}, the zero convergence in
\ref{ft:C5d} holds with $t_n=a_n$: a simple real zero near $a_1$
and two zeros counted with multiplicity near each $a_n$, $n\ge2$.
\item\label{ft:C5c} \textbf{Dual measures.} Under \ref{ft:H4b} alone (Appendix~\ref{ft:dual}) at the Hermite--Biehler level $N=P\Ai+Q\Ai'$, the rescaled dual measures $\mu_c$ converge vaguely to the Hermite--Biehler quadrature measure $\sum_n w_n^{*-1}\delta_{t_n}$, so the limiting measure assigns its quadrature weight to each prescribed level; for $N=\Ai$ this is the Airy quadrature measure $\sum_n\Ai'(a_n)^{-2}\delta_{a_n}$.
\item\label{ft:C5d} \textbf{Fixed prescribed levels.} Fix $N$ with terminal index $m$
as in \eqref{eq:hb-extremal-intro}. For a sequence of feasible competitors $g=g_c$, if $g(T_{j,c})\ge0$ at
$T_{j,c}=\xi_*\tilde c-(t_j/\beta)\tilde c^{1/3}+o(\tilde c^{1/3})$
for $j<m$, the terminal threshold has
$\liminf (T-\xi_*\tilde c)\tilde c^{-1/3}\ge -t_m/\beta$.
Suppose the physical sites are
$T_{j,c}=\xi_*\tilde c-(t_j/\beta)\tilde c^{1/3}+r_{j,c}$ with $|r_{j,c}|\le D_{\mathrm{off}}$ and $D_{\mathrm{off}}=o(\tilde c^{1/3})$.
Then there are $C$ and $c_1$, independent of $g$ and of the offsets $r_{j,c}$ beyond the bound $D_{\mathrm{off}}$, with
\begin{equation}\label{ft:param-remainder}
 T\ge \xi_*\tilde c-\frac{t_m}{\beta}\tilde c^{1/3}
 -C\Bigl(D_{\mathrm{off}}+\log\tilde c+\tilde c^{1/3}\bigl[\upsilon_c+\eta_{\mathrm{vac}}+\delta_{\mathrm{lobe}}\bigr]+\tilde c^{-1/3}\Bigr),\qquad c\ge c_1 .
\end{equation}
In particular, under \ref{ft:H2plus} and offsets $D_{\mathrm{off}}=O(\log\tilde c)$,
$T\ge \xi_*\tilde c-(t_m/\beta)\tilde c^{1/3}-C_-\log\tilde c$.
When the terminal coefficient $(T-\xi_*\tilde c)\tilde c^{-1/3}$
tends to $-t_m/\beta$,
$\tilde\Psi^h_{g_c}\to G_N/\|G_N\|_1$ locally uniformly on $\C$,
the real chart densities $\tilde\Psi_{g_c}$ (extended by zero off the
chart interval) converge to the same limit in $L^1$, and
$\int\Psi_{g_c}\to0$.
Under \ref{ft:H4a}, on every fixed disc whose boundary avoids the nodes,
the zeros of $G_c:=-M[g_c]\,\tilde\Psi^h_{g_c}/W_c$, the analytic continuation of $u\mapsto g_c(\tilde c\,\xi_c(u))$ from the chart interval,
converge to the nodes in that disc: one simple real zero near each
of $t_1,\ldots,t_m$, and two counted with multiplicity near each
later node (a double real zero or a nonreal conjugate pair).
There are no other zeros on the disc for large $c$.
For $m=2$ this includes the fixed Clark rule with
$t_1=-\beta A_1>a_1$ and $t_2=z_2(\alpha)$.
\end{enumerate}
\end{enumerate}
\end{result}

\paragraph{Instances.}\label{ft:instances}

The basic fold hypotheses \ref{ft:H1}--\ref{ft:H2} are verified
for the Hankel, Cohn--Elkies and modular rows below.
The Fox row is a conditional illustration, not an additional
threshold theorem.
Each row of Table~\ref{tab:ft-instances} gives the leading slope $\xi_*$, the fold coefficient $K_\xi$, the resulting coefficient
$A=|a_1|/\beta$ of \ref{ft:C2}, the size $\upsilon_c$ of the envelope perturbation in \ref{ft:H2}, and where the matching
upper bound (\ref{ft:H3}, \ref{ft:C4}) comes from.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{0.25\linewidth}p{0.25\linewidth}p{0.15\linewidth}p{0.27\linewidth}@{}}
\toprule
problem & $\xi_*$, $K_\xi$, $A$ & $\upsilon_c$ & matching construction (\ref{ft:H3})\\
\midrule
Hankel threshold, both signs of the eigenvalue, real $c$ &
$\xi_*=\pi^{-2}$, $K_\xi=4\pi^2/\sqrt3$, $\beta=(\pi^2\sqrt3)^{2/3}$, $A\simeq0.3523364248$ & $0$ &
two-sided $O(1)$, \ref{thm:hankel-one-two}; all Hermite--Biehler levels, \ref{thm:hb-thresholds}\\
Cohn--Elkies radius, competitor $f\propto\widehat h-h$ (negative Fourier eigenprojection) & as for the Hankel threshold, $\varepsilon=-1$ & $0$ &
two-sided $O(1)$ at one level, \ref{thm:ce-radius}; at other levels when the canonical Laplace condition holds, {Theorem\nobreakspace  {}S4.13}\\
Fox's symmetric Fourier kernel~\cite{Fox1961} of Meijer type $G^{2,0}_{0,4}$ (an involution whose Mellin multiplier is a ratio of gamma factors) &
$\xi_*=1$, $K_\xi=\tfrac23$, $\beta=2^{-2/3}$, $A=2^{2/3}|a_1|\simeq3.7115141630$ & $0$ &
two-sided $O(1)$, both signs, at one level and at every fixed Hermite--Biehler level, expected (not proved here; see below)\\
Virasoro, $\mathcal N=1$ super-Virasoro, $\mathcal W_N$ and $U(1)^k\times$Vir characters at fixed weight (scalar crossing; \cite{ModularCompanion}) &
$\xi_*=\operatorname{arcsinh}(1)^2/(3\pi^2)$, $K_\xi\simeq32.7579383401$, $A\simeq0.2766597045$ & $C_1\tilde c^{-1/3}\log\tilde c$ &
two-sided $O(1)$ at one and two levels, \cite{ModularCompanion}\\
\bottomrule
\end{tabular}
\caption{Instances of the fold-tip theorem: leading slope, fold coefficient, Airy coefficient,
envelope perturbation and the source of the matching upper bound.}
\label{tab:ft-instances}
\end{table}

\noindent\emph{Discharge of the hypotheses.}
The common Hankel verification of \ref{ft:H1}, \ref{ft:H2}
and \ref{ft:H2plus} is in the proof of \ref{gt:7.5}; it applies
to both eigenvalues and hence to the negative projection of a
Cohn--Elkies pair.
The upper bounds indicated in the table give \ref{ft:H3} at the
one-level datum. At fixed prescribed levels use
\ref{thm:hb-thresholds} or, in the canonical Cohn--Elkies case,
{Theorem\nobreakspace  {}S4.13}.
For the Hankel and Cohn--Elkies rows the real profile agrees with a holomorphic
one only up to an exponentially small remainder, so exact holomorphy
\ref{ft:H2hol}, and hence \ref{ft:H4a}, is not available there; the conclusion
\ref{ft:C5b} and the zero-convergence clause of \ref{ft:C5d} are therefore not
asserted for these rows.

\noindent In the modular rows \ref{ft:H1} holds with $\eta_{\mathrm{vac}}=0$, and $\tilde c=c-1$ in the Virasoro rows ($c-3/2$ for
$\mathcal N=1$). The continuous-spin Virasoro problem satisfies \ref{ft:H1}
with $\eta_{\mathrm{vac}}=O(\tilde c^{-2/3}(\log\tilde c)^{2/3})$ and is treated in \cite{ModularCompanion}; there only the negative deep-lobe mass is bounded, not the absolute far-lobe mass of \ref{ft:H2}. In the fixed-weight modular rows the two-edge lower bound also allows vacuum slack $O(\tilde c^{-1/3})$ at every fixed Hermite--Biehler level~\cite{ModularCompanion}.

\medskip
\noindent\emph{Dual measures (hypothesis \ref{ft:H4b}, conclusion \ref{ft:C5c}).}
Hypothesis \ref{ft:H4b} is verified only in the modular rows, where the designs are the Airy comb designs of the companion
paper~\cite{ModularCompanion}: at the one-level datum $N=\Ai$ (with the windows of its comb family) and at the
two-level Clark data; see the note on diagonal approximation after \ref{ft:H4b}. For fixed Hermite--Biehler data with $m\ge3$ tapered combs supply the
designs in the modular rows, and the resulting spectral rigidity at every such level is proved in \cite{ModularCompanion}, including positive finite mixtures and uniformly dominated sources, together with exact common clusters and inactivity of extra sites at the finite-charge optimum. For the Hankel and Cohn--Elkies rows no one-sided window designs are constructed here, so
\ref{ft:C5c} is not verified for them: it is conditional on \ref{ft:H4b}. In every row the other conclusions of \ref{ft:FT} do not use \ref{ft:H4b}.

\medskip
\noindent\emph{Conditional extensions.}
For the Fox kernel the vacuum identity gives \ref{ft:H1}
with $\eta_{\mathrm{vac}}=0$ and the explicit saddle equation at
$\xi_*=1$ gives the fold coefficient displayed in the table.
The holomorphic envelope and far-lobe estimates of \ref{ft:H2}
are not verified here. Verifying these and adapting the Mellin-strip
criterion \ref{teb:mellin}, the two-edge argument of
Section~\ref{sec:ft-twoedge} and the lift of Appendix~\ref{sec:u1c}
would give the expected law
$T_c^\pm=c+2^{2/3}|a_1|c^{1/3}+O(1)$ and the analogous fixed-level
bounded remainders. No result of this paper relies on that extension.

For the unflavoured $\mathcal N=(2,2)$ Neveu--Schwarz problem,
with $\tilde c=c-3$ and the constants of the modular row,
\ref{ft:H1}, \ref{ft:H2} and the one-level conclusions of \ref{ft:FT}
can be shown for long, generic chiral/antichiral and endpoint
character rows, including a two-sided $O(1)$ law over a closed
weight-two test class (for compactly supported finite-order
functionals only the lower bound is known).
The two-level upper transfer is available there only without the
BPS rows. Neither proof is given here or in \cite{ModularCompanion},
nothing here depends on them, and this problem is not one of the modular
rows in the table.

\medskip
\noindent\emph{Remark (scope).}
\ref{ft:FT} concerns densities with a holomorphic extension near the fold, and the weak threshold $T_c$ of this paper (the
origin condition $\varepsilon f(0)\le0$ is allowed to be an equality). It does not apply to lattice problems such as the
Delsarte linear program for binary codes in the Krawtchouk basis, where the Airy coefficient $|a_1|/(3\pi/2)^{1/3}$ nevertheless
reappears, and the strict threshold ($\varepsilon f(0)<0$) is bounded below by $T_c$ but is not claimed to equal it.

\subsubsection*{Proof of the competitor conclusions (\ref{ft:C1}--\ref{ft:C5b}, \ref{ft:C5d})}

The proof is by blow-up. \ref{ft:L1} gives uniform tails, and \ref{ft:L2} combines Montel's theorem with the qualitative mass transfer of \ref{lem:qual-compact}; the Airy extremal results then identify the limits. The quantitative bounds also use the finite-disc estimate of \ref{ft:riesz}. (The proof of \ref{ft:C5c} is given in Appendix~\ref{ft:dual}.)

\begin{result}[uniform tails]{Lemma}\label{ft:L1}
For $K>0$ and each $c\ge c_0$ let $m_{K,c}(R):=\sup\int_{u_c(x/\tilde c)>R}|\Psi_g|\,dx$ over $g$ feasible at some $T\le\xi_*\tilde c+K\tilde c^{1/3}$, put $\bar\alpha:=\sup_{c\ge c_0}\upsilon_c$ (finite after enlarging $c_0$, since $\upsilon_c\to0$) and $\eta_K(R):=C_0\int_R^\infty e^{-(4/3)v^{3/2}+\bar\alpha\sqrt v}(1+v)^{N_0}v^{-q/2}\,dv$. Then for all $R>0$ and $c\ge c_0$
\begin{equation}
m_{K,c}(R)\le\eta_K(R)+2\Wwin_c^2C_0e^{-\kappa\tilde c}+\delta_{\mathrm{lobe}}(c),
\end{equation}
so $\limsup_{c\to\infty}m_{K,c}(R)\le\eta_K(R)\to 0$ as $R\to\infty$. (The supremum over $c\ge c_0$ at fixed $R$ need not tend to $0$: at fixed $c$ the far lobe counts as $u_c=+\infty$.) Below $m(R):=m_{K,c}(R)$ at the $c$ under consideration, with $K=1$ in \ref{ft:C1} and $K=A+1$ in \ref{ft:C3}.
\begin{proof}
$\{u_c(x/\tilde c)>R\}\subset\{R<u_c\le \Wwin_c^2\}\cup\{u_c>\Wwin_c^2\}$ (the first set is empty if $R\ge \Wwin_c^2$). On the first, $\int|\Psi_g|\,dx=\int|\tilde\Psi_g|\,du\le\eta_K(R)+2\Wwin_c^2C_0e^{-\kappa\tilde c}$ by the envelope ($\upsilon_c\le\bar\alpha$) and $\|r_g\|_\infty\le C_0e^{-\kappa\tilde c}$; the second is the far-lobe clause.
\end{proof}
\end{result}

\begin{result}[blow-up compactness]{Lemma}\label{ft:L2}
Let $g_j$ be feasible at $T_j$, $c_j\to\infty$, with $|T_j-\xi_*\tilde c_j|\le K\tilde c_j^{1/3}$ (\ref{ft:H2} with this $K$; then $u_{1j}:=u_{c_j}(T_j/\tilde c_j)$ is bounded). Along a subsequence $u_{1j}\to u_1$, $\tilde\Psi^h_{g_j}\to f$ locally uniformly on $\C$, with $f\in\mathcal G\setminus 0$, $f\ge 0$ on $(-\infty,u_1]$, $\int f\le 0$, $\int f_-\ge\tfrac12$ and $\int|f|\le 1$.
\begin{proof}
(i) \emph{Montel.} Off the cut the envelope bounds $\tilde\Psi^h_j$ on compacts. Across the cut, $\log|\tilde\Psi^h_j|$ is subharmonic and the logarithm of the envelope is bounded by $C+q\log_+(1/|\operatorname{Im}u|)$, which is integrable over discs; the sub-mean-value inequality on unit discs gives a uniform bound on compacts for any $q\ge 0$. A subsequence converges locally uniformly to a real entire $f$, with $u_{1j}\to u_1$.

(ii) \emph{Class.} Letting $j\to\infty$ in the envelope ($\upsilon_c\to 0$) gives $\log|f(u)|\le\log C_0+\log e(u)+N_0\log(1+|u|)+q\log_+(1/\operatorname{Re}\sqrt u)$ off the cut. Fix any $u_0\in\C$ with $|u_0|\ge 1$, on or off the cut, and put $\rho:=(1+|u_0|)^{-1/2}$. The function $\operatorname{Re}u^{3/2}$ is continuous on $\C$ (it vanishes on both sides of the cut) and has gradient of modulus $\tfrac32|u|^{1/2}$ off the cut, so $|\log e(u)-\log e(u_0)|\le 2(2|u_0|)^{1/2}\rho\le 3$ on $D(u_0,\rho)$. Since $|\operatorname{Im}u|=2\operatorname{Re}\sqrt u\,|\operatorname{Im}\sqrt u|\le 2|u|^{1/2}\operatorname{Re}\sqrt u$, the average of $\log_+(1/\operatorname{Re}\sqrt u)$ over $D(u_0,\rho)$ is at most $\log(4|u_0|^{1/2})+\log(1/\rho)+C$. The sub-mean-value inequality for $\log|f|$ on $D(u_0,\rho)$ therefore gives $|f(u_0)|\le C(1+|u_0|)^{N_0+q}e(u_0)$ for all $|u_0|\ge 1$, and $f$ is bounded on $|u|\le 1$.

(iii) \emph{Signs and mass.} Extend the decreasing physical-to-window
chart linearly outside the interval mapped to $[-\Wwin_{c_j}^2,\Wwin_{c_j}^2]$,
and push forward the physical signed density by this extended chart,
extending the resulting density $F_j$ by zero off its image.
On the chart $F_j=\tilde\Psi_{g_j}$, and the pushforward preserves signs,
signed mass and total variation. Then $\|F_j\|_1=1$, $\int_{\R}F_j=\int\Psi_{g_j}\le\eta_{\mathrm{vac}}(c_j)\to 0$, $F_j\ge 0$ a.e.\ on $(-\infty,u_{1j}]$, $F_j\to f$ uniformly on compact subsets of $\R$ (since $\|r_{g_j}\|_\infty\to 0$), and $\limsup_j\int_R^\infty|F_j|\le\eta_K(R)\to 0$ as $R\to\infty$ by \ref{ft:L1}. Applying \ref{lem:qual-compact} gives $\|f\|_1\le 1$ (so $f\in\mathcal G$), $f\ge 0$ on $(-\infty,u_1]$, $\int f\le 0$, and $\int_{u_1}^\infty f_-\ge\tfrac12$ (hence $f\not\equiv 0$).
\end{proof}
\end{result}

\emph{Proof of \ref{ft:C1}.} Choose $R_0$ with $\eta_1(R_0)<\tfrac18$; by \ref{ft:L1}, $m(R_0)<\tfrac14$ for all large $c$. Only thresholds below the point with chart coordinate $R_0$ need to be excluded; a threshold to the right of the chart, or with $u_c(T/\tilde c)<R_0$, satisfies the conclusion trivially, because $u_c$ is decreasing in $\xi$ and $u_c(\xi)=\beta(\xi_*\tilde c-\tilde c\xi)\tilde c^{-1/3}(1+o(1))$ on the scale of the chart. So let $g$ be feasible at a threshold $T$ with $T/\tilde c<\xi_c(R_0)$, that is, either $T/\tilde c$ lies in the chart with $u_1:=u_c(T/\tilde c)>R_0$ or $T/\tilde c<\xi_*-r_0$ (to the left of the chart; this is the only way $T$ can lie outside the chart under this hypothesis, and then $u_1:=+\infty$, in agreement with the convention of \ref{ft:H2}). Then $g$ is feasible at $\xi_*\tilde c$ by \ref{ft:M}, so the envelope and \ref{ft:L1} apply to $g$, and $\Psi_g\ge0$ on $[T,\infty)$, so the negative part of $\Psi_g$ lies in $\{x<T\}\subset\{u_c(x/\tilde c)>R_0\}$ (points of $\{x<T\}$ in the chart have $u_c>u_1\ge R_0$, and points to the left of the chart count as $u_c=+\infty$; no point of $\{x<T\}$ lies to the right of the chart). Hence $\int_{u_c>R_0}|\Psi_g|\ge\int(\Psi_g)_-\ge(1-\eta_{\mathrm{vac}})/2$, while $\int_{u_c>R_0}|\Psi_g|\le m(R_0)<\tfrac14$ for large $c$, a contradiction. So $T/\tilde c\ge\xi_c(R_0)$, i.e.\ $T\ge\xi_*\tilde c-(R_0/\beta+o(1))\tilde c^{1/3}$. $\qed$

\emph{Qualitative part of \ref{ft:C5d}.}
Consider a subsequence with finite limiting threshold coefficient,
and apply \ref{ft:L2}. Its nonzero limit $f$ has $\int f\le0$,
is nonnegative on $(-\infty,u_T]$ for the limiting terminal coordinate
$u_T$, and is nonnegative at all $t_j$, $j<m$, by the prescribed signs.
If $u_T\ge t_m$, \ref{lem:hb-uniqueness} gives $f=bG_N$, $b>0$.
The simple terminal zero with negative slope excludes $u_T>t_m$.
At equality $\int f=0$, so the equality case of \ref{lem:qual-compact}
in the proof of \ref{ft:L2} gives $\|f\|_1=1$ and strong $L^1$
convergence of the extended real profiles.
Thus $b=\|G_N\|_1^{-1}$. The discarded mass outside the chart tends to
zero, since its image under the extended chart lies outside
$[-\Wwin_c^2,\Wwin_c^2]$ and $\Wwin_c^2\to\infty$. Uniqueness gives convergence
of the whole family of holomorphic and real profiles at the terminal
coefficient, and $\int\Psi_g\to0$.
This proves the qualitative part of \ref{ft:C5d}.

Taking $N=\Ai$ in the preceding argument gives \ref{ft:C5a}
and the lower bound in \ref{ft:C2} (use approximate minimizers).
Hypothesis~\ref{ft:H3} supplies \ref{ft:C4} and hence the matching
upper bound in \ref{ft:C2}.

\begin{result}[Finite-disc bound at fixed Hermite--Biehler levels]{Lemma}
\label{ft:riesz}\label{lem:finite-airy-bound}
Fix the rule of \ref{gt:1.0pp} with terminal node $t_m$ as in
\eqref{eq:hb-extremal-intro}, and write $\omega_n=1/w_n^*$ for its weights.
Let $p$ be holomorphic on $|u|\le \Wwin^2$, real on the diameter, and satisfy
\begin{equation}\label{ft:riesz-env}
 |p(u)|\le C e(u)e^{\upsilon\operatorname{Re}\sqrt u}
 (1+|u|)^B(\operatorname{Re}\sqrt u)^{-q},
 \qquad u\notin(-\infty,0],\quad 0\le\upsilon\le1 ,
\end{equation}
with $B\in\mathbb R$, $q\ge0$. Suppose $0<x\le1/2$,
$p\ge-r$ up to $t_m+x$ on the diameter, and, at each prescribed
site $j<m$, $p(v_j)\ge-r$ with $|v_j-t_j|\le d\le1/2$ and
$|p'|\le M$ on $[t_j-1,t_j+1]$. Choose $\theta\in(0,1/2]$ so that
\begin{equation}
 2M\theta\sum_{j<m}\omega_j\le s\omega_m/4
\end{equation}
for a fixed $s>0$, and suppose $p(t_m+\theta x)\ge sx-r$.
For a good radius $R\in[\Wwin^2/2,\Wwin^2/2+2]$, assume
$\int_{-R+\theta x}^{R+\theta x}p\le\eta$, with $r,\eta\ge0$.
Then for large $\Wwin$,
\begin{equation}\label{ft:riesz-gap}
 x\le C'\left(d+\upsilon+\frac{\log \Wwin}{\Wwin}+\eta+\Wwin^2r\right).
\end{equation}
The constants depend on the fixed node data and the stated envelope
and slope constants. For $m=1$ take $d=0$ and $\theta=1/2$.
\end{result}
\begin{proof}
Set $\ell=\theta x$, $k=\lceil\log \Wwin\rceil$ and
$H(u)=(1+u/R)^{k+1}p(u+\ell)$. We may assume
$x>C_\theta(\upsilon+\log \Wwin/\Wwin)$, with $C_\theta$ chosen below.
For $j\le m$ the taper at $t_j$ lies in $[1/2,2]$ for large $\Wwin$.
The terminal term is at least $s\omega_m x/2-2\omega_m r$.
The mean-value theorem bounds the loss at the earlier sites by
$2\sum_{j<m}\omega_j(r+M(\ell+d))$. For $n>m$ the taper lies in
$[0,1]$ and the band sign applies at $t_n+\ell$.
The spacing and weight bounds of \ref{gt:1.0p} give
$\sum_{|t_n|<R}\omega_n=O(R)$. Thus the node sum is bounded below by
$s\omega_m x/4-O(d+Rr)$.

On the line put $W(v)=(1+(v-\ell)/R)^{k+1}$.
It is increasing on the interval of integration and
$W(t_m+x)\le1$ since $t_m\le a_1<-1/2$ and $x\le1/2$.
Splitting at $t_m+x$ gives
\begin{equation}
 I_R(H)\le\eta+O(Rr)+
 \int_{t_m+x}^{R+\ell}\bigl(W(v)-W(t_m+x)\bigr)|p(v)|\,dv .
\end{equation}
The last term is $O(k/R)$. Indeed the envelope bounds $p$ on
$[t_m,1]$ by subharmonic averaging across the slit, and gives an
integrable majorant with finite exponential moments for $v\ge1$.
Use $W'(v)\lesssim (k+1)R^{-1}e^{v_+}$ there.

On the arc let $\psi=\pi-|\arg u|$ and $t=\cos(\arg u/2)$.
Then $\psi/\pi\le t\le\psi/2$ and $|1+u/R|=2t\le\psi$.
The shift bound of \ref{ap:E3} gives
$e(u+\ell)\le e(u)e^{-2\ell\sqrt R\,t}$.
Also $\operatorname{Re}\sqrt{u+\ell}\ge\sqrt R\,t$ and
$|\sqrt{u+\ell}-\sqrt u|=O(\ell/\sqrt R)$.
Choose $C_\theta$ such that $\ell\ge2\upsilon$ and
$\gamma=3\ell\sqrt R/(2\pi)\ge C_*\log \Wwin$, where $C_*$ is sufficiently
large in terms of $B,q$. The arc error is bounded by
\begin{equation}
 O\left(R^{B+1-q/2}\int_0^\pi
        \psi^{k+1-q}e^{-\gamma\psi}\,d\psi\right)
 =O\left(R^{B+1-q/2}\frac{\Gamma(k+2-q)}{\gamma^{k+2-q}}\right)
 =O(\Wwin^{-8}),
\end{equation}
by Stirling's bound. Comparing the node sum to the line integral
through \ref{gt:1.0pp}(2) proves
$x=O(d+\eta+Rr+k/R+\Wwin^{-8})$ in this case.
The complementary range of $x$ gives \eqref{ft:riesz-gap}.
\end{proof}

\emph{Proof of \ref{ft:C3}.} Apply the finite-disc argument for \ref{ft:C5d} below with $m=1$.

\emph{Zero rigidity in \ref{ft:C5b} and \ref{ft:C5d}.}
Under \ref{ft:H4a}, the holomorphic profile $\tilde\Psi^h_{g_c}$ agrees with the real profile on the chart interval, and is the analytic continuation of $g_c(\tilde c\,\xi_c(u))$ times a zero-free analytic weight (with the fixed orientation sign of $W_c$, and normalization by $M[g_c]$). Therefore the two have the same zeros in a fixed disc for large $c$. At the fixed-level optimal coefficient the holomorphic profile converges locally uniformly to $G_N/\|G_N\|_1$. Rouch\'e's theorem on small disjoint circles around its nodes, and on the boundary of the fixed disc, gives precisely one zero near each of $t_1,\ldots,t_m$ and two near each later node, with no others. The single zeros are real by conjugation symmetry. Near $t_n$ with $n>m$ the real chart lies strictly inside the nonnegative terminal band for large $c$; a real zero there has even order, so the pair is either double real or nonreal conjugate. Taking $N=\Ai$ gives \ref{ft:C5b}.

\emph{Remainder in \ref{ft:C5d}.}
For the lower bound it suffices to consider competitors with
$u_c(T/\tilde c)=t_m+x$, $x>0$ (called violators below).
These have thresholds below the terminal node in the physical
coordinate, because the chart reverses orientation.
By the coefficient bound and compactness, $x\to0$ uniformly over
violators (this needs only $\upsilon_c,\eta_{\mathrm{vac}},\delta_{\mathrm{lobe}}\to0$ and $D_{\mathrm{off}}=o(\tilde c^{1/3})$). Their holomorphic profiles converge locally in $C^1$ to
$G_N/\|G_N\|_1$. In particular their derivative is at most $-2s<0$
from $t_m$ to $t_m+x$, for some fixed $s>0$, and their derivatives
at the earlier nodes are uniformly bounded on fixed neighborhoods; the same compactness argument, by contradiction along a sequence of violators, makes $s$ and the other constants of \ref{ft:riesz} uniform over all $g$ and all offsets with $|r_{j,c}|\le D_{\mathrm{off}}$.
The sign at $t_m+x$ gives
$\tilde\Psi^h(t_m+\theta x)\ge sx-r_\infty$ for $\theta\le1/2$, with $r_\infty=C_0e^{-\kappa\tilde c}$.
Since $u_c(\xi)=\tilde c^{2/3}\beta(\xi_*-\xi)(1+O(\xi-\xi_*))$, the site $T_{j,c}$ has chart coordinate $t_j-\beta\tilde c^{-1/3}r_{j,c}+O(\tilde c^{-2/3})$, so the earlier sites satisfy the hypotheses of \ref{ft:riesz}
with $d=O(\tilde c^{-1/3}D_{\mathrm{off}}+\tilde c^{-2/3})$, which is at most $\tfrac12$ for large $c$.
For the shifted interval one can take
$\eta=\eta_{\mathrm{vac}}+m_{K,c}(R)+2Rr_\infty$ with $K$ fixed
depending on $t_m$ and a good $R\asymp \Wwin_c^2\asymp\tilde c^{2/3}$. The omitted left tail has nonnegative mass
and the omitted right tail starts above $R$.
By \ref{ft:L1}, $\eta\le\eta_{\mathrm{vac}}+\delta_{\mathrm{lobe}}+O(e^{-\kappa'\tilde c})$ for some $\kappa'>0$ ($\eta_K(R)$ is bounded by $e^{-\kappa'\tilde c}$ because $R^{3/2}\asymp\tilde c$), and $\Wwin_c^2r_\infty$ is also exponentially small.
Thus \ref{ft:riesz} gives
\begin{equation}
 x\le C\bigl(\tilde c^{-1/3}D_{\mathrm{off}}+\tilde c^{-2/3}+\upsilon_c+\tilde c^{-1/3}\log\tilde c+\eta_{\mathrm{vac}}+\delta_{\mathrm{lobe}}\bigr).
\end{equation}
Inverting the chart, $T=\xi_*\tilde c-\beta^{-1}(t_m+x)\tilde c^{1/3}+O(\tilde c^{-1/3})$, where the error comes from the factor $1+O(\xi-\xi_*)$ in $u_\infty$ and $x$ is bounded. This proves \eqref{ft:param-remainder}.
Under \ref{ft:H2plus} and $D_{\mathrm{off}}=O(\log\tilde c)$ every term on the right is $O(\log\tilde c)$ after multiplication by $\tilde c^{1/3}$, which gives the logarithmic form
of \ref{ft:C5d}, including \ref{ft:C3} when $m=1$. $\qed$

\subsection{A bounded remainder from both edges}
\label{sec:ft-twoedge}
The preceding local argument gives a logarithmic lower remainder
but not a bounded one: even a translated Airy extremal can satisfy
the local envelope with a displacement of this order
(\ref{u1cl:rem}). To improve it we need information beyond the
Airy disc, in particular near the intersection of its contour with
the oscillatory band. The estimates of Appendix~\ref{teb:sec}
use a shifted and tapered quadrature to bound the physical
threshold displacement by $C(1+\log L)$, where $L$ is the
contour-envelope constant. Feedback through the physical band
then gives $L\le C'(1+\log L)$ and hence a uniform bound on $L$
and the displacement. The required feedback is an additional
hypothesis, not a consequence of the local fold alone.

\begin{result}[two-edge quantitative fold-tip theorem]{Theorem}
\label{fto1:thm}\label{thm:fold-two-edges}
Consider a family of sign-uncertainty problems satisfying hypotheses
\ref{ft:H1} and \ref{ft:H2} of \ref{ft:FT}, with large effective
parameter $\tilde c\to\infty$ (as in \ref{ft:FT}), fold coordinate
$u_c(\xi)=\tilde c^{2/3}u_\infty(\xi)$, and
$u_\infty(\xi)=\beta(\xi_*-\xi)(1+O(\xi-\xi_*))$, $\beta>0$.
Fix polynomial Hermite--Biehler data $(P,Q)$ as in
\eqref{eq:hb-extremal-intro}, with $N=P\Ai+Q\Ai'$, terminal index
$m=\max(2\deg P+1,2\deg Q+2)\ge1$, real simple zeros $t_1>t_2>\cdots$,
and terminal node $u_*:=t_m\le a_1<0$ (in particular $(P,Q)=(1,0)$ is
the Airy model $m=1$, $u_*=a_1$, and $(P,Q)=(\cos\alpha,-\sin\alpha)$
with $\sin\alpha\ne0$ is the Clark model $m=2$, $u_*=z_2(\alpha)$).
Fix an offset bound $R_{\mathrm{off}}\ge0$, and consider feasible
competitors $g$ at terminal threshold $T$ that additionally satisfy
the prescribed-level signs
\begin{equation}\label{fto1:levels}
 g(T_{j,c})\ge0,\qquad
 T_{j,c}=\xi_*\tilde c-\frac{t_j}{\beta}\tilde c^{1/3}+r_{j,c},
 \qquad |r_{j,c}|\le R_{\mathrm{off}},\qquad 1\le j<m
\end{equation}
(empty when $m=1$).

Suppose that, for every sufficiently large $\tilde c$ and every such
competitor whose threshold $T$ lies in the Langer chart and has
$u_c(T/\tilde c)>t_m$, its normalized physical measure $dm$ and holomorphic
local density $\widetilde\Psi$ satisfy \ref{teb:B1} and \ref{teb:B3}
of \ref{teb:bootstrap}, together with \ref{teb:B2HB} of
\ref{teb:bootstrap}(4) (or \ref{teb:B2} when $m\in\{1,2\}$), with $c$
there replaced by $\tilde c$, the chart inverse $\Delta(u)=\tilde c\xi_c(u)$, and
all constants uniform over competitors and over all offsets
$|r_{j,c}|\le R_{\mathrm{off}}$. In particular, $\int|dm|=1$,
$dm\ge0$ above $T$, the transport errors are exponentially small, the
quantitative node-slope bounds hold, and the two-edge envelope
feedback is uniform.

Then for all sufficiently large $\tilde c$, every feasible
threshold subject to \eqref{fto1:levels} satisfies
\begin{equation}
 T\ \ge\ \xi_*\tilde c+\frac{|t_m|}{\beta}\tilde c^{1/3}-K_-,
 \label{fto1:lower}
\end{equation}
where $K_-$ depends only on $(P,Q)$, $R_{\mathrm{off}}$, and the
uniform constants in the hypotheses. If the instance also admits a
matching feasible construction with
$T\le\xi_*\tilde c+|t_m|\tilde c^{1/3}/\beta+K_+$ for fixed $K_+$ (uniformly over
$|r_{j,c}|\le R_{\mathrm{off}}$), then its optimal threshold (the infimum over competitors
satisfying \eqref{fto1:levels}) has the two-sided expansion
\begin{equation}
 T_c^{\mathrm{opt}}
 =\xi_*\tilde c+\frac{|t_m|}{\beta}\tilde c^{1/3}+O(1).
 \label{fto1:two}
\end{equation}
\end{result}

\begin{proof}
A threshold with $T\ge\xi_*\tilde c+(|t_m|/\beta)\tilde c^{1/3}$ satisfies
\eqref{fto1:lower} trivially (so does every $T$ with $T/\tilde c>\xi_*+r_0$,
for large $\tilde c$). Since imposing the prescribed-level constraints
\eqref{fto1:levels} restricts the class of feasible competitors,
conclusion~\ref{ft:C1} of \ref{ft:FT} still gives
$T\ge\xi_*\tilde c-O(\tilde c^{1/3})$ for every feasible threshold. Consequently it
suffices to consider thresholds $T=\xi_*\tilde c+O(\tilde c^{1/3})$, which lie in
the fixed Langer chart for large $\tilde c$. If $u_c(T/\tilde c)\le t_m$, strict
monotonicity of the chart and
$u_\infty(\xi)=\beta(\xi_*-\xi)(1+O(\xi-\xi_*))$ give
$T\ge\xi_*\tilde c-(t_m/\beta)\tilde c^{1/3}-O(\tilde c^{-1/3})$, which implies
\eqref{fto1:lower} because $t_m\le a_1<0$ so $-t_m=|t_m|$.

Otherwise put $\tilde x:=u_c(T/\tilde c)-t_m>0$ and $K:=\tilde c^{1/3}\tilde x>0$.
For the fixed configuration $(P,Q)$, \ref{gt:1.0p} and \ref{gt:1.0pp}
supply good radii $R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$, the contour quadrature
bound $|P_{N,R}(H)-I_R(H)|\le C_N\oint_{|u|=R}|H|/|e|\,|du|$, and the
spacing and weight bounds $1/w_n^*\asymp|t_n|^{-1/2}$ with consecutive
separation $\asymp|t_n|^{-1/2}$, whence
$\sum_{|t_n|<R}1/w_n^*\le C_NR$: for large $n$, the quadrature
weight is comparable to the adjacent node spacing, so the sum
is bounded by the length of the covered interval plus a fixed
contribution from the first few nodes. The uniform
assumptions \ref{teb:B1}, \ref{teb:B2HB} (or \ref{teb:B2} for
$m\in\{1,2\}$) and \ref{teb:B3} therefore allow
\ref{teb:bootstrap}(4) (resp.\ \ref{teb:bootstrap}(1)--(3)) to be
applied, yielding $K\le K_{\mathrm{bs}}$ independently of the competitor and of
the offsets $|r_{j,c}|\le R_{\mathrm{off}}$. Inverting the analytic
chart at $t_m+K\tilde c^{-1/3}$ gives
\begin{equation}
 T=\xi_*\tilde c-\frac{t_m}{\beta}\tilde c^{1/3}
   -\frac{K}{\beta}+O(\tilde c^{-1/3})
  \ \ge\ \xi_*\tilde c+\frac{|t_m|}{\beta}\tilde c^{1/3}-K_-.
\end{equation}
Taking the infimum of feasible thresholds together with the matching
upper construction gives \eqref{fto1:two}.
\end{proof}

\begin{result}[local-stability and Mellin-strip discharge for the two-edge fold-tip theorem]{Corollary}
\label{fto1:mellin}
In the setting of \ref{fto1:thm}, fix Hermite--Biehler data $(P,Q)$
and $R_{\mathrm{off}}\ge0$, and assume the vacuum defect vanishes,
$\eta_{\mathrm{vac}}\equiv0$, that is $\int dm\le0$ for every competitor
(the form of \ref{teb:B1} used in \ref{fto1:thm}, not the weaker
$\int dm\le\eta_{\mathrm{vac}}$ of \ref{teb:bootstrap}(5); the proof of~(a)
uses it). For every violator ($u_c(T/\tilde c)>t_m$) in
the chart at large $\tilde c$:
\begin{enumerate}
\item[(a)] \emph{(Local stability.)} Hypothesis \ref{teb:B2HB} is
supplied uniformly by \ref{teb:quant_c1_hb}(2) whenever \ref{teb:Q1} and \ref{teb:Q2N} hold uniformly over violators and
allowed offsets. In particular, given \ref{teb:B1}, it suffices that
the far-lobe mass obey $\delta_{\mathrm{lobe}}(\tilde c)\le C_0\tilde c\,e^{-\kappa\tilde c}$,
and that the
transported site bounds $\widetilde\Psi(u_c(T_{j,c}/\tilde c))\ge-r_\infty$
hold for $1\le j<m$.
\item[(b)] \emph{(Mellin-strip feedback.)} Hypothesis \ref{teb:B3} is
supplied uniformly (with $C_D=2$) by \ref{teb:mellin}(3) whenever the
strip hypotheses \ref{teb:MS1}--\ref{teb:MS3} and the two stationary-point bounds of \ref{teb:mellin}(1) hold uniformly over
violators, with $R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$ a good radius of $N$ from
\ref{gt:1.0p}.
\end{enumerate}
Hence any family satisfying \ref{ft:H1}--\ref{ft:H2}, \ref{teb:B1},
and the uniform hypotheses in \textup{(a)} and \textup{(b)} obeys the
bounded lower remainder \eqref{fto1:lower}. With an exponentially small vacuum slack the same conclusion follows through \ref{teb:bootstrap}(5) (see the remark below).
\end{result}

\begin{proof}
For (a), the chart expansion
$u_c(\xi)=\beta \tilde c^{2/3}(\xi_*-\xi)(1+O(\xi-\xi_*))$ gives
$\tilde u_{j,c}:=u_c(T_{j,c}/\tilde c)=t_j-\beta r_{j,c}\tilde c^{-1/3}+O(\tilde c^{-2/3})$,
so $|\tilde u_{j,c}-t_j|\le(\beta R_{\mathrm{off}}+1)\tilde c^{-1/3}$ for
all sufficiently large $\tilde c$; with the transported site bounds
this is the node clause of \ref{teb:Q2N}, with $D_1=\beta R_{\mathrm{off}}+1$.
The other clauses of \ref{teb:Q2N} follow from the data of \ref{teb:B1}:
$\int|dm|=1$, $dm\ge0$ on $[T,\infty)$, $\int dm\le0$,
$|\widetilde\Psi\,dv-(\Delta^{-1})^*dm|\le r_\infty\,dv$ on
$[-\Wwin_c^2,\Wwin_c^2]$ with $r_\infty\le C_0\tilde c^{1/3}e^{-\kappa\tilde c}$, the identity
$\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\,dv=\int_0^{\Delta(-R')}dm+O(\tilde c\,e^{-\kappa\tilde c})$,
and $\int_0^{\Delta(\Wwin_c^2)}|dm|\le\delta_{\mathrm{lobe}}(\tilde c)\le C_0\tilde c\,e^{-\kappa\tilde c}$.
Since $\Wwin_c^2=2b^2\tilde c^{2/3}$, the quantity
$\eta_{\mathrm{tr}}:=\delta_{\mathrm{lobe}}(\tilde c)+2\Wwin_c^2r_\infty+O(\tilde c\,e^{-\kappa\tilde c})$
is at most $C_0'\tilde c\,e^{-\kappa\tilde c}$. The clauses are:
\begin{itemize}
\item \emph{Sign:} $\widetilde\Psi\ge-r_\infty$ on $[-\Wwin_c^2,\tilde u_T]$,
because there $\Delta(v)\ge T$ and $dm\ge0$.
\item \emph{Total variation:}
$\int_{-\Wwin_c^2}^{\Wwin_c^2}|\widetilde\Psi|\le\int|dm|+2\Wwin_c^2r_\infty\le1+\eta_{\mathrm{tr}}$.
\item \emph{Negative mass beyond the threshold:}
$\int_{\tilde u_T}^{\Wwin_c^2}\widetilde\Psi_-\ge\frac12-\eta_{\mathrm{tr}}$.
Indeed, with $a:=\int_{[T,\infty)}dm\ge0$ we have $|dm|((0,T))=1-a$ and
$\int_{(0,T)}dm\le\int dm-a\le-a$, so $\int_0^T(dm)_-\ge\frac12$. Discarding
$\int_0^{\Delta(\Wwin_c^2)}|dm|\le\delta_{\mathrm{lobe}}$ and using
$|\widetilde\Psi\,dv-(\Delta^{-1})^*dm|\le r_\infty\,dv$ (which can lower the
negative part on $[\tilde u_T,\Wwin_c^2]$ by at most $2\Wwin_c^2r_\infty$) gives the claim.
\item \emph{Tail integral:} $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\le\eta_{\mathrm{tr}}$
for $0\le R'\le \Wwin_c^2$ with $-R'<\tilde u_T$. Here $\Delta(-R')>T$ and
$dm\ge0$ on $[T,\infty)$, so
$\int_0^{\Delta(-R')}dm=\int dm-\int_{\Delta(-R')}^\infty dm\le\int dm\le0$
(this uses $\eta_{\mathrm{vac}}\equiv0$), and the identity above gives the bound.
\end{itemize}
Thus \ref{teb:quant_c1_hb}(2) yields
\ref{teb:B2HB} uniformly with $D_1=\beta R_{\mathrm{off}}+1$. Part (b)
is immediate from \ref{teb:mellin}(3), and \ref{fto1:thm} then yields
\eqref{fto1:lower}.
\end{proof}

\begin{remark}[Exponential vacuum slack]
The same argument, with the change described below, gives a bounded
lower remainder \eqref{fto1:lower} if the origin condition is relaxed
to an exponentially small slack and the remaining two-edge hypotheses
are verified for that relaxed class,
$\int dm\le e^{-\kappa\tilde c}$ for a fixed $\kappa>0$; for the Hankel problem this is $\varepsilon f(0)\le e^{-\kappa c}M[f]$.
The vacuum term enters the proof of \ref{fto1:mellin}(a) only through the tail integral and the negative-mass count, where it adds
$e^{-\kappa\tilde c}$ to $\eta_{\mathrm{tr}}$ (still at most $C\tilde c\,e^{-\kappa'\tilde c}$), and \ref{teb:bootstrap}(5) allows a vacuum error up to
$C\tilde c^{-1/3}$ in the bootstrap itself. The slack version is thus obtained through \ref{teb:bootstrap}(5) in place of (1)--(4), as in the lower bounds of the companion paper~\cite{ModularCompanion}, which already carry the slack.
\end{remark}

\paragraph{Verification in Mellin-strip families.}
A practically checkable sufficient condition for \ref{teb:B3}
is \ref{teb:mellin}, encapsulated in \ref{fto1:mellin}(b) above:
\ref{teb:MS1}--\ref{teb:MS3} and the two stationary-point bounds of \ref{teb:mellin}(1) imply the feedback estimate once
\ref{teb:B1} and \ref{teb:B2HB} (or \ref{teb:B2}) are established.
Thus \ref{teb:mellin_o1} is the one- and two-level Mellin-strip
specialisation of \ref{ft:FT} and \ref{fto1:thm}.  For fixed-weight crossing problems the companion paper~\cite{ModularCompanion} uses the strip band reduction \ref{teb:mellin}(1) with its own contour window, not the vertical-contour specialization (2). The Hankel sign-uncertainty problems
verify them for all fixed Hermite--Biehler configurations in
\ref{u1cl:multilevel}; Cohn--Elkies uses the negative-eigenvalue
relaxation for the lower bound and requires a separate
positive-Fourier-transform construction for the upper bound.

\begin{result}[Graded lower remainder]{Proposition}\label{fto1:sub}
Use the fold hypotheses and chart of \ref{fto1:thm}, with the terminal
node $u_*$ of a fixed Airy, Clark or Hermite--Biehler rule.
Suppose \ref{teb:B1} of \ref{teb:bootstrap}, with the vacuum error
allowed in \ref{teb:bootstrap}(5), and \ref{teb:B2}, or
\ref{teb:B2HB} at one $\theta$ as in
\ref{teb:bootstrap}(5), hold uniformly for every violator in the chart.
For each such violator let $L\ge1$ be the least envelope constant in
\eqref{teb:env}. Its displacement obeys
\[
 K=\tilde c^{1/3}(u_c(T/\tilde c)-u_*)\le C_1'(1+\log L).
\]
If every violator also satisfies the weak feedback in
\ref{teb:bootstrap}(5) with $\Upsilon_c\ge1$, then
$L\le C_{\mathrm{fb}}'\Upsilon_c$ and every feasible threshold satisfies
\begin{equation}\label{fto1:sub2}
 T\ge\xi_*\tilde c+\frac{|u_*|}{\beta}\tilde c^{1/3}
                  -C_-(1+\log\Upsilon_c).
\end{equation}
\end{result}
\begin{proof}
Both bounds for the displacement are \ref{teb:bootstrap}(5).
Inverting the chart as in \ref{fto1:thm} gives \eqref{fto1:sub2}.
\end{proof}

\emergencystretch=3em
\section{The Hankel thresholds and radii}\label{sec:thresholds}

The leading threshold and its Airy correction have different
sources: the cubic turning point of the Mellin phase fixes the
leading location $c/\pi^2$, while the Airy sign problem selects the
terminal node $t_m$. We first apply the fold-tip theorem of
Section~\ref{ft:sec} to transfer that node and its extremal profile
to the Hankel problem, giving the Airy-order lower bound and the
limiting profile. The two-edge argument and the matching Mellin
lifts then give bounded remainders at fixed levels. We also
establish attainment and strict sign ordering for finite real $c$,
independently of the asymptotic estimates. Finally, without
prescribed levels, we refine the expansion through order $c^{-2/3}$.

\begin{result}[Threshold and profile at fixed Airy levels]{Theorem}
\label{gt:7.5}\label{thm:radial-rigidity}
Fix Hermite--Biehler data $N,t_j,m$ as in \eqref{eq:hb-extremal-intro}.
For either Fourier eigenvalue, let $f_c\in\mathcal A_c^\varepsilon$
be feasible at a threshold $T$ (which may depend on $c$)
and nonnegative at sites
\begin{equation}
 T_{j,c}=\frac{c}{\pi^2}-\frac{t_j}{\beta_1}c^{1/3}
             +o(c^{1/3}),\qquad j<m .
\end{equation}
Then $\liminf_{c\to\infty}c^{-1/3}(T-c/\pi^2)\ge-t_m/\beta_1$.
If the rescaled threshold converges to $-t_m/\beta_1$, then
$\Psi_{f_c,c}/M[f_c]$ converges locally uniformly and in $L^1(\mathbb R)$
to $G_N/\|G_N\|_1$, and $f_c(0)/M[f_c]\to0$.
\end{result}
\begin{proof}
We invoke \ref{ft:FT} (\ref{ft:C5d}) with effective parameter
$\tilde c=c$, weight $\rho_c=\rho_0$, $\xi_*=1/\pi^2$, and
$\beta=\beta_1=(\pi^2\sqrt3)^{2/3}$. For feasible $f\in\mathcal A_c^\varepsilon$ normalized by
$M[f]=1$, \ref{ft:H1} holds with
$\eta_{\mathrm{vac}}\equiv0$ since
$\int\Psi_f=\varepsilon f(0)/M[f]\le0$. For \ref{ft:H2}, take the
Langer chart $u_c(\xi)=\widetilde u(\xi)$ of \ref{gt:7.7b} with
$r_0=10^{-4}$ and $\Wwin_c^2=\beta_1 r_0c^{2/3}/2$; by \ref{gt:7.7c} and
\ref{gt:7.7p}(a)--(b) the rescaled chart density decomposes as
$\widetilde\Psi+r_f$ with $|\widetilde\Psi(u)|\le C_0e(u)
(\operatorname{Re}\sqrt u)^{-1/2}$ ($\upsilon_c=0$, $N_0=0$,
$q=1/2$) and $\|r_f\|_\infty\le Cc^{1/3}e^{-2\cdot10^{-3}c}$,
which is exponentially small after reducing the exponent. Also
\ref{lem:radial-compactness} gives the far-lobe bound
$\int_{u_c(x/c)>\Wwin_c^2}|\Psi_f|\,dx\le Ce^{-\kappa c}$ (as in the
proof of \ref{gt:7.7p}(c)). In particular the rates of
\ref{ft:H2plus} hold for both eigenvalues. This verification also
applies to the negative projection of every Cohn--Elkies pair
by Section~\ref{sec:fourier-mellin}.

Conclusion~\ref{ft:C5d} of \ref{ft:FT} therefore gives
$\liminf_{c\to\infty}c^{-1/3}(T-c/\pi^2)\ge-t_m/\beta_1$, and at
equality it gives $\widetilde\Psi\to G_N/\|G_N\|_1$ locally uniformly
on $\mathbb C$ and $\varepsilon f_c(0)/M[f_c]=\int\Psi_{f_c}\to0$.
On each compact real interval, \ref{gt:7.7b}(iv) yields
$u_c(1/\pi^2-(u/\beta_1)c^{-2/3})=u+O(c^{-2/3})$ and
$c|\xi_c'(u)|=(c^{1/3}/\beta_1)(1+O(c^{-2/3}))$ uniformly
on compact real intervals. Thus the change from the nonlinear
chart density to the linear-window density has a Jacobian ratio
tending to one. With $\|r_{f_c}\|_\infty\to0$ the linear-window profile
$\Psi_{f_c,c}/M[f_c]$ converges locally uniformly on $\mathbb R$ to
$G_N/\|G_N\|_1$. Since $\|\Psi_{f_c,c}/M[f_c]\|_1=1=\|G_N/\|G_N\|_1\|_1$,
Scheff\'e's lemma gives $L^1(\mathbb R)$ convergence.
\end{proof}

\subsection{Bounded remainders at fixed levels}

Compactness alone gives a one-sided Airy-order lower bound.
For bounded site offsets the local finite-disc argument improves
this to a logarithmic lower remainder. To obtain a bounded lower
remainder, the strip Poisson representation supplies the two-edge
feedback of \ref{fto1:thm}; a matching construction supplies
the upper estimate in the original $\Delta$ coordinate.
\providecommand{\ulRe}{\operatorname{Re}}
\providecommand{\ulIm}{\operatorname{Im}}

\begin{result}[All fixed Hermite--Biehler thresholds]{Theorem}
\label{u1cl:multilevel}\label{thm:hb-thresholds}\label{thm:intro-hb}\label{gt:7.3}\label{gt:7.8}
Fix $P,Q$ as in \eqref{eq:hb-extremal-intro}, and $R_{\mathrm{off}}\ge0$.
For either Fourier eigenvalue, real $c$ sufficiently large, and
prescribed levels
\begin{equation}
 T_{j,c}=\frac{c}{\pi^2}-\frac{t_j}{\beta_1}c^{1/3}+r_{j,c},
 \qquad |r_{j,c}|\le R_{\mathrm{off}},\qquad 1\le j<m,
\end{equation}
the infimum $T^{\mathrm{opt},\varepsilon}_{m,c}$ over feasible
$f\in\mathcal A_c^\varepsilon$ with $f(T_{j,c})\ge0$ satisfies
\begin{equation}\label{eq:hankel-hb-bound}
 T^{\mathrm{opt},\varepsilon}_{m,c}
 =\frac{c}{\pi^2}-\frac{t_m}{\beta_1}c^{1/3}+O_{P,Q,R_{\mathrm{off}}}(1).
\end{equation}
The infimum is attained and unchanged by the extra condition $f(0)=0$
(\ref{gt:7.9a}, \ref{gt:7.9b}). The constants are uniform over the indicated offsets.
\end{result}

\begin{proof}
We deduce the lower bound by invoking \ref{fto1:thm} and
\ref{fto1:mellin} for the Hermite--Biehler data $(P,Q)$ and offset
bound $R_{\mathrm{off}}$. As verified in the proof of \ref{gt:7.5},
the normalized feasible Hankel family ($M[f]=1$) satisfies \ref{ft:H1} and
\ref{ft:H2} on the Langer chart $\widetilde u$ of \ref{gt:7.7b} with
$\xi_*=1/\pi^2$, $\beta=\beta_1$, $r_0=10^{-4}$,
$\Wwin_c^2=\beta_1r_0c^{2/3}/2$, and exponentially small far-lobe mass
$\delta_{\mathrm{lobe}}(c)\le Ce^{-\kappa c}$ (\ref{lem:radial-compactness}).

For every normalized violator ($u_c(T/c)>t_m$) in the chart,
\ref{gt:7.7p}(a)--(c) supplies \ref{teb:B1} (type~\textup{(I)}) with
$r_\infty=Cc^{1/3}e^{-2\cdot10^{-3}c}$ and the transported site
bounds $\widetilde\Psi(\widetilde u(T_{j,c}/c))\ge-r_\infty$
($1\le j<m$); the type~\textup{(I)} envelope also supplies \ref{teb:Q1}. This
verifies clause~(a) of \ref{fto1:mellin}.

For clause~(b) of \ref{fto1:mellin}, put $c_s=(\pi^2/3)^{1/3}$,
$\kappa_\zeta=2/c_s$, and choose a good radius
$R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$ of $N$ (\ref{gt:1.0p}). The normalized
multiplier $\widetilde W_c=e^{-c\mathcal H(\zeta)}\widetilde M_f(c(1-\zeta))$
satisfies \ref{teb:MS1} of \ref{teb:mellin} with $M=1/2$ by
\ref{gt:7.4}. Its boundary representation \ref{u1cl:rep} has
amplitude $a_0(\tau)=(1-i\tau)^{1/2}e^{-B_c(i\tau)}$, which obeys
\ref{teb:MS2} (after pushing the normalized measure to $\Delta=c\xi$) by \ref{mat:T1} together with the phase inequalities
\ref{mat:T4}(f). Hypothesis \ref{teb:MS3} holds with vertical
curvature $\pi^2/24$, connector margin $0.07$ and angle errors
$10^{-3}$ by \ref{gt:7.7c} and \ref{u1cl:langer} (the constraint $2\kappa_\zeta b<0.035$ of \ref{teb:MS3},
with $b=(\beta_1r_0/4)^{1/2}$, holds at $r_0=10^{-4}$:
$2\kappa_\zeta b\approx0.0346$); at the threshold,
$\tau_0(T)=\tau_0^{\rm Mel}(T/c)\le\kappa_\zeta c^{-1/3}\sqrt{|t_m|}(1+10^{-3})$, so the
lobe cutoff may be taken as $A_0=2\kappa_\zeta\sqrt{|t_m|}+1$. The two stationary-point bounds of \ref{teb:mellin}(1) follow on the whole subthreshold range from the increasing $\mu(\Delta)=\log(\pi^2\Delta/c)$ in the physical variable $\Delta$ (and $\tau_0=0$ for $\mu\le0$), and on the near band from the chart formula for $\tau_0$ in \ref{u1cl:langer}.

Hence \ref{fto1:thm} and \ref{fto1:mellin} yield the uniform lower
bound
$T_{m,c}^{\mathrm{opt},\varepsilon}\ge c/\pi^2-(t_m/\beta_1)c^{1/3}-O_{P,Q,R_{\mathrm{off}}}(1)$.
The matching upper bound is \ref{u1co:O9p} for the same $N$ and
$R_{\mathrm{off}}$, giving \eqref{eq:hankel-hb-bound}. Attainment and exact origin follow from \ref{gt:7.9a} and \ref{gt:7.9b}, since for each sufficiently large $c$ the prescribed sites are positive.
\end{proof}

\begin{remarkx}[Which constants are effective]{Remark}
\label{u1cl:effective}
The constant implicit in the lower bound of \eqref{eq:hankel-hb-bound} is effective in principle, although no numerical value is computed. It is built from the bootstrap constant $K_{\mathrm{bs}}$ of \ref{teb:bootstrap}(4), whose inputs are the local stability constants of \ref{teb:quant_c1_hb}, the Mellin-strip constants of \ref{teb:mellin} and the explicit Langer-chart constants of \ref{gt:7.7p}; none of these arguments uses compactness in $c$.
The threshold in $c$ beyond which the bound holds is not claimed to be effective. The proof of \ref{fto1:thm} uses the slope conclusion \ref{ft:C1} of the fold-tip theorem only to place thresholds inside the Langer chart. The constants of \ref{ft:C1} come from the uniform-tail estimate \ref{ft:L1}; they are effective whenever $\delta_{\mathrm{lobe}}$ and the constants of \ref{lem:radial-compactness} are, which we do not verify. The ineffective compactness constants of \ref{ft:C3} are not used, and \ref{gt:7.5} uses only the qualitative conclusions of \ref{ft:FT}.
\end{remarkx}

\begin{result}[The Airy and Clark specializations]{Corollary}
\label{u1cl:main}\label{thm:hankel-one-two}
At one level, $T_c^\varepsilon=c/\pi^2+|a_1|c^{1/3}/\beta_1+O(1)$.
At two levels, fix $A_1<|a_1|/\beta_1$ and let $\alpha\ne0$ be the
unique Clark angle with $z_1(\alpha)=-\beta_1 A_1$ (it exists since $-\beta_1A_1>a_1$). For prescribed first
level $c/\pi^2+A_1c^{1/3}+O(1)$ the optimal terminal threshold is
$c/\pi^2+|z_2(\alpha)|c^{1/3}/\beta_1+O(1)$ for either sign $\varepsilon=\pm1$.
\end{result}
\begin{proof}
Take $N=\Ai$ or $N=\psi_\alpha$, respectively, in \ref{thm:hb-thresholds}.
\end{proof}

\begin{remarkx}[Why strip reflection is needed beyond the local disc]{Remark}
\label{u1cl:rem}
The one-level Airy-model translate
$f_\delta(u)=f_*(u-\delta)/(2L_*)$ is normalized, has zero integral,
and has cutoff $a_1+\delta$. The Airy growth bound and the horizontal monotonicity of
$\operatorname{Re}\sqrt u$ give
\begin{equation}
 \log\frac{e(u-\delta)}{e(u)}
 =2\int_0^\delta\operatorname{Re}\sqrt{u-s}\,ds
 \le2\delta\operatorname{Re}\sqrt u .
\end{equation}
The identity extends across the cut by continuity. Hence, uniformly
for $0<\delta\le1$,
\begin{equation}
 |f_\delta(u)|/e(u)\lesssim
 (1+|u|)^{-3/2}\exp(2\delta\operatorname{Re}\sqrt u).
\end{equation}
Take $\delta=\log \Wwin_c/(2\Wwin_c)$. Splitting the disc at $|u|=\Wwin_c$
shows that this ratio, even multiplied by $(\operatorname{Re}\sqrt u)^{1/2}$,
is bounded uniformly on $|u|\le \Wwin_c^2$. Thus the local envelope
of type (I) permits an Airy-coordinate displacement of order
$c^{-1/3}\log c$, or order $\log c$ in the physical threshold.
On the arc of \eqref{teb:env}, the ratio to its envelope weight is
$\asymp e^{2\delta\sqrt R}$ at the positive real point (by the
Airy asymptotic), and is bounded by a constant times this quantity
elsewhere on the arc. For the smaller shift $\delta=Kc^{-1/3}$ with fixed $K$, the same
calculation yields the envelope constant $L\asymp e^{2\delta\sqrt R}$.
At fixed Hermite--Biehler data the translates
$G_N(u-\delta)/\|G_N\|_1$ likewise converge in $C^1_{\rm loc}$ to the
normalized extremal as $\delta\to0$; their isolated sites
and terminal node move together. None of these examples
asserts feasibility at unshifted prescribed sites, or for the physical
two-edge problem. In particular enforcing strip reflection by adding a
reflected wave would still require verifying the band signs.
In the strip problem, decoupling the contour shift $\ell$ from the
threshold violation $x$ in \ref{teb:bootstrap} makes the arc cost
$Le^{-k}$ and the node cost linear in $\ell$, so the additional
strip feedback closes the contraction $L\mapsto C(1+\log L)$
and improves the logarithmic remainder to $O(1)$.
\end{remarkx}

\subsection{Finite-\texorpdfstring{$c$}{c} sign ordering and the active origin constraint}

The finite-parameter arguments require no strip estimates: they apply
for real $c>1/2$, where the bounded Hankel kernel decays at infinity
in its product variable. The tail-integral intertwiner and strict
ordering for integer dimensions were established in
\cite[Chapter~1, Appendix~A, Proposition~A.1]{OpenAI2026}.
We give the real-$c$ version and include the attainment, active
origin condition and additional-site assertions needed below.

\begin{result}[Fixed-parameter Hankel compactness]{Lemma}\label{lem:finite-hankel-compactness}
Fix $c>1/2$. If $f_j,g_j$ are continuous mutual Hankel transforms with $M[f_j]+M[g_j]$ bounded, a subsequence of the pairs converges locally uniformly on $(0,\infty)$ to a continuous integrable Hankel pair (extended to zero by the transform).
\end{result}
\begin{proof}
Both functions are uniformly bounded by the mass of the other. The fixed-order Bessel estimate
$K^{(c)}(\Delta,s)=O_c((\Delta s)^{1/4-c/2})$ as $\Delta s\to\infty$ implies that the part of either transform integral over $s>R$ is uniformly small as $R\to\infty$ for $\Delta$ in a compact subset of $(0,\infty)$. On $s\le R$, uniform continuity of the kernel gives equicontinuity, so a diagonal Arzel\`a--Ascoli subsequence converges on $(0,\infty)$. Fatou bounds both limiting masses; the same splitting of the integrals and dominated convergence on $[0,R]$ pass both transform relations to the limit. The transforms of the limiting functions are continuous also at zero by $|K^{(c)}|\le1$ and dominated convergence. They supply the required extensions.
\end{proof}

\begin{result}[the Hardy--Mellin intertwiner from $-1$ to $+1$ eigenfunctions]{Proposition}\label{gt:7.9a}
Let $c>1/2$ and $f\in\gA_c^{-1}$. Then:
\begin{enumerate}
\item[(1)] $\int_0^\oo|f(s)|s^{c/2-1}ds<\oo$ and $\int_0^\oo f(s)s^{c/2-1}ds=0$.
\item[(2)] The function
\begin{equation}(\mathcal I_cf)(\Delta):=\Delta^{-c/2}\int_\Delta^\oo f(s)s^{c/2-1}ds=-\Delta^{-c/2}\int_0^\Delta f(s)s^{c/2-1}ds\qquad(\Delta>0)\end{equation}
extends continuously to $[0,\oo)$, with $(\mathcal I_cf)(0)=-\tf2cf(0)$, $M[\mathcal I_cf]\le\tf2cM[f]$ and $\widehat{\mathcal I_cf}=\mathcal I_cf$; and $\mathcal I_cf\ne0$ if $f\ne0$. So $\mathcal I_c$ is an injective map $\gA_c^{-1}\to\gA_c^{+1}$.
\item[(3)] If $f$ is $(-1)$-feasible at $T$ ($f(0)\ge0$, $f\ge0$ on $[T,\oo)$), then $\mathcal I_cf$ is $(+1)$-feasible at $T$. Both thresholds are attained, and $0<T_c^{+1}<T_c^{-1}<\infty$ for every real $c>1/2$.
Attainment also holds with additional nonnegative sign constraints on any fixed set of positive sites, whenever the feasible class is nonempty. For bounded sites bounded away from zero, this class is nonempty for both signs, even with $f(0)=0$ and strict positivity at the sites. Hence $\Asign_+(d)<\Asign_-(d)$ for every integer $d\ge2$.
\end{enumerate}
\end{result}
\begin{proof}
The midpoint integral is absolutely convergent because
$|f|\le M[f]$ and $M[f]<\infty$.
Reflection \eqref{eq:hankel-mellin-pair} at $z=c/2$ gives
$\Mt_f(c/2)=-\Mt_f(c/2)$, hence the vanishing in (1).

By (1) and the substitution $s=\Delta e^{2t}$, with $U_tf(\Delta):=e^{ct}f(e^{2t}\Delta)$,
\begin{equation}\label{i1}
 \mathcal I_cf(\Delta)=2\int_0^\infty U_tf(\Delta)\,dt
 =-2\int_{-\infty}^0 U_tf(\Delta)\,dt\qquad(\Delta>0).
\end{equation}
The second integral extends continuously to zero with value $-2f(0)/c$ by dominated convergence. Differentiation of the defining primitive proves injectivity. Homogeneity of $\rho_0$ and the product dependence of $K^{(c)}$ give
\begin{equation}\label{i2}
 M[U_tf]=e^{-ct}M[f],\qquad \widehat{U_tf}=U_{-t}\widehat f .
\end{equation}
The first identity gives $M[\mathcal I_cf]\le 2M[f]/c$ and permits Fubini in the first integral of \eqref{i1}. Thus $\widehat{\mathcal I_cf}=-2\int_0^\infty U_{-t}f\,dt=\mathcal I_cf$ on $(0,\infty)$, hence also at zero by continuity. This proves (2).

(3) $\mathcal I_cf\in\gA_c^{+1}\setminus0$, $(\mathcal I_cf)(0)=-\tf2cf(0)\le0$, and $(\mathcal I_cf)(\Delta)\ge0$ for $\Delta\ge T$ because the integrand is $\ge0$. This proves the weak inequality of the two unconditioned
thresholds. We now establish attainment and strictness.

For finiteness, including the case of bounded prescribed sites
bounded away from zero, use the Gaussians
$g_b(\Delta)=e^{-2\pi b\Delta}$ from the proof of \ref{gt:7.4}.
Their transforms give the reciprocal-scale eigenfunctions
\begin{equation}
 V_b^\varepsilon=
 \frac{b^{-c}g_{1/b}+\varepsilon g_b}{1+\varepsilon b^{-c}},
 \qquad b>1 .
\end{equation}
The Gaussian transform gives $\widehat V_b^\varepsilon=\varepsilon V_b^\varepsilon$
and $V_b^\varepsilon(0)=\varepsilon$. For a nonempty bounded site set
$S$ bounded away from zero, choose $b$ large enough that $V_b^\varepsilon>0$
on $\overline S$: for the negative sign the unique crossing is
$c\log b/(2\pi(b-b^{-1}))\to0$, and the positive sign is everywhere positive.
Since $V_B^\varepsilon\to0$ uniformly on $\overline S$ as $B\to\infty$,
\[
 f=V_b^\varepsilon-2V_B^\varepsilon+V_{2B}^\varepsilon
\]
has zero origin value and is strictly positive on $\overline S$
for sufficiently large $B>b$. Its slowest-decaying exponential
$g_{1/(2B)}$ has a positive coefficient, giving a strictly positive
terminal ray. With no sites, the two-term difference
$V_B^{-1}-V_b^{-1}$ for $B>b>1$ already suffices for the negative
sign, and the intertwiner supplies a positive-eigenvalue competitor.

For either sign, take a minimizing sequence $f_j$ normalized by $M[f_j]=1$, with feasible thresholds $T_j\to T_c^\varepsilon$, $T_j\le B$. The negative mass is at least $1/2$, supported in $[0,T_j]$, and $|f_j|\le1$. Thus $\int_0^{T_j}\rho_0\ge1/2$, giving $T_c^\varepsilon\ge(\Gamma(c+1)/2)^{1/c}/(2\pi)>0$. Apply \ref{lem:finite-hankel-compactness} to $(f_j,\varepsilon f_j)$. The convergence is in weighted $L^1$ on compact intervals,
including at zero by $|f_j|\le1$ and local integrability of
$\rho_0$. The negative parts are tight in this measure since
their support is in $[0,B]$. Hence \ref{lem:qual-compact} gives a nonzero limit with nonpositive signed mass (equivalently $\varepsilon f(0)\le0$); its terminal sign passes by continuity. This proves attainment, also with additional prescribed nonnegative signs on any fixed set of positive sites whenever the feasible class is nonempty.

Apply $\mathcal I_c$ to a negative-eigenvalue minimizer at $T=T_c^{-1}$. Its tail integral is strictly positive for every $\Delta\ge T$: a zero would force $f$ to vanish on the whole remaining ray, whereas a compactly supported Hankel eigenfunction must be zero (its transform is entire in $\Delta$ by the normalized Bessel power series). By continuity $\mathcal I_cf$ is positive on $[T-\delta,T]$ for some $\delta>0$, while its origin sign is unchanged. Thus $T_c^{+1}\le T-\delta<T_c^{-1}$. The integer-dimensional claim follows from the identification in \ref{gt:7.9b}.
\end{proof}

\begin{result}[Exact origin and compactness of minimizers]{Proposition}
\label{gt:7.9b}
For either eigenvalue and every real $c>1/2$, the relaxed Hankel threshold equals the infimum with $f(0)=0$. The same holds with additional nonnegative sign constraints on any fixed set of sites bounded away from zero, provided the feasible class is nonempty. In each case every minimizer satisfies $f(0)=f(T)=0$ at its optimal terminal threshold $T$, and every minimizing sequence normalized by $M[f]=1$ has a subsequence converging in weighted $L^1$ and uniformly on $[0,\infty)$ to a normalized minimizer. In particular $\Asign_\varepsilon(d)^2/2=T_{d/2}^\varepsilon$ for every integer $d\ge2$, where $\Asign_\varepsilon(d)$ is the Fourier sign-uncertainty radius defined in the Introduction.
\end{result}
\begin{proof}
The negative eigenfunction
$u_b=(1-b^{-c})V_b^{-1}=b^{-c}g_{1/b}-g_b$ of \ref{gt:7.9a}
has $u_b(0)=b^{-c}-1<0$ and its crossing tends to zero as $b\to\infty$. For a negative-sign feasible $f$, choose $b$ so the crossing is below the terminal threshold and all prescribed sites, and set $f_0=f+f(0)u_b/(1-b^{-c})$. This is feasible, vanishes at zero and dominates $f$ at all constrained points. For the positive eigenvalue use $f_0=f-f(0)e^{-2\pi\Delta}$. The correction is nonnegative at every constrained point, and strictly positive on the terminal ray if the origin inequality is strict; if $f(0)=0$ then $f_0=f$. The corrected function is nonzero: if a correction is needed,
it is strictly positive on the terminal ray, where $f\ge0$;
otherwise $f_0=f$. Thus the exact-origin and relaxed infima agree.
For a minimizer, a strict origin inequality would give $f_0(T)>0$ at its positive terminal threshold $T$ and hence, by continuity, feasibility at a strictly smaller threshold, a contradiction.
The same continuity argument applied to the minimizer itself gives
$f(T)=0$: strict positivity there would allow a smaller terminal ray
without changing any prescribed-site condition.

The fixed first Laguerre mode $u_0(\Delta)=(4\pi\Delta/c-1)e^{-2\pi\Delta}$
also corrects the negative sign, by $f_0=f+f(0)u_0$, when all
constrained points are at or above $c/(4\pi)$. The reciprocal-scale
Gaussians remove that restriction, since their crossing can be put
below any positive lower bound on the sites.

In the compactness proof of \ref{gt:7.9a}, the limiting minimizer now has zero signed mass, so the equality case of \ref{lem:qual-compact} gives $M[f]=1$ and weighted $L^1$ convergence. The eigenrelation and the kernel bound upgrade this to uniform convergence, including at zero. For the identification in integer dimensions, $\Asign_\varepsilon(d)$ is the infimum
of the last sign radius over nonzero real $f\in L^1(\mathbb R^d)$ with
$\widehat f=\varepsilon f$, $f(0)\le0$ for $\varepsilon=+1$ and $f(0)=0$
for $\varepsilon=-1$ (the eigenfunction formulations of \cite{BCK2010,CG2019}).
Such functions are continuous by Fourier inversion. Averaging over $O(d)$
preserves the eigenrelation, the origin value and the terminal sign. The
average cannot vanish identically: nonnegativity beyond the radius
would then force $f$ to vanish outside the ball, as would $\widehat f$,
contrary to the compact-support uncertainty principle. Thus
$T_{d/2}^\varepsilon\le\Asign_\varepsilon(d)^2/2$.
Conversely an exact-origin Hankel minimizer is an admissible radial
Fourier eigenfunction by \eqref{eq:hankel}, so equality holds.
\end{proof}

\subsection{The common unconditioned Airy correction}

At one level, the first Airy zero sets the threshold for both
Hankel eigenvalues. The Cohn--Elkies lift attains the same
coefficient because the corresponding Airy extremal, with the
physical sign reversed, has positive Laplace transform.

\begin{result}[Unconditioned Airy-order radii]{Corollary}\label{thm:unconditioned-airy}
For real $c\to\infty$, with $A=|a_1|/\beta_1$,
\[
 T_c^+,\ T_c^-,\ T_c^{\rm CE}=\frac{c}{\pi^2}+Ac^{1/3}+O(1),
 \qquad 0\le T_c^{\rm CE}-T_c^-=O(1).
\]
For integer $d=2c\ge2$ the squared Fourier sign-uncertainty
and Schwartz Cohn--Elkies radii divided by two are the corresponding
Hankel thresholds. In particular, for any of these three radii $r(d)$,
\[
 \frac{r(d)}{\sqrt d}=\frac1\pi+|a_1|(6\pi)^{-1/3}d^{-2/3}
                         +O(d^{-1}).
\]
The Cohn--Elkies ball-volume bound $V_{\rm CE}(d)=\operatorname{vol}B_{r_{\rm CE}(d)/2}$ consequently satisfies
\[
 \log V_{\rm CE}(d)
 =c\log\frac{e}{2\pi}+\pi^2Ac^{1/3}-\tfrac12\log c+O(1).
\]
\end{result}
\begin{proof}
The Hankel estimates are the one-level case of
\ref{thm:hb-thresholds}. The negative projection in
Section~\ref{sec:fourier-mellin} gives $T_c^{\rm CE}\ge T_c^-$.
For the upper bound take $N=\Ai$ in {Theorem\nobreakspace  {}S4.13}, whose
Fourier-side estimates (the positive Fourier source and the Mellin and
Fourier transfer bounds) are Appendices~\ref{ceo:sec}--\ref{cegt:sec}:
the canonical physical profile $\Ai(u)^2/(u-a_1)$ has zero
integral and changes sign from negative to positive at $a_1$,
so subtracting $e^{ya_1}$ in its Laplace integral proves strict
positivity for $y>0$. Thus the one-level lift supplies the
matching bounded remainder, independently of the fine expansion.
The integer-dimensional identifications are \ref{gt:7.9b} and
\ref{lem:ce-schwartz} with no shells (radial averaging preserves
the Cohn--Elkies signs and equal positive origin values).
Taking square roots gives the radius formula; finiteness for the
finitely many small dimensions follows from \ref{gt:7.9a} and
\ref{thm:ce-gaussian}. For the volume, use
$V_{\rm CE}(d)=(\pi T_c^{\rm CE}/2)^c/\Gamma(c+1)$ and Stirling,
with $\pi^2T_c^{\rm CE}/c=1+\pi^2Ac^{-2/3}+O(c^{-1})$.
This estimates the LP upper bound, not the maximal packing density.
\end{proof}

\subsection{The five-term expansion}\label{sec:ct-lower}

The preceding Airy-order results, including the prescribed-shell
theory below, do not require the fine expansion. With no prescribed
shells, we now distinguish the two Hankel thresholds at constant
order and follow the thresholds and radii through five terms (order
$c^{-2/3}$), with an $O(c^{-1})$ lower remainder and an $O(c^{-3/4})$
upper remainder. The long analytic proofs are in the supplement
\cite{SoftEdgeSupplement}. Put
$m(t)=\log\bigl((\pi t/2)/\tanh(\pi t/2)\bigr)$, so that
$m'(t)=1/t-\pi/\sinh(\pi t)$, let $A=|a_1|/\beta_1$ as in
\eqref{eq:intro-constants}, and define
\begin{equation}\label{eq:ct-I0}
 I_0:=\int_0^\infty\log\Bigl(\frac{6(\sinh y-y)}{y^3}\Bigr)\frac{\cosh y}{\sinh^2y}\,dy=0.2430339252\ldots,
\end{equation}
\begin{equation}\label{eq:ct-kappa}
 c_0^{-}:=\frac{-3\log2+I_0}{\pi^2}=-0.1860669933\ldots,\qquad
 c_0^{+}:=c_0^{-}-\frac1\pi=-0.5043768795\ldots,
\end{equation}
\begin{equation}\label{eq:ct-c1}
 c_1^{\mathrm{Langer}}:=\frac{9\pi^2}{25}A^2=0.4410799661\ldots,
\end{equation}
\begin{equation}\label{eq:ct-theta3}
 \theta_3^-:=\frac{\zeta(3)}2+\frac\pi6\int_0^\infty\Bigl(\frac{d^2}{dt^2}\log\frac{m'(t)}{t}+\frac{7\pi^2}{30}\Bigr)\frac{\cosh\pi t}{\sinh^2\pi t}\,dt,\qquad
 \theta_3^+:=\theta_3^-+\frac{\pi^3}{6},
\end{equation}
\begin{equation}\label{eq:ct-d2}
 d_2^{*,\varepsilon}:=A\Bigl(\pi^2c_0^{\varepsilon}+\frac{12}{\pi^2}\,\theta_3^\varepsilon\Bigr),
 \qquad d_2^{*,-}=-0.2638901699\ldots,\quad d_2^{*,+}=0.8430073539\ldots,
\end{equation}
and the five-term expansion
\begin{equation}\label{eq:ct-delta5}
 \Delta_5^\varepsilon(c):=\frac{c}{\pi^2}+A\,c^{1/3}+c_0^{\varepsilon}+c_1^{\mathrm{Langer}}\,c^{-1/3}+d_2^{*,\varepsilon}\,c^{-2/3}.
\end{equation}
Both integrals converge. At the origin,
$\log(6(\sinh y-y)/y^3)=y^2/20+O(y^4)$ and
$\log(m'(t)/t)=\log(\pi^2/6)-7\pi^2t^2/60+O(t^4)$,
so the factors multiplying the inverse-square singularities
vanish to second order. At infinity the hyperbolic weights
decay exponentially.

\begin{result}[Five-term expansion of the Hankel thresholds and radii]{Theorem}\label{thm:ct-upper}\label{thm:intro-radii}\label{thm:ct-lower}\label{gt:7.9}\label{cor:fourier-radii}\label{gt:7.12}\label{thm:ce-radius}
Let $r_{\mathrm{CE}}(d)$ be the infimum of admissible radii for Schwartz Cohn--Elkies functions on $\mathbb R^d$. This infimum coincides with the infimum over continuous Cohn--Elkies pairs with $h,\widehat h\in L^1(\mathbb R^d)$. There are constants $c_{\min},C>0$, which are not effective, such that:
\begin{enumerate}
\item[(i)] \emph{(Real $c$.)} For $\varepsilon=\pm1$ and all real $c\ge c_{\min}$,
\begin{equation}\label{eq:ct-lower}
 \Delta_5^\varepsilon(c)-C\,c^{-1}\ \le\ T_c^\varepsilon\ \le\ \Delta_5^\varepsilon(c)+C\,c^{-3/4}.
\end{equation}
The same two-sided estimate \eqref{eq:ct-lower} with $\varepsilon=-1$
holds for $T_c^{\rm CE}$. In particular
$0\le T_c^{\rm CE}-T_c^-=O(c^{-3/4})$,
$T_c^\varepsilon=\Delta_5^\varepsilon(c)+O(c^{-3/4})$, and
\begin{equation}\label{eq:ct-split}
 T_c^{+1}-T_c^{-1}=-\frac1\pi+\pi A\,c^{-2/3}+O(c^{-3/4}).
\end{equation}
\item[(ii)] \emph{(Integer dimensions.)} For every integer $d\ge 2c_{\min}$ with $c=d/2$, the two-sided bound \eqref{eq:ct-lower} holds for $\tfrac12\Asign_\varepsilon(d)^2$ ($\varepsilon=\pm1$) and, with $\varepsilon=-1$, for $\tfrac12r_{\mathrm{CE}}(d)^2$:
\begin{equation}\label{eq:ct-two-sided-d}
 \tfrac12\Asign_\varepsilon(d)^2=\Delta_5^\varepsilon(c)+O(d^{-3/4}),\qquad
 \tfrac12r_{\mathrm{CE}}(d)^2=\Delta_5^-(c)+O(d^{-3/4}),
\end{equation}
whence $0\le r_{\mathrm{CE}}(d)^2-\Asign_-(d)^2=O(d^{-3/4})$ and $0\le r_{\mathrm{CE}}(d)-\Asign_-(d)=O(d^{-5/4})$.
\item[(iii)] \emph{(All dimensions at Airy order.)} For every integer $d\ge2$, even or odd,
\begin{equation}
 \tfrac12\Asign_\pm(d)^2,\ \tfrac12r_{\mathrm{CE}}(d)^2=\frac{d}{2\pi^2}+A\Bigl(\frac d2\Bigr)^{1/3}+O(1),
 \qquad
 \frac{\Asign_\pm(d)}{\sqrt d},\ \frac{r_{\mathrm{CE}}(d)}{\sqrt d}=\frac{1}{\pi}+|a_1|(6\pi)^{-1/3}d^{-2/3}+O(d^{-1}).
\end{equation}
\end{enumerate}
\end{result}

\begin{proof}
The negative projection in Section~\ref{sec:fourier-mellin} gives
$T_c^-\le T_c^{\rm CE}$ for every real $c>1/2$.
For integer $d=2c$, the eigenfunction radii are identified with the
real-$c$ thresholds by \ref{gt:7.9b}. Radial averaging preserves the
Cohn--Elkies signs and origin values, and \ref{lem:ce-schwartz}
(empty strict constraint set) identifies the Schwartz and
continuous-integrable infima. Hence $T_c^{\rm CE}=\frac12r_{\rm CE}(d)^2$.

The lower bound for real $c$ is proved in \suppsection{sec:ct-proofs}, and
the two matching upper bounds in \suppsection{fct:sec1}
({Theorem\nobreakspace  {}S9.1} and~{Theorem\nobreakspace  {}S9.2}).
Together with $T_c^-\le T_c^{\rm CE}$ and the radius identifications,
these prove (i)--(ii): both squared radii
for the negative sign have the same five terms, and division of their
difference by $r_{\rm CE}(d)+\Asign_-(d)\asymp d^{1/2}$ gives the
stated $O(d^{-5/4})$ radius difference. Subtraction gives
\eqref{eq:ct-split} using $\theta_3^+-\theta_3^-=\pi^3/6$ and
$c_0^{+}-c_0^{-}=-1/\pi$. Part (iii) is the independent bounded-remainder result
\ref{thm:unconditioned-airy}.
\end{proof}

For the lower bound (\suppsection{sec:ct-proofs}), an outer
function on the Mellin strip supplies a dual kernel and an exact
identity for feasible eigenfunctions. Its boundary phase is
\begin{equation}
 \theta_\varepsilon(\tau)
 =\pi^2c_0^\varepsilon\tau+\theta_3^\varepsilon\tau^3+O(\tau^5).
\end{equation}
The linear phase shifts the first Airy node. Converting back
from the Langer coordinate gives the $c^{-1/3}$ term, and the
cubic phase contributes at order $c^{-2/3}$. Away from the Airy
window the error is controlled by a lower bound on the weighted
integral of the oscillating band kernel $1-2\sin\bigl(c\,\PhiPh(\tau_0)-\theta_\varepsilon(\tau_0)\bigr)$,
where $\PhiPh$ is the imaginary-edge phase and $\tau_0$ its
stationary point ({Lemma\nobreakspace  {}S7.11}). Inserting the strip Blaschke factor
$\tan(\pi/4-\pi\zeta/2)$ changes the eigenvalue from $-1$ to $+1$.
It shifts the linear phase coefficient by $-\pi$ and the cubic
one by $\pi^3/6$.

For the upper bound (\suppsection{fct:sec1}), the Mellin
multiplier is chosen so that the numerator vanishes at the
predicted first node in the Langer coordinate. An exact integral
cancellation balances the far oscillatory contribution against
the positive floor. The $O(c^{-3/4})$ remainder comes from
balancing the cost at the origin against the sign margins in
physical space. For Cohn--Elkies the strip pairing splits as
$H_*(\zeta)=H_{\mathrm{CE}}(\zeta)-H_{\mathrm{CE}}(1-\zeta)$, and the
two Fourier projections are built from the two halves. Whether the
upper remainder $O(c^{-3/4})$ can be improved to $O(c^{-1})$ is open
(Section~\ref{sec:open}).

\section{The Cohn--Elkies radius and prescribed shells}\label{sec:ce-main}

In integer dimension a Cohn--Elkies function is a real function
$h$ on $\mathbb R^d$ with $h(0)=\widehat h(0)>0$, $\widehat h\ge0$ and
$h\le0$ outside a ball. For radial pairs these conditions extend to
real $c=d/2>1/2$ in the Hankel formulation of Section~\ref{sec:fourier-mellin}.
We work with continuous $h$ and integrable $h,\widehat h$. This class
has the compactness needed to attain the optimal threshold at fixed $c$,
also with prescribed shells. In integer dimensions smoothing relates it
to the Schwartz class, so it suffices for the Euclidean packing bound
(\ref{gt:7.10}); strict shell signs provide the margin needed for
smoothing. We also derive the packing-density consequences
of \ref{thm:ct-upper}, and then turn to the extra constraints imposed
by prescribed shells.

The normalization $h(0)=\widehat h(0)>0$ sets the dilation.
For $h_\lambda(x)=h(\lambda x)$, the physical origin value is
unchanged and $\widehat h_\lambda(0)=\lambda^{-d}\widehat h(0)$.
The Hankel scaling has exponent $2c$. A positive scalar
multiple preserves equality of the two origin values, so we can
set both to one when proving attainment.

\subsection{A Gaussian test and finite-parameter attainment}\label{sec:finite-ce}
An elementary quadratic Gaussian supplies a Cohn--Elkies Hankel
pair for every real $c>1/2$. Dilations of this pair give both the
strict sign correction and the compact-shell feasibility construction
in \ref{prop:ce-finite-attainment}.

\begin{result}[Quadratic Gaussian test]{Lemma}\label{thm:ce-gaussian}
For real $c>1/2$, put $d=2c$, $t_d=(2/(d+2))^{2/d}$,
$a_d=2\pi t_d/(d+2)$ and $h_c(\Delta)=(1-2a_d\Delta)e^{-2\pi t_d\Delta}$.
Then $h_c(0)=\widehat h_c(0)=1$,
$\widehat h_c>0$ and
$h_c<0$ for $\Delta>1/(2a_d)$.
For integer $d\ge2$, the radial Schwartz function
$H_d(x)=h_c(|x|^2/2)$ is thus Cohn--Elkies admissible with last sign
radius $r_d^2=1/a_d$. For the optimal Cohn--Elkies density bound
$V_{\rm CE}(d)=\operatorname{vol}B_{r_{\rm CE}(d)/2}$ we have
\begin{equation}\label{eq:finite:E.1}
 V_{\rm CE}(d)\le D_d:=\frac{d+2}{2\Gamma(d/2+1)}\Bigl(\frac{d+2}{8}\Bigr)^{d/2}.
\end{equation}
\end{result}
\begin{proof}
For $h(\Delta)=(1-2a\Delta)e^{-2\pi t\Delta}$, differentiate the
Gaussian transform $\widehat g_t=t^{-c}g_{1/t}$ from the proof
of \ref{gt:7.4}(1) in $t$
(the Gaussian identity also gives $\widehat{\widehat h}=h$):
\begin{equation}
 \widehat h(s)=t^{-c}e^{-2\pi s/t}
 \left(1-\frac{ac}{\pi t}+\frac{2as}{t^2}\right).
\end{equation}
The equal unit origin values require $a=\pi t(1-t^c)/c$; then the bracket is
$t^c+2as/t^2$, so $\widehat h>0$, and $a>0$ requires $0<t<1$.
Also $h>0$ for $\Delta<1/(2a)$ and $h<0$ beyond. The smallest squared sign radius
$1/a$ within this family maximizes $t(1-t^c)$, whose derivative vanishes
exactly at $t^c=1/(c+1)$, giving $t=t_d$ and $a=a_d$.
For integer $d=2c$, since $t_d^{-c}=(d+2)/2$, the ball volume is $\operatorname{vol}B_{r_d/2}
=(\pi/(4a_d))^c/\Gamma(c+1)=\frac{d+2}{2}\bigl(\frac{d+2}{8}\bigr)^c/\Gamma(c+1)=D_d$,
and the Cohn--Elkies bound \cite{CE2003} gives $V_{\rm CE}(d)\le D_d$.
\end{proof}

\begin{result}[Finite-dimensional Cohn--Elkies attainment]{Proposition}\label{prop:ce-finite-attainment}
Fix real $c>1/2$ and a set $S\subset(0,\infty)$ of prescribed
$\Delta$-coordinates (possibly empty). Consider continuous integrable
mutual Hankel transforms $h,g$ with $h(0)=g(0)>0$, $g\ge0$ on $[0,\infty)$ and $h\le0$
on $S\cup[T,\infty)$. Nonemptiness forces $S$ to be bounded away from zero
by continuity at the origin, and is automatic for bounded such $S$
(including $S=\emptyset$), even with strict signs at the sites and
strict transform positivity. If the weak class is nonempty for some
$T$, its infimal threshold is positive and attained. In particular
$T_c^{\rm CE}$ is finite, positive and attained for every real $c>1/2$. Every minimizing sequence
normalized by $h(0)=g(0)=1$ has a subsequence converging in weighted $L^1$
and uniformly on $[0,\infty)$ for both members, to a minimizing pair
with the same normalization. For integer $d=2c\ge2$ this is attainment
and compactness for radial continuous-integrable Cohn--Elkies pairs,
with terminal radius $\sqrt{2T}$; without shells it attains $r_{\rm CE}(d)$.
Every minimizing pair has $h(T)=0$ at its terminal threshold $T$.
If the infimal threshold equals the negative Hankel threshold
with the same prescribed nonnegative signs at $S$, then every
minimizing pair also satisfies $g(T)=0$.
\end{result}
\begin{proof}
For nonemptiness when $S$ is bounded away from zero and bounded,
use the Gaussian $h_c$ of \ref{thm:ce-gaussian} (alone if $S=\emptyset$).
Put $w_b(\Delta)=h_c(b^2\Delta)$, so $w_b(0)=1$,
$\widehat w_b(0)=b^{-2c}$ and $\widehat w_b>0$.
Fix $b>1$ large enough that $w_b<0$ on the closure of $S$,
with a uniform strict margin by compactness. For $0<a<1$ put
\begin{equation}\label{eq:ce-gaussian-buffer}
 h=w_b+\frac{1-b^{-2c}}{a^{-2c}-1}w_a.
\end{equation}
Its two origin values agree and are positive, its transform is
strictly positive, and both summands are strictly negative sufficiently
far out. As $a\downarrow0$ the second summand tends uniformly to zero
on the closure of $S$; thus $h<0$ there for small $a$. In integer
dimension these pairs are Schwartz.

For attainment, in the coordinates of \eqref{eq:hankel}, take a normalized minimizing sequence $(h_j,g_j)$, $g_j=\widehat h_j\ge0$, with terminal thresholds $T_j\to T$ bounded by $B$. We have $M[g_j]=1$, $|h_j|\le1$, $\int h_j\rho_0=1$, and $(h_j)_+$ supported in $[0,B]$. Consequently $M[h_j]\le 2\int_0^B\rho_0-1$ and
$\int_0^{T_j}\rho_0\ge1$, so in fact
$T\ge\Gamma(c+1)^{1/c}/(2\pi)>0$.
Compactness (\ref{lem:finite-hankel-compactness}) gives a
locally uniform limit $(h,g)$ off zero. The positive parts have
convergent integrals by dominated convergence on $[0,B]$; Fatou's
lemma bounds the limiting negative mass from above by the liminf
of the negative masses. Hence $\int h\rho_0\ge1$, while
$g\ge0$ and $M[g]\le1$. Thus
$g(0)=\int h\rho_0\ge1\ge h(0)=M[g]>0$:
if $M[g]=0$, the transform relation would give $h=0$.
All physical signs pass to the limit, including the terminal contact
by continuity.

If $g(0)>h(0)$, use the quadratic Gaussian $h_c$ of
\ref{thm:ce-gaussian} and set $w(\Delta)=h_c(b^2\Delta)$ with $b>1$
large enough for its terminal threshold to lie below $T$ and all
prescribed sites. By Hankel scaling, $\widehat w\ge0$ and
$w(0)-\widehat w(0)=1-b^{-2c}>0$, while $w<0$ at every constrained point.
Adding $(g(0)-h(0))w/(1-b^{-2c})$ to $h$ restores equal positive
origin values, preserves transform positivity and the shell signs,
and makes $h$ strictly negative at $T$. Continuity gives a smaller
terminal threshold, a contradiction. Thus $g(0)=h(0)=1$, and $(h,g)$ attains the infimum. Thus $M[g_j]\to M[g]$; convergence of the positive masses of $h_j$
and equality of the signed masses now give $M[h_j]\to M[h]$ as well.
Scheff\'e's lemma (applied to the two parts of the signed density)
gives weighted $L^1$ convergence of both members. Since the kernel
is bounded by one, the uniform error of either member is at most
the weighted $L^1$ error of the other. In integer dimensions radial averaging suffices without shell constraints,
since it preserves the equal positive origin values and both signs.

Finally, if $h(T)<0$, continuity extends the terminal sign to
a smaller threshold without affecting any site condition. Hence
$h(T)=0$. By Section~\ref{sec:fourier-mellin}, the difference
$f=g-h$ is a nonzero negative Hankel eigenfunction with
$f(0)=0$ and the required ray and site signs. When the two
infima coincide, $f$ minimizes the Hankel threshold, so the
same continuity argument gives $f(T)=0$. Hence $g(T)=0$ as well.
\end{proof}

In particular strict Fourier positivity at the terminal point of
a Cohn--Elkies minimizer is sufficient for strict separation of the
two finite-parameter thresholds, with or without prescribed shells.

\subsection{Schwartz smoothing and the packing-density bound}

\begin{result}[Schwartz smoothing at strict signs]{Lemma}\label{lem:ce-schwartz}
Let $(h,\widehat h)$ be a continuous Cohn--Elkies pair on $\mathbb R^d$ (real $h$ with $h,\widehat h\in L^1$, $\widehat h\ge0$ and $h(0)=\widehat h(0)>0$) with $h\le0$ for $|x|\ge r$, and let $X\subset\mathbb R^d$ be compact (for instance finite, or a finite union of spheres) with $h<0$ on $X$. For every $\eta_0>0$ there is a Schwartz Cohn--Elkies pair $(\widetilde h,\widehat{\widetilde h})$ (so $\widetilde h(0)=\widehat{\widetilde h}(0)>0$ and $\widehat{\widetilde h}\ge0$), radial if $h$ is, with $\widetilde h\le0$ for $|x|\ge r+\eta_0$ and $\widetilde h<0$ on $X$.
\end{result}
\begin{proof}
Let $\phi_\eta$ be a nonnegative smooth bump of integral one
supported in the ball of radius $\eta$ (radiality is not needed, since $\widehat{\phi_\eta*\check\phi_\eta}=|\widehat\phi_\eta|^2\ge0$; a radial $\phi_\eta$ keeps $h_\eta$ radial). Put
\begin{equation}
 h_\eta=(h e^{-\pi\eta|\cdot|^2})*(\phi_\eta*\check\phi_\eta),
 \qquad \check\phi_\eta(x)=\phi_\eta(-x).
\end{equation}
Since $|h|\le\|\widehat h\|_1<\infty$, the first factor is bounded by
a Gaussian. Every derivative can be put on the smooth compactly
supported second factor, so all derivatives of $h_\eta$ decay faster
than any power and $h_\eta\in\mathcal S(\R^d)$. Its Fourier transform is
$\widehat h_\eta=\bigl(\widehat h*\mathcal F(e^{-\pi\eta|\cdot|^2})\bigr)
|\widehat\phi_\eta|^2\ge0$.
The support of the convolution kernel gives $h_\eta\le0$
for $|x|\ge r+2\eta$. Since $h$ is continuous and $\phi_\eta*\check\phi_\eta$ is an approximate identity,
$h_\eta\to h$ locally uniformly, so $h_\eta(0)\to h(0)$. If $X=\emptyset$ there is nothing to check on $X$. Otherwise, as $X$ is compact and $h<0$ on it, $\max_Xh=-\delta<0$, and uniform convergence on $X$ gives $h_\eta\le-\delta/2$ on $X$ for small $\eta$. Also
dominated convergence gives
$\widehat h_\eta(0)=\int_{\R^d}h(x)e^{-\pi\eta|x|^2}\,dx\to\widehat h(0)$.
Both origin values are eventually positive. Put $\lambda_\eta=(\widehat h_\eta(0)/h_\eta(0))^{1/d}\to1$ and
$\widetilde h(x)=h_\eta(\lambda_\eta x)$, so that $\widehat{\widetilde h}(0)=\lambda_\eta^{-d}\widehat h_\eta(0)=h_\eta(0)=\widetilde h(0)$. Then
$\widetilde h\le0$ for $|x|\ge(r+2\eta)/\lambda_\eta$, which is at most $r+\eta_0$ once $\eta$ is small enough (as $\lambda_\eta\to1$), and $\widetilde h(x)=h_\eta(\lambda_\eta x)\to h(x)$ uniformly on $X$, because $h_\eta\to h$ uniformly on the ball $|x|\le2\max_X|x|$ and $h$ is uniformly continuous there while $\lambda_\eta\to1$. Hence $\widetilde h\le-\delta/4$ on $X$ for small $\eta$ (when $X\ne\emptyset$).
\end{proof}

\begin{result}[Packing bound for integrable Cohn--Elkies pairs]{Lemma}\label{gt:7.10}\label{lem:ce-periodization}
Let $h\in C(\R^d)$ be real with $h,\widehat h\in L^1(\R^d)$, $\widehat h\ge0$, $h(0)=\widehat h(0)>0$ and $h\le0$ on $|x|\ge r$. Then every sphere packing in $\R^d$ has density at most $\mathrm{vol}\,B_{r/2}$. This applies in particular to $h$ with $|h(x)|+|\widehat h(x)|\le C(1+|x|)^{-d}\omega(|x|)$, where $\omega$ is decreasing and $\int_1^\oo\omega(t)\,dt/t<\oo$, the logarithmic decay class of the constructions below.
\end{result}
\begin{proof}
The stated decay at infinity implies integrability there, since
$(1+t)^{-d}t^{d-1}\le t^{-1}$; the pair is continuous on compact
sets. By \ref{lem:ce-schwartz} with $X=\emptyset$, for every $\eta_0>0$ there is a Schwartz Cohn--Elkies pair with $\widetilde h(0)=\widehat{\widetilde h}(0)>0$ and $\widetilde h\le0$ for $|x|\ge r+\eta_0$. The Cohn--Elkies theorem \cite{CE2003} applies to Schwartz functions and bounds the density by $\mathrm{vol}\,B_{(r+\eta_0)/2}$; let $\eta_0\to0$.
\end{proof}

The smoothing lemma transfers the strict-shell constructions to Schwartz
functions without loss in the infima. For a compact $X\subset\mathbb R^d$,
write $R_{\rm int}^{\rm w}(X),R_{\rm int}^{\rm s}(X)$ for the continuous-integrable
infima with respectively $h\le0$ and $h<0$ on $X$, and
$R_{\mathcal S}^{\rm w}(X),R_{\mathcal S}^{\rm s}(X)$ for the corresponding
Schwartz infima; in each case $h\le0$ beyond the terminal radius.

\begin{result}[Strict shells in the Schwartz class]{Corollary}\label{cor:ce-schwartz-shells}
\begin{enumerate}
\item For every such $X$,
\begin{equation}
 R_{\rm int}^{\rm w}(X)\le R_{\mathcal S}^{\rm w}(X)
 \le R_{\mathcal S}^{\rm s}(X)=R_{\rm int}^{\rm s}(X).
\end{equation}
The equality holds also with all competitors radial, for every compact $X$
(the smoothing of \ref{lem:ce-schwartz} keeps radial functions radial).
In particular, with $X=\emptyset$ the continuous and Schwartz radii agree.
\item In integer dimensions, for the compact shell sets of {Theorem\nobreakspace  {}S4.4}, let
$\rho_d^{\mathcal S}$ be the analogue, for the strict Schwartz infimum, of the normalized
coefficient $\rho_d$ of \eqref{eq:rho-d} (Section~\ref{sec:ce-canonical-iff}), and let
$u_{\rm sh}(S)$ be the strict-site cutoff of the limiting Airy program.
Then
\begin{equation}
 \limsup_d\rho_d^{\mathcal S}\le-u_{\rm sh}(S)/\beta_1.
\end{equation}
The exact coefficient at $u_{\rm sh}=u_{\rm LP}$ and the uniform convergence
in {Theorem\nobreakspace  {}S4.4}(4) hold for either Schwartz infimum. The
bounded-remainder criterion of \ref{thm:ce-canonical-iff}(3) likewise holds
with weak or strict Schwartz shell signs.
\end{enumerate}
\end{result}
\begin{proof}
In (1) all inequalities are inclusions of feasible classes; the reverse
inequality for the strict infima follows by \ref{lem:ce-schwartz}, since
the increase of the terminal radius can be made arbitrarily small in
each fixed dimension. For (2), take $X$ to be the compact union of the
spheres corresponding to the prescribed squared radii.
The upper bounds of {Theorem\nobreakspace  {}S4.4}(1) and
{Theorem\nobreakspace  {}S4.14} use strict signs on $X$, as does the canonical
bounded-remainder lift {Theorem\nobreakspace  {}S4.13}: the seed floor of
\ref{lem:hb-seed-mass} dominates the window errors at the prescribed sites.
Thus (1) transfers each upper bound to the strict Schwartz infimum,
while the weak continuous lower bounds apply to both Schwartz infima.
This gives the exact and uniform conclusions and all the implications
of the canonical equivalence. If actual Schwartz witnesses rather than
infima are desired, a physical radius increment $\eta_0$ changes the
squared radius divided by two by at most $R\eta_0+\eta_0^2/2$; for
$R=O(\sqrt d)$ choose $\eta_0=d^{-1/2}$ for bounded error, or
$o(d^{-1/6})$ for $o(1)$ in $\rho_d$.
\end{proof}

The smoothing argument uses a strict sign margin at each prescribed
site; it does not smooth a weak zero at a prescribed site while
preserving its sign. When the two Airy cutoffs coincide, the weak
continuous lower bound and the strict Schwartz upper bound identify
the common coefficient. Existence of a weak continuous limit alone
does not identify the strict Schwartz limit, and no equality of the
weak and strict finite-dimensional infima with nonempty shell
constraints is assumed.

\begin{result}[the density bound and the radii compared]{Corollary}
\label{gt:7.12a}\label{cor:ce-density}
Let $c=d/2$, and let $V_{\rm CE}(d)$, $V_\pm(d)$ be the volumes of the balls of radii $r_{\rm CE}(d)/2$ and $\Asign_\pm(d)/2$. As $d\to\infty$ (constants not effective),
\begin{equation}\label{eq:ce-density-exact}
 V_{\rm CE}(d)=\frac{e^{I_0}}{8\sqrt{2\pi c}}\Bigl(\frac{e}{2\pi}\Bigr)^c
  \exp\Bigl(\pi^2Ac^{1/3}-\frac{7\pi^4A^2}{50}\,c^{-1/3}+12A\theta_3^-\,c^{-2/3}+O(c^{-3/4})\Bigr),
\end{equation}
\begin{equation}\label{eq:ce-density-ratios}
 \frac{V_{\rm CE}(d)}{V_-(d)}=1+O(c^{-3/4}),\qquad \frac{V_+(d)}{V_-(d)}=e^{-\pi}\bigl(1+2\pi^3Ac^{-2/3}+O(c^{-3/4})\bigr),
\end{equation}
\begin{equation}\label{eq:ce-radius-differences}
 0\le r_{\rm CE}(d)-\Asign_-(d)=O(d^{-5/4}),\qquad
 \Asign_+(d)-\Asign_-(d)=d^{-1/2}\Bigl(-1+\frac32\pi^2A\,c^{-2/3}+O(c^{-3/4})\Bigr).
\end{equation}
In particular the Cohn--Elkies bound on the maximal density $\Delta_{\mathbb R^d}$ of sphere packings in $\mathbb R^d$ is
\begin{equation}\label{eq:ce-log-density}
 \begin{aligned}
 \log\Delta_{\mathbb R^d}\le{}&\frac d2\log\frac{e}{2\pi}+\pi^2A\Bigl(\frac d2\Bigr)^{1/3}-\frac12\log d+I_0-\log8-\frac12\log\pi\\
 &-\frac{7\pi^4A^2}{50}\Bigl(\frac d2\Bigr)^{-1/3}+12A\theta_3^-\Bigl(\frac d2\Bigr)^{-2/3}+O(d^{-3/4}).
 \end{aligned}
\end{equation}
These statements concern the linear-programming bound and the radii of the two Fourier problems; they give neither an asymptotic formula nor a lower bound for the maximal packing density.
\end{result}
\begin{proof}
Let $r$ be one of the three radii and $T=r^2/2$. Then $\mathrm{vol}\,B_{r/2}=(\pi T/2)^c/\Gamma(c+1)$. By \eqref{eq:ct-two-sided-d}, $T=\Delta_5^\varepsilon(c)+O(c^{-3/4})$ with $(c_0,d_2^*)=(c_0^{-},d_2^{*,-})$ for $r_{\rm CE}$ and $\Asign_-$ and $(c_0^{+},d_2^{*,+})$ for $\Asign_+$. Write $\pi^2T/c=1+x$ with $x=\pi^2\bigl(Ac^{-2/3}+c_0c^{-1}+c_1^{\rm Langer}c^{-4/3}+d_2^*c^{-5/3}\bigr)+O(c^{-7/4})$. Stirling's formula $\Gamma(c+1)=\sqrt{2\pi c}\,(c/e)^c(1+O(c^{-1}))$ gives
\begin{equation}
 \log\mathrm{vol}\,B_{r/2}=c\log\frac{e}{2\pi}-\frac12\log(2\pi c)+c\log(1+x)+O(c^{-1}),
\end{equation}
and $c\log(1+x)=cx-\frac c2x^2+O(cx^3)$ with $cx^3=O(c^{-1})$ and $\frac c2x^2=\frac{\pi^4}2\bigl(A^2c^{-1/3}+2Ac_0c^{-2/3}\bigr)+O(c^{-1})$. Hence
\begin{equation}
 c\log(1+x)=\pi^2Ac^{1/3}+\pi^2c_0+\bigl(\pi^2c_1^{\rm Langer}-\tfrac{\pi^4}2A^2\bigr)c^{-1/3}+\bigl(\pi^2d_2^*-\pi^4Ac_0\bigr)c^{-2/3}+O(c^{-3/4}).
\end{equation}
By \eqref{eq:ct-c1}, $\pi^2c_1^{\rm Langer}-\frac{\pi^4}2A^2=-\frac{7\pi^4}{50}A^2$, and by \eqref{eq:ct-d2}, $\pi^2d_2^{*,\varepsilon}-\pi^4Ac_0^{\varepsilon}=12A\theta_3^\varepsilon$. For $c_0=c_0^{-}$, $e^{\pi^2c_0^{-}}=e^{-3\log2+I_0}=e^{I_0}/8$, which is \eqref{eq:ce-density-exact}. The same computation applies to the other two radii, and the ratios \eqref{eq:ce-density-ratios} follow because the $c^{-1/3}$ term is independent of the sign, $c_0^{+}-c_0^{-}=-1/\pi$, and the $c^{-2/3}$ terms of $\log V_+$ and $\log V_-$ differ by $12A(\theta_3^+-\theta_3^-)=2\pi^3A$, while $r_{\rm CE}$ and $\Asign_-$ share the same expansion through $O(c^{-3/4})$. For the radii, $r_a^2-r_b^2=2(T_a-T_b)$ and $r_a+r_b=\frac2\pi\sqrt d\,\bigl(1+\tfrac12\pi^2Ac^{-2/3}+O(c^{-1})\bigr)$. Hence $r_{\rm CE}-\Asign_-=O(d^{-5/4})$ and, using $2(T_+-T_-)=-\frac2\pi+2\pi Ac^{-2/3}+O(c^{-3/4})$,
\begin{equation}
 \Asign_+(d)-\Asign_-(d)
 = d^{-1/2}\,\frac{-1+\pi^2Ac^{-2/3}+O(c^{-3/4})}{1+\tfrac12\pi^2Ac^{-2/3}+O(c^{-1})}
 = d^{-1/2}\Bigl(-1+\frac32\pi^2A\,c^{-2/3}+O(c^{-3/4})\Bigr),
\end{equation}
which is \eqref{eq:ce-radius-differences}; $\Asign_-\le r_{\rm CE}$ is the negative-eigenvalue relaxation of the Cohn--Elkies problem. Finally $\Delta_{\mathbb R^d}\le V_{\rm CE}(d)$ by \ref{gt:7.10} and the definition of $r_{\rm CE}$ as an infimum, and the logarithm of \eqref{eq:ce-density-exact} with $c=d/2$ is \eqref{eq:ce-log-density}.
\end{proof}

\subsection{Prescribed shells and the limiting Airy program}\label{sec:ce-shells}

The negative Fourier projection gives the Hankel lower bound for
Hermite--Biehler shells, but it need not retain the information
$\widehat h\ge0$. To recover that information, we take the limit of
the physical profile of $h$ itself and use reflection on the Mellin
strip. This gives a Laplace positivity constraint, even when the
normalized Fourier profile tends to zero, and a potentially
stronger lower bound for arbitrary prescribed shells.

For a real-$c$ Cohn--Elkies Hankel pair $(h,\widehat h)$ of Section~\ref{sec:fourier-mellin} (so $h(0)=\widehat h(0)>0$ and $\widehat h\ge0$), put
$p=\tfrac12(\widehat h+h)$, $q=\tfrac12(\widehat h-h)$ and
$f=\widehat h-h=2q$. Thus $h=p-q$, $\widehat h=p+q$, and
$\widehat p=p$, $\widehat q=-q$.
The difference $f$ is nonzero by
Section~\ref{sec:fourier-mellin}; it belongs to $\mathcal A_c^-$,
has $f(0)=0$ and is
nonnegative at the shells and on the terminal ray.
In the shell results write $R_d^{\rm CE}=\sqrt{2T}$ for the infimal
radius parameter, where $T$ is the infimal terminal threshold for the
indicated shells and $d=2c$ may be real. For integer $d$ this is the
radial Cohn--Elkies radius in $\mathbb R^d$; only the Schwartz and
packing statements require integer dimension.

\begin{result}[Shell reduction]{Theorem}\label{thm:ce-shell-reduction}
Fix $P,Q$ as in \eqref{eq:hb-extremal-intro} and a bound on the shell offsets.
For sufficiently large real $c$, suppose a Cohn--Elkies Hankel
pair satisfies $h(\Delta_{j,c})\le0$ at the first $m-1$ shells, where
\begin{equation}
 \Delta_{j,c}=\frac{c}{\pi^2}-\frac{t_j}{\beta_1}c^{1/3}+O(1).
\end{equation}
If $h\le0$ for $\Delta\ge T$, then
\begin{equation}
 T\ge \frac{c}{\pi^2}-\frac{t_m}{\beta_1}c^{1/3}-O(1),
\end{equation}
uniformly over the allowed offsets.
\end{result}
\begin{proof}
Apply the prescribed-level Hankel lower bound \ref{u1cl:multilevel}
to the negative projection $f=\widehat h-h$ of the setting above.
\end{proof}

The shell analysis uses the Hermite--Biehler extremal $G_N$
of \eqref{eq:hb-extremal-intro}. For $F\in\mathcal G$ and $y\ge0$ write
\begin{equation}\label{eq:ce-laplace-def}
 L_F(y)=\int_{\mathbb R}F(u)e^{yu}\,du,\qquad
 \mathscr L_y(F)=e^{-y^3/12}L_F(y).
\end{equation}
The cubic factor is positive, so $L_F$ and $\mathscr L_y(F)$ have
the same signs and positive zeros with the same multiplicities.
The twisted functional $\mathscr L_y$ arises by evaluating the
normalized Mellin transform of $h$ at
$z=c-(3/\pi^2)^{1/3}yc^{2/3}$ for fixed $y>0$, after division
by the strip majorant. By reflection this is a positive real
Mellin integral of $\widehat h$ at $c-z$.
The cubic twist is precisely the one from the phase in
Section~\ref{sec:fourier-mellin}.
Physical limits satisfy weak inequalities. To construct a lift
whose signs persist at moving sites, we use witnesses with a strict
margin there. This leads to two cutoffs of the same Airy linear
program. For a set $S\subset\mathbb R$ of prescribed
shell coordinates and a cutoff $v\in\mathbb R$, a \emph{weak witness at $v$} is a nonzero
$H\in\mathcal G$ with
\begin{equation}\label{eq:ce-witness}
 H|_S\le0,\qquad H|_{(-\infty,v]}\le0,\qquad
 \mathscr L_y(H)\ge0\quad(y\ge0).
\end{equation}
Here $\mathscr L_0(H)=\int H$. A \emph{strict-site witness} additionally satisfies
$H(s)<0$ for every $s\in S$ (the ray sign and Laplace inequalities
remain weak). Larger $v$ means a smaller physical radius, so the
optimization in Airy coordinates is a supremum. Denote the suprema of the two sets of cutoffs by
$u_{\rm LP}(S)$ and $u_{\rm sh}(S)$, with $\sup\emptyset=-\infty$. A weak witness at
$u_{\rm LP}(S)$ is an \emph{optimizer}; by \ref{prop:ce-one-profile} one exists if
the weak problem is feasible. For a finite list $s=(s_1,\ldots,s_k)$ of distinct
sites we also write $u_{\rm LP}(s)$ and $u_{\rm sh}(s)$; the empty list is allowed.

\begin{result}[Physical-profile lower transfer]{Theorem}
\label{thm:ce-physical-profile}
Let real $c\to\infty$ and let
$E_c=\{c/\pi^2-(s/\beta_1)c^{1/3}:s\in S_c\}\subset(0,\infty)$,
where $\operatorname{dist}(s,S_c)\to0$ for every $s\in S$ (vacuously
if $S=\emptyset$).
Suppose Cohn--Elkies Hankel pairs $(h_c,\widehat h_c)$, along a sequence
of such $c$, satisfy $h_c\le0$ on $E_c$ and for $\Delta\ge T_c$, with
$T_c\le c/\pi^2-(v/\beta_1)c^{1/3}+o(c^{1/3})$ for a fixed cutoff $v$.
Normalize by $M[h_c]=1$; the equal-origin condition and
$\widehat h_c\ge0$ imply $M[\widehat h_c]=\int h_c\rho_0\le1$.
Every subsequence has a further subsequence on which
$\Psi_{h_c,c}$ converges locally uniformly to $H\in\mathcal G$ with
\begin{equation}\label{eq:ce-physical-profile}
 \|H\|_1\le1,\quad \int H_+\ge\tfrac12,\quad
 H|_S\le0,\quad H|_{(-\infty,v]}\le0,\quad \mathscr L_y(H)\ge0\quad(y\ge0).
\end{equation}
If a subsequential limit $H$ has $\int H=0$, then along that
subsequence the physical profiles converge also in $L^1$, with
$\|H\|_1=1$, and $\Psi_{\widehat h_c,c}\to0$ in $L^1$ and locally
uniformly, in the normalization $M[h_c]=1$.

Independently of the existence of the above sequence of pairs,
let $R_d^{\rm CE}$ be the infimal radius parameter for the shell sets $E_c$.
Then
\begin{equation}\label{eq:ce-physical-lower}
 \liminf_{d\to\infty}
 \frac{(R_d^{\rm CE})^2/2-c/\pi^2}{c^{1/3}}
 \ge-\frac{u_{\rm LP}(S)}{\beta_1},\qquad c=d/2,
\end{equation}
with the extended-real convention for an infeasible problem.
\end{result}

The proof is in \suppsection{sec:shells-supp}.
The key compactness step uses $-\Psi_{h_c,c}$ in
\ref{lem:qual-compact}: the ray sign and deep-lobe mass bound give
tightness of its negative part. The lower bound $\int H_+\ge1/2$
prevents the entire normalized physical profile from disappearing
in the limit. The Laplace sign is then passed separately via
Mellin reflection, using the decay in the lobe to justify the
exponential weight.

\begin{result}[Attainment in the limiting Airy problem]{Proposition}
\label{par:ce-one-profile}\label{prop:ce-one-profile}
For any set $S$ of real sites, if a weak witness exists (as in
\eqref{eq:ce-witness}), its optimal cutoff $u_{\rm LP}(S)\le a_1$ is attained.
More generally, if $S_n,S\subset\mathbb R$ satisfy
$\operatorname{dist}(s,S_n)\to0$ for every $s\in S$ and weak witnesses for $S_n$
exist at cutoffs $v_n\to v$, then a weak witness for $S$ exists at $v$.
In particular $\limsup_nu_{\rm LP}(S_n)\le u_{\rm LP}(S)$. For the top $m-1$ sites of strict
Hermite--Biehler data one has $u_{\rm LP}\le t_m$, with equality exactly when
$\mathscr L_y(-G_N)\ge0$ for all $y>0$.

At every feasible cutoff $v$ there is a weak witness $H^\circ$
whose zeros on $S\cup(-\infty,v]$ and positive Laplace zeros are
exactly the common zeros of all weak witnesses there. At each common
positive height its zero order is the least order among the witnesses.
In particular a strict-site witness exists at $v$ if and only if
each site can separately be made strict by a weak witness at $v$.
\end{result}
The proof is in \suppsection{sec:shells-supp}.

\subsection{Canonical Laplace signs and deflation}

Two elementary facts control these Laplace signs: the number of
positive zeros is at most the number of sign changes of the
profile, and the right tail of the profile fixes the sign at
large heights.

\begin{result}[Laplace sign changes and large-height asymptotics]{Lemma}
\label{lem:airy-laplace-general}
Let $H\in\mathcal G$ be nonzero.
\begin{enumerate}
\item If $H$ has $n<\infty$ real sign changes, its Laplace transform
$L_H(y)=\int H(u)e^{yu}\,du$ has at most $n$ zeros on $(0,\infty)$,
counted with multiplicity. More generally, if $M\ge0$ is an integer,
$\int |u|^M|H(u)|\,du<\infty$ and $\int u^\ell H(u)\,du=0$ for
$0\le\ell\le M$, then $n\ge M+1$ and the bound improves to $n-M-1$.
In particular zero mass improves the bound to $n-1$ without
any assumption of a finite first moment.
\item If for some $p\in\mathbb R$, $\delta>0$, and $C\ne0$,
\[
 H(u)=e^{-4u^{3/2}/3}\bigl(Cu^{-p}+O(u^{-p-\delta})\bigr)\qquad(u\to+\infty),
\]
then $\mathscr L_y(H)\sim C\,2^{2p}\sqrt\pi\,y^{1/2-2p}$ as $y\to\infty$. The equivalent is uniform under uniform tail estimates, a uniform $L^1$ bound, and $|C|$ bounded away from zero (for fixed $p,\delta$).
\end{enumerate}
\end{result}
\begin{proof}
For (1), denote the sign-changing zeros by $z_j$. The product $\prod_j(u-z_j)H(u)$ has fixed sign and is nonzero on an interval. Thus $\prod_j(\partial_y-z_j)L_H$ has strict sign on $y>0$ by differentiation under the integral. Multiplication by $e^{-z_jy}$ preserves zeros and multiplicities, and
$(\partial_y-z_j)L=e^{z_jy}(e^{-z_jy}L)'$.
Iterating Rolle's theorem gives the bound. In the moment case, $n\le M$
would contradict the vanishing integral of the fixed-sign function
$\prod_j(u-z_j)H(u)$. Moreover $L_H$ is $C^M$ up to $0$ from the right
by absolute moment integrability and Airy decay, and $L_H^{(\ell)}(0)=0$
for $\ell\le M$. Each of the first $M+1$ weighted differentiations
therefore has an additional zero at the left endpoint before
differentiation, so loses no positive zeros by Rolle's theorem.
Each remaining differentiation loses at most one; the last transform
has strict sign, giving $n-M-1$.

For (2), the part below a fixed sufficiently large $U>0$ is bounded by $\|H\|_1e^{yU-y^3/12}$. Put $u=t^2$ on $[U,\infty)$ and use the exact identity
\[
 yt^2-\tfrac43t^3-y^3/12=-\tfrac43(t-y/2)^2(t+y/4).
\]
The range $\sqrt U\le t<y/4$ is exponentially small, even after multiplication by any fixed power of $y$. On $t\ge y/4$ put $t=y/2+s/\sqrt y$. The exponent tends to $-s^2$ and is at most $-2s^2/3$ there. The leading density $2t^{1-2p}\,dt$, divided by $y^{1/2-2p}$, tends to $2^{2p}\,ds$ and is bounded by a fixed polynomial in $1+|s|$ times $ds$. The remainder has an extra factor $O(y^{-2\delta})$ on this range. Dominated convergence against the Gaussian proves the formula and the stated uniformity.
\end{proof}

\begin{result}[Endpoints and zeros of the canonical Laplace transform]{Corollary}
\label{thm:ce-laplace-zeros}
For Hermite--Biehler data with $m$ levels let $\gamma_N$ be the leading
coefficient of $P$ if $\deg P>\deg Q$, and of $Q$ otherwise. Put
$F_N(y)=\int_{\mathbb R}(-G_N(u))e^{yu}\,du$, so that $\mathscr L_y(-G_N)=e^{-y^3/12}F_N(y)$ has the same sign. Then
\begin{equation}\label{eq:ce-laplace-endpoints}
 \mathscr L_y(-G_N)=\frac{\gamma_N^2}{\sqrt\pi}\sqrt y+O(y)
 \quad(y\downarrow0),\qquad
 \mathscr L_y(-G_N)\sim (-1)^{m+1}\frac{2\gamma_N^2}{\sqrt\pi}y^{-5/2}
 \quad(y\to\infty).
\end{equation}
Both estimates are uniform for fixed degrees, bounded coefficients and
bounded selected roots $t_1,\ldots,t_m$, with $|\gamma_N|$ bounded away from zero.
The function $F_N$ has at most $m-1$ positive zeros, counting
multiplicity, and their total multiplicity is congruent to $m-1$ modulo $2$. Consequently:
\begin{enumerate}
\item for odd $m$, $\{F_N<0\}$ has at most $(m-1)/2$ components, all bounded, and if $F_N\ge0$ it has at most $(m-1)/2$ distinct zeros, all of even multiplicity;
\item for even $m$, $\{F_N<0\}$ has one unbounded component and at most $(m-2)/2$ bounded ones;
\item for $m=3$, $F_N$ is either strictly positive everywhere, positive
except for a single double zero, or negative on exactly one interval
whose two endpoints are simple zeros.
\end{enumerate}
The same statements hold for $\mathscr L_y(-G_N)$.

\emph{Openness.} For odd $m$, the set of strict Hermite--Biehler data of fixed
degrees for which $F_N>0$ on $(0,\infty)$ is open in the coefficients of $P,Q$. For even $m$ it is
empty, by the second estimate of \eqref{eq:ce-laplace-endpoints}.
\end{result}
The zero count comes from the $m$ sign changes of $-G_N$ and its zero
integral. Near $y=0$ its first absolute moment diverges: the averaged
$x^{-3/2}$ negative-axis tail gives the $\sqrt y$ term instead
of a linear Taylor term. At large $y$ the positive-axis saddle is
at $u=y^2/4$, where the leading coefficient of $-G_N$ has
sign $(-1)^{m+1}$. Thus even $m$ is excluded by a large-height sign
obstruction, while odd $m$ can fail only at an intermediate height.
The endpoint estimates, parity and openness arguments are proved in
\suppsection{sec:ce-lift-proofs}.

\subsection{Canonical endpoint rigidity and examples of a gap}

\begin{result}[Endpoint rigidity and the shell gap]{Corollary}
\label{thm:ce-shell-gap}
Under the hypotheses of \ref{thm:ce-physical-profile} with Hermite--Biehler
sites $S=\{t_1,\ldots,t_{m-1}\}$, one has $v\le t_m$. At $v=t_m$ the physical and Fourier profiles satisfy
\begin{equation}
 \frac{\Psi_{h_c,c}}{M[h_c]}\longrightarrow-\frac{G_N}{\|G_N\|_1},
 \qquad \frac{\Psi_{\widehat h_c,c}}{M[h_c]}\longrightarrow0
\end{equation}
locally uniformly and in $L^1$. In particular, with
$f_c=\widehat h_c-h_c$,
$\Psi_{f_c,c}/M[f_c]\to G_N/\|G_N\|_1$ in both senses,
$M[\widehat h_c]/M[f_c]\to0$, and $\mathscr L_y(-G_N)\ge0$ for all $y>0$.
Independently of the existence of a sequence with $v=t_m$,
if $\mathscr L_y(-G_N)<0$ for some $y>0$ (in particular for every
even $m$), the infimal radius parameter for these shell sets satisfies
\begin{equation}\label{eq:strict-gap}
 \liminf_{d\to\infty}\frac{(R_d^{\rm CE})^2/2-d/(2\pi^2)}{(d/2)^{1/3}}
 \ge -u_{\rm LP}/\beta_1 >-t_m/\beta_1.
\end{equation}
\end{result}
\begin{proof}
The bound on $v$ follows from \ref{prop:ce-one-profile}. At equality,
$H=-bG_N$ for some $b\ge0$ by \ref{lem:hb-uniqueness}, with $b>0$ because
$\int H_+\ge\frac12$ in \eqref{eq:ce-physical-profile}, and $\int H=0$. The zero-mass conclusion
of \ref{thm:ce-physical-profile} now gives $\|H\|_1=1$, strong
convergence of the physical profile and vanishing Fourier profile.
In the physical normalization $M[h_c]=1$,
$|M[f_c]-1|\le M[\widehat h_c]\to0$ by the reverse triangle inequality.
The limit $-G_N/\|G_N\|_1$ is unique, so these conclusions hold for the
whole family; subtraction gives the negative-eigenfunction profile.
The lower radius inequality is \eqref{eq:ce-physical-lower}.
Attainment of the Airy supremum gives the strict inequality when $-G_N$ fails
Laplace positivity. For even $m$ the large-height asymptotic in
\ref{thm:ce-laplace-zeros} gives this failure.
\end{proof}

The following families show that at every odd number of levels greater
than one both a strict gap and canonical attainment occur.

\begin{result}[Analytic odd-level shell gaps and attainment]{Corollary}
\label{thm:ce-odd-family}
For every odd $m=2\ell+1\ge3$ there are strict polynomial
Hermite--Biehler data with $m$ levels for which $\mathscr L_y(-G_N)<0$ at some $y>0$, and others with
$\mathscr L_y(-G_N)>0$ for every $y>0$.
\end{result}
Both families are obtained by moving real polynomial roots slightly
into the lower half-plane. One limit inserts an extra sign change
on the positive axis; the other reduces to the one-level Airy
extremal. The construction, including the uniform endpoint
estimates needed for strict positivity, is in \suppsection{sec:ce-lift-proofs}.

The specific odd configuration $N=u\Ai-\Ai'$ gives a strict
Airy-scale gap: its twisted Laplace transform is negative at
$y=4/5$ (\cite{SoftEdgeSupplement}, {Remark\nobreakspace  {}S5.15}).

At one level $-G_{\Ai}=\Ai^2/(u-a_1)$ has integral zero and
the sign of $u-a_1$ away from its zeros. Subtracting $e^{ya_1}$
from the Laplace weight proves strict positivity for $y>0$.
The canonical lift therefore gives an $O(1)$ upper remainder
independently of the five-term construction. The next subsection
treats general Hermite--Biehler profiles, including those whose
Laplace transforms touch zero.

\subsection{Hermite--Biehler shells: thresholds and the canonical criterion}
\label{sec:ce-canonical-iff}

At the terminal node $t_m$, quadrature leaves only the canonical
profile $-G_N$ up to scale. Thus its Laplace sign decides whether
the optimal Cohn--Elkies cutoff can reach $t_m$. When the weak
cutoff lies below $t_m$, quadrature also gives lower bounds and
criteria for equality with the strict-site cutoff.

Fix strict polynomial Hermite--Biehler data $(P,Q)$ as in
\eqref{eq:hb-extremal-intro} with $m$ levels and zeros $t_1>t_2>\cdots$
of $N$, and prescribe
the sites $s_j=t_j$ for $j<m$. Let $u_{\rm LP}$ and $u_{\rm sh}$
be the weak and strict-site cutoffs. Put $k_n(u)=\Ai(u)/(u-a_n)$; these
functions are orthonormal in $L^2(\mathbb R)$. For $M\ge m$ the Rayleigh bound
on the span of $k_1,\ldots,k_M$, with the functions required to vanish at the
prescribed sites, is
\begin{equation}\label{eq:hb-rayleigh-section}
 \Lambda_M=\max\Bigl\{\frac{\sum_{n=1}^M a_nc_n^2}{\sum_{n=1}^M c_n^2}:
 0\ne c\in\mathbb R^M,\ \sum_{n=1}^M c_nk_n(t_j)=0\ (1\le j<m)\Bigr\};
\end{equation}
the $m-1<M$ linear conditions leave a nonzero subspace. Write
$\lambda=\sup_M\Lambda_M$ for the limiting bound
(\suppsection{sec:ce-airy-lp}). For $d=2c$ the normalized
coefficient for the physical problem is
\begin{equation}\label{eq:rho-d}
 \rho_d=\frac{(R_d^{\rm CE})^2/2-c/\pi^2}{c^{1/3}}.
\end{equation}
For $m\ge2$, put $\nu=\lfloor m/2\rfloor$, $D=P(P+Q')-Q(P'+uQ)$ and
$T_0=\{m,\ldots,m+\nu\}$. The Hermite--Biehler weights give the explicit square bound
\begin{equation}\label{eq:hb-node-bound}
 \omega_n=\frac{D(t_n)}{\prod_{k\in T_0\setminus\{n\}}(t_n-t_k)^2}>0,\qquad
 \tau_N=\frac{\sum_{n\in T_0}\omega_nt_n}{\sum_{n\in T_0}\omega_n}
 \in(t_{m+\nu},t_m).
\end{equation}

\begin{result}[Hermite--Biehler shells]{Theorem}
\label{thm:ce-canonical-iff}\label{thm:intro-gap}\label{prop:airy-strictification}\label{lem:airy-last-gap}
Fix $(P,Q)$ as above.
\begin{enumerate}
\item \emph{(Thresholds.)} $u_{\rm LP}\le t_m$, with equality if and only if $\mathscr L_y(-G_N)\ge0$ for all $y>0$.
If $m\ge2$, then
\begin{equation}
 \begin{gathered}
 \Lambda_M\le\lambda<u_{\rm sh}\le u_{\rm LP}\ \ (M\ge m),\qquad
 \Lambda_m>a_m,\qquad \lambda>\tau_N>t_{m+\nu}.
 \end{gathered}
\end{equation}
If $u_{\rm LP}<t_m$, there is a common positive height $y_*$ at
which every optimizer has a Laplace zero, necessarily of even order.
In particular $L_{H_*}(y_*)=L'_{H_*}(y_*)=0$ for every optimizer
(with $L_H$ as in \eqref{eq:ce-laplace-def}).
For such an optimizer $H_*$, at every real zero $z>u_{\rm LP}$ that is not
a prescribed site, and at every site zero $z$ with $H_*'(z)\le0$,
\begin{equation}\label{eq:airy-deflation-obstruction}
 \int_{\mathbb R}\frac{H_*(u)}{u-z}\,du<0 .
\end{equation}
\item \emph{(Weak equals strict.)} Let $b=u_{\rm LP}<t_m$ and let $H_*$ be an optimizer. Then $u_{\rm sh}=b$ if either
\begin{enumerate}
\item[(a)] $\int_{\mathbb R}H_*(u)/(u-b)\,du\ge0$ (the quotient is in $\mathcal G$), or
\item[(b)] (node-sign criterion) there are no zeros $t'<t''<t'''$ of $N$ in $(b,t_m]$ with $H_*(t')>0$, $H_*(t'')<0$, $H_*(t''')>0$.
\end{enumerate}
More generally the cumulative node-sum criterion of {Theorem\nobreakspace  {}S5.10} suffices. Consequently $u_{\rm sh}=u_{\rm LP}$ whenever $u_{\rm LP}\ge t_{m+2}$: this contains the canonical case $u_{\rm LP}=t_m$,
the last-gap case $u_{\rm LP}\ge t_{m+1}$, and every case in which $\lambda\ge t_{m+2}$. Finite-section lower bounds $\Lambda_M$ increase to $\lambda$, so they certify $\lambda>t_{m+2}$ at some finite $M$; they attain $\lambda$ only when every constraint is at a Dirichlet node ({Theorem\nobreakspace  {}S4.3}), so otherwise they cannot certify the equality case $\lambda=t_{m+2}$. Node square bounds of the form \eqref{eq:hb-node-bound} on a larger finite node set (\suppsection{sec:hb-node-squares-supp}) satisfy $\tau_T<\lambda$ strictly ({Lemma\nobreakspace  {}S5.9}), so they also certify only the strict case $\lambda>t_{m+2}$.
It also holds for every configuration with $m\le5$:
for $2\le m\le5$, $\nu\le2$, and the square bound of (1)
puts $u_{\rm LP}$ above $t_{m+\nu}\ge t_{m+2}$.
For $m=1$ there are no prescribed sites.
\item \emph{(Canonical coefficient.)} The following are equivalent:
\begin{enumerate}
\item[(i)] $\mathscr L_y(-G_N)\ge0$ for every $y>0$ (in particular $m$ is odd; positive Laplace zeros are allowed, each of even multiplicity since $\mathscr L_y(-G_N)\ge0$, and at most $m-1$ in total by \ref{thm:ce-laplace-zeros});
\item[(ii)] for every offset bound $R_{\mathrm{off}}\ge0$ and
prescribed shells $\Delta_{j,c}=c/\pi^2-(t_j/\beta_1)c^{1/3}+r_{j,c}$
with $|r_{j,c}|\le R_{\mathrm{off}}$ ($1\le j<m$),
\begin{equation}\label{eq:ce-canonical-iff}
 \frac{(R_d^{\rm CE})^2}{2}
 =\frac{d}{2\pi^2}-\frac{t_m}{\beta_1}\Bigl(\frac d2\Bigr)^{1/3}+O(1)
 \qquad(d=2c,\ c\to\infty);
\end{equation}
\item[(iii)] $\lim\rho_d=-t_m/\beta_1$ for all prescribed shells with offsets $o(c^{1/3})$;
\item[(iv)] $\liminf_{d\to\infty}\rho_d=-t_m/\beta_1$ for some prescribed shells with offsets $o(c^{1/3})$
(for instance with offsets $0$).
\end{enumerate}
\end{enumerate}
\end{result}

Whether $u_{\rm sh}=u_{\rm LP}$ for every strict configuration with $m\ge6$ and
$u_{\rm LP}<t_{m+2}$ is not known. For offsets $o(c^{1/3})$, {Theorem\nobreakspace  {}S4.4} gives
$-u_{\rm LP}/\beta_1\le\liminf\rho_d\le\limsup\rho_d\le
-u_{\rm sh}/\beta_1$. Thus the coefficient has a limit in the
weak--strict equality cases above, whether or not it is canonical.
A bounded remainder at a noncanonical optimum is not asserted. Explicit
node-square bounds, the finite-dimensional cone at covered cutoffs and the proofs are in
\suppsection{sec:shells-supp} and \suppsection{sec:airy-lp-proofs}.

\begin{result}[Inactive additional shells]{Corollary}\label{cor:hb-inactive-shells}
For fixed Hermite--Biehler data, let the first $m-1$ prescribed
levels have bounded offsets as in \ref{thm:hb-thresholds}, and
let $K\subset\{u:G_N(u)>0\}$ be compact. Adding any set of
sites of the form $c/\pi^2-(s/\beta_1)c^{1/3}$ with $s\in K$
leaves the exact optimal Hankel threshold unchanged, for both
eigenvalues and all sufficiently large real $c$. If
$\mathscr L_y(-G_N)\ge0$ for all $y>0$, the same holds for the
Cohn--Elkies threshold. In each case every original minimizer
satisfies the additional signs strictly, uniformly over the
allowed original offsets. The conclusion about strict signs
also holds for any sequence of near-minimizers with thresholds
exceeding the original optimum by $o(c^{1/3})$.
\end{result}
The proof is in \suppsection{sec:shells-supp}.

Shells at the terminal contact behave differently. Suppose the
threshold is initially canonical, at the terminal Hermite--Biehler node $t_m$
(for Cohn--Elkies, under the canonical Laplace condition of
\ref{thm:ce-canonical-iff}), and add one shell whose Airy coordinate
tends to $t_m$. With the constrained signs taken nonpositive, the
canonical profile $-G_N$ vanishes simply at $t_m$ and is positive
immediately inside it. A shell placed inside the actual finite-$c$
optimum $B_c$ (not merely inside the leading-order location
$E_c(t_m)$) therefore cannot be accommodated by a profile whose cutoff
stays near $t_m$, and the next cutoff allowed by quadrature is
$t_{m+1}$: one added shell moves the threshold by a full node gap.

\begin{result}[Insertion of a shell at the terminal contact]{Theorem}
\label{thm:terminal-shell-jump}
Fix Hermite--Biehler data as above and the first $m-1$ shells with
offsets $o(c^{1/3})$. Write $E_c(u)=c/\pi^2-(u/\beta_1)c^{1/3}$.
Let $B_c$ be the weak optimal threshold in any one of the three
continuous-integrable Hankel problems (either eigenvalue or
Cohn--Elkies). Assume
$B_c=E_c(t_m)+o(c^{1/3})$.
This holds for the eigenfunction problems by \ref{gt:7.5} and
\ref{thm:hb-construction}, and for Cohn--Elkies under the canonical
Laplace condition of \ref{thm:ce-canonical-iff}.
Add one physical shell $s_c=E_c(w_c)$ with $w_c\to t_m$; let
$W_c$ and $S_c$ be the new weak and strict infimal thresholds,
where strictness is required only at this added site.
\begin{enumerate}
\item If $s_c\ge B_c$, then $W_c=B_c$. If $s_c>B_c$, then
every original minimizer has the strict added-site sign for all
sufficiently large $c$, so $S_c=B_c$.
\item Along the indicated branches,
\[
 W_c=E_c(t_{m+1})+o(c^{1/3})\quad(s_c<B_c),\qquad
 S_c=E_c(t_{m+1})+o(c^{1/3})\quad(s_c\le B_c).
\]
For Cohn--Elkies in integer dimensions the two inward-branch
asymptotics also hold for the Schwartz infima, including the
strict added-site case at $s_c=B_c$.
For $m=1$ both Schwartz infima equal $B_c$ on the exterior
branch $s_c>B_c$.
\end{enumerate}
\end{result}
The proof and its extension to fold families with exact local
holomorphy are in \suppsection{sec:shells-supp}.
Local $C^1$ convergence controls the sign between nearby sites.
Orient the profiles to have nonpositive constrained signs.
For an inward site, any limiting cutoff above $t_{m+1}$ forces the
canonical profile $-G_N/\|G_N\|_1$ by quadrature and rigidity.
Its positive slope at $t_m$, together with the ray sign and the
added-site sign, extends the terminal ray to the added site
(or past it if strict). This contradicts optimality of $B_c$.
The matching upper bound uses a separate lift.

The discontinuity in \ref{thm:terminal-shell-jump} is centred
at the actual finite-$c$ optimum, not at its leading Airy
approximation. For the unconditioned problems the supplementary refinement
\ref{thm:ct-upper} gives $B_c=E_c(a_1)+c_0^{\varepsilon}+
(9\pi^2A^2/25)c^{-1/3}+o(c^{-1/3})$ (use $\varepsilon=-1$ for
Cohn--Elkies). Thus for a shell $E_c(a_1)+r$ with fixed offset $r$,
the weak and strict thresholds keep the first Airy zero if
$r>c_0^{\varepsilon}$ and jump to the second if
$r\le c_0^{\varepsilon}$; equality is on the inward branch because
the coefficient of $c^{-1/3}$ is positive. In particular the fixed
Airy shell $r=0$ is strictly exterior for both signs and Cohn--Elkies.
Choosing $c_0^{+}<r<c_0^{-}$ amplifies the constant-order parity
splitting to Airy order: the positive-eigenvalue threshold is
unchanged, whereas the other two become $E_c(a_2)+o(c^{1/3})$.

For Cohn--Elkies the increase of the squared radius divided by two
on the inward branch is $(t_m-t_{m+1})c^{1/3}/\beta_1+o(c^{1/3})$.
The corresponding ratio of the bounds obtained from the weak
continuous-integrable LP infima (with and without the added shell,
in integer dimensions) is therefore
\[
 \left(\frac{W_c}{B_c}\right)^c
 =\exp\!\left(\frac{\pi^2(t_m-t_{m+1})}{\beta_1}c^{1/3}
                 +o(c^{1/3})\right).
\]
Even an arbitrarily small inward displacement of a canonical
terminal shell thus has a stretched-exponential cost in the bound.
For $m=1$ this is the usual unconditioned Cohn--Elkies LP bound
compared with the one subject to the additional shell sign.

\section{Open problems}\label{sec:open}
\paragraph{Exact lifting and prescribed signs.}
The asymptotic equality of the unconditioned Cohn--Elkies and
negative-eigenfunction bound values does not decide the
finite-dimensional lifting conjecture \cite{CE2003}.
If the two thresholds coincide, every continuous-integrable
Cohn--Elkies minimizer must have a common physical and Fourier
zero at the terminal radius (\ref{prop:ce-finite-attainment}).
Does the equality of threshold values hold in all dimensions, and
can the optimal negative eigenfunctions be lifted?

For Hermite--Biehler configurations with $m\ge6$ and
$u_{\rm LP}<t_{m+2}$, equality of the weak and strict cutoffs
remains open (\ref{thm:ce-canonical-iff}). At noncanonical optima
where equality holds, the present lifts give an $o(c^{1/3})$ error.
Can one obtain a bounded remainder? Even when the weak cutoff is
canonical, prescribing additional node contacts can lower the strict
cutoff ({Proposition\nobreakspace  {}S4.10}). The physical coefficient
can then depend on the positions of the moving sites at finer scales.
\ref{thm:terminal-shell-jump} resolves the transition for one terminal
site. How do several moving node contacts interact?

\paragraph{Fine remainders and effectivity.}
The three thresholds are determined through order $c^{-2/3}$
(\ref{thm:ct-upper}), with lower error $O(c^{-1})$ and upper
error $O(c^{-3/4})$. Is $T_c^\varepsilon$ equal to the five-term
expression up to $O(c^{-1})$? In our construction the exponent $\frac34$ balances the origin-value cost
$O(\tau_1^3)$ of the localized compensator with the two physical-margin
costs $O(c^{-2}\tau_1^{-5}+c^{-1}\tau_1^{-1})$ at $\tau_1=c^{-1/4}$.
A smaller scale requires improving both margin estimates, not just
cancelling the leading stationary-phase term. An alternative is a
different construction, such as a position-space comb with an
expanding hole.

Discretized linear programs in a Laguerre basis give numerical estimates
of $T_c^\varepsilon$. The finite basis and the normalisation narrow the feasible set
and raise the threshold, while checking signs on a finite grid
relaxes it; no certificate is computed, so these are not rigorous
upper or lower bounds. At $c=12,24,48$,
after grid refinement, the difference between the estimate and $\Delta_5^\varepsilon(c)$, multiplied by $c$, is
$0.255,0.297,0.340$ for the negative sign and $-1.65,-1.81,-1.91$
for the positive sign. The negative-sign values increase by about
$0.04$ per doubling of $c$. The positive-sign values are compatible with an
$O(c^{-1})$ remainder; the negative-sign values are compatible with
$O(c^{-1})$ and equally with $O(c^{-1}\log c)$. This is numerical
evidence only.
A separate quantitative problem is to give explicit dimension thresholds
and remainder constants for the Airy-sharp constructions, including
explicit values of $c_{\min}$ and $C$ in \ref{thm:ct-upper}.

\section*{Use of AI}
All results, documents and scripts were generated by AI agents (Claude Opus and Sonnet 5.5, OpenAI's GPT 6.1 sol and Gemini 4 Argon/Carbon)
with human supervision and many cross-checks, including exact symbolic and high-precision numerical regression checks of the stated formulas.
I thank DeepMind and Anthropic for access to their scientist programs.

\section*{Acknowledgements}
I acknowledge support by UKRI grants ST/T000473/1 and ST/B001164/1.

\appendix
\section{Airy--Poisson quadrature, Clark summation and Hermite--Biehler equality}\label{app:airy}

This appendix proves the Airy results of
Section~\ref{sec:airy-model}. The contour calculation gives
both the quadrature on the Airy zeros and an estimate on the
error at finite radius. The product-space theorem identifies
the functions to which this quadrature applies. Clark and
Hermite--Biehler quadratures then extend the argument to other
node sets, and the twisted Fourier transform gives a second
description of the growth class.
The notation is as in Section~\ref{sec:fourier-mellin}: $e(u)=\exp(-\frac43\operatorname{Re}u^{3/2})$, and the classes $\mathcal G_N\subset\mathcal G=\bigcup_N\mathcal G_N$ of real entire functions with $|f(u)|\le C(1+|u|)^Ne(u)$ and $f\in L^1(\mathbb R)$ are recalled below.

\ifdefined\cftPaperLayout\subsection{Airy--Poisson summation}\label{ap:sec}\else\section{Airy Poisson summation and Airy sign uncertainty}\fi

\emergencystretch=3em

This part proves that, for functions with the growth of the Airy weight, the integral over the real line equals a weighted sum over the zeros of $\Ai$, and derives from it the sign-uncertainty principle at the first node. The method is to integrate $f\operatorname{Bi}/\Ai$ over a large circle. The poles are the Airy zeros, with residues $-f(a_n)/(\pi\Ai'(a_n)^2)$, and the combinations $\operatorname{Bi}\mp i\Ai$ give an exact formula for the difference between the sum over zeros and the integral over a segment (\ref{ap:thmD}, \S\ref{ap:s:defect}). For a function that is integrable on the band $(-\infty,0]$ the remaining arc term tends to zero. This is proved by unfolding the slit plane to a half plane by $u=-z^2$, which turns the arc term into a Hardy-space estimate (\ref{ap:lemU}, \ref{ap:lemH} and \ref{ap:lemFR}) and gives the quadrature formula, \ref{ap:thmQ} (\S\ref{ap:s:quad}). \ref{ap:thmB} (\S\ref{ap:s:onenode}) is the consequence used for the leading threshold coefficient: a function that is nonnegative to the left of a point $u_1$ and has nonpositive integral forces $u_1\le a_1$, with an explicit extremal.

Throughout, $a_1>a_2>\cdots$ are the zeros of $\Ai$ (all real, negative and simple), $\omega:=e^{2\pi i/3}$, and powers are principal. The band is $u<0$ and the lobe is $u>0$. The Airy weight is $e(u):=\exp(-\tfrac43\operatorname{Re}u^{3/2})$: it equals $1$ on the band and decays on the lobe, and $e(u)^{1/2}$ is the size of $\Ai(u)$ up to the factor $|u|^{-1/4}$ (\ref{ap:E1}). For $\tau\ge0$ let $\Phi_\tau(u):=\Ai(k(u+\tau))$ with $k:=2^{2/3}$; these translates have the same weight $e$ because $k^{3/2}=2$, and appear only in remarks. For $f$ holomorphic near $[-r,r]$ put
$I_r(f):=\int_{-r}^{r}f$ and $P_r(f):=\sum_{|a_n|<r}f(a_n)/\Ai'(a_n)^2$.

The function classes are as follows. For $N\in\R$, $\mathcal G_N$ is the set of real entire $f$ with $|f(u)|\le C(1+|u|)^Ne(u)$ on $\C$ and $f\in L^1(\R)$, and $\mathcal G:=\bigcup_N\mathcal G_N$ (this equals $\mathcal G_{1/2}$ by \ref{ap:thmQ}(2)). The \emph{quadrature class} $\mathcal Q$ is the set of $f\in\mathcal G$ with
\begin{equation}\label{eq:Q}
\int_\R f(u)\,du=\sum_n\frac{f(a_n)}{\Ai'(a_n)^2}\qquad\text{(absolutely convergent).}
\end{equation}
\ref{ap:thmQ}(4) shows $\mathcal Q=\mathcal G$.

\cftAirySubheading[ap:s:inputs]{Standard inputs}

The proofs use four elementary facts about $\Ai$ and the weight $e$. They follow from the uniform asymptotics of $\Ai$ (DLMF 9.7~\cite{DLMF}).

\begin{result}[growth of $\Ai$]{Lemma}\label{ap:E1}
For all $x\in\C$, $|\Ai(x)|\le C(1+|x|)^{-1/4}\exp(-\tfrac23\operatorname{Re}x^{3/2})$.
\end{result}
\begin{proof}
Use DLMF 9.7.5 on $|\operatorname{ph}x|\le 5\pi/6$ and 9.7.9 on the rest, together with continuity on compact sets.
\end{proof}

\begin{result}[good circles for $\Ai$]{Lemma}\label{ap:E2}
There are an absolute constant $c>0$ and $R_0$ such that every interval $[R,R+1]$ with $R\ge R_0$ contains a radius $r$ such that $\Ai$ has no zero on $|u|=r$ and
$|\Ai(u)|\ge c(1+|u|)^{-1/4}e(u)^{1/2}$ on $|u|=r$. Such a radius is called \emph{good}. More precisely, every $r\ge R_0$ with $|\sin(\tfrac23r^{3/2}+\tfrac\pi4)|\ge\tfrac1{\sqrt2}$ is good.
\end{result}
\begin{proof}
This is \ref{gt:1.0p} for $P=1$, $Q=0$. In outline: for $|\arg u|\le\pi-\varepsilon$, $\Ai(u)\sim e^{-\frac23u^{3/2}}/(2\sqrt\pi\,u^{1/4})$, and near the negative axis $\Ai(-re^{i\theta})$ is a sum of two exponentials; a radius with $|\sin(\tfrac23r^{3/2}+\tfrac\pi4)|\ge\tfrac1{\sqrt2}$ avoids the zeros there (the set of \ref{gt:1.0p}(1)), and every interval $[R,R+1]$ with $R$ large contains such a radius because $\tfrac{d}{dr}\bigl(\tfrac23r^{3/2}\bigr)=\sqrt r$.
\end{proof}

\begin{result}[the weight under translation]{Lemma}\label{ap:E3}
For $\tau\ge 0$ and $u$ in the closed upper half plane, $\operatorname{Re}(u+\tau)^{3/2}\ge\operatorname{Re} u^{3/2}+\tfrac32\tau\operatorname{Re} u^{1/2}$. Hence, for all $u\in\C$,
$e(u+\tau)\le e(u)\exp(-2\tau\operatorname{Re}\sqrt u)$.
\end{result}
\begin{proof}
We have $\tfrac{d}{ds}\operatorname{Re}(u+s)^{3/2}=\tfrac32\operatorname{Re}(u+s)^{1/2}$, so it suffices to show that $s\mapsto\operatorname{Re}\sqrt{u+s}$ is nondecreasing for $s\ge 0$. Write $\sqrt u=x+iy$ with $x,y\ge 0$ and $A:=x^2-y^2+s$, $B:=2xy$, so that $u+s=A+iB$. Then $\operatorname{Re}\sqrt{u+s}=\bigl((\sqrt{A^2+B^2}+A)/2\bigr)^{1/2}$ is nondecreasing in $A$, hence in $s$, because $\tfrac{d}{dA}(\sqrt{A^2+B^2}+A)\ge 0$. For $u$ in the lower half plane, apply this to $\bar u$ and use $e(\bar u)=e(u)$ and $\operatorname{Re}\sqrt{\bar u}=\operatorname{Re}\sqrt u$.
\end{proof}

\begin{result}[Airy translates]{Corollary}\label{ap:E4}
For $\tau\ge 0$ and $u\in\C$, $|\Phi_\tau(u)|\le C(1+\tau)^{1/4}(1+|u|)^{-1/4}e(u)\exp(-2\tau\operatorname{Re}\sqrt u)$.
\end{result}
\begin{proof}
Apply \ref{ap:E1} to $x=k(u+\tau)$, using $k^{3/2}=2$ (so that the exponential is $e(u+\tau)$) and $1+k|u+\tau|\ge 1+|u+\tau|\ge(1+|u|)/(1+\tau)$; then apply \ref{ap:E3}.
\end{proof}

\cftAirySubheading[ap:s:defect]{The defect formula}

Since $\Ai\operatorname{Bi}'-\Ai'\operatorname{Bi}=1/\pi$, we have $\operatorname{Bi}(a_n)=-1/(\pi\Ai'(a_n))$ and therefore $\operatorname{Res}_{a_n}(\operatorname{Bi}/\Ai)=-1/(\pi\Ai'(a_n)^2)$: these residues are the weights of the quadrature. The quotient $\operatorname{Bi}/\Ai$ itself cannot be integrated against $\Phi_\tau$ over a large circle, because in the sector $\pi/3<|\arg u|<\pi$ it tends to $\pm i$ while $\Phi_\tau$ grows like $e^{(4/3)|\operatorname{Re}u^{3/2}|}$. One uses instead the two combinations
$R_+:=(\operatorname{Bi}-i\Ai)/\Ai=-2i e^{i\pi/3}\Ai(\bar\omega u)/\Ai(u)$ on the upper half plane and $R_-:=(\operatorname{Bi}+i\Ai)/\Ai=2i e^{-i\pi/3}\Ai(\omega u)/\Ai(u)$ on the lower half plane, which are of size $1/e(u)$ on good circles. This gives the exact defect formula of \ref{ap:thmD}. For $\Phi_\tau$ with $\tau>0$, which is not integrable on the band, that formula and \ref{ap:E4} bound the defect only by $O(r^{1/4}/\tau)$; this is why the class $\mathcal G$ requires integrability on the band.

\begin{result}[exact defect formula]{Theorem}\label{ap:thmD}\label{thm:airy-defect}
Let $r$ be a radius with no zero of $\Ai$ on $|u|=r$ and $f$ holomorphic on a neighbourhood of the closed disc $|u|\le r$ (for example $f$ entire). Then
\begin{equation}
\begin{gathered}
P_r(f)=I_r(f)+\tfrac i2(A_++A_-),\\
A_+:=\int_{\text{upper semicircle},\ r\to-r} fR_+\,du,\qquad A_-:=\int_{\text{lower semicircle},\ -r\to r} fR_-\,du.
\end{gathered}
\end{equation}
If $r$ is good (\ref{ap:E2}), $|R_+(u)|\le C_0/e(u)$ on the closed upper semicircle of $|u|=r$, and $|R_-(u)|\le C_0/e(u)$ on the closed lower semicircle, with $C_0$ depending only on the constant $c$ in the definition of a good radius (its value is not used below), so
\begin{equation}
|P_r(f)-I_r(f)|\le\tfrac{C_0}{2}\oint_{|u|=r}|f|/e\,|du|.
\end{equation}
\end{result}

\begin{proof}
$g:=f\cdot\operatorname{Bi}/\Ai$ is meromorphic with at most simple poles at the $a_n$ and
\begin{equation}\operatorname{Res}_{a_n}g=f(a_n)\operatorname{Bi}(a_n)/\Ai'(a_n)=-f(a_n)/(\pi\Ai'(a_n)^2),\end{equation}
so $\oint_{|u|=r}g\,du=-2i P_r(f)$. Write $\operatorname{Bi}/\Ai=R_++i=R_--i$. On the upper semicircle $g=fR_++if$, on the lower $g=fR_--if$. Cauchy for $f$ on the two half discs gives $\int_{\text{upper},\,r\to-r}f=-I_r$ and $\int_{\text{lower},\,-r\to r}f=+I_r$. Hence
$-2iP_r=A_++A_--2iI_r$. For the bound: $|R_+|=2|\Ai(\bar\omega u)|/|\Ai(u)|$; for $\arg u\in[0,\pi]$, $\arg(\bar\omega u)\in[-2\pi/3,\pi/3]$ and
$(\bar\omega u)^{3/2}=-u^{3/2}$, so \ref{ap:E1} gives $|\Ai(\bar\omega u)|\le Cr^{-1/4}e^{(2/3)\operatorname{Re} u^{3/2}}$, and \ref{ap:E2} bounds $|\Ai(u)|$ from below. Same for $R_-$ with $\omega u$.
The two connection formulas $\Ai(z)\pm i\operatorname{Bi}(z)=2e^{\pm i\pi/3}\Ai(z e^{\mp 2\pi i/3})$ are DLMF 9.2.11.
\end{proof}

\begin{result}[the case $N<-1$]{Corollary}\label{ap:corD1}
$\mathcal G_N\subset\mathcal Q$ for every $N<-1$: the case $N<-1$ of \ref{ap:thmQ}, where the circle bound $|f|/e\le Cr^N$ on good circles and \ref{ap:thmD} already suffice (the majorant $\sum |a_n|^N/\Ai'(a_n)^2\asymp\sum n^{(2N-1)/3}$ converges iff $N<-1$).
\end{result}

\cftAirySubheading[ap:s:quad]{Quadrature on the Airy class}

Unfolding the slit plane $\C\setminus(-\infty,0]$ to the upper half plane by $u=-z^2$ makes the band $(-\infty,0]$ the entire real boundary and moves the lobe $(0,\infty)$ into the interior (the imaginary axis), where the Fej\'er--Riesz inequality bounds every circle integral in terms of the band $L^1$ norm alone. Write $\mathbb H=\{\operatorname{Im} z>0\}$, $\|f\|_b:=\int_{-\infty}^0|f(u)|\,du$ and $\psi:=|f|/e$. For $f\in\mathcal G_N$ put
\begin{equation}
G(z):=z\,f(-z^2)\exp\bigl(\tfrac43 i z^3\bigr),\quad z\in\C\ (\text{entire}),\qquad g:=G|_\R.
\end{equation}

\begin{result}[unfolding]{Lemma}\label{ap:lemU}
For $z\in\mathbb H$ and $u=-z^2$: the principal square root is $\sqrt u=-iz$ and $u^{3/2}=(-iz)^3=iz^3$; since $\operatorname{Re}u^{3/2}=0$ on both sides of the cut, the identities below extend to $\overline{\mathbb H}$ by continuity. Hence

(a) $|\exp(\tfrac43 iz^3)|=\exp(\tfrac43\operatorname{Re} u^{3/2})=1/e(u)$, so $|G(z)|=|z|\psi(u)$, and $|G(z)|\le C|z|(1+|z|^2)^N$ on $\overline{\mathbb H}$: polynomial growth;

(b) on $\R$: $|G(x)|=|x||f(-x^2)|$, so $\int_\R|g|=2\int_0^\infty x|f(-x^2)|\,dx=\|f\|_b<\infty$;

(c) $z\mapsto -z^2$ maps the open semicircle $S_a:=\{|z|=a,\ \operatorname{Im} z>0\}$ bijectively onto $\{|u|=a^2\}\setminus\{-a^2\}$ ($\arg u=2\arg z-\pi$), $|du|=2|z|\,|dz|$, hence
$\oint_{|u|=a^2}\psi\,|du|=2\int_{S_a}|G|\,|dz|$ (both the upper and the lower half of the $u$-circle are covered by the one semicircle $S_a$);

(d) the reflection $z\mapsto-\bar z$ ($u\mapsto\bar u$) preserves $|G|$, and for $w$ in the lower half plane $|G(w)|=|G(\bar w)|\exp((8/3)\operatorname{Im}\bar w^3)\le|G(\bar w)|\exp(8(\operatorname{Re} w)^2|\operatorname{Im} w|)$.

\end{result}
\begin{proof}
$(-iz)^2=-z^2$ and $\operatorname{Re}(-iz)=\operatorname{Im} z\ge 0$, so $-iz$ is the principal root. (a)–(c) are then direct. For (d): $f(-\bar w^2)=\overline{f(-w^2)}$, so $|G(\bar w)|=|w||f(-w^2)|\exp(-(4/3)\operatorname{Im}\bar w^3)$ and
$|G(w)|=|w||f(-w^2)|\exp(-(4/3)\operatorname{Im} w^3)$ with $\operatorname{Im} w^3=-\operatorname{Im}\bar w^3$.
\end{proof}

\begin{result}[Hardy space]{Lemma}\label{ap:lemH}
Let $G$ be analytic in $\mathbb H$, continuous on $\overline{\mathbb H}$, $|G(z)|\le C(1+|z|)^M$, and $g=G|_\R\in L^1(\R)$. Then for every $z=x+iy\in\mathbb H$
\begin{equation}
\begin{gathered}
G(z)=\int_\R P_z(t)g(t)\,dt\quad(P_z(t)=y/(\pi|t-z|^2)),\qquad |G(z)|\le\frac{\|g\|_1}{\pi y},\\
\int_\R|G(x+iy)|\,dx\le\|g\|_1,\qquad \int_\R g=0.
\end{gathered}
\end{equation}
\end{result}
\begin{proof}
Fix an integer $m\ge\max(0,M+2)$ and put $G_\varepsilon(z):=G(z)(1-i\varepsilon z)^{-m}$, $\varepsilon>0$. For $z\in\overline{\mathbb H}$, $|1-i\varepsilon z|^2=(1+\varepsilon y)^2+\varepsilon^2x^2\ge 1+\varepsilon^2|z|^2\ge(1+\varepsilon|z|)^2/2$ and $|1-i\varepsilon t|\ge 1$ on $\R$, so
$G_\varepsilon$ is analytic in $\mathbb H$, continuous on $\overline{\mathbb H}$, $|G_\varepsilon(z)|\le C_\varepsilon(1+|z|)^{-2}$ and $|G_\varepsilon(t)|\le|g(t)|$. Cauchy's formula on the half discs of radius $R\to\infty$ (the arc contributes $\le C_\varepsilon R^{-1}/(R-|z|)\to 0$),
applied at $z$ and at $\bar z$ (where it gives $0$), yields $G_\varepsilon(z)=\int P_z(t)G_\varepsilon(t)\,dt$. Since $\int P_{x+iy}(t)\,dx=1$, $\int|G_\varepsilon(x+iy)|\,dx\le\int|G_\varepsilon(t)|\,dt\le\|g\|_1$.
Let $\varepsilon\to 0$: $G_\varepsilon\to G$ pointwise, Fatou gives the second claim, dominated convergence ($|G_\varepsilon(t)|\le|g(t)|$) the first, and $P_z\le 1/(\pi y)$ the third.
Finally, the Cauchy integral at $\bar z=-iy$ gives $0=\int g(t)/(t+iy)\,dt$ for all $y>0$ (the same limit); multiplying by $y$ and letting $y\to\infty$ (dominated, $|y/(t+iy)|\le 1$) gives $\int g=0$.
\end{proof}

\begin{result}[from Hardy control to the Airy class]{Lemma}\label{ap:lemHp}
Let $s\ge0$, let $f$ be real entire, and suppose
\begin{equation}
 G(z)=z f(-z^2)\exp\bigl(i(\tfrac43 z^3+2sz)\bigr),
 \qquad \sup_{y>0}\int_\R|G(x+iy)|\,dx\le B .
\end{equation}
Then $|f(u+s)|\le C_s B(1+|u|)^{1/2}e(u)$ on $\C$.
In particular, if $f\in L^1(\R)$ then $f(\cdot+s)\in\mathcal G_{1/2}$.
\end{result}

\begin{proof}
For $|z|\ge1$ in the closed upper half-plane, take a disc centered
at $z$ of radius $r=(4(1+|z|^2))^{-1}$. At points $w$ in its lower
half-plane portion, reality of $f$ gives
$|G(w)|=|G(\bar w)|\exp(2\operatorname{Im}(\frac43\bar w^3+2s\bar w))$.
The last factor is bounded by $C_s$ since $|\operatorname{Im} w|\le r$
and $|\operatorname{Re} w|\le |z|+r$. The upper portion of the disc
lies in a strip of height at most $2r$, and the reflected lower
portion lies in $0\le\operatorname{Im} w\le r$. Thus the area mean-value
inequality gives $|G(z)|\le C_s B/r$. Divide by $|z|$ and put
$v=-z^2$ to obtain
\begin{equation}
 |f(v)|\le C_sB(1+|v|)^{1/2}
       \exp\bigl(-\tfrac43\operatorname{Re}v^{3/2}
                   +2s\operatorname{Re}\sqrt v\bigr).
\end{equation}
The estimate extends to $|v|\le1$ by the maximum modulus principle,
after adjusting $C_s$. For $|u|>2s+1$, the exponent at $v=u+s$
differs from $-\frac43\operatorname{Re}u^{3/2}$ by
$O_s(|u|^{-1/2})$, by Taylor expansion on either side of the cut.
The compact remainder is bounded, which proves the claim.
\end{proof}

\begin{result}[arc bound]{Lemma}\label{ap:lemFR}
Under the hypotheses of \ref{ap:lemH}, for every $a>0$,
\begin{equation}
\int_{S_a}|G|\,|dz|\le\tfrac12\|g\|_1,\qquad \int_{S_a}|G|\,|dz|\to 0\ \text{as } a\to\infty\ \text{(along every sequence)}.
\end{equation}
\end{result}
\begin{proof}
(1) \emph{A decaying $h$.} Let $h$ be analytic in $\mathbb H$, continuous on $\overline{\mathbb H}$, $|h(\tau)|\le C(1+|\tau|)^{-2}$. Let $\varphi_a(w):=a(w+i)/(1+iw)$. It is a Möbius map with $\varphi_a(0)=ia$, $\varphi_a(\pm1)=\pm a$, $\varphi_a(-i)=0$, pole at $w=i$;
hence it maps $\mathbb D$ onto $\mathbb H$, $\partial\mathbb D\setminus\{i\}$ onto $\R$, and, since $|1+ix|=|x+i|$ for real $x$, $(-1,1)$ onto $S_a$ ($|\varphi_a(x)|=a$). Also $\varphi_a'=2a/(1+iw)^2$, $|1+iw|=|w-i|$, $|\varphi_a(w)|=a|w+i|/|w-i|$.
Put $g_a:=(h\circ\varphi_a)\varphi_a'$. Then $|g_a(w)|\le 2aC|w-i|^{-2}(1+a|w+i|/|w-i|)^{-2}\le 2aC(|w-i|+a|w+i|)^{-2}\le 2aC/(4\min(1,a)^2)$, since $|w-i|+|w+i|\ge 2$. So $g_a\in H^\infty(\mathbb D)\subset H^1(\mathbb D)$, continuous on $\overline{\mathbb D}\setminus\{i\}$.
The Fejér--Riesz inequality (\ifdefined\cftHasPaperI\cite[Theorem~3.13]{Duren1970}\else Duren, \emph{Theory of $H^p$ Spaces}, Theorem~3.13\fi), $\int_{-1}^1|g_a(x)|\,dx\le\tfrac12\int_{-\pi}^{\pi}|g_a(e^{i\theta})|\,d\theta$, becomes, by the change of variable $\tau=\varphi_a(w)$ on both sides,
\begin{equation}
\int_{S_a}|h|\,|d\tau|\le\tfrac12\int_\R|h(t)|\,dt.\label{eq:FR}
\end{equation}
(2) \emph{General $G$.} Choose an integer $K\ge\max(0,M+2)$ and put $h_\delta:=G(1-i\delta\tau)^{-K}$, $\delta>0$. As in \ref{ap:lemH}, $|h_\delta|\le C_\delta(1+|\tau|)^{-2}$ on $\overline{\mathbb H}$ and $|h_\delta|\le|G|$ on $\R$, so \eqref{eq:FR} holds for $h_\delta$ and for $h_\delta-h_\eta$ (also of this type).
Letting $\delta\to 0$ ($h_\delta\to G$ uniformly on the compact $S_a$, and dominated convergence on $\R$, $|h_\delta-h_\eta|\le 2|g|$): $\int_{S_a}|G|\le\tfrac12\|g\|_1$ and $\int_{S_a}|G-h_\eta|\le\tfrac12\|g-h_\eta|_\R\|_1$.
Hence $\int_{S_a}|G|\le\tfrac12\|g-h_\eta|_\R\|_1+\int_{S_a}|h_\eta|\le\tfrac12\|g-h_\eta|_\R\|_1+C_\eta\pi a(1+a)^{-2}\le\tfrac12\|g-h_\eta|_\R\|_1+C_\eta\pi/a$. Let $a\to\infty$ and then $\eta\to 0$ ($\|g-h_\eta|_\R\|_1\to 0$ by dominated convergence).
\end{proof}

\begin{result}[quadrature on the Airy class]{Theorem}\label{ap:thmQ}\label{thm:airy-quadrature}
Let $N\in\R$ and $f\in\mathcal G_N$ (real entire, $|f|\le C(1+|u|)^N e(u)$, $f\in L^1(\R)$). Then
\begin{enumerate}
\item \emph{(arc)} $\oint_{|u|=\rho}(|f|/e)\,|du|\le\|f\|_b$ for every $\rho>0$, and $\to 0$ as $\rho\to\infty$. Hence $|P_r(f)-I_r(f)|\le\tfrac{C_0}{2}\|f\|_b$ at every good radius and $\to 0$ along every good sequence $r\to\infty$ (\ref{ap:thmD}).
\item \emph{(pointwise bound)} $\psi(u)\le\|f\|_b/(4\pi|u|^{1/2}\operatorname{Re}\sqrt u)$ on $\C\setminus(-\infty,0]$ (sharp constant for unrestricted $H^1$ evaluation, by the factorization $H^1=H^2\cdot H^2$; the Poisson bound of \ref{ap:lemH} gives the weaker constant $\pi$, which suffices below), and $\psi(u)\le C_1\|f\|_b|u|^{1/2}$ for $|u|\ge 1$ ($C_1$ absolute). In particular $f\in\mathcal G_{1/2}$ (any $N$), with the gain
$\psi\le C\|f\|_b/|u|$ on $|\arg u|\le 2\pi/3$; so $\bigcup_N\mathcal G_N=\mathcal G_{1/2}$.
\item \emph{(sampling inequality)} $\sum_n|f(a_n)|/\Ai'(a_n)^2\le C_{PP}\|f\|_b$, $C_{PP}$ absolute.
More generally, for a strictly decreasing sequence $t_n\to-\infty$,
assume that, for some $X_0\ge1$, the positive weights satisfy
$\omega_n\le B|t_n|^{-1/2}$ whenever $|t_n|\ge X_0$, and
$t_n-t_{n+1}\ge b|t_n|^{-1/2}$ whenever both consecutive
samples lie in $(-\infty,-X_0]$ or both in $[X_0,\infty)$,
where $b,B>0$. Then
\begin{equation}\label{eq:airy-sampling-general}
 \sum_n\omega_n|f(t_n)|\le C\|f\|_b.
\end{equation}
The constant $C$ depends only on $b,B,X_0$ and the sum of the
weights of the samples with $|t_n|<X_0$. In particular the usual
two-sided spacing hypothesis on the negative tail, with finitely
many fixed exceptional samples, suffices. No upper spacing bound
is needed.
\item \emph{(quadrature)} $\int_\R f=\sum_n f(a_n)/\Ai'(a_n)^2$, absolutely convergent: $\mathcal G_N\subset\mathcal Q$ for every $N\in\R$.
\end{enumerate}
\end{result}
\begin{proof}
(1) By \ref{ap:lemU}, $G$ is entire with polynomial growth on $\overline{\mathbb H}$ and $g\in L^1$; \ref{ap:lemFR} and \ref{ap:lemU}(c) give $\oint\psi\,|du|=2\int_{S_{\sqrt\rho}}|G|\,|dz|\le\|g\|_1=\|f\|_b$ and $\to 0$. \ref{ap:thmD} bounds $|P_r-I_r|$ by $(C_0/2)\oint\psi\,|du|$.

(2) \ref{ap:lemH} gives $G\in H^1(\mathbb H)$ with $\|G\|_{H^1}\le\|g\|_1=\|f\|_b$. The standard $H^1=H^2\cdot H^2$ factorization, $G=G_1G_2$ with $\|G_1\|_2\|G_2\|_2=\|G\|_{H^1}$, and the $H^2$ evaluation bound $|G_j(z)|^2\le\|G_j\|_2^2/(4\pi\operatorname{Im}z)$ give $|G(z)|\le\|f\|_b/(4\pi\operatorname{Im}z)$. Since $\operatorname{Im} z=\operatorname{Re}\sqrt u$, $|z|=|u|^{1/2}$ and $\psi=|G|/|z|$, this gives the pointwise bound in (2) with the sharp unrestricted $H^1$ evaluation constant. For $|z|\ge 1$ let $\rho=1/(4|z|^2)$. By subharmonicity, $|G(z)|\le(\pi\rho^2)^{-1}\int_{D(z,\rho)}|G|\,dA$. By \ref{ap:lemU}(d) the part of the disc in the lower half plane is bounded by
$e^{8(|z|+\rho)^2\rho}\le e^4$ times the values at the reflected points (which lie in the strip $0<\operatorname{Im}<\rho$), and by \ref{ap:lemH} the integral of $|G|$ over a strip of height $2\rho$ is $\le 2\rho\|g\|_1$ ($\int|G(x+iy)|\,dx\le\|g\|_1$ for every $y$).
So $|G(z)|\le(1+e^4)\cdot 2\rho\|g\|_1/(\pi\rho^2)=C|z|^2\|g\|_1$, i.e. $\psi\le C_1|u|^{1/2}\|f\|_b$; the same bound holds at real $z$ (limit). On $|\arg u|\le 2\pi/3$, $\operatorname{Re}\sqrt u\ge|u|^{1/2}/2$.

(3) For the Airy nodes the spacing and weight hypotheses follow from
the Airy asymptotics (DLMF 9.9.6--9.9.7, 9.9.18 and 9.9.20).
In particular $\Ai'(a_n)^2\asymp\sqrt{|a_n|}$.
First consider the negative tail $t_n\le-X_0$, writing
$z_n:=\sqrt{|t_n|}\ge1$. The lower spacing bound gives
\[
 z_{n+1}-z_n\ge\sqrt{z_n^2+b/z_n}-z_n
 =\frac{b}{z_n^2(\sqrt{1+b/z_n^3}+1)}
 \ge\frac{b}{\sqrt{1+b}+1}z_n^{-2}.
\]
This argument does not require successive centers to be comparable.
In particular each dyadic interval $[2^j,2^{j+1})$, $j\ge0$,
contains $O(2^{3j})$ centers, uniformly in the sequence.
For a sufficiently small fixed $\gamma>0$ the discs
$D_n=D(z_n,\rho_n)$ with $\rho_n=\gamma z_n^{-2}$ are disjoint.
For the Airy nodes one may take $\gamma=1/4$ for all $n$:
Sturm comparison for $y''+ty=0$ gives
$\pi/z_{n+1}\le z_{n+1}^2-z_n^2\le\pi/z_n$ and
$z_{n+1}<\sqrt2\,z_n$ since $z_1^3>\pi$, so
$z_{n+1}-z_n>\pi/((2+\sqrt2)z_n^2)>\rho_n+\rho_{n+1}$.

As in (2), subharmonicity and \ref{ap:lemU}(d) give
$|G(z_n)|\le C\rho_n^{-2}\int_{D_n^+}|G|\,dA$,
where $D_n^+=D_n\cap\mathbb H$: the reflection factor is bounded
since $z_n^2\rho_n=\gamma$. Since $|f(t_n)|=|G(z_n)|/z_n$
and $\omega_n\lesssim z_n^{-1}$, the contribution of node $n$ is
bounded by $Cz_n^2\int_{D_n^+}|G|\,dA$. The Poisson representation
of \ref{ap:lemH} therefore gives
\begin{equation}
 \sum_{t_n\le-X_0}\omega_n|f(t_n)|\le C\int_{\mathbb R}|g(t)|\,k(t)\,dt,\qquad
 k(t):=\sum_{t_n\le-X_0} z_n^2\iint_{D_n^+}P_\eta(\xi-t)\,d\xi\,d\eta.
\end{equation}
Each term of $k(t)$ is at most $z_n^2\rho_n=\gamma$, and if
$|t-z_n|\ge2\rho_n$ it is at most
$2\gamma^3z_n^{-4}(t-z_n)^{-2}$ by the Poisson kernel bound.
Terms with $|t-z_n|\ge1$ sum to $O(\sum_n z_n^{-4})=O(1)$
by the dyadic count above.
For the terms with $|t-z_n|<1$ and large $t$, $z_n\asymp t$,
and the centers are separated by at least $c/t^2$.
At most two centers are within $2\rho_n$ of $t$ (decrease $\gamma$
if necessary); the remaining terms are bounded in sum by
$Ct^{-4}\sum_{j\ge1}(t^2/j)^2=O(1)$, using the distance
$|t-z_n|\ge2\rho_n\asymp t^{-2}$ also for the nearest such centers.
For bounded $t$ the same spacing bound gives a uniform bound on
the number of near centers. Thus $\sup_t k(t)$ is bounded solely
in terms of the spacing constants and $\gamma$.

For the positive samples $t_n\ge X_0$, (2) gives
$\omega_n|f(t_n)|\le C\|f\|_b\,t_n^{-3/2}e^{-4t_n^{3/2}/3}$.
The lower spacing bound gives $O(1+\sqrt j)$ samples in
$[j,j+1)$, $j\ge1$, so summing the last estimate over these
intervals gives $O(\|f\|_b)$, with constants depending only on
the spacing and weight bounds. Finally, the samples with
$|t_n|<X_0$ are controlled by (2) and the maximum principle on
a fixed circle of radius greater than $X_0$, using only the
sum of their weights. This completes
\eqref{eq:airy-sampling-general} with the stated uniformity,
including the Airy case.
(Carleson's embedding theorem for $H^1(\mathbb H)$ with the
measure $\sum_nz_n^21_{D_n^+}dA$ gives the same bound.)

(4) By (1), $P_{r_j}(f)-I_{r_j}(f)\to 0$ along good radii and $I_r(f)\to\int f$ ($f\in L^1$); by (3) the series converges absolutely, so $\sum_n f(a_n)/\Ai'(a_n)^2=\lim P_{r_j}(f)=\int f$. (This is the case $\alpha=0$ of Clark--Airy summation, \ref{gt:1.1}, which extends it to every angle: at $\alpha=0$ the nodes are the $a_n$ and $K(a_n,a_n)=\Ai'(a_n)^2$.)
\end{proof}

\begin{result}[vanishing oscillatory moments]{Corollary}\label{ap:corQp}
For every $f\in\mathcal G$ (reality of $f$ is not used) and every $\lambda\ge 0$, $\int_0^\infty f(-v)\sin(\tfrac43 v^{3/2}+\lambda\sqrt v)\,dv=0$. More generally, if $|f|\le C(1+|u|)^N e(u)\exp(-2\varepsilon_0\operatorname{Re}\sqrt u)$ (for instance $f=f_m$ with $\operatorname{supp} m\subset[\varepsilon_0,\infty)$), the same holds for all $\lambda\ge -2\varepsilon_0$.
\end{result}
\begin{proof}
$G(z)e^{i\lambda z}$ satisfies the hypotheses of \ref{ap:lemH} for $\lambda\ge 0$ ($|e^{i\lambda z}|=e^{-\lambda\operatorname{Im} z}\le 1$), so $\int_\R G(x)e^{i\lambda x}\,dx=0$. The parts $x>0$ and $x<0$ of the integral are $x f(-x^2)e^{\pm i((4/3)|x|^3+\lambda|x|)}$ with opposite signs of $x$, so it equals $i\int_0^\infty f(-v)\sin(\tfrac43 v^{3/2}+\lambda\sqrt v)\,dv$.
Under the extra decay, $|G|\le C|z|(1+|z|^2)^Ne^{-2\varepsilon_0\operatorname{Im} z}$ ($|e^{-2\varepsilon_0\operatorname{Re}\sqrt u}|=e^{-2\varepsilon_0\operatorname{Im} z}$), and the same argument applies for $\lambda\ge -2\varepsilon_0$.
\end{proof}
The corollary says that the Fourier transform of $g$ is supported in $[0,\infty)$, the dual form of the one-sided translation condition $\operatorname{supp}\mu\subset[0,\infty)$. Here $f_m(u):=\int_0^\infty m(\tau)\Phi_\tau(u)\,d\tau$, and the exponent $e^{\pm i((4/3)v^{3/2}-2\tau\sqrt v)}$ of $\Phi_\tau$ is resonant with $\lambda=-2\tau$.

\begin{remarkx}[the role of the exponent $N$, and sharpness]{Remark}\label{ap:remQ1}
Polynomial growth of $G$ on $\overline{\mathbb H}$ is used only to make $G(1-i\delta z)^{-K}$ decay, so $N$ plays no role: what matters is the $L^1$ boundary value, that is, integrability on the band. The exponent $N$ enters \ref{ap:thmD} only through $|f|/e$, which \ref{ap:thmQ}(1) bounds by $\|f\|_b$.
Integrability on the band is necessary. First, $\Phi_\tau\notin L^1$, so $G_{\Phi_\tau}\notin H^1$ and \ref{ap:lemFR} does not apply: the arc integral of $\Phi_\tau$ is bounded only by a multiple of $r^{1/4}/\tau$ (\ref{ap:thmD} and \ref{ap:E4}), and $N=-1/4$ already defeats the circle bound $|f|/e\le Cr^N$. Second, $h_1:=\Ai\cdot\Ai'/(u-a_1)$ has growth exponent $N=-1$ but is not integrable on the band, $\psi\asymp1/|u|$ on the lobe and $\int_{-r}^0|h_1|\asymp\log r$, and it fails \eqref{eq:Q}: $P_r(h_1)=1$ (only $n=1$ contributes, since $\Ai(a_n)=0$) while $I_r(h_1)\to\tfrac12\int\Ai^2/(u-a_1)^2=\tfrac12$, so the defect is $\tfrac12$.
\end{remarkx}

\cftAirySubheading[ap:s:onenode]{One-node sign uncertainty}

By \ref{ap:thmQ}, \eqref{eq:Q} holds on all of $\mathcal G$. The sign-uncertainty principle at the first node follows from it, together with a second source of functions satisfying \eqref{eq:Q}, the products of two functions in a reproducing-kernel space (\ref{lam:Q2}).

\begin{result}[quadrature on all $\mathcal G_N$]{Lemma}\label{lam:Q1}
$\mathcal G_N\subset\mathcal Q$ for every $N\in\R$; in particular $\mathcal A_{3/2}:=\mathcal G_{-3/2}\subset\mathcal Q$. This is \ref{ap:thmQ}(4); for $N<-1$ it already follows from \ref{ap:corD1} and the exact defect formula, \ref{ap:thmD}.
\end{result}

For complex $x,y$ put $K(x,y):=\int_0^\infty\Ai(x+t)\Ai(y+t)\,dt$ (the integral converges by \ref{ap:E1}).

\begin{result}[the sampling kernel]{Lemma}\label{lam:Q2a}
For $x\ne y$, $K(x,y)=\bigl(\Ai(x)\Ai'(y)-\Ai'(x)\Ai(y)\bigr)/(x-y)$, and $K(x,x)=\Ai'(x)^2-x\Ai(x)^2$. Moreover, for all $u\in\C$,
\begin{equation}
K(u,\bar u)=\int_0^\infty|\Ai(u+t)|^2\,dt\le C(1+|u|)^{1/2}e(u).
\end{equation}
\end{result}
\begin{proof}
(a) \emph{Christoffel--Darboux.} For complex $x,y$, $W(t):=\Ai(x+t)\Ai'(y+t)-\Ai'(x+t)\Ai(y+t)$ has $W'=(y-x)\Ai(x+t)\Ai(y+t)$ (since $\Ai''=w\Ai$) and $W(t)\to0$ as $t\to+\infty$, so
$K(x,y)=W(0)/(x-y)$ for all complex $x\ne y$, and by continuity on the diagonal. For $y=\bar u$, $K(u,\bar u)=\int_0^\infty|\Ai(u+t)|^2dt$.

(b) \emph{Integral formula.} Let $u=x+iy$ with $y>0$. By (a), $K(u,\bar u)=\operatorname{Im}(\Ai(u)\overline{\Ai'(u)})/y$. For $w:=x+is$ and $\varphi(s):=\Ai(w)\overline{\Ai'(w)}$ we have $\varphi'(s)=i|\Ai'(w)|^2+\Ai(w)\overline{i\Ai''(w)}=i(|\Ai'(w)|^2-\bar w|\Ai(w)|^2)$ with $\operatorname{Re}\bar w=x$, and $\varphi(0)$ is real, so
\begin{equation}
K(x+iy,x-iy)=\frac1y\int_0^y\bigl(|\Ai'(x+is)|^2-x|\Ai(x+is)|^2\bigr)ds.
\end{equation}

(c) \emph{Monotonicity.} $\frac{d}{ds}\operatorname{Re}(x+is)^{3/2}=-\tfrac32\operatorname{Im}(x+is)^{1/2}\le0$, because $\operatorname{Im}\sqrt w\ge0$ on the closed upper half plane. Hence $e(x+is)\le e(u)$ for $s\in[0,y]$.

(d) \emph{Derivative bound.} The real part of the principal power is continuous across the cut; on the unit disc about $w$ it is Lipschitz with constant $\tfrac32(|w|+1)^{1/2}$, by integrating its gradient along line segments on each side of the cut. Cauchy's estimate on $D(w,\rho)$, $\rho=(1+|w|)^{-1/2}$, and \ref{ap:E1} give $|\Ai'(w)|\le\rho^{-1}\max_{D(w,\rho)}|\Ai|\le C(1+|w|)^{1/4}\exp(-\tfrac23\operatorname{Re}w^{3/2})$ (the exponent moves by at most $\tfrac23\cdot\tfrac32(|w|+1)^{1/2}\rho=O(1)$).

(e) \emph{Conclusion.} For $w=x+is$, $0\le s\le y$, we have $|w|\le|u|$ and $|x|\le|w|$, so $|\Ai'(w)|^2\le C(1+|u|)^{1/2}e(w)$ and $|x||\Ai(w)|^2\le C|w|(1+|w|)^{-1/2}e(w)\le C(1+|u|)^{1/2}e(w)$. With (c), the integrand in (b) is $\le C(1+|u|)^{1/2}e(u)$, hence so is the average. For $y<0$ use $K(u,\bar u)=K(\bar u,u)$; for $y=0$, $K(x,x)=\Ai'(x)^2-x\Ai(x)^2\le C(1+|x|)^{1/2}e(x)$ by (d) and \ref{ap:E1}.
\end{proof}

\begin{result}[orthogonal sampling]{Lemma}\label{lam:Q2}
Let $\mathrm{PW}:=\{\mathcal A\varphi(u)=\int_0^\infty\varphi(t)\Ai(u+t)\,dt:\ \varphi\in L^2(0,\infty)\}$ with the $L^2(\R)$ norm. Then:
\begin{itemize}
\item $\mathrm{PW}$ is a reproducing-kernel space of entire functions with kernel $K$ of \ref{lam:Q2a}; the Airy operator $\mathcal A$ on $L^2(\R)$ (kernel $\Ai(u+t)$, defined by $L^2$ extension from Schwartz inputs) is a unitary involution, whereas the Fourier-defined convolution with $\Ai$ (kernel $\Ai(u-t)$) is unitary but not an involution; the two differ by the reflection $R\varphi(t)=\varphi(-t)$.
\item $\{K(\cdot,a_n)/|\Ai'(a_n)|\}$ is an orthonormal basis of $\mathrm{PW}$.
\item Every finite sum $f=\sum F_jG_j$ with $F_j,G_j\in\mathrm{PW}$ real lies in $\mathcal Q$, with growth $N=1/2$.
\end{itemize}
\end{result}

\begin{proof}
With the angular-frequency Fourier convention
$\widehat h(\xi)=\int_\R h(u)e^{-i\xi u}\,du$, the Airy identity
$\widehat{\Ai}(\xi)=e^{i\xi^3/3}$ in tempered distributions gives
$\widehat{\mathcal A\varphi}(\xi)=e^{i\xi^3/3}\widehat\varphi(-\xi)$.
Initially on Schwartz inputs, this extends by Plancherel to a
unitary operator on $L^2(\R)$, with $\mathcal A^2=I$ since the two
cubic multipliers cancel. For inputs supported on $(0,\infty)$
the integral defining $\mathrm{PW}$ converges locally uniformly
in $u$ by Cauchy--Schwarz and \ref{ap:E1}, and agrees with this
extension by density. Thus $\mathrm{PW}$ is closed, and its
evaluation kernel is $K$ by the isometry and the defining integral
of $K$ in \ref{lam:Q2a}.
\begin{enumerate}
\item \emph{Orthonormality.} $K(a_m,a_n)=0$ for $m\ne n$, and $K(a_n,a_n)=\Ai'(a_n)^2$.
\item \emph{Growth.} $|F(u)|^2\le\|F\|^2K(u,\bar u)\le C\|F\|^2(1+|u|)^{1/2}e(u)$, by Cauchy--Schwarz, unitarity of $\mathcal A$ and \ref{lam:Q2a}.
\item \emph{Completeness.} If $F\in\mathrm{PW}$ vanishes at every $a_n$, then $F/\Ai$ is entire. By step 2 and the good-circle lower bound (\ref{ap:E2}), $F/\Ai=O(r^{1/4}e^{1/2}\cdot r^{1/4}e^{-1/2})=O(r^{1/2})$ on every good circle $|u|=r$, so by the maximum principle and Cauchy's estimate $F/\Ai$ is bounded by $Cr^{1/2}$ for arbitrarily large $r$, hence constant, $F=c\,\Ai$. But $\Ai\notin L^2$, so $F=0$.
\item \emph{Parseval.} $\langle F,G\rangle=\sum_nF(a_n)\overline{G(a_n)}/\Ai'(a_n)^2$, absolutely convergent. For real $F,G$, $FG\in L^1$ with $|FG|\le C(1+|u|)^{1/2}e(u)$ by step 2 and $\int FG=\langle F,G\rangle$: this is \eqref{eq:Q} for $FG$, hence for finite sums.
\end{enumerate}
\end{proof}

For $E=\sqrt\pi(\Ai+i\Ai')$ the kernel identity
in \ref{lam:Q2a} gives
$|E(z)|^2-|E^\#(z)|^2=4\pi\operatorname{Im}z\,K(z,\bar z)>0$
in the upper half-plane, where $E^\#(z)=\overline{E(\bar z)}$.
There are no real zeros of $E$, since $\Ai,\Ai'$ have no common
zero. Thus $E$ is Hermite--Biehler. The de Branges kernel
formula~\cite{deBranges1968} gives $K(z,\bar w)$ as the reproducing
kernel of $\mathcal H(E)$. Equality of the kernels identifies
$\mathcal H(E)$ and $\mathrm{PW}$ isometrically, so \ref{lam:Q2}
is the de Branges sampling theorem at the zeros of
$A=\sqrt\pi\,\Ai\notin\mathrm{PW}$.
The kernel itself is the familiar soft-edge Airy kernel of random matrix
theory~\cite{TracyWidom1994}. Its reproducing-kernel space, orthogonal
sampling and product quadrature were studied by Levin and
Lubinsky~\cite[Theorem~1 and Corollaries~3--4]{LevinLubinsky2009}, using
Tuan's Airy transform isometry~\cite{Tuan1998}.
Our full-class quadrature is proved under a global polynomial growth
envelope; their characterization assumes sectorial growth bounds and a
separate sample-summability condition~\cite[Eq.~(1.8)]{LevinLubinsky2009}.

\begin{result}[Paley--Wiener converse]{Lemma}\label{lam:Q2b}
An entire function $q$ belongs to $\mathrm{PW}$ if and only if
$\int_\R|q|^2<\infty$ and $|q(z)|^2\le C(1+|z|)^Ne(z)$ on $\C$ for some $C,N$.
\end{result}
\begin{proof}
Necessity is step~2 of the proof of \ref{lam:Q2}. Conversely, let $q$ be real on $\R$ first.
Then $q^2\in\mathcal G$, and \eqref{eq:Q} gives $\sum_nq(a_n)^2/\Ai'(a_n)^2=\int q^2<\infty$.
Let $q_d=\sum_nq(a_n)K(\cdot,a_n)/\Ai'(a_n)^2\in\mathrm{PW}$, the expansion in the orthonormal basis
of \ref{lam:Q2}; then $q_d(a_n)=q(a_n)$ for every $n$. The difference $q-q_d$ is real entire, square
integrable and has the same type of growth bound, so $(q-q_d)^2\in\mathcal G$ vanishes at every node and
\eqref{eq:Q} gives $\int(q-q_d)^2=0$, hence $q=q_d$. For complex $q$ apply this to $(q+q^\#)/2$ and
$(q-q^\#)/(2i)$, where $q^\#(z)=\overline{q(\bar z)}$ satisfies the same bounds because $e(\bar z)=e(z)$.
\end{proof}

\begin{result}[The Airy product space]{Theorem}\label{thm:airy-product}
Let $\mathrm{PW}=\mathcal H(E)$ be the complex Airy space of \ref{lam:Q2},
where $E=\sqrt\pi(\Ai+i\Ai')$, with Lebesgue $L^2$ norm, and write
$q^\#(z)=\overline{q(\bar z)}$. The nonnegative cone of $\mathcal G$
consists exactly of the functions $qq^\#$ with $q\in\mathrm{PW}$.
Every real $F\in\mathcal G$ is a difference of two such squares.
If $\|F\|_\otimes$ is the infimum of $\sum_j\|f_j\|_2\|g_j\|_2$
over norm-summable representations $F=\sum_j f_jg_j$ with real
$f_j,g_j\in\mathrm{PW}$, then
\begin{equation}\label{eq:airy-majorant-norm}
\begin{split}
 \|F\|_\otimes
 &=\min_{M\in\mathcal G,\ M\ge |F|}\int M\\
 &=\min_{F=qq^\#-rr^\#}(\|q\|_2^2+\|r\|_2^2),\\
 \|F\|_b&\le\|F\|_1\le\|F\|_\otimes\le C\|F\|_b .
\end{split}
\end{equation}
Here inequalities between functions are on the real axis. In
particular the finite real span of products already equals $\mathcal G$;
the completed product image has the same functions, with equivalent norm.
\end{result}
\begin{proof}
Write $p_v(z)=K(z,v)^2/K(v,v)$ for real $v$. By \ref{lam:Q2a}
and \ref{lam:Q2}, $p_v\ge0$ on $\mathbb R$, $\int p_v=1$ and
$|p_v(z)|\le K(z,\bar z)\lesssim(1+|z|)^{1/2}e(z)$ uniformly in $v$.

\emph{Positive majorants.}
On the negative tail partition into cells
$I_j=[-X_{j+1},-X_j]$, where $X_{j+1}=X_j+\eta X_j^{-1/2}$
for fixed small $\eta>0$ and $X_0\ge1$ sufficiently large.
The Christoffel--Darboux formula gives
$p_{-X_j}(u)\gtrsim\sqrt{X_j}$ on $I_j$: the numerator vanishes
at $-X_j$, its first derivative is $K(-X_j,-X_j)\asymp\sqrt{X_j}$,
and the Airy equation bounds the second derivative there and
throughout the cell by $O(X_j)$. Thus coefficients
$c_j=C X_j^{-1/2}\sup_{I_j}|F|$ suffice to majorize $|F|$ on the
cells. Choose maximizing samples on even and odd cells separately.
Both sequences have the uniform spacing of \ref{ap:thmQ}(3), so
$\sum c_j\lesssim\|F\|_b$.

On the positive lobe use cells $[v,4v]$, $v=4^j$, $j\ge0$.
The positive-axis Airy estimates give
$K(v,v)\asymp \Ai(v)^2/\sqrt v$ and
$K(u,v)\gtrsim\Ai(u)\Ai(v)/\sqrt v$ on the cell: for the latter
integrate over $0\le t\le v^{-1/2}$ in the kernel formula.
Hence $p_v(u)\gtrsim e(u)/v$ there. The sufficient coefficients
$C v\sup_{[v,4v]}|F|/e$ are summable as well. Indeed for
$G(z)=zF(-z^2)e^{4iz^3/3}$ they are bounded by a constant times
$\sup_{2^j\le y\le2^{j+1}} y|G(iy)|$, and $G$ satisfies the
hypotheses of \ref{ap:lemH} with $\int_\R|G|=\|F\|_b$ (\ref{ap:lemU}).
For $y>0$ the multiplier $m_y(z)=4iyz/(z+iy)^2$ is analytic on
$\overline{\mathbb H}$, with $m_y(iy)=1$ and $|m_y|\le4$ there
(since $|z+iy|\ge\max(|z|,y)$), and $|m_y(x)|=4y|x|/(x^2+y^2)$ on $\R$.
\ref{ap:lemH} applied to $m_yG$ gives
$y|G(iy)|\le\frac4\pi\int_\R\frac{y|x|}{x^2+y^2}|G(x)|\,dx$.
For $2^j\le y\le2^{j+1}$ the kernel is at most $2^{j+1}|x|/(x^2+4^j)$,
and $\sum_{j\ge0}2^j|x|/(x^2+4^j)$ is bounded uniformly in $x$
(compare with $\min(2^j/|x|,|x|/2^j)$). Hence
$\sum_j\sup_{2^j\le y\le2^{j+1}}y|G(iy)|\lesssim\|F\|_b$.
On the remaining compact interval finitely many kernel squares
suffice, by positivity near their centers and \ref{ap:thmQ}(2).
The resulting sum $M=\sum c_jp_{v_j}$ converges locally normally
by the common kernel bound, belongs to $\mathcal G$ by Tonelli,
and satisfies $M\ge |F|$, $\int M\lesssim\|F\|_b$.

\emph{Spectral factorization.}
Let $F\in\mathcal G$ be nonnegative on $\R$, $F\not\equiv0$, with
$|F(z)|\le C(1+|z|)^Ne(z)$, and fix an integer $k\ge\max(N,0)$. On
$\overline{\mathbb H}$ the function
$A(z)=F(z)\exp(\tfrac43z^{3/2})/(z+i)^k$ is continuous, analytic in
$\mathbb H$ and bounded, since $|\exp(\tfrac43z^{3/2})|=1/e(z)$ and
$|z+i|\ge(1+|z|)/\sqrt2$ there. Its zeros in $\mathbb H$ are those of $F$
and satisfy the Blaschke condition; let $B$ be their Blaschke product.
Factors normalized at $0$,
$(1-z/z_n)/(1-z/\bar z_n)$, converge locally meromorphically
by the Blaschke condition and the absence of finite accumulation
of zeros; $BB^\#=1$, and $|A/B|\le\sup|A|$ on $\mathbb H$. All zeros of
the entire function $F/B$ are even (the upper zeros cancel, the lower
ones double, and real zeros of $F$ are even). Its entire square root
$q$ satisfies $q^2=F/B$. Since $F^\#=F$ and $B^\#=1/B$,
$(q^\#)^2=FB=(Bq)^2$, so $q^\#=\pm Bq$; on the real axis
$qq^\#=|q|^2\ge0$ and $F\ge0$, so the sign is $+$ and $F=qq^\#$.
On $\mathbb H$, $|q|^2=|A/B|\,|z+i|^ke(z)\lesssim(1+|z|)^ke(z)$, and
$|q(\bar z)|=|q^\#(z)|=|B(z)q(z)|\le|q(z)|$ with $e(\bar z)=e(z)$ gives
the same bound on the lower half-plane. On $\R$, $|q|^2=F$ is integrable.
By \ref{lam:Q2b}, $q\in\mathrm{PW}$. The zero case is trivial.
Apply this to $(M+F)/2$ and $(M-F)/2$ to obtain the signed
decomposition. Splitting the complex factors into real and
imaginary parts gives four signed real squares, or two real
products by difference of squares. Conversely every norm-summable
product series lies in $\mathcal G$ by the kernel bound and
Cauchy--Schwarz.

\emph{Optimal norm.}
Each real product $fg$ has a square-sum majorant
$(a f^2+a^{-1}g^2)/2$ of mass $\|f\|_2\|g\|_2$ with
$a=\|g\|_2/\|f\|_2$ (zero terms are omitted). Summing gives
a majorant of mass at most the product cost. Conversely factoring
$(M\pm F)/2$ and splitting into real and imaginary parts gives
a representation of cost $\int M$. A minimizing sequence of
majorants has bounded mass; \ref{ap:thmQ}(2) and the maximum
principle give a locally normal subsequence. The limit still
dominates $|F|$, has at most the limiting mass by Fatou, and
belongs to $\mathcal G$ by the uniform growth bound. This gives
both minima and \eqref{eq:airy-majorant-norm}.
\end{proof}

\begin{result}[Kernel testing]{Corollary}\label{cor:airy-kernel-testing}
Put $p_v=K(\cdot,v)^2/K(v,v)$ for real $v$.
For any positive measure $\nu$ on $\mathbb R$, the estimates
$\int |F|\,d\nu\lesssim\|F\|_1$ on $\mathcal G$,
$\int |q|^2\,d\nu\lesssim\|q\|_2^2$ on $\mathrm{PW}$, and
$\sup_{v\in\mathbb R}\int p_v\,d\nu<\infty$ are equivalent,
with comparable constants. For locally finite $\nu$ of support
bounded above it suffices that
$\nu([-X-c/\sqrt X,-X+c/\sqrt X])\lesssim X^{-1/2}$
for all large $X$ and some fixed $c>0$.
In particular the isometric measures for $\mathrm{PW}$ are exactly
the positive quadrature measures for $\mathcal G$.
\end{result}
\begin{proof}
Denote the best constants of the three estimates by $A,B,D$.
Taking $F=qq^\#$ gives $B\le A$, and testing the normalized kernel
$q=K(\cdot,v)/\sqrt{K(v,v)}$ gives $D\le B$. The construction in
\ref{thm:airy-product} gives $|F|\le\sum_jc_jp_{v_j}$ with $c_j\ge0$ and
$\sum_jc_j\le C\|F\|_b\le C\|F\|_1$, so by Tonelli
$\int|F|\,d\nu\le CD\|F\|_1$, i.e.\ $A\le CD$. For the upper-bounded case, use the negative cells
$I_j=[-X_{j+1},-X_j]$ of that proof with $\eta<c$. Since
$X_{j+1}-X_j=\eta X_j^{-1/2}<cX_j^{-1/2}$, each $I_j$ lies in
$[-X_j-c/\sqrt{X_j},-X_j+c/\sqrt{X_j}]$, so $\nu(I_j)\lesssim X_j^{-1/2}$. The
cells cover $(-\infty,-X_0]$, and the sampling inequality
$\sum_jX_j^{-1/2}\sup_{I_j}|F|\lesssim\|F\|_b$ proved there gives
\[
 \int_{(-\infty,-X_0]}|F|\,d\nu\le\sum_j\nu(I_j)\sup_{I_j}|F|
 \lesssim\sum_jX_j^{-1/2}\sup_{I_j}|F|\lesssim\|F\|_b\le\|F\|_1 .
\]
The remaining set $[-X_0,\sup\operatorname{supp}\nu]$ is compact; it is bounded
by local finiteness and \ref{ap:thmQ}(2). The two-square decomposition
gives the exact identity for isometric measures, absolutely
convergently; the converse follows by testing modulus squares.
\end{proof}

\begin{result}[Division at finitely many exceptional nodes]{Lemma}\label{ap:finite-exception}
Let $N\not\equiv0$ be real entire with only simple real zeros $t_n$,
giving an absolutely convergent positive quadrature on $\mathcal G$. For some integer $m\ge0$
suppose $|N(z)|^2\lesssim(1+|z|)^{m-3/2}e(z)$, and
$|N(z)|^2\gtrsim(1+|z|)^{m-3/2}e(z)$ on a sequence of circles $|z|=s\to\infty$.
For a finite set $J$ of node indices, $r=|J|$, the functions
$H\in\mathcal G$ with $\int H\ge0$, $H(t_n)\le0$ for every $n$
and $H'(t_n)=0$ for $n\notin J$ are precisely
\begin{equation}\label{eq:airy-finite-exception}
 H(u)=\frac{N(u)^2 R(u)}{\prod_{j\in J}(t_j-u)},\qquad
 R\in\mathbb R[u],\quad \deg R\le r-m.
\end{equation}
A negative degree bound allows only $R=0$.
\end{result}
\begin{proof}
Quadrature forces $\int H=0$ and $H(t_n)=0$ at every node.
In particular, nonpositivity in a neighbourhood of a node
outside $J$ suffices for its derivative condition.
The quotient $R=H\prod_{j\in J}(t_j-u)/N^2$ is real entire.
On the stated circles, Cauchy's formula and \ref{ap:thmQ}(1) give
\begin{equation}
 |R^{(\ell)}(0)|\le C_\ell s^{r-m+1/2-\ell}
 \oint_{|u|=s}\frac{|H(u)|}{e(u)}\,|du|
 \le C_\ell s^{r-m+1/2-\ell}\|H\|_1.
\end{equation}
Letting $s\to\infty$ proves the degree
bound. Conversely, each polynomial quotient in
\eqref{eq:airy-finite-exception} is entire, has the indicated
contacts and is $O(|u|^{-3/2}e(u))$ outside a fixed disc by the
upper bound on $N$. Thus it belongs to $\mathcal G$ and has zero
integral by quadrature.
\end{proof}

\begin{result}[sign uncertainty at the first node]{Theorem}\label{lam:thmB}\label{ap:thmB}\label{thm:airy-threshold}
Let $f\in\mathcal Q$, $f\not\equiv0$, with $f\ge0$ on $(-\infty,u_1]$ and $\int_\R f\le0$. Then $u_1\le a_1$. At $u_1=a_1$ the feasible functions are exactly
$f=\mu\,\Ai(u)^2/(u-a_1)$ with $\mu<0$ (their largest feasible cutoff is $a_1$). Since $\mathcal G\subset\mathcal Q$ (\ref{lam:Q1}) and $\mathrm{PW}\cdot\mathrm{PW}\subset\mathcal Q$ (\ref{lam:Q2}), the theorem holds on $\mathcal G+\mathrm{PW}\cdot\mathrm{PW}$, in particular for every real entire $f\in L^1(\R)$ with $|f|\le C(1+|u|)^Ne(u)$ for some $N\in\R$.
\end{result}

\begin{proof}[Proof (via the quadrature \eqref{eq:Q})]
Suppose $u_1\ge a_1$. Apply \ref{ap:finite-exception} to $H=-f$,
$N=\Ai$, $m=1$ and $J=\{1\}$. Its hypotheses follow from
\ref{ap:E1}, \ref{ap:E2} and \eqref{eq:Q}; the nodes $a_n$ for
$n\ge2$ are in the interior of the sign ray, so their derivative
conditions follow from quadrature. Thus $f=c\Ai^2/(u-a_1)$ with
$c<0$ by the ray sign and $f\ne0$. Its simple zero at $a_1$ excludes
$u_1>a_1$. Conversely such multiples belong to $\mathcal G_{-3/2}$
by the same lemma, have zero integral and the required ray sign.

The sign hypothesis is used only locally: $f\ge0$ on a neighbourhood of each node $a_n<u_1$ (and on a left neighbourhood of $a_1$ if $u_1=a_1$) is all the argument needs, since the proof uses only $f(a_n)\ge0$, the vanishing of $f'(a_n)$ at a zero where $f\ge0$ nearby, and the sign of the constant $R$.
\end{proof}

\begin{remarkx}[local rigidity and its failure in norm]{Remark}\label{ap:remB1}
Put $F_*:=-\Ai^2/(u-a_1)$. If feasible $f_\varepsilon$ (hypotheses of \ref{ap:thmB} at $u_1=a_1$) satisfy $f_\varepsilon=F_*+\varepsilon g+o(\varepsilon)$ locally uniformly and in $L^1$, the equality case gives $f_\varepsilon=\mu_\varepsilon F_*$, so $g=\alpha F_*$: every feasible first-order deformation of the extremal is a rescaling. Closeness in norm does not give the band sign, however. For $m\ne\ell\ge2$ put $k_j:=\Ai/(u-a_j)$; then $k_j^2\in\mathcal G$ and $\int k_j^2=\sum_nk_j(a_n)^2/\Ai'(a_n)^2=1$ by \ref{ap:thmQ}. So $f_\varepsilon:=F_*-\varepsilon k_m^2+\varepsilon k_\ell^2$ has $\int f_\varepsilon=0$ and $f_\varepsilon(a_1)=0$, but $f_\varepsilon(a_m)=-\varepsilon\Ai'(a_m)^2<0$. A finite-$c$ transfer therefore needs a one-sided or factor-relative defect estimate, not an absolute one.
\end{remarkx}

\begin{remarkx}[the factorization of $\mathcal G$]{Remark}\label{ap:remB2}
The factorization $\mathcal G=\mathrm{PW}\cdot\mathrm{PW}+\mathrm{PW}\cdot\mathrm{PW}$ is not a consequence of \ref{ap:thmQ}; it is proved separately in \ref{thm:airy-product} (the Airy product space). The Airy Paley--Wiener--Schwartz theorem (for real $f\in L^1$: $f\in\mathcal G\iff k\,e^{-i\xi^3/12}\hat f\in H^\infty(\mathbb H)\iff f=\int\Phi_\tau\,d\mu(\tau)$ with $\operatorname{supp}\mu\subset[0,\infty)$) is proved independently in \ref{gt:3.1}, the $u$-Fourier-side companion of \ref{ap:corQp}.
\end{remarkx}

\emergencystretch=4em
\ifdefined\cftPaperLayout\subsection{Clark and polynomial Hermite--Biehler quadrature}\else\section{Clark--Airy summation, the Airy Paley--Wiener--Schwartz theorem}\fi

\providecommand{\vep}{\varepsilon}
\providecommand{\Rp}{\mathrm{Re}\,}
\providecommand{\Ipp}{\mathrm{Im}\,}
\providecommand{\Rm}{\mathrm{Re}}
\providecommand{\gG}{\mathcal{G}}
\providecommand{\tf}{\tfrac}
\providecommand{\tpa}{\tilde\psi_\alpha}
\providecommand{\pa}{\psi_\alpha}
\providecommand{\HHb}{\overline{\mathbb{H}}}
\providecommand{\HH}{\mathbb{H}}
\providecommand{\PW}{\mathrm{PW}}
\providecommand{\al}{\alpha}
\providecommand{\oo}{\infty}

The quadrature formula of \ref{ap:thmQ} sums over the zeros of $\Ai$. Replacing $\Ai$ by a real combination $N=P\cdot\Ai+Q\cdot\Ai'$ gives further positive quadrature formulas on the same class $\gG$. For constant $(P,Q)=(\cos\al,-\sin\al)$ the nodes are the zeros of $\cos\al\,\Ai-\sin\al\,\Ai'$, a Robin boundary condition at the edge (Clark--Airy summation, \ref{gt:1.1}); for polynomial $P,Q$ satisfying a Hermite--Biehler condition the weights stay positive (\ref{gt:1.0pp}). These formulas give the sign-uncertainty theorem with two prescribed levels (\ref{gt:1.2}) and its equality case for any number of levels (\ref{lem:hb-uniqueness}); they are proved in \S\ref{ca:s:clark} and \S\ref{ca:s:eq}, after the good-circle lower bounds on which every contour argument rests (\ref{gt:1.0} and \ref{gt:1.0p}). The last part, \S\ref{ca:s:pws}, characterizes the same Airy class $\gG$ by a twisted Fourier transform (Airy Paley--Wiener--Schwartz theorem).

\cftAirySubheading[ca:s:clark]{Clark--Airy summation on $\gG$ and the two-node theorem}

For $\al\in(-\pi/2,\pi/2]$ let $\pa:=\cos\al\,\Ai-\sin\al\,\Ai'$ and $\tpa:=\cos\al\,\Bi-\sin\al\,\Bi'$, and let $z_1(\al)>z_2(\al)>\dots$ be the zeros of $\pa$; write $K(u,u)=\Ai'(u)^2-u\,\Ai(u)^2$ as in \ref{lam:Q2a}. The zeros are real and simple; for $\al=0$ they are the Airy zeros, $z_n(0)=a_n$, and for $\al\ne0$ there is one in each $(a_n,a_{n-1})$ for $n\ge 2$ ($a_0:=+\oo$) and $z_1\in(a_1,\oo)$,
because $m:=\Ai'/\Ai$ satisfies $m'=-K(u,u)/\Ai^2<0$ . As $\al$ runs from $0^+$ through $\pi/2$ ($\equiv -\pi/2$) to $0^-$, $z_1(\al)$ increases from $a_1$ through $a'_1\simeq-1.0188$ ($\al=\pi/2$) to $+\oo$, so $\al\mapsto z_1(\al)$ is a bijection of $(0,\pi/2]\cup(-\pi/2,0)$ onto $(a_1,\oo)$, and
$z_n(\al)\to a_n$ as $\al\to 0^+$, $z_n(\al)\to a_{n-1}$ as $\al\to 0^-$ ($n\ge 2$). For fixed $\sin\al\ne0$, the Airy asymptotics give, with $\vartheta=\frac23v^{3/2}+\frac\pi4$,
\[
\pa(-v)=\pi^{-1/2}v^{1/4}\bigl[\sin\al\cos\vartheta
+v^{-1/2}\cos\al\sin\vartheta+O(v^{-3/2})\bigr]:
\] the nodes lie asymptotically half-way between consecutive Airy zeros .

\begin{result}[good circles for $\psi_\alpha$]{Lemma}\label{gt:1.0}
Let $\mathcal K\subset(-\pi/2,\pi/2]\setminus\{0\}$ be compact. There are $c_{\mathcal K}$, $C_{\mathcal K}$, $R_{\mathcal K}$ such that every interval $[R,R+1]$ with $R\ge R_{\mathcal K}$ contains a radius $r$ (the same $r$ for every $\al\in \mathcal K$) with $\pa\ne 0$ on $|u|=r$,
$|\pa|\ge c_{\mathcal K}(1+|u|)^{1/4}e(u)^{1/2}$ there, and, with $R_{\al,\pm}:=(\tpa\mp i\pa)/\pa$, $|R_{\al,\pm}(u)|\le C_{\mathcal K}/e(u)$ on the closed upper/lower half of that circle. For $\mathcal K=\{\al\}$ this is the analogue of \ref{ap:E2} for $\psi_\alpha$. (For $\al=0$, and for every $N=P\cdot\Ai+Q\cdot\Ai'$, see \ref{gt:1.0p}.)
\end{result}
\begin{proof}
This is the uniform case of \ref{gt:1.0p}(1)--(2) below,
with $P=\cos\al$, $Q=-\sin\al$. The coefficients are bounded and
$|\sin\al|$ is bounded away from zero on $\mathcal K$, so the
dominant term is always the $\Ai'$ term with $\kappa=1/4$.
The good radii in that proof depend only on this choice of dominant
term, not on $\al$.

\end{proof}

\begin{result}[good circles, arc ratio and weights for $N=P\cdot\Ai+Q\cdot\Ai'$]{Lemma}\label{gt:1.0p}\label{lem:hb-good-circles}
Let $P,Q$ be real polynomials, not both zero, $p:=\deg P$, $q:=\deg Q$ ($\deg 0:=-\oo$), $N:=P\cdot\Ai+Q\cdot\Ai'$, $M:=P\cdot\Bi+Q\cdot\Bi'$, $D:=P(P+Q')-Q(P'+uQ)$, and $\kappa:=p-1/4$ if $p>q$, $\kappa:=q+1/4$ if $p\le q$. There are $c,C,R_0>0$ such that:
\begin{enumerate}
\item[(1)] every interval $[R,R+1]$ with $R\ge R_0$ contains a radius $r$ (a \emph{good radius of $N$}) with $N\ne 0$ on $|u|=r$ and $|N(u)|\ge c\,r^\kappa e(u)^{1/2}$ there; the proof shows that every $r\ge R_0$ with $\operatorname{dist}(\tfrac23r^{3/2}-\tfrac\pi4,\mathcal L_T)\le\tfrac\pi4$ has this property, where $(T,\mathcal L_T)=(\cos,\pi\mathbb Z)$ if $p>q$ and $(\sin,\tfrac\pi2+\pi\mathbb Z)$ if $p\le q$;
\item[(2)] on a good circle, $|M/N\mp i|\le C/e(u)$ on the closed upper/lower half of the circle;
\item[(3)] outside a bounded set the zeros of $N$ are real and simple, consecutive zeros $t\to-\oo$ are separated by $\asymp|t|^{-1/2}$, and $D(t)/N'(t)^2\asymp|t|^{-1/2}$ at each of them.
\end{enumerate}
The constants and good radii in (1)--(2) can be chosen uniformly
over families with bounded coefficients, fixed dominant term and
degree, and its leading coefficient bounded away from zero.
The case $P=1$, $Q=0$ ($\kappa=-1/4$) gives \ref{ap:E2}; constant $(P,Q)=(\cos\al,-\sin\al)$, $\sin\al\ne 0$, is \ref{gt:1.0}.
\end{result}
\begin{proof}
Write $r=|u|$, $\vartheta=\arg u$, $\zeta=(2/3)u^{3/2}$
(principal branch), $e(u)=e^{-2\Rp\zeta}$, and $\xi=(2/3)z^{3/2}$
for $u=-z$ in the negative-axis sector.
Let $P_0,Q_0$ denote the leading coefficients of the nonzero polynomials.
For large $r$ the dominant polynomial is bounded below on $|u|=r$
by half the modulus of its leading coefficient times its degree power
of $r$. The polynomial prefactors of the two Airy terms have orders
$r^{p-1/4}$ and $r^{q+1/4}$; the subdominant one is at least
$r^{1/2}$ smaller. These estimates are uniform under the stated
coefficient bounds, even if the subdominant polynomial vanishes.

(1) \emph{Sector $|\vartheta|\le 5\pi/6$.} By DLMF 9.7.5--9.7.6~\cite{DLMF},
\begin{equation}N=\frac{e^{-\zeta}}{2\sqrt{\pi}}[P\,u^{-1/4}(1+O(r^{-3/2}))-Q\,u^{1/4}(1+O(r^{-3/2}))].\end{equation}
The dominant term has modulus $\ge \tf12|P_0|r^{p-1/4}$ ($p>q$) or $\ge \tf12|Q_0|r^{q+1/4}$ ($p\le q$), the other is $O(r^{\kappa-1/2})$, so $|N|\ge c\,r^\kappa e^{-\Rp\zeta}=c\,r^\kappa e(u)^{1/2}$.

\emph{Sector $\pi/2\le|\vartheta|\le\pi$.} By DLMF 9.7.9--9.7.10, $\Ai(-z)=\pi^{-1/2}z^{-1/4}[\cos(\xi-\pi/4)+O(r^{-3/2}e^{|\Ipp\xi|})]$ and $\Ai'(-z)=\pi^{-1/2}z^{1/4}[\sin(\xi-\pi/4)+O(r^{-3/2}e^{|\Ipp\xi|})]$. With $|\cos w|$, $|\sin w|\le e^{|\Ipp w|}$ this gives
\begin{equation}
N(-z)=\begin{cases}\pi^{-1/2}P(-z)\,z^{-1/4}[\cos(\xi-\pi/4)+E] & \text{if } p>q,\\ \pi^{-1/2}Q(-z)\,z^{1/4}[\sin(\xi-\pi/4)+E] & \text{if } p\le q,\end{cases}
\qquad |E|\le C r^{-1/2}e^{|\Ipp\xi|}.
\end{equation}
Let $T=\cos$ if $p>q$ and $T=\sin$ otherwise. Call $r$ good if
$\operatorname{dist}((2/3)r^{3/2}-\pi/4,\mathcal L_T)\le\pi/4$,
where $\mathcal L_{\cos}=\pi\mathbb Z$ and
$\mathcal L_{\sin}=\pi/2+\pi\mathbb Z$. Every interval $[R,R+1]$
with $R\ge40$ contains such radii, since the phase derivative is
$\sqrt r\ge2\pi$ there. Put $\xi-\pi/4=x+iy$.
If $|y|\ge1$, $|T(x+iy)|\ge\sinh|y|\ge0.4e^{|y|}$.
Otherwise $t:=\arg\xi=\frac32\arg z\in[-3\pi/4,3\pi/4]$ satisfies
$|\sin t|<\frac32r^{-3/2}<1/\sqrt2$ (as $r\ge40$), hence $|t|<\pi/4$ and $|t|<\frac{3\pi}{4}r^{-3/2}$.
Thus $\Rp\xi=(2/3)r^{3/2}-O(r^{-3/2})$ and, at good radii,
$|T(x)|\ge1/\sqrt2-O(r^{-3/2})\ge0.6$ for large $r$.
In both cases $|T(\xi-\pi/4)|\ge0.2e^{|\Ipp\xi|}$.
Subtracting the error $E$ leaves at least $(0.2-Cr^{-1/2})e^{|\Ipp\xi|}$.
Since $|\Ipp\xi|=-\Rp\zeta$ in this sector, $|N|\ge c\,r^\kappa e(u)^{1/2}$ on good circles there too, and the two sectors cover the circle, so $N\ne 0$. This proves (1).

(2) \emph{Arc ratio.} Differentiating DLMF 9.2.11, $\Ai(\bar\omega u)=\tf12e^{-i\pi/3}(\Ai(u)+i\Bi(u))$ and $\bar\omega\,\Ai'(\bar\omega u)=\tf12e^{-i\pi/3}(\Ai'(u)+i\Bi'(u))$ ($\omega=e^{2\pi i/3}$). So $M-iN=-i(N+iM)=-2ie^{i\pi/3}\mathsf U_+$ with $\mathsf U_+(u):=P(u)\Ai(\bar\omega u)+\bar\omega Q(u)\Ai'(\bar\omega u)$. For $0\le\vartheta\le\pi$, $|\mathrm{ph}(\bar\omega u)|\le 2\pi/3$ and $\zeta(\bar\omega u)=-\zeta(u)$, so DLMF 9.7.5--9.7.6 give $|\mathsf U_+|\le C(r^{p-1/4}+r^{q+1/4})e^{\Rp\zeta}\le C\,r^\kappa e^{\Rp\zeta}$. Hence $|M/N-i|=2|\mathsf U_+|/|N|\le Ce^{2\Rp\zeta}=C/e(u)$. On the lower half use complex conjugation ($P$, $Q$ real).

(3) \emph{Zeros and weights.} By the first sector, $N$ has no zero with $|\vartheta|\le 5\pi/6$ and $r\ge R_0$. In the sector $\pi/2\le|\vartheta|\le\pi$, put $w:=\xi-\pi/4$ and let $w_k$ be the zeros of the dominant factor ($\cos w$ if $p>q$, $\sin w$ if $p\le q$). On $|w-w_k|=1/2$ and outside $\bigcup_k\{|w-w_k|<1/2\}$ that factor has modulus $\ge c_0e^{|\Ipp w|}$, while $|E|\le Cr^{-1/2}e^{|\Ipp\xi|}$. So by Rouch\'e, for $r\ge R_0$ every zero of $N$ lies in one of these discs and each disc holds exactly one. In the $z$-variable the discs have diameter $\asymp|z|^{-1/2}$. Hence, apart from finitely many, the zeros $t$ of $N$ lie one in each disc; the discs are centred on the negative axis, so by conjugation symmetry ($P$, $Q$ real) these zeros are real. In the variable $v=\sqrt{|t|}$ adjacent zeros are at least $(\pi-1)/(2v^2)$ apart, more than the $1/(2v^2)$ needed for disjoint Carleson discs, so consecutive zeros are separated by $\asymp|t|^{-1/2}$.
For real zeros $t\to-\oo$ and $D:=P(P+Q')-Q(P'+uQ)$, the weight $D(t)/N'(t)^2$ is $\asymp|t|^{-1/2}$. Write $N'=P'\Ai+(P+Q')\Ai'+uQ\cdot\Ai$ and use DLMF 9.7.9--9.7.10 at real $z=-t$:
\begin{itemize}
\item If $p>q$, the dominant term of $N'$ is $P\cdot\Ai'\approx\pi^{-1/2}P|t|^{1/4}\sin(w)$; at a zero $\cos w=O(|t|^{-1/2})$, so $|N'(t)|\asymp|t|^{p+1/4}$, while $D\asymp|t|^{2p}$.
\item If $p\le q$, the dominant term is $uQ\cdot\Ai\approx\pi^{-1/2}uQ|t|^{-1/4}\cos(w)$; at a zero $\sin w=O(|t|^{-1/2})$, so $|N'(t)|\asymp|t|^{q+3/4}$, while $D\approx -uQ^2\asymp|t|^{2q+1}$.
\end{itemize}
Either way $D/N'^2\asymp|t|^{-1/2}$. (With the spacing in (3), this is all that the disc argument for absolute convergence of $\sum D(t)f(t)/N'(t)^2$, $f\in\gG$, needs; it is carried out in the proof of \ref{gt:1.0pp}(3).)
\end{proof}

\begin{result}[finite-Blaschke Airy quadrature]{Lemma}\label{gt:1.0pp}\label{lem:hb-quadrature}\label{u1cl:blaschke}
Let $P,Q$ be real polynomials, not both zero, such that $Q+iP$ is a Hermite--Biehler polynomial (either a nonzero constant or all its roots lie in the open lower half-plane $\C_-$). Put $N:=P\Ai+Q\Ai'$, $M:=P\Bi+Q\Bi'$, and $D:=P(P+Q')-Q(P'+uQ)$. Then:
\begin{enumerate}
\item every zero of $N$ is real and simple, with $D(t)>0$ and $w_n^*:=N'(t_n)^2/D(t_n)>0$ at the ordered zeros $t_1>t_2>\cdots$ of $N$;
\item for every function $H$ holomorphic on a neighbourhood of the closed disc $|u|\le R$ (for example entire) and every radius $R$ with no zero of $N$ on $|u|=R$, with $P_{N,R}(H):=\sum_{|t_n|<R}H(t_n)/w_n^*$ and $I_R(H):=\int_{-R}^R H$,
\begin{equation}
\bigl|P_{N,R}(H)-I_R(H)\bigr|\ \le\ C_N\oint_{|u|=R}\frac{|H(u)|}{|e(u)|}\,|du|
\end{equation}
whenever $R$ is a good radius of $N$ (\ref{gt:1.0p});
\item for every $f\in\gG$, $\int_\R f=\sum_{n=1}^\infty f(t_n)/w_n^*=\sum_{N(t)=0}\frac{D(t)}{N'(t)^2}f(t)$, absolutely convergent.
\end{enumerate}
\end{result}
\begin{proof}
(1) Set $E(z):=\Ai(z)+i\Ai'(z)$ and $H_0(z):=Q(z)+iP(z)$. For $z=x+iy$ with $y>0$, integrating $\partial_x(\overline{\Ai}\Ai'-\Ai\overline{\Ai'})=2iy|\Ai|^2$ from $x$ to $+\infty$ yields $|E(z)|^2-|E(\bar z)|^2=4y\int_x^\infty|\Ai(t+iy)|^2\,dt>0$, while every root $w_j\in\C_-$ of $H_0$ obeys $|\bar z-w_j|<|z-w_j|$, so $|H_0(\bar z)|\le|H_0(z)|$. Putting $G:=H_0E$ gives $N(z)=(G(z)-G^\#(z))/(2i)$ with $|G^\#(z)|<|G(z)|$ on $\C_+$ (equivalently $G^\#/G=\Theta B$ with $\Theta=E^\#/E$ inner and $B=H_0^\#/H_0$ a finite Blaschke product), so $N$ has no non-real zeros. At a real zero $t$ of $N$, since $Q+iP$ has no real root we have $P(t)^2+Q(t)^2>0$, and since $\Ai,\Ai'$ have no common zero, $(\Ai(t),\Ai'(t))=s(-Q(t),P(t))$ for some $s\ne 0$. Using $\Ai''=u\Ai$, direct substitution gives $N'(t)=sD(t)$ and
\begin{equation}
s^2D(t)=K(t,t)+s^2\bigl(P(t)Q'(t)-Q(t)P'(t)\bigr)>0,
\end{equation}
because $K(t,t)=\Ai'(t)^2-t\Ai(t)^2>0$ and $(PQ'-QP')/(P^2+Q^2)=-\partial_u\arg(Q+iP)=\sum_j(-\operatorname{Im}w_j)/|t-w_j|^2\ge 0$. Hence $D(t)>0$ and $N'(t)\ne 0$, so every zero is simple; by \ref{gt:1.0p}(3) the zeros are bounded above and discrete, hence orderable as $t_1>t_2>\cdots$.
(The same positivity in Pr\"ufer-phase form: along $\R$ write $\Ai+i\Ai'=i\rho e^{-i\vartheta}$ with $\vartheta'>0$ and $Q+iP=r_0e^{i\varpi}$, so $\varpi'=(QP'-PQ')/(P^2+Q^2)\le 0$ and $\Lambda:=\vartheta-\varpi$ is strictly increasing; at a zero of $N$, where $\cos\Lambda(t)=0$, $\Lambda'(t)=D(t)/(P(t)^2+Q(t)^2)>0$.)

(2)--(3) From $\Ai\Bi'-\Ai'\Bi=1/\pi$ we have $NM'-N'M=D/\pi$, so at each zero $t_n$ of $N$ the residue of $-\pi HM/N$ is $H(t_n)D(t_n)/N'(t_n)^2=H(t_n)/w_n^*$. Writing $-\pi HM/N=-\pi H(M/N\mp i)\mp\pi i H$ on the upper/lower halves of $|u|=R$ and applying Cauchy's residue theorem with the good-circle bound $|M/N\mp i|\le C_N/e(u)$ of \ref{gt:1.0p}(2) gives (2). The spacing and weight bounds of \ref{gt:1.0p}(3) are exactly
the hypotheses of the general sampling inequality
in \ref{ap:thmQ}(3).
For (3) take $H=f\in\gG$; thus $\sum_n|f(t_n)|/w_n^*\le C_N\|f\|_b$,
including the finitely many exceptional samples. Letting $R\to\infty$
through good radii and using \ref{ap:thmQ}(1) for the
contour term gives (3).
\end{proof}

The global summation also has a Hilbert-space interpretation.
For $R=Q+iP$ and $E=\sqrt\pi(\Ai+i\Ai')$, multiplication by $R$
embeds $\mathcal H(E)$ isometrically in $\mathcal H(RE)$: the two Hardy quotients
are $q/E$ and $(R^\#/R)q^\#/E$. The imaginary part of $RE$ is
$\sqrt\pi N$, and its Clark system is complete since
$|N/RE|^2$ is comparable at $+\infty$ to $1$ if $\deg Q\ge\deg P$
and to $1/u$ otherwise, hence $N\notin \mathcal H(RE)$.
At a node write $(\Ai,\Ai')=s(-Q,P)$ as above; the de Branges
kernel of $\mathcal H(RE)$ has diagonal $K_R(t,t)=s^2|R(t)|^2D(t)$.
Restricted Clark sampling therefore has weight
$|R(t)|^2/K_R(t,t)=D(t)/N'(t)^2$. By \ref{cor:airy-kernel-testing} the rule is therefore an exact
positive quadrature on all of $\mathcal G$; the contour proof above is
still needed for the finite-radius defect estimate.

\cftAirySubheading[ca:s:eq]{Equality at the terminal node}

This subsection generalizes the equality case of \ref{ap:thmB} from one node to the first $m$ nodes of an arbitrary Hermite--Biehler quadrature. Fix real polynomials $P,Q$ with $Q+iP$ either a nonzero constant or a
polynomial with all zeros in the open lower half-plane. With
$\deg 0=-\infty$, use
\begin{equation}\label{eq:hb-profile}
 N=P\Ai+Q\Ai',\qquad m=\max(2\deg P+1,2\deg Q+2),\qquad
 G_N(u)=\frac{N(u)^2}{\prod_{j=1}^m(t_j-u)},
\end{equation}
where $t_1>t_2>\cdots$ are the zeros of $N$. For $(P,Q)=(1,0)$ ($m=1$) we
write $G_{\Ai}(u)=\Ai(u)^2/(a_1-u)=f_*(u)$. All singularities in $G_N$
are removable. The Airy asymptotics give $G_N\in\mathcal G$.
The positive quadrature of \ref{gt:1.0pp} gives $\int G_N=0$, since
$G_N$ vanishes at every quadrature site. It is nonnegative on
$(-\infty,t_m]$, so \ref{ap:thmB} gives $t_m\le a_1$.

\begin{result}[Finite exceptional nodes and Hermite--Biehler rigidity]{Lemma}
\label{lem:hb-uniqueness}
Let $P,Q,N,t_n$ be as in \ref{gt:1.0pp} and
$m=\max(2\deg P+1,2\deg Q+2)$ (with $\deg0:=-\infty$).
For a finite set $J$ of node indices put $r=|J|$.
The functions $H\in\mathcal G$ with $\int H\ge0$, $H(t_n)\le0$ for all $n$,
and $H'(t_n)=0$ for $n\notin J$ are exactly
\[
 H(u)=\frac{N(u)^2 R(u)}{\prod_{j\in J}(t_j-u)},
 \qquad R\in\mathbb R[u],\quad \deg R\le r-m .
\]
Here a negative degree bound allows only $R=0$; the empty product is one.
In particular, if $H\in\mathcal G$ satisfies $\int H\ge0$, $H(t_j)\le0$ for $j<m$ and
$H(u)\le0$ for $u\le t_m$, then $H=-bG_N$ for some $b\ge0$.
For a nonzero $H$ we have $b=\|H\|_1/\|G_N\|_1$ and $H'(t_j)\ne0$
for $j\le m$. If $m=2$, then
\begin{equation}\label{eq:hb-two-node-norm}
 \|G_N\|_1=2\int_{t_2}^{t_1}(-G_N(u))\,du.
\end{equation}
\end{result}
\begin{proof}
Apply the finite-exception division of \ref{ap:finite-exception}.
Its positive quadrature is \ref{gt:1.0pp}(3). The upper bound on
$N$ follows from \ref{ap:E1} and the derivative bound in
\ref{lam:Q2a}; the lower bound on good circles is \ref{gt:1.0p},
since $m-2\kappa=3/2$ for both
$(m,\kappa)=(2p+1,p-\tfrac14)$ and $(2q+2,q+\tfrac14)$,
with $p=\deg P$, $q=\deg Q$.

For the terminal-node hypotheses take $J=\{1,\ldots,m\}$:
all node values are nonpositive and the nodes $t_n$ for $n>m$ are
interior maxima after quadrature forces their values to vanish.
Thus $H=RG_N$ for a constant $R=-b\le0$, its sign fixed by
$G_N\ge0$ on $(-\infty,t_m]$. Taking norms gives the stated $b$.
At each of the first $m$ nodes the denominator of $G_N$ cancels
one of the two factors of the zero of $N^2$, giving the derivative assertion.
For $m=2$ the negativity set of $G_N$, up to isolated zeros,
is $(t_2,t_1)$. Equation \eqref{eq:hb-two-node-norm} then follows from
$\int G_N=0$.

The sign hypothesis on $(-\infty,t_m]$ is used only at the nodes: $H(t_n)\le0$ for $n\ge m$, $H\le0$ on a neighbourhood of each $t_n$ with $n>m$ (to get $H'(t_n)=0$), and the sign of the constant $R$, which one point where $H\le0$ and $G_N>0$ fixes. So the conclusion $H=-bG_N$ holds under these weaker hypotheses, and so does the equality conclusion $f=cg_\alpha$ of \ref{gt:1.2} (its inequality $u_2\le z_2$ does use the half-line).
\end{proof}

\begin{result}[Clark--Airy summation]{Theorem}\label{gt:1.1}\label{cor:clark-quadrature}
For every $\al\in(-\pi/2,\pi/2]$ and every $f\in\gG$ the series $\sum_n f(z_n(\al))/K(z_n(\al),z_n(\al))$ converges absolutely and equals $\int_\R f$.
\end{result}
\begin{proof}
Apply \ref{gt:1.0pp} with $P=\cos\alpha$ and $Q=-\sin\alpha$ (so $Q+iP$ is a nonzero constant).
Here $D(u)=\cos^2\alpha-u\sin^2\alpha$. At a node write
$(\Ai,\Ai')=\chi(\sin\alpha,\cos\alpha)$. Then
$N'=\chi D$ and $K=\chi^2D$, so the weight $D/N'^2$ is $1/K$.
On $\mathrm{PW}\cdot\mathrm{PW}$ this is also the sampling formula
of de Branges \cite[Theorem~22]{deBranges1968}.
\end{proof}

\begin{remarkx}[operator interpretation of the nodes]{Remark}\label{gt:remOp}The nodes $z_n(\alpha)$ are minus the eigenvalues of $-\partial_x^2+x$ on $(0,\infty)$ with the Robin condition $\varphi'(0)/\varphi(0)=\cot\alpha$ (Dirichlet at $\alpha=0$, Neumann at $\alpha=\pi/2$): the eigenfunctions are $\Ai(x+z_n)$, and $\int_0^\infty\Ai(x+z)^2\,dx=\Ai'(z)^2-z\Ai(z)^2=K(z,z)$. The weights $1/K(z_n,z_n)$ of \ref{gt:1.1} are therefore the reciprocal squared norms of these eigenfunctions, and the one-parameter family of summation formulas is the family of Robin boundary conditions.\end{remarkx}

\begin{result}[two-node sign uncertainty on $\gG$]{Theorem}\label{gt:1.2}\label{thm:clark-threshold}
Let $u_1>a_1$, $\al=\al(u_1)\in(-\pi/2,\pi/2]\setminus\{0\}$ the angle with $z_1(\al)=u_1$, $z_2:=z_2(\al)\in(a_2,a_1)$. If $f\in\gG\setminus 0$, $\int f\le 0$, $f(u_1)\ge 0$ and $f\ge 0$ on $(-\oo,u_2]$ for some real $u_2$, then $u_2\le z_2$,
and at $u_2=z_2$ the feasible functions are exactly $f=\mu\cdot g_\al$, $\mu>0$, with $g_\al:=\pa^2/((u-z_1)(u-z_2))\in\PW\cdot\PW$, $\int g_\al=0$; $g_\al\ge 0$ on $(-\oo,z_2]$, $<0$ on $(z_2,z_1)$, $>0$ on $(z_1,\oo)$.
\end{result}
\begin{proof}
If $u_2\ge z_2$, apply \ref{lem:hb-uniqueness} to $H=-f$ with
$N=\psi_\alpha$ and $m=2$. Thus $f=\mu g_\alpha$, $\mu>0$.
The zero at $z_2$ is simple, so $u_2>z_2$ is impossible.
The two kernel factors $\psi_\alpha(u)/(u-z_j)$ are proportional
to $K(u,z_j)$, so $g_\alpha\in\mathrm{PW}\cdot\mathrm{PW}$.
The denominator gives the stated signs and the quadrature gives
$\int g_\alpha=0$.
\end{proof}

\begin{result}[Motion of the Clark nodes]{Corollary}\label{lem:clark-node-motion}
Write $z_n=z_n(\alpha(u_1))$, $u_1=z_1>a_1$ and
$r(u)=\Ai'(u)/\Ai(u)$. The nodes are real-analytic in $u_1$.
For every $k>j\ge1$,
\begin{equation}\label{eq:clark-node-motion}
 \frac{dz_k}{dz_j}=
 \frac{z_j-r(u_1)^2}{z_k-r(u_1)^2}\in(0,1).
\end{equation}
Thus each later node is a strictly increasing, $1$-Lipschitz
function of any earlier node. For $k\ge2$,
$z_k\to a_k$ as $u_1\downarrow a_1$, whereas
$a_{k-1}-z_k\sim u_1^{-1/2}$ as $u_1\to\infty$.
\end{result}
\begin{proof}
All the nodes satisfy $r(z_n)=r(u_1)$ in their respective
pole intervals. The Airy equation and kernel identity give
$r'(z)=z-r(z)^2=-K(z,z)/\Ai(z)^2<0$ on each real pole interval.
Implicit differentiation gives the formula, and $z_j>z_k$
makes the ratio strictly less than one.
At $u_1\downarrow a_1$, $r(u_1)\to+\infty$, forcing $z_k\to a_k$;
at infinity $r(u_1)\sim-\sqrt{u_1}$ and the simple pole
$r(z_k)\sim1/(z_k-a_{k-1})$ give the second limit.
\end{proof}

\cftAirySubheading[ca:s:pws]{The Airy Paley--Wiener--Schwartz theorem}

The class $\gG$ of integrable functions of Airy growth has a second description on the Fourier side. With $k=2^{2/3}$ and $\Phi_\tau(u)=\Ai(k(u+\tau))$ as in \S\ref{ap:s:inputs}, use the angular-frequency Fourier transform $\hat f(\xi):=\int f(u)e^{-i\xi u}\,du$ for real $\xi$ and set $\tilde F(\xi):=k\,e^{-i\xi^3/12}\hat f(\xi)$. Since $\widehat{\Ai}(\omega)=e^{i\omega^3/3}$ in tempered distributions, the Fourier transform of $\Phi_\tau$ is $k^{-1}e^{i\xi^3/12}e^{i\xi\tau}$ in the sense of tempered distributions: the twist $e^{-i\xi^3/12}$ turns the Airy translates into plane waves, and $\gG$ consists of the functions that are superpositions of translates with a one-sided tempered distribution.

\begin{result}[Airy Paley--Wiener--Schwartz theorem]{Theorem}\label{gt:3.1}\label{thm:airy-paley-wiener}
For real $f\in L^1(\R)$ the following are equivalent. (a) $f$ is (a.e.) an element of $\gG$. (b) $\tilde F$ (continuous and bounded on $\R$) is the boundary function of an $\tilde F\in H^\oo(\HH)$; then $\|\tilde F\|_\oo\le k\|f\|_1$. (c) the tempered distribution $\mu$ defined by $\widehat\mu(-\xi)=\tilde F(\xi)$ in $\mathcal S'$ has $\operatorname{supp}\mu\subset[0,\oo)$, i.e. $f=\int\Phi_\tau\,d\mu(\tau)$ in $\mathcal{S}'$ with a one-sided $\mu$, where the superposition is defined by the Fourier multiplier
$\widehat f(\xi)=k^{-1}e^{i\xi^3/12}\widehat\mu(-\xi)$.
In that case $f(u)=\frac{1}{2\pi k}\int_{\R+i\eta}e^{i\zeta^3/12}\tilde F(\zeta)e^{i\zeta u}\,d\zeta$ for every $\eta>0$, and $|f(u)|\le\|f\|_1 e(u)/\sqrt{2\pi\,\Rm\sqrt{u}}$ off the cut.
\end{result}
\begin{proof}
 $(a)\Rightarrow(b)$: $f$ entire, $|f|\le C(1+|u|)^Ne$. For $\zeta=\xi+i\eta$, $\eta\ge 0$, $|f(u)e^{-i\zeta u}|=|f|e^{\eta u}$, integrable (lobe decay), so $\tilde F$ is holomorphic in $\HH$, continuous on $\HHb$, $|\tilde F|\le k\|f\|_1$ on $\R$. By reality it suffices to take $\xi\le 0$; put $s_0:=-i\zeta/2=a+ib$, $a=\eta/2>0$, $b=-\xi/2\ge 0$.
The identity $-\tf43 s^3-i\zeta s^2-i\zeta^3/12=-\tf43(s-s_0)^2(s+s_0/2)$  shows that in $u=s^2$ the integrand $f(s^2)e^{-i\zeta s^2-i\zeta^3/12}\,2s$ has modulus $\le C\,2|s|(1+|s|^2)^N\exp(-\tf43\,\Rm[(s-s_0)^2(s+s_0/2)])$ on $\Rp s\ge 0$.
Deform the path ($i\oo\to 0\to+\oo$) (the real $u$-line) to ($i\oo\to ib\to ib+\oo$) (Cauchy; the integrand decays like $e^{-c\,\Rp s^3}$ on the vertical segments). On the vertical ray $s=iy$, $y\ge b$: $|e^{i\zeta y^2-i\zeta^3/12}|=\exp(-\eta(y^2-b^2)-\eta^3/12)\le 1$, contributing $\le k\int_{-\oo}^0|f|$. On $s=s_0+t$, $t\ge -a$: $\Rm[(s-s_0)^2(s+s_0/2)]=t^2(t+3a/2)\ge 0$.
On $[-a,0]$ the length and prefactor are polynomially bounded in
$|\zeta|$, while on $[0,\infty)$ the exponent is bounded above by
$-4t^3/3$, so the whole horizontal integral is polynomially bounded.
So $|\tilde F|\le C(1+|\zeta|)^M$ on $\HHb$, and Phragm\'en--Lindel\"of for the half plane gives $\|\tilde F\|_{H^\oo}\le k\|f\|_1$.

 $(b)\Rightarrow(a)$: $\Lambda(\zeta):=k^{-1}e^{i\zeta^3/12}\tilde F(\zeta)$ is holomorphic in $\HH$ with $|e^{i\zeta^3/12}|=\exp(-(3\xi^2\eta-\eta^3)/12)$, Gaussian in $\xi$, so $f_E(u):=(2\pi)^{-1}\int_{\R+i\eta}\Lambda(\zeta)e^{i\zeta u}\,d\zeta$ is independent of $\eta>0$ (Cauchy) and entire. With $\Rm[i\zeta^3/12+i\zeta u]=-(\eta/4)(\xi+2\,\Ipp u/\eta)^2+\eta^3/12-\eta\,\Rp u+(\Ipp u)^2/\eta$ and $\eta:=2\,\Rm\sqrt{u}$ ($\sqrt{u}=a+ib$), the exponent at the saddle is
$(2a)^3/12-2a(a^2-b^2)+2ab^2=-\tf43\,\Rp u^{3/2}$ , so $|f_E(u)|\le\|\tilde F\|_\oo e(u)/(k\sqrt{2\pi\,\Rm\sqrt{u}})$. Near the band, on $\Rm\sqrt{u}\le(1+|u|)^{-1}$, take instead $\eta=(1+|u|)^{-1}$: the Gaussian integral gives $|f_E(u)|\le C\eta^{-1/2}\exp(\eta^3/12-\eta\,\Rp u+(\Ipp u)^2/\eta)$, and there $|\Ipp u|=2a|b|\le 2|u|^{1/2}(1+|u|)^{-1}$, so $(\Ipp u)^2/\eta\le 4$, $\eta|\Rp u|\le 1$, and $e(u)\ge e^{-4a|u|}\ge e^{-4}$ ($|\Rp u^{3/2}|=a|a^2-3b^2|\le 3a|u|$); hence $|f_E|\le C(1+|u|)^{1/2}\le C'(1+|u|)^{1/2}e(u)$. Off that region, $\Rm\sqrt u>(1+|u|)^{-1}$ and the saddle bound gives the same. Thus $|f_E|\le C(1+|u|)^{1/2}e(u)$ on $\mathbb{C}$. Finally $\Lambda(\cdot+i\eta)\to k^{-1}e^{i\xi^3/12}\tilde F=\hat f$ in $\mathcal{S}'$ as $\eta\downarrow 0$, while the inverse transform of $\Lambda(\cdot+i\eta)$ is $e^{\eta u}f_E(u)\to f_E$ in $\mathcal{S}'$ (polynomial bound on the band, super-exponential decay on the lobe), so $f=f_E$ a.e. and $f\in\gG$ ($f\in L^1$ by hypothesis).

 $(b)\Leftrightarrow(c)$: the standard Paley--Wiener--Schwartz/Titchmarsh correspondence for $H^\oo(\HH)$ states that the inverse Fourier transform of its boundary function (with our negative-exponent forward transform) is supported in $(-\oo,0]$; equivalently its reflection $\mu$ is supported in $[0,\oo)$. By the transform formula for $\Phi_\tau$ and invertibility on $\mathcal S'$, the reflected distribution gives precisely the stated superposition.
\end{proof}

The same theorem holds for complex $f$, with $\gG$ replaced by its
complexification: apply the forward argument to the real and imaginary parts,
and Phragm\'en--Lindel\"of to their combination.

\begin{remarkx}[the one-sided density of the node functions]{Remark}\label{gt:remKernel}Consider the quotient $f_x:=\Ai^2/(u-x)$ for $x\in\R$ (meromorphic, with a removable singularity at $x$ precisely when $\Ai(x)=0$): $\Ai(u)^2=c_0\int_0^\oo\Phi_\tau\,\tau^{-1/2}\,d\tau$ ($c_0=2^{-1/3}/\pi$, the case $x=y$ of the product formula $\Ai(x)\Ai(y)=c_0\int_\R\Ai\bigl(k(q^2+(x+y)/2)\bigr)\cos((x-y)q)\,dq$) and $uf_m=f_{m''/4-\tau m}$ (for $m(0)=m'(0)=0$; two integrations by parts, since $\partial_\tau^2\Phi_\tau=4(u+\tau)\Phi_\tau$) give $(u-x)f_m=\Ai^2$ iff $\tf14 m''-(\tau+x)m=c_0\tau^{-1/2}$, $m(0)=m'(0)=0$. The solution that is square-integrable at $\oo$ exists iff $\Ai(x)=0$ (otherwise the solution with $m(0)=m'(0)=0$ grows like $2\pi 2^{1/3}\Ai(x)^2\Bi(k(\tau+x))$), and then
\begin{equation}m_n(\tau)=-2\Bi(k(\tau+a_n))\int_\tau^\oo\Ai(k(\sigma+a_n))\sigma^{-1/2}\,d\sigma-2\Ai(k(\tau+a_n))\int_0^\tau\Bi(k(\sigma+a_n))\sigma^{-1/2}\,d\sigma,\end{equation}
$m_n=O(\tau^{3/2})$ at $0$, $m_n=-c_0\tau^{-3/2}+c_0a_n\tau^{-5/2}+O(\tau^{-7/2})$ at $\oo$ (in $L^1$), $\int m_n=0$ ($\int f_n=2^{-2/3}\int m_n$ and $\int\Ai^2/(u-a_n)=0$), and $\tilde F_n(\zeta)=\int_0^\oo e^{i\zeta\tau}m_n(\tau)\,d\tau$.

\emph{Derivation of the growth and of the expansion.} As $k^3=4$ and $\Ai''=u\Ai$, $\Ai(k(\tau+x))$ and $\Bi(k(\tau+x))$ solve the homogeneous equation, with Wronskian $k/\pi$, and $4c_0\pi/k=2$. Variation of constants gives the solution with $m(0)=m'(0)=0$ (unique, as $\Ai,\Bi$ have independent Cauchy data):
\[m_x(\tau)=2\Bi(k(\tau+x))\int_0^\tau\Ai(k(\sigma+x))\sigma^{-1/2}d\sigma-2\Ai(k(\tau+x))\int_0^\tau\Bi(k(\sigma+x))\sigma^{-1/2}d\sigma.\]
By the product formula above, $\int_0^\oo\Ai(k(\sigma+x))\sigma^{-1/2}d\sigma=\Ai(x)^2/c_0$; write $\int_0^\tau=\int_0^\oo-\int_\tau^\oo$ in the first term. Now $\Ai\Bi(k(\tau+x))\asymp\tau^{-1/2}$, and by Laplace's endpoint estimate (the exponent $\tf43(\sigma+x)^{3/2}$ has derivative $2\sqrt{\sigma+x}$) $\int_\tau^\oo\Ai\,\sigma^{-1/2}\asymp\tau^{-1}\Ai$ and $\int_0^\tau\Bi\,\sigma^{-1/2}\asymp\tau^{-1}\Bi$ at $k(\tau+x)$. Hence $m_x=2c_0^{-1}\Ai(x)^2\Bi(k(\tau+x))+O(\tau^{-3/2})$, and $2/c_0=2\pi2^{1/3}$. This is the stated growth. For $x=a_n$, $m_x=m_n$ of the display and $m_n=O(\tau^{-3/2})$. Put $L:=\tf14\partial_\tau^2-(\tau+a_n)$ and $\mu:=-c_0\tau^{-3/2}+c_0a_n\tau^{-5/2}$. Since $(\tau+a_n)\mu=-c_0\tau^{-1/2}+c_0a_n^2\tau^{-5/2}$, we get $L\mu-c_0\tau^{-1/2}=\tf14\mu''-c_0a_n^2\tau^{-5/2}=O(\tau^{-5/2})$, so $\varepsilon:=m_n-\mu\to0$ has $|L\varepsilon|\le A\tau^{-5/2}$ for $\tau\ge\tau_0>|a_n|$. Take $\psi=C\tau^{-7/2}$ with $\tau_0$ large, $C\ge2A$ and $\psi(\tau_0)\ge|\varepsilon(\tau_0)|$, so $L\psi\le-\tf12C\tau^{-5/2}$. Then $W_\pm:=\psi\pm\varepsilon$ satisfy $LW_\pm\le0$, $W_\pm(\tau_0)\ge0$, $W_\pm\to0$; a negative minimum at an interior point would have $W''\ge0$ and $LW\ge-(\tau+a_n)W>0$, impossible. So $|\varepsilon|\le\psi$, which is the expansion.\end{remarkx}

\emph{Remarks.} (a) $\gG=\{f\in L^1:\ e^{-i\xi^3/12}\hat f\in H^\oo\}$: the Airy transform of $f$ is a one-sided distribution. (b) \ref{gt:3.1} is the $u$-Fourier-side companion of \ref{ap:corQp} (the Fourier transform of the \emph{unfolded} function $G=zf(-z^2)e^{(4/3)iz^3}$ is supported in $[0,\oo)$); the two are different statements about $\gG$
(the map $\Phi_\tau\leftrightarrow e^{-2i\tau z}$ under $f\mapsto G$ is not exact, since $\Phi_\tau\notin L^1$; the dual of $\operatorname{supp}\mu\subset[\tau_0,\oo)$ is \ref{ap:corQp} with $\lambda\ge -2\tau_0$ under the extra decay, as stated there). (c) $\int f=k^{-1}\tilde F(0)=2^{-2/3}\widehat\mu(0)$, with the last evaluation taken in the continuous representative of $\widehat\mu$, the exact form of ``$\int f_m=2^{-2/3}\int m$''. This does not by itself give \ref{ap:thmQ}: $\sum f(a_n)/\Ai'(a_n)^2=\langle\mu,S\rangle$ with $S\equiv 2^{-2/3}$ on $(0,\oo)$ would need control of $\mu$ at $\tau=0$ , and \ref{ap:thmQ} is proved by contour methods instead.

\emergencystretch=4em
\section{Mellin--Airy kernel and symbol estimates}\label{mat:sec}

The same Mellin kernel underlies the lower bounds and the
constructions. Binet's formula separates its exponential phase
from a controlled amplitude. We use this separation to estimate
vertical contours, control the oscillatory edge and transfer
Airy seeds to Hankel pairs.

The results are used throughout the appendices that follow and are
recalled there by statement and label.
Put $g_{\mathrm{tan}}(\zeta)=\log\bigl(\tan(\pi\zeta/2)/(\pi\zeta/2)\bigr)$
(even, with real coefficients, $g_{\mathrm{tan}}=\pi^2\zeta^2/12+O(\zeta^4)$)
and $\widetilde S_0(\zeta)=\int_0^\zeta g_{\mathrm{tan}}(t)\,dt$.
The Mellin phase is
$\PhiMel(\zeta;\xi)=\widetilde S_0(\zeta)+\zeta\log(\pi^2\xi)$,
and $\mathcal H(\zeta)=\int_0^\zeta\log\bigl[(1-t)\tan(\pi t/2)/t\bigr]\,dt$
is the strip majorant exponent of \ref{gt:7.4}.

\subsection*{Binet remainder and the exact Mellin-strip kernel}

\begin{result}[Binet remainder]{Lemma}\label{mat:T1}
Let $B_{\mathrm{Bin}}(w):=\int_0^\infty\mu_{\mathrm{Bin}}(t)e^{-tw}\,dt$ for $\operatorname{Re}w>0$, with $\mu_{\mathrm{Bin}}(t):=\frac1t\bigl(\frac{1}{e^t-1}-\frac1t+\frac12\bigr)=\sum_{k\ge1}\frac{2}{t^2+4\pi^2k^2}\in(0,\tfrac1{12}]$.
\begin{enumerate}
\item[(a)] $\log\Gamma(w)=(w-\frac12)\log w-w+\frac12\log(2\pi)+B_{\mathrm{Bin}}(w)$ (the holomorphic logarithm of $\Gamma$ on the right half-plane, real for $w>0$, and the principal logarithm of $w$), and for every integer $r\ge0$ and $\operatorname{Re}w>0$: $|B_{\mathrm{Bin}}^{(r)}(w)|\le\dfrac{r!}{12(\operatorname{Re}w)^{r+1}}$. In particular $|\log\Gamma(w)-\mathrm{Stirling}(w)|\le 1/(12\operatorname{Re}w)$.
\item[(b)] For $c\ge2$ real and $B_c(\zeta):=B_{\mathrm{Bin}}(c(1-\zeta))-B_{\mathrm{Bin}}(c)$ ($\operatorname{Re}\zeta<1$): $|B_c(\zeta)|\le\frac1{12c}\bigl(\frac{1}{1-\operatorname{Re}\zeta}+1\bigr)$, so $|B_c|\le\frac1{6c}$ on $\operatorname{Re}\zeta\le0$ and $|B_c|\le\frac{0.2}{c}$ on $0<\operatorname{Re}\zeta\le0.1$; and, for $\operatorname{Re}\zeta\le0$ and integers $r\ge1$, $|\partial_\zeta^rB_c(\zeta)|\le\frac{r!}{12c}$, see \eqref{e31} below. Moreover (vertical comparison) $\operatorname{Re}B_c(\sigma+i\tau)\le B_c(\sigma)$ for $\sigma<1$, $\tau\in\R$; in particular $\operatorname{Re}B_c(i\tau)\le0$.
\end{enumerate}
\end{result}
\begin{proof}
Binet's integral formula is DLMF 5.9.10$_2$ (Binet's first formula; Whittaker--Watson \S12.31). Differentiating under the integral, $|B_{\mathrm{Bin}}^{(r)}(w)|\le\frac1{12}\int_0^\infty t^re^{-t\operatorname{Re}w}dt=\frac{r!}{12(\operatorname{Re}w)^{r+1}}$, which is (a). For (b), $\operatorname{Re}c(1-\zeta)=c(1-\operatorname{Re}\zeta)$ and $|B_{\mathrm{Bin}}(c)|\le\frac1{12c}$. The display below is the case $\operatorname{Re}\zeta\le0$ ($1-\operatorname{Re}\zeta\ge1$); at $\operatorname{Re}\zeta=0.1$, $\frac1{12}(\frac1{0.9}+1)=\frac{19}{108}<0.2$. The vertical comparison follows by taking the real part inside the integral in the definition of $B_c$, using $\cos(c\tau t)\le1$ and $\mu_{\mathrm{Bin}}\ge0$. The bound $0<\mu_{\mathrm{Bin}}\le\sum_{k\ge1}\frac1{2\pi^2k^2}=\frac1{12}$ is read off the partial fractions. For $\operatorname{Re}\zeta\le0$ and integers $r\ge1$:
\begin{equation}
|B_c(\zeta)|\le\frac{1}{6c},\qquad|\partial_\zeta^rB_c(\zeta)|=c^r|B_{\mathrm{Bin}}^{(r)}(c(1-\zeta))|\le\frac{r!\,c^r}{12\,c^{r+1}(1-\operatorname{Re}\zeta)^{r+1}}\le\frac{r!}{12c}.\label{e31}
\end{equation}
\end{proof}

\begin{result}[exact Mellin-strip kernel]{Lemma}\label{mat:T2}
Let $c\ge2$ be real, $\varsigma:=c^{-1/3}$, $\xi>0$, and $\zeta=\sigma+i\tau$ with $0\le\sigma<1$ (so that the line $\operatorname{Re}z=c(1-\sigma)$ lies in $0<\operatorname{Re}z\le c$).
\begin{enumerate}
\item[(1)] (Kernel identity.) $\dfrac{\Gamma(c(1-\zeta))}{\Gamma(c)}(2\pi c\xi)^{c\zeta}e^{c\mathcal H(\zeta)}=K_0(\zeta,\xi)$, where $K_0(\zeta,\xi):=(1-\zeta)^{-1/2}e^{B_c(\zeta)}\exp(c\,\PhiMel(\zeta;\xi))$ is the kernel of \eqref{e33} below ($B_c$ of \ref{mat:T1}).
\item[(2)] (Exact inversion form.) Suppose $f_c$ is continuous at $c\xi$ and
$\int_0^\infty|f_c(\Delta)|\Delta^{x-1}d\Delta<\infty$,
where $x=c(1-\sigma)$. Define its normalized Mellin transform on
$\operatorname{Re}z=x$ by
$\widetilde M_{f_c}(z)=(2\pi)^z\Gamma(z)^{-1}\int_0^\infty f_c(\Delta)\Delta^{z-1}d\Delta$
and put $\widetilde W_c(\zeta)=e^{-c\mathcal H(\zeta)}\widetilde M_{f_c}(c(1-\zeta))$
on $\operatorname{Re}\zeta=\sigma$. If
$K_0(\sigma+i\,\cdot,\xi)\widetilde W_c(\sigma+i\,\cdot)\in L^1(\R)$,
then \eqref{e32} holds at $\Delta=c\xi$. No continuation of the
Mellin transform off the inversion line is needed for this identity.
\end{enumerate}
\end{result}
\begin{proof}
(1) By \ref{mat:T1}(a) with $w=c(1-\zeta)$ and $w=c$, $\log\Gamma(c(1-\zeta))-\log\Gamma(c)=-\frac12\log(1-\zeta)-c\zeta\log c+c[(1-\zeta)\log(1-\zeta)+\zeta]+B_c(\zeta)$. Now $(1-\zeta)\log(1-\zeta)+\zeta=-\int_0^\zeta\log(1-t)\,dt$, $\mathcal H'(t)-\log(1-t)=\log\frac{\tan(\pi t/2)}{t}=g_{\mathrm{tan}}(t)+\log\frac\pi2$ (on $0\le\operatorname{Re}t<1$ both $1-t$ and $\tan(\pi t/2)/t$ lie in the open right half-plane: for $t=\sigma'+i\tau'$ with $\sigma'>0$, $\tan\frac{\pi t}2=\frac{\sin\pi\sigma'+i\sinh\pi\tau'}{\cos\pi\sigma'+\cosh\pi\tau'}$ and $t$ have arguments in $(-\frac\pi2,\frac\pi2)$ with the sign of $\tau'$, so the argument of the quotient has modulus $<\frac\pi2$, and for $\sigma'=0$ the quotient $\tanh(\pi\tau'/2)/\tau'$ is positive; hence the principal logarithms add without $2\pi i$ corrections) and $(2\pi c\xi)^{c\zeta}=\exp(c\zeta\log c+c\zeta\log(2\pi\xi))$; adding, the $\log c$ terms cancel and the exponent is $c[\widetilde S_0(\zeta)+\zeta\log\frac\pi2+\zeta\log(2\pi\xi)]+B_c(\zeta)-\frac12\log(1-\zeta)$, and $\frac\pi2\cdot2\pi\xi=\pi^2\xi$.

(2) Let $h(t)=e^{xt}f_c(e^t)\in L^1(\R)$, where $x=c(1-\sigma)$.
Its Fourier transform with the positive exponential convention is
$(2\pi)^{-x-iy}\Gamma(x+iy)\widetilde M_{f_c}(x+iy)$.
By (1), the kernel-integrability hypothesis is exactly absolute
integrability of this transform: the factor $(c\xi)^{-x-iy}$ has
constant modulus on the line, and $dy=-c\,d\tau$ when $z=c(1-\zeta)$.
Fourier inversion at $t=\log(c\xi)$ (where $h$ is continuous)
gives
\[
 f_c(c\xi)=\frac{1}{2\pi i}\int_{\operatorname{Re}z=x}
 (2\pi)^{-z}\Gamma(z)\widetilde M_{f_c}(z)(c\xi)^{-z}\,dz .
\]
Multiplying by $\rho_0(c\xi)=(2\pi)^c(c\xi)^{c-1}/\Gamma(c)$,
changing variables to $\zeta=1-z/c$ and using (1) yields
\begin{equation}
(f_c\rho_0)(c\xi)=\frac{1}{2\pi\xi}\int_\R K_0(\sigma+i\tau,\xi)\,\widetilde W_c(\sigma+i\tau)\,d\tau,\label{e32}
\end{equation}
where
\begin{equation}
\begin{gathered}K_0(\zeta,\xi):=(1-\zeta)^{-1/2}e^{B_c(\zeta)}\exp(c\,\PhiMel(\zeta;\xi)),\\\PhiMel(\zeta;\xi):=\widetilde S_0(\zeta)+\zeta\log(\pi^2\xi),\qquad\widetilde S_0(\zeta):=\int_0^\zeta\log\Bigl(\frac{\tan(\pi t/2)}{\pi t/2}\Bigr)\,dt\end{gathered}\label{e33}
\end{equation}
\end{proof}

\subsection*{The strip function $g_{\mathrm{tan}}$: coefficients, derivative bounds, vertical-line phase}

\begin{result}[the strip function $g_{\mathrm{tan}}$]{Lemma}\label{mat:T3}
\begin{enumerate}
\item \textbf{(Coefficients, monotonicity and two-sided derivative bounds.)} The function $g_{\mathrm{tan}}(\zeta)=\log\frac{\tan(\pi\zeta/2)}{\pi\zeta/2}$ is even and holomorphic on $|\zeta|<1$ with strictly positive Taylor coefficients $g_{\mathrm{tan}}(\zeta)=\sum_{k=1}^\infty c_{2k}\zeta^{2k}$ ($c_2=\frac{\pi^2}{12}$, $c_{2k}>0$), maps $(0,1)$ bijectively and strictly increasingly onto $(0,\infty)$, and satisfies for all $\sigma\in(0,1)$:
\begin{equation}\frac34\,\frac{\sigma}{1-\sigma}<g_{\mathrm{tan}}'(\sigma)<\frac{2\sigma}{1-\sigma^2}<2\,\frac{\sigma}{1-\sigma}.\label{cel:5.1}\end{equation}
\item \textbf{(Uniform bound on $|c\widetilde S_0(\varsigma w)|$ on $|w|\le\frac{2}{\sqrt3}$, $c\ge 2$.)} On $|z|<\frac\pi2$, $\log\frac{\tan z}{z}=\sum_{n=1}^\infty c_{2n}z^{2n}$ has strictly positive coefficients $c_{2n}>0$ (part (1)), so $\bigl|\log\frac{\tan z}{z}\bigr|\le\log\frac{\tan|z|}{|z|}$. For $c\ge 2$ and $|w|\le\frac{2}{\sqrt3}$, $|\varsigma w|\le 2^{-1/3}\frac{2}{\sqrt3}=\frac{2^{2/3}}{\sqrt3}<0.9165<1$, so $|\widetilde S_0(\varsigma w)|\le C|\varsigma w|^3$ ($c|\varsigma w|^3=|w|^3$) and
\begin{equation}
\sup_{c\ge 2,\ |w|\le 2/\sqrt3}|c\,\widetilde S_0(\varsigma w)|\le 2\,\widetilde S_0\Bigl(\frac{2^{2/3}}{\sqrt3}\Bigr)<1.1.\label{e35}
\end{equation}
Indeed each positive coefficient of the integrated series scales as
$c^{1-(2n+1)/3}$ ($n\ge1$), which is nonincreasing in $c$.
The last bound follows from
$2\widetilde S_0(1)=2(1-\log(\pi/2))<1.1$ (the integral of
$\log\tan(\pi t/2)$ on $[0,1]$ is zero by $t\mapsto1-t$).
For the scalar comparison one may use
$\log(\pi/2)\ge2(q+q^3/3)>0.45$ with $q=(\pi-2)/(\pi+2)$
and $\pi>3.14159$.
\item \textbf{(Global vertical phase monotonicity and lower bound.)} For all $\sigma\in(0,1)$, $\tau\in\R$, and $\xi>0$, $\operatorname{Re}\PhiMel(\sigma+i\tau;\xi)-\PhiMel(\sigma;\xi)=-\int_0^{|\tau|}\operatorname{Im} g_{\mathrm{tan}}(\sigma+it)\,dt$, and for all $\sigma\in(0,1)$ and $t>0$:
\begin{equation}\operatorname{Im} g_{\mathrm{tan}}(\sigma+it)=\arctan\!\bigl(\frac{\sinh(\pi t)}{\sin(\pi\sigma)}\bigr)-\arctan(\frac t\sigma)\ge\begin{cases}\frac15\min(g_{\mathrm{tan}}'(\sigma)t,\;1), & 0<t<\frac12,\\[4pt]\frac{3}{20}\min(1,\;\frac\sigma t), & t\ge\frac12,\end{cases}\label{cel:5.5}\end{equation}
so in particular $\operatorname{Im} g_{\mathrm{tan}}(\sigma+it)\ge\frac17\min\bigl(g_{\mathrm{tan}}'(\sigma)t,\;1,\;\frac\sigma t\bigr)$ for all $(\sigma,t)\in(0,1)\times(0,\infty)$.
\item \textbf{(Gaussian-type vertical-line bound, $\sigma\le\frac12$.)} Let $\Upsilon(\mu,\nu):=\operatorname{Re}\mathcal H(1-\mu-i\nu)+\operatorname{Re}(z\log z-z)+1$ at $z=\mu+i\nu$ (so that $c\Upsilon$ is the exponent of $|\Gamma(cz)\widetilde M_f(cz)|/\Gamma(c)$ up to $c^{c(\mu-1)}$, \ref{gt:7.4}). Then $-\partial_\nu\Upsilon(1-\sigma,\nu)=\operatorname{Im}g_{\mathrm{tan}}(\sigma+i\nu)$, and for $\sigma\in(0,\frac12]$, $\nu>0$,
\begin{equation}-\partial_\nu\Upsilon(1-\sigma,\nu)\ge2\kappa_V\,\sigma\min(\nu,1/\nu),\qquad\kappa_V:=\tfrac3{56}.\end{equation}

\item \textbf{(Integrated form.)} For $\sigma\in(0,\frac12]$ and $\nu>0$,
\begin{equation}\begin{gathered}\Upsilon(1-\sigma,0)-\Upsilon(1-\sigma,\nu)\ge2\kappa_V\sigma\bigl[\tfrac12\min(\nu^2,1)+\log_+\nu\bigr],\\ S_0(\sigma):=\Upsilon(1-\sigma,0)=\int_0^\sigma\log\frac{\tan(\pi t/2)}{t}\,dt.\end{gathered}\end{equation}
\end{enumerate}
\end{result}
\begin{proof}
\textbf{(1)} On $|x|<\frac\pi2$, $\frac{d}{dx}\log\frac{\tan x}{x}=\tan x+\cot x-\frac1x=\sum_{k=1}^\infty\frac{2^{2k}(2^{2k}-2)|B_{2k}|}{(2k)!}x^{2k-1}$ has strictly positive coefficients ($2^{2k}-2\ge 2$), giving $c_{2k}>0$ on $|\zeta|<1$. Next, Euler's partial-fraction expansion of $\frac{\pi}{\sin(\pi\sigma)}$ gives for $\sigma\in(0,1)$:
\begin{equation}
g_{\mathrm{tan}}'(\sigma)=\frac{\pi}{\sin(\pi\sigma)}-\frac1\sigma=\sum_{n=1}^{\infty}(-1)^{n-1}\frac{2\sigma}{n^2-\sigma^2}.
\end{equation}
Since $n\mapsto\frac{2\sigma}{n^2-\sigma^2}$ is positive, strictly decreasing for $n\ge 1$, and tends to $0$, Leibniz's alternating series bound gives $\frac{2\sigma}{1-\sigma^2}-\frac{2\sigma}{4-\sigma^2}<g_{\mathrm{tan}}'(\sigma)<\frac{2\sigma}{1-\sigma^2}$. Multiplying by $\frac{1-\sigma}{\sigma}$ gives $\frac{1-\sigma}{\sigma}g_{\mathrm{tan}}'(\sigma)<\frac{2}{1+\sigma}<2$ and $\frac{1-\sigma}{\sigma}g_{\mathrm{tan}}'(\sigma)>\frac{6}{(1+\sigma)(4-\sigma^2)}>\frac{6}{2\cdot 4}=\frac34$, which is \eqref{cel:5.1}.

\textbf{(2)} Proved with the statement.

\textbf{(3)} Writing $\tan(\frac\pi2(\sigma+it))=\frac{\sin(\pi\sigma)+i\sinh(\pi t)}{\cos(\pi\sigma)+\cosh(\pi t)}$ with $\cos(\pi\sigma)+\cosh(\pi t)>0$, $\sin(\pi\sigma)>0$, and $\sinh(\pi t)>0$ ($t>0$) gives $\operatorname{Im} g_{\mathrm{tan}}(\sigma+it)=\arctan A-\arctan B$ with $A:=\frac{\sinh(\pi t)}{\sin(\pi\sigma)}>B:=\frac t\sigma>0$, and integrating $\partial_\tau\operatorname{Re}\PhiMel(\sigma+i\tau;\xi)=-\operatorname{Im} g_{\mathrm{tan}}(\sigma+i\tau)$ gives the real-part formula. To prove \eqref{cel:5.5}:
\begin{itemize}
\item \emph{Case $t\ge\frac12$:} Here $A\ge\sinh(\frac\pi2)>2.30$, so $\arctan A>\arctan(2.30)>1.16$. If $B\le 1$, $\arctan B\le\frac\pi4<0.79$, giving $\arctan A-\arctan B>0.37>\frac{3}{20}$. If $B>1$ ($\frac\sigma t<1$), write $\arctan A-\arctan B=\arctan(\frac1B)-\arctan(\frac1A)$. Since $t\mapsto\frac{\sinh(\pi t)}{t}$ increases on $(0,\infty)$, $\sinh(\pi t)\ge 2\sinh(\frac\pi2)t>4.60\,t$ while $\sin(\pi\sigma)<\pi\sigma$, so $\frac1A<\frac{\pi}{4.60}\frac\sigma t<0.69\,\frac1B$. Because $0<\frac1A<\frac1B<1$ and $(\arctan)'(x)=\frac{1}{1+x^2}\ge\frac12$ on $[0,1]$, $\arctan(\frac1B)-\arctan(\frac1A)\ge\frac12(1-0.69)\frac\sigma t>\frac{3}{20}\frac\sigma t$.
\item \emph{Case $0<t<\frac12$:} Note the identity $A-B=\bigl(\frac{\pi}{\sin(\pi\sigma)}-\frac1\sigma\bigr)t+\frac{\sinh(\pi t)-\pi t}{\sin(\pi\sigma)}>g_{\mathrm{tan}}'(\sigma)t$. If $A\le 2$, $\arctan A-\arctan B\ge\frac{A-B}{1+A^2}>\frac15 g_{\mathrm{tan}}'(\sigma)t$. If $A>2$ and $B\le 1$, $\arctan A-\arctan B>\arctan 2-\frac\pi4>0.32>\frac15$. Finally, if $A>2$ and $B>1$, then $0<\sigma<t<\frac12$; using $\sinh(\pi t)\ge\pi t+\frac16(\pi t)^3$, $\sin(\pi\sigma)\le\pi\sigma$, and $\sinh(\pi t)\le 2\sinh(\frac\pi2)t<4.61\,t$ on $(0,\frac12)$ gives $\frac1B-\frac1A=\frac{\sigma\sinh(\pi t)-t\sin(\pi\sigma)}{t\sinh(\pi t)}\ge\frac{\pi^3}{6\times 4.61}\sigma t>1.12\,\sigma t$, so $(\arctan)'\ge\frac12$ on $[0,1]$ and \eqref{cel:5.1} ($g_{\mathrm{tan}}'(\sigma)<\frac83\sigma$ for $\sigma<\frac12$) yield $\arctan(\frac1B)-\arctan(\frac1A)>0.56\,\sigma t>\frac15 g_{\mathrm{tan}}'(\sigma)t$.
\end{itemize}

\textbf{(4)} \emph{The identity.} With $\zeta=\sigma-i\nu$ and $z=1-\zeta=\mu+i\nu$: $\partial_\nu\operatorname{Re}\mathcal H(\sigma-i\nu)=\operatorname{Im}\mathcal H'(\zeta)=\arg(1-\zeta)+\operatorname{Im}\log\frac{\tan(\pi\zeta/2)}{\zeta}$ and $\partial_\nu\operatorname{Re}(z\log z-z)=-\arg z=-\arg(1-\zeta)$, so $\partial_\nu\Upsilon=\operatorname{Im}g_{\mathrm{tan}}(\sigma-i\nu)=-\operatorname{Im}g_{\mathrm{tan}}(\sigma+i\nu)$.  \emph{The bound.} Let $\sigma\in(0,\frac12]$ and $\nu>0$. By (1), $g_{\mathrm{tan}}'(\sigma)>\frac34\frac{\sigma}{1-\sigma}\ge\frac34\sigma$, so each term of the minimum in (3) at $t=\nu$ is at least $\frac34\sigma\min(\nu,1/\nu)$: $g_{\mathrm{tan}}'(\sigma)\nu\ge\frac34\sigma\nu$, $1\ge\frac34\sigma\min(\nu,1/\nu)$ (as $\sigma\le\frac12$), and $\sigma/\nu\ge\frac34\sigma/\nu$. Hence $-\partial_\nu\Upsilon(1-\sigma,\nu)=\operatorname{Im}g_{\mathrm{tan}}(\sigma+i\nu)\ge\frac17\cdot\frac34\sigma\min(\nu,1/\nu)=2\kappa_V\sigma\min(\nu,1/\nu)$.

\textbf{(5)} Integrate (4) in $\nu$, using $\int_0^\nu\min(t,1/t)\,dt=\tfrac12\min(\nu^2,1)+\log_+\nu$. For the last identity, $\Upsilon(1-\sigma,0)=\operatorname{Re}\mathcal H(\sigma)+(1-\sigma)\log(1-\sigma)+\sigma$, and $(1-\sigma)\log(1-\sigma)+\sigma=-\int_0^\sigma\log(1-t)\,dt$ cancels the factor $1-t$ in the integrand of $\mathcal H$.
\end{proof}

\subsection*{The imaginary-edge phase $\PhiPh(\tau;L)$}

Notation. $\ell(x):=\log(x\coth x)$ for $x>0$ and $m(\tau):=\ell(\pi\tau/2)=\log\frac{\pi\tau/2}{\tanh(\pi\tau/2)}$. Since $\tan(i\pi u/2)/(i\pi u/2)=\tanh(\pi u/2)/(\pi u/2)>0$, $\widetilde S_0(i\tau)=-i\int_0^\tau m(u)\,du\in i\R$. For $L>0$ put $\PhiPh(\tau;L):=-i\PhiMel(i\tau;\xi)=L\tau-\int_0^\tau m$ ($L=\log\pi^2\xi$), so that $\PhiPh'(\tau;L)=L-m(\tau)$ is even and decreasing in $|\tau|$, and let $\tau_0(L)$ be its positive zero ($m(\tau_0)=L$, $\tilde x:=\pi\tau_0/2$, $\ell(\tilde x)=L$).

\begin{result}[the edge phase]{Lemma}\label{mat:T4}
\begin{enumerate}
\item[(a)] \textbf{(Comparison inequalities.)} $\ell$ is strictly increasing from $0$ to $\infty$ on $(0,\infty)$ ($\ell'(x)=\frac1x-\frac2{\sinh2x}>0$ because $\sinh2x>2x$, and $\ell(x)=\log x+O(1)$). With $t=x^2/3$,
\begin{equation}
 \boxed{\log\frac{x}{\tanh x}\le\frac{x^2}{3\sqrt{1+t}},
 \qquad
 \frac{d}{dx}\log\frac{x}{\tanh x}\ge\frac{2x}{3(1+t)^{3/2}}\qquad(x>0),}
 \label{ceo:O11aw.5}
\end{equation}
both \textbf{strict} for $x>0$.
\item[(b)] \textbf{(Purely imaginary edge phase and remainder.)} Since $\frac{\tan(i\pi u/2)}{i\pi u/2}=\frac{\tanh(\pi u/2)}{\pi u/2}>0$, $\widetilde S_0(i\tau)\in i\R$ for all $\tau\in\R$, so $|K_0(i\tau,\xi)|=(1+\tau^2)^{-1/4}e^{\operatorname{Re} B_c(i\tau)}\le (1+\tau^2)^{-1/4}$ for all $\tau\in\R$ and $\xi>0$. Write $\widetilde S_0(\zeta)=\frac{\pi^2}{36}\zeta^3+\widetilde R_5(\zeta)$. For real $x>0$, put $h_{\mathrm{th}}(x):=\log\frac{\tanh x}{x}+\frac13 x^2$: then $h_{\mathrm{th}}(0)=0$ and $h_{\mathrm{th}}(x)>0$ by part (a) ($\ell(x)<x^2/3$); meanwhile for $0\le x\le1$ the ODE $(\tanh x)'=1-\tanh^2 x$ gives $\tanh x\le x$, then $\tanh x\ge x-x^3/3$, and then $\tanh x\le x-x^3/3+2x^5/15$ by integrating $1-(x-x^3/3)^2\le 1-x^2+2x^4/3$. Combining this with $\log u\le u-1$ gives $h_{\mathrm{th}}(x)\le\frac{2}{15}x^4$ on $(0,1]$, while $\frac{\tanh x}{x}<1$ gives $h_{\mathrm{th}}(x)<\frac13 x^2\le\frac13 x^4$ on $[1,\infty)$. Integrating $t=iu$ ($x=\frac{\pi u}{2}$) yields for all $\tau\in\R$:
\begin{equation}
|\widetilde R_5(i\tau)|=\Bigl|\int_0^\tau h_{\mathrm{th}}\Bigl(\frac{\pi u}{2}\Bigr)du\Bigr|\le\frac{\pi^4}{240}|\tau|^5<2|\tau|^5,\qquad|e^{c\widetilde R_5(i\tau)}-1|\le 2c|\tau|^5.\label{e34}
\end{equation}
Only $x\le1$ enters when $|\tau|\le\frac2\pi$, so for $0<\tau\le\frac2\pi$ the bound on $(0,1]$ alone gives the sharper $0<\int_0^\tau h_{\mathrm{th}}(\frac{\pi u}{2})\,du\le\frac{\pi^4}{600}\tau^5$.
Also $\frac{d^2}{dx^2}(1-ix)^{-1/2}=-\frac34(1-ix)^{-5/2}$ gives $\bigl|(1-ix)^{-1/2}-(1+\frac12 ix)\bigr|\le\frac38 x^2$ for all $x\in\R$.
\item[(c)] \textbf{(Monotone phase region below the stationary point $\tau_0$ of $\PhiPh$.)} For $\xi>\frac{1}{\pi^2}$, set $L:=\log(\pi^2\xi)>0$, $\PhiPh(\tau):=-i\PhiMel(i\tau;\xi)=\tau L+\int_0^\tau\log\frac{\tanh(\pi u/2)}{\pi u/2}\,du\in\R$, and
\begin{equation}
\tau_*(\xi):=\begin{cases}\dfrac{\sqrt L}{\pi}, & 0<L\le 1,\\[6pt]\dfrac{e^{(L-1)/2}}{\pi}, & L>1.\end{cases}\label{e36}
\end{equation}
Since $\tau\mapsto\PhiPh'(\tau)=L+\log\frac{\tanh(\pi\tau/2)}{\pi\tau/2}$ is even and strictly decreasing in $|\tau|$, for $|\tau|\le\tau_*(\xi)$ ($x_*:=\frac\pi2\tau_*(\xi)$): if $0<L\le 1$, $x_*=\frac12\sqrt L\le\frac12$ gives $\frac{\tanh x_*}{x_*}\ge 1-\frac13 x_*^2\ge\frac{11}{12}$ and $\log\frac{\tanh x_*}{x_*}\ge-\frac12 x_*^2=-\frac18 L$; if $L>1$, $x_*=\frac12 e^{(L-1)/2}\ge\frac12$ gives $\log\frac{\tanh x_*}{x_*}=\log(2\tanh x_*)-\frac{L-1}{2}\ge\log(2\tanh\tfrac12)+\frac12-\frac12 L>+0.42-\frac12 L$. Hence
\begin{equation}
\PhiPh'(\tau)\ge\frac12 L\qquad(\forall L>0,\ |\tau|\le\tau_*(\xi)).\label{e37}
\end{equation}
\item[(d)] \textbf{(Higher phase derivatives on $\R\setminus\{0\}$.)} Put $y:=\pi\tau=2x$ ($x=\frac{\pi\tau}{2}$); by evenness take $y>0$. Differentiating $\PhiPh'(\tau)=L+\log\frac{\tanh x}{x}$ gives $\PhiPh''(\tau)=-\pi\frac{\sinh y-y}{y\sinh y}$ and $\PhiPh'''(\tau)=\pi^2 g(y)$, $g(y):=\frac{1}{y^2}-\frac{\cosh y}{\sinh^2 y}$. Then
\begin{equation}
|\PhiPh''(\tau)|\le\min\Bigl(\frac{\pi^2}{6}|\tau|,\ \frac{1}{|\tau|}\Bigr),\qquad|\PhiPh'''(\tau)|\le\frac{\pi^2}{3}\qquad(\forall\tau\ne 0).
\end{equation}
\emph{Proof.} $\frac{\sinh y-y}{y\sinh y}<\frac1y$ gives $|\PhiPh''|<\frac{\pi}{y}=\frac{1}{|\tau|}$. For the other bound, $6(\sinh y-y)\le y^2\sinh y$: the coefficients of $y^{2k+1}$ ($k\ge 1$) are $\frac{6}{(2k+1)!}$ and $\frac{1}{(2k-1)!}$, and $6\le 2k(2k+1)$; hence $|\PhiPh''|\le\frac{\pi y}{6}=\frac{\pi^2}{6}|\tau|$. For $\PhiPh'''$, use $\sinh^2 y=\sum_{k\ge1}\frac{2^{2k-1}y^{2k}}{(2k)!}$ and $y^2\cosh y=\sum_{k\ge1}\frac{y^{2k}}{(2k-2)!}$. (a) $g\ge-\frac16$ is $6y^2\cosh y\le(6+y^2)\sinh^2 y$; the $y^{2k}$ coefficients are $\frac{6}{(2k-2)!}$ against $\frac{6\cdot 2^{2k-1}}{(2k)!}+\frac{2^{2k-3}}{(2k-2)!}\mathbf 1_{k\ge2}$, i.e.\ $6\le\frac{6\cdot 2^{2k-1}}{2k(2k-1)}+2^{2k-3}\mathbf 1_{k\ge2}$, which holds with equality at $k=1,2$ and since $2^{2k-3}\ge 8$ for $k\ge 3$. (b) $g\le\frac16$ is $6y^2\cosh y-(6-y^2)\sinh^2 y\ge0$. The coefficient of $y^2$ vanishes; for $k\ge2$ the coefficient of $y^{2k}$, multiplied by $(2k-2)!$, is
$6+2^{2k-3}(1-24/[2k(2k-1)])$, which is positive at $k=2$ and at every $k\ge3$. Hence $|g|\le1/6$ and in fact $\sup_{\tau\ne0}|\PhiPh'''(\tau)|=\pi^2/6$, since $g(y)\to-1/6$ as $y\to0$.
\item[(e)] \textbf{(Phase facts.)} In the notation above:
\begin{itemize}
\tagitem{mat:P1}{(P1)} $\tau_0(L)>\frac{2\sqrt 3}{\pi}L^{1/2}$ for all $L>0$ (as $\ell(x)<x^2/3$), and $\tau_0(L)>\frac 2\pi\tanh(\sqrt 3)\,e^L>0.59\,e^L$ for $L>1$ (as $\tilde x=e^L\tanh\tilde x$ with $\tilde x>\sqrt 3$) .
\tagitem{mat:P2}{(P2)} Since $\ell'=\gamma/x$, where $\gamma(x):=x\ell'(x)=1-2x/\sinh 2x$ is increasing: $\PhiPh'(\tau;L)\ge\gamma(\tilde x/2)\log 2$ for $|\tau|\le\tau_0/2$, and $-\PhiPh'(\tau;L)\ge\gamma(\tilde x)\log(3/2)$ for $|\tau|\ge 3\tau_0/2$. Moreover $\gamma(x)\ge\min(x^2/3,\,0.149)$ : with $y=2x\le 1$, $\gamma=(\sinh y-y)/\sinh y\ge y^2/(6\cosh y)$ (from $\sinh y-y\ge y^3/6$ and $\sinh y\le y\cosh y$), so $\gamma\ge 4x^2/(6\cosh 1)\ge x^2/3$, and $\gamma$ increases. At $x=1/2$, $\sinh 1>1+1/6+1/120+1/5040>1000/851$, so $\gamma(1/2)>0.149$. Thus both bounds are $\ge\nu(L):=\log(3/2)\min(L/4,\,0.149)$. Also $-\PhiPh'(\tau;L)\ge c_3\min(\tau^2,1)$ for $|\tau|\ge 3\tau_0/2$, with $c_3>0$ absolute (integrate $\ell'\ge\min(x/3,\,0.149/x)$ from $\tilde x$ to $\pi|\tau|/2\ge 3\tilde x/2$).
\tagitem{mat:P3}{(P3)} $|\PhiPh''(\tau)|=\pi(1/y-1/\sinh y)\ge\pi^2|\tau|/(6+\pi^2\tau^2)$ with $y=\pi|\tau|$ (because $6\sinh y-6y-y^3\ge 0$ coefficientwise). As $t/(6+t^2)$ is unimodal, its minimum on $[a,16a/3]$ is at least $3/16$ of its value at $a$. So on $3\tau_0/8\le|\tau|\le 2\tau_0$, $|\PhiPh''|\ge\mu(\tau_0):=\frac 3{16}\cdot\frac{\pi^2(3\tau_0/8)}{6+\pi^2(3\tau_0/8)^2}$, and $\mu(\tau_0)\asymp\tau_0/(1+\tau_0^2)$.
\tagitem{mat:P4}{(P4)} $|\PhiPh''(\tau)|\le\min(\pi^2|\tau|/6,\,1/|\tau|)$ and $|\PhiPh'''|\le\pi^2/3$ (part (d)). $\PhiPh'(\tau;L)\ge L-\log(1+\pi|\tau|/2)$, since $x\coth x\le 1+x$. On $[0,\tau_0/2]$, $\int|\PhiPh''|=\PhiPh'(0)-\PhiPh'(\tau_0/2)\le L$.
\end{itemize}
\item[(f)] \textbf{(The function $m$.)} (M1) $m(\tau)-m(\tau/2)\ge\frac38\,\tau^2/(1+\tau^2)$ ; (M2) $\tau/(1+\tau^2)\le m'(\tau)\le(\pi^2/6)\,\tau/(1+\tau^2)$ for $\tau>0$ .
\end{enumerate}
\end{result}
\begin{proof}
(a) For the first, the positive partial-fraction identity $\coth z-\frac1z=2z\sum_{n\ge1}\frac1{z^2+\pi^2n^2}\le\frac z3$ implies $\sinh z/z\le e^{z^2/6}$. With $z=2x$,
\begin{equation}
 \ell'(x)=\frac1x-\frac2{\sinh2x}\le\frac{1-e^{-2t}}x.
 \label{ceo:O11aw.6}
\end{equation}
Define $U(t)=t(2+t)/(1+t)^{3/2}$. Then $U(0)=0$ and $U'(t)=\frac{2+t+t^2/2}{(1+t)^{5/2}}\ge2e^{-2t}$, because $e^{2t}\ge(1+t)^2$ and $(2+t+t^2/2)^2-4(1+t)=t^2(t^2+4t+12)/4\ge0$. Thus $1-e^{-2t}\le U(t)$. But $U(t)/x=\frac{d}{dx}\frac{x^2}{3\sqrt{1+t}}$. Combining with \eqref{ceo:O11aw.6} and integrating from $0$ to $x$ gives the first inequality.

For the second, truncate the positive Taylor series $\sinh2x\ge2x(1+2t+\frac65t^2)$. Then
\begin{equation}
 \ell'(x)\ge\frac{2x}{3}\,\frac{1+\frac35t}{1+2t+\frac65t^2}\ge\frac{2x}{3(1+t)^{3/2}}.
 \label{ceo:O11aw.8}
\end{equation}
The last inequality follows by squaring both positive sides, since
\begin{equation}
 (1+\tfrac35t)^2(1+t)^3-(1+2t+\tfrac65t^2)^2
 =\frac t{25}\bigl(9t^4+21t^3+22t^2+14t+5\bigr)>0.
 \label{ceo:O11aw.7}
\end{equation}

(b)--(e) are proved in the statements above, from (a) and \ref{mat:T3}(1) (positive Taylor coefficients of $\log(\tan z/z)$).

(f) (M2): with $y=\pi\tau$, $m'(\tau)(1+\tau^2)/\tau=(\pi^2+y^2)(\sinh y-y)/(y^2\sinh y)$. The lower bound is \ref{mat:P3} of part (e): $m'(\tau)=|\PhiPh''(\tau)|\ge\pi^2\tau/(6+\pi^2\tau^2)\ge\tau/(1+\tau^2)$, because $\pi^2\ge 6$. The upper bound: $m'(\tau)(1+\tau^2)/\tau\le\pi^2/6$ iff $\pi^2[y^2\sinh y-6(\sinh y-y)]\ge6y^2(\sinh y-y)$; compare coefficients of $y^{2k+1}$: $\pi^2(2k(2k+1)-6)/(2k+1)!\ge6/(2k-1)!$ for $k\ge2$ ($\Leftrightarrow(\pi^2-6)2k(2k+1)\ge6\pi^2$), and the $y^3$ terms cancel. (M1): by (M2), $m(x)-m(x/2)=\int_{x/2}^xm'\ge\tfrac12\log\frac{1+x^2}{1+x^2/4}$, and $\frac{d}{du}\bigl[\tfrac12\log\frac{1+u}{1+u/4}-\tfrac38\frac u{1+u}\bigr]=\frac{9u}{8(1+u)^2(4+u)}\ge0$ with value $0$ at $u=0$.
\end{proof}

\subsection*{The Fourier--Sobolev inequality}

\begin{result}[Fourier--Sobolev inequality]{Lemma}\label{mat:T5}
With $\widehat f(\xi)=\int f(X)e^{-iX\xi}dX$, for every $f\in H^1(\R)$
\begin{equation}
 \|\widehat f\|_1\le2\pi\,\|f\|_2^{1/2}\|f'\|_2^{1/2}.
 \label{cepf:FG.3c}
\end{equation}
\end{result}
\begin{proof}
If $f=0$ there is nothing to prove, and $f'=0$ forces $f=0$ in $H^1$; otherwise put $\lambda:=\|f'\|_2/\|f\|_2>0$. By Cauchy--Schwarz and Plancherel ($\|\widehat f\|_2^2=2\pi\|f\|_2^2$, $\|\xi\widehat f\|_2^2=2\pi\|f'\|_2^2$),
\begin{equation}
\|\widehat f\|_1^2\le\int_\R\frac{d\xi}{\lambda^2+\xi^2}\int_\R(\lambda^2+\xi^2)|\widehat f(\xi)|^2\,d\xi=\frac\pi\lambda\cdot2\pi\bigl(\lambda^2\|f\|_2^2+\|f'\|_2^2\bigr)=4\pi^2\|f\|_2\|f'\|_2 .
\end{equation}

\end{proof}

\subsection*{Airy symbol transfer: \ref{cegt:GT1}, \ref{cegt:GT1s}, \ref{cegt:GT2a}}

\begin{result}[real-axis Airy symbol transfer]{Proposition}\label{cegt:GT1}
Let $F$ range over real Airy Paley--Wiener seeds with a uniform $H^\infty$ twisted-transform bound, and uniformly bounded Schwartz seminorms after a fixed smooth cutoff to $u\ge -2x_0$. The cutoff and the seminorms (including all finite derivative orders used) are fixed across the family. Suppose on the negative tail $x=-u\ge x_0>0$ that
\begin{equation}
 F(-x)=b_0(x)+\sum_{\sigma=\pm1}b_\sigma(x)e^{i\sigma4x^{3/2}/3},
 \qquad |\partial_x^j b_\sigma(x)|\le C_j x^{-3/2-j}\quad(\sigma\in\{0,\pm1\}).
\end{equation}
Enlarging $x_0$ (the added piece is Schwartz, with uniformly bounded seminorms) we may and do take $x_0\ge1$; the constants depend on $x_0$. Only $j\le12=3\cdot3+3$ symbol derivatives enter.
Let $W_F(iv)=M_\psi(iv)\widetilde F(-c_sv)$, with the Airy twist and normalization of \ref{u1co:O5} and B-spline multiplier $M_\psi$ of order $m\ge3$. Then for $0\le j\le3$,
\begin{equation}
 |\partial_v^j W_F(iv)|\le
 \begin{cases}
 C_j |v|^{1/2-j}, &0<|v|\le1,\ j\ge1,\\
 C_j |v|^{-5/2-j}, &|v|\ge1.
 \end{cases} \label{cegt:eqGT1}
\end{equation}
Here $\partial_v$ differentiates the whole composition. Also $W_F(0)=O(1)$ and $W_F(iv)-W_F(0)=O(|v|^{1/2})$ for $|v|\le1$, uniformly in $0\le\delta_0\le2$.
\end{result}

\begin{result}[scalar Airy symbol transfer]{Proposition}\label{cegt:GT1s}
Fix an integer $j\ge0$ and $x_{\min}>0$, and put $\|b\|_{(N)}:=\max_{0\le k\le N}\sup_{x>0}x^{3/2+k}|b^{(k)}(x)|$. For $\sigma\in\{-1,0,1\}$ and $q\ge1$ let
\begin{equation}
I_\sigma(q;b)=e^{iq^3/12}\int_0^\infty b(x)\,e^{i(\sigma4x^{3/2}/3-qx)}dx .
\end{equation}
There is $C=C(j,x_{\min})$ such that for every $b\in C^\infty$ with $\operatorname{supp}b\subset[x_1,\infty)$, $x_1\ge x_{\min}$,
\begin{equation}
\big|\partial_q^jI_\sigma(q;b)\big|\le C\,\|b\|_{(3j+3)}\,q^{-5/2-j}\qquad(q\ge1),
\end{equation}
with $C$ independent of $x_1$. For $j\le1$ the norm is $\|b\|_{(6)}$; the stationary zone alone uses only $\|b\|_{(j+1)}$.
\end{result}

The proofs of \ref{cegt:GT1} and \ref{cegt:GT1s} are given in
\cite{SoftEdgeSupplement}, \suppsection{sec:proof-symbol-transfer}.

\begin{remarkx}[Symbol bounds for rational Airy functions]{Remark}\label{mat:T6}
Every bounded family of seeds $F\in\mathcal R_{\mathrm{Ai}}$ (\ref{u1c:U1}'s class, \eqref{e21}--\eqref{e23}) satisfies the hypotheses of \ref{cegt:GT1} and the intermediate transfer of \ref{cegt:GT2a}. Indeed $\mathcal R_{\mathrm{Ai}}\subset\mathcal G\cap L^1(\R)$ and $\|\widetilde F\|_{H^\infty}\le k\|F\|_{L^1}$ (\ref{gt:3.1}), uniformly on a bounded family; $F$ is real entire with Airy-square decay as $u\to+\infty$, so after a fixed cutoff its Schwartz seminorms are bounded (constants are linear in the coefficients in a fixed finite basis); and on the negative tail the connection formula $\Ai(-x)=e^{i\pi/3}\Ai(xe^{i\pi/3})+e^{-i\pi/3}\Ai(xe^{-i\pi/3})$ (DLMF 9.2.12) writes $\Ai(-x)=e^{-i\zeta}a_+(x)+e^{i\zeta}a_-(x)$, $\zeta=\frac23x^{3/2}$, with $a_\pm$ holomorphic in a sector around $x>0$ and $|a_\pm(x)|\le Cx^{-1/4}$ there (DLMF 9.7.5), so Cauchy estimates on discs of radius $\asymp x$ give $|\partial_x^ja_\pm|\le C_jx^{-1/4-j}$; likewise for $\Ai'(-x)$ with order $\frac14$ (DLMF 9.7.6). Hence $\Ai(-x)^2$, $\Ai(-x)\Ai'(-x)$ and $\Ai'(-x)^2$ in \eqref{e22} are exact $\{1,e^{\pm i4x^{3/2}/3}\}$ combinations of symbols of orders $-\frac12$, $0$, $\frac12$, while $R_{00}=O(x^{-1})$, $R_{01}=O(x^{-2})$, $R_{11}=O(x^{-2})$ are rational (each $x$-derivative gains $x^{-1}$, \eqref{e23}). Hence $F(-x)=b_0+\sum_{\sigma=\pm1}b_\sigma e^{i\sigma4x^{3/2}/3}$ with $|\partial_x^jb_\sigma|\le C_jx^{-3/2-j}$.
\end{remarkx}

\begin{result}[middle transfer for symbol families]{Proposition}\label{cegt:GT2a}
Let $F\in\mathcal G$ range over a family bounded in $L^1$ whose multipliers $W_F$ satisfy the conclusion of \ref{cegt:GT1}: the bounds \eqref{cegt:eqGT1}, $W_F(0)=O(1)$ and $W_F(iv)-W_F(0)=O(|v|^{1/2})$ for $|v|\le1$, uniformly in $0\le\delta_0\le2$. (Every family satisfying the hypotheses of \ref{cegt:GT1} qualifies; the spatial three-phase form is not used.) Then the conclusion of \ref{u1co:O5}(2) holds with the uniform bound
\begin{equation}
 \left|
 \xi I_{\rm main}[F](\xi)-\frac{k}{c_s}
 F_\psi\!\left(-\kappa_0(L)\beta_1 S-\frac{\varsigma}{2c_s}\right)
 \right|
 \le C\left(S^{-3/2} L+c^{-5/2}\right)
 \quad (S\ge100,\ 0<L\le0.002). \label{cegt:eqGT2a}
\end{equation}
Here $\kappa_0(L)=1+O(L)$ is the cubic phase-matching coefficient of \ref{u1co:O4}, distinct from the spline width coefficient $\kappa$ and from the constant $\kappa_V$ of \ref{mat:T3}(4).
\end{result}

The proof of \ref{cegt:GT2a} is given in \cite{SoftEdgeSupplement},
\suppsection{sec:proof-symbol-transfer}.

\subsection{Mellin-strip inversion and admissibility}\label{mat:admiss-sec}

For a multiplier $W$ on the closed strip $\overline S=\{0\le\operatorname{Re}\zeta\le1\}$ and a real $c\ge2$ put, for $\Delta>0$ and $x_0\in(0,c)$,
\begin{equation}\label{mat:lift}
 f_W(\Delta):=\frac1{2\pi i}\int_{\operatorname{Re}z=x_0}G(z)\,W(1-z/c)\,\Delta^{-z}\,dz,\qquad G(z):=(2\pi)^{-z}\Gamma(z)e^{c\mathcal H(1-z/c)} .
\end{equation}
Write $K^{(c)}(\Delta,s)=\Gamma(c)(2\pi\sqrt{\Delta s})^{1-c}J_{c-1}(4\pi\sqrt{\Delta s})$ and $\rho_0(s)=(2\pi)^cs^{c-1}/\Gamma(c)$, so that $\widehat f(\Delta)=\int_0^\infty f(s)K^{(c)}(\Delta,s)\rho_0(s)\,ds$ is the radial Hankel transform (the Euclidean Fourier transform of radial functions in dimension $d=2c$ when $d$ is an integer). \ref{mat:T7} provides the common inversion, endpoint value, vertical-line representation, and Hankel reflection assuming $f_W\in L^1(\rho_0)$. Two distinct tail criteria follow it: \ref{ceo:O11ak} handles two-edge B-spline multipliers from Airy Paley--Wiener seeds with an $O(|u|^{-3/2})$ left tail via a spline-convolution kernel, whereas \ref{uct:admiss} handles general strip multipliers (such as the outer-twisted seeds and Laplace bumps of the five-term construction in the supplement) via $C^2$ edge traces and integration by parts. The two tail arguments are independent and neither implies the other.

\begin{result}[Mellin-strip lift: inversion and reflection]{Lemma}\label{mat:T7}
Fix a real $c\ge2$ and let $W:\overline S\to\C$ satisfy
\begin{itemize}
\item[\textup{(W1)}] $W$ is holomorphic on $S=\{0<\operatorname{Re}\zeta<1\}$, continuous on $\overline S$, real-symmetric ($W(\bar\zeta)=\overline{W(\zeta)}$), and $|W(\sigma+i\tau)|\le C(1+|\tau|)^{-1/2-\eta}$ on $\overline S$ for some $\eta>0$;
\item[\textup{(W2)}] for some $\alpha\in(0,1]$, $|W(\zeta)-W(0)|\le C|\zeta|^\alpha$ for $\zeta\in\overline S$, $|\zeta|\le\frac12$, and $|W(\zeta)-W(1)|\le C|1-\zeta|^\alpha$ for $\zeta\in\overline S$, $|1-\zeta|\le\frac12$.
\end{itemize}
Then:
\begin{enumerate}
\item[\textup{(a)}] $f_W$ does not depend on $x_0\in(0,c)$, is real, and extends continuously to $[0,\infty)$ with $f_W(0)=W(1)$.
\item[\textup{(b)}] For every $\xi>0$ and $\sigma\in[0,1)$, $(f_W\rho_0)(c\xi)=\frac1{2\pi\xi}\int_\R K_0(\sigma+i\tau,\xi)W(\sigma+i\tau)\,d\tau$, the integral converging absolutely ($K_0$ of \ref{mat:T2}).
\item[\textup{(c)}] If in addition $f_W\in L^1((0,\infty),\rho_0\,d\Delta)$, then $f_W(\Delta)\Delta^{x-1}\in L^1(0,\infty)$ for every $x\in(0,c]$; the Mellin transform of $f_W$ is $G(z)W(1-z/c)$ on $0<\operatorname{Re}z\le c$; and
\begin{equation}\label{mat:reflect}
 \widehat{f_W}=f_{W(1-\,\cdot\,)}\ \text{ on }[0,\infty),\qquad\widehat{f_W}(0)=W(0),
\end{equation}
where $W(1-\,\cdot\,)$ again satisfies \textup{(W1)}--\textup{(W2)}. In particular, if $W(1-\zeta)=\sigma W(\zeta)$ with $\sigma=\pm1$, then $\widehat{f_W}=\sigma f_W$.
\end{enumerate}
\end{result}
\begin{proof}
\emph{Kernel bound.} Put $z=c(1-\zeta)$, $\zeta=\beta+i\tau$. By \ref{mat:T2}(1) at $\xi=1/c$, $|G(z)|=\Gamma(c)(2\pi)^{-c}|K_0(\zeta,1/c)|$. Let $0\le\beta\le\beta_1<1$ and $|\tau|\ge1$. The mediant identity $|\tan(x+iy)|^2=(\sin^2x+\sinh^2y)/(\cos^2x+\sinh^2y)$ shows that $|\tan\frac{\pi(s+i\tau)}2|\le\max(1,\tan\frac{\pi\beta_1}2)$ for $0\le s\le\beta_1$, and $|s+i\tau|\ge|\tau|$, so $\operatorname{Re}\log\frac{\tan(\pi t/2)}{\pi t/2}\le\log\max(1,\tan\frac{\pi\beta_1}2)-\log\frac{\pi|\tau|}2$ at $t=s+i\tau$. On the imaginary axis $\widetilde S_0(i\tau)$ is purely imaginary, and integrating along $s\in[0,\beta]$ at height $\tau$ gives $|\exp(c\widetilde S_0(\zeta))|\le C|\tau|^{-c\beta}$. By \ref{mat:T1}(b), $|e^{B_c(\zeta)}|\le C$, and $|1-\zeta|^{-1/2}\le|\tau|^{-1/2}$. Hence $|G(z)|\le C|\tau|^{-1/2-c\beta}=C|\operatorname{Im}z|^{\operatorname{Re}z-c-1/2}\le C|\operatorname{Im}z|^{-1/2}$ for $\operatorname{Re}z=c(1-\beta)\in[1,c]$ (take $\beta_1=1-1/c$). For $0\le\operatorname{Re}z\le1$, $\mathcal H(1-\zeta)=\mathcal H(\zeta)$ gives $G(z)=(2\pi)^{c-2z}\frac{\Gamma(z)}{\Gamma(c-z)}G(c-z)$, where $\operatorname{Re}(c-z)\in[c-1,c]\subset[1,c]$ (here $c\ge2$ is used) and Stirling's formula gives $|\Gamma(z)/\Gamma(c-z)|\le C|\operatorname{Im}z|^{2\operatorname{Re}z-c}$. Altogether
\begin{equation}\label{mat:Gbound}
 |G(z)|\le C_c|\operatorname{Im}z|^{-1/2}\qquad(0\le\operatorname{Re}z\le c,\ |\operatorname{Im}z|\ge1).
\end{equation}
With (W1), the integrand $G(z)W(1-z/c)\Delta^{-z}$ of \eqref{mat:lift} is $O_{c,\Delta}(|\operatorname{Im}z|^{-1-\eta})$ uniformly on $0\le\operatorname{Re}z\le c$; it is holomorphic on $0<\operatorname{Re}z<c$ and continuous on $0<\operatorname{Re}z\le c$.

(a) By Cauchy's theorem (the horizontal sides tend to $0$) $f_W$ does not depend on $x_0\in(0,c)$; it is continuous on $(0,\infty)$ by dominated convergence, and real because the integrand is real on $(0,c)$ and $\overline{G(\bar z)W(1-\bar z/c)}=G(z)W(1-z/c)$.
For the value at $0$ fix $x_0=1$ and subtract $W(1)\Gamma(z)$, the Mellin transform of $W(1)e^{-\Delta}$. By \eqref{mat:Gbound} and (W1) the difference $G(z)W(1-z/c)-W(1)\Gamma(z)$ is $O(|\operatorname{Im}z|^{-1-\eta})$ on $0\le\operatorname{Re}z\le1$, $|\operatorname{Im}z|\ge1$. Near $z=0$, $(2\pi)^{-z}e^{c\mathcal H(1-z/c)}=1+O_c(|z|)$ (the integrand $\log[(1-t)\tan(\pi t/2)/t]$ of $\mathcal H$ is holomorphic on $|t|<1\cup|t-1|<1$, its singularities at $t=0,1$ being removable, and $\mathcal H(1)=\mathcal H(0)=0$ by the symmetry $\mathcal H(1-\zeta)=\mathcal H(\zeta)$; so the left side is holomorphic on $|z|<c$ and equals $1$ at $z=0$) and (W2) at $\zeta=1$ give $W(1-z/c)-W(1)=O_c(|z|^\alpha)$, so the difference is $O_c(|z|^{\alpha-1})$ on $\{0\le\operatorname{Re}z\le1,\,0<|z|\le1\}$, which is integrable on $i\R$. First shift the subtracted integral to $\operatorname{Re}z=\epsilon>0$ (the horizontal sides vanish), then let $\epsilon\downarrow0$. Near zero, $|\epsilon+iy|^{\alpha-1}\le|y|^{\alpha-1}$ since $0<\alpha\le1$, and the preceding large-$|y|$ bound supplies domination away from zero. For each fixed $\Delta>0$, dominated convergence therefore gives
\begin{equation}
 f_W(\Delta)-W(1)e^{-\Delta}=\frac1{2\pi}\int_{\R}\bigl[G(iy)W(1-iy/c)-W(1)\Gamma(iy)\bigr]\Delta^{-iy}\,dy
\end{equation}
with an $L^1(\R)$ integrand. The Riemann--Lebesgue lemma as $\log\Delta\to-\infty$ gives $f_W(\Delta)\to W(1)$ as $\Delta\downarrow0$.

(b) Let $\sigma\in(0,1)$. Substituting $z=c(1-\zeta)$ in \eqref{mat:lift}, with $\xi=\Delta/c$, the kernel identity of \ref{mat:T2}(1) gives $G(z)\Delta^{-z}=\Gamma(c)(2\pi)^{-c}(c\xi)^{-c}K_0(\zeta,\xi)$, and the stated formula follows from $\rho_0(c\xi)=(2\pi)^c(c\xi)^{c-1}/\Gamma(c)$; absolute convergence is the bound on the integrand above. For $\sigma=0$ move the line from $\operatorname{Re}z=x_0$ to $\operatorname{Re}z=c$ by Cauchy's theorem, which applies by the uniform bound on $0<\operatorname{Re}z\le c$ and the continuity at $\operatorname{Re}z=c$.

(c) First, $f_W$ is bounded on $[0,\infty)$: it is continuous with a limit at $0$ by (a), and by (b) with $\sigma=0$, the bound $|K_0(i\tau,\xi)|\le(1+\tau^2)^{-1/4}$ of \ref{mat:T4}(b) and (W1), $|(f_W\rho_0)(c\xi)|\le\frac1{2\pi\xi}\int_\R(1+\tau^2)^{-1/4}C(1+|\tau|)^{-1/2-\eta}\,d\tau\le C'/\xi$, that is $|f_W(\Delta)|\le C_c\Delta^{-c}$ for $\Delta\ge1$. Since $\Delta^{x-1}\le\Delta^{c-1}$ for $\Delta\ge1$, $x\le c$, the hypothesis then gives $f_W\Delta^{x-1}\in L^1(0,\infty)$. For $x\in(0,c)$ the line integrand of \eqref{mat:lift} is absolutely integrable, so by the Fourier inversion theorem on $\R$ (in the variable $\log\Delta$) the Mellin transform of $f_W$ on $\operatorname{Re}z=x$ is $G(z)W(1-z/c)$. The Mellin transform of a function in $L^1(\Delta^{x-1}d\Delta)\cap L^1(\Delta^{c-1}d\Delta)$ is continuous on $x\le\operatorname{Re}z\le c$, and $G(z)W(1-z/c)$ is continuous at $\operatorname{Re}z=c$, which gives the identity on $0<\operatorname{Re}z\le c$.

For the reflection use the line $\operatorname{Re}z=\sigma_1:=c-\frac58\in(0,c)$. One has $|K^{(c)}|\le1$ and $|K^{(c)}(\Delta,s)|\le C_c(\Delta s)^{-(2c-1)/4}$ for $\Delta s\ge1$, so for fixed $\Delta>0$
\begin{equation}\label{mat:weber-abs}
 |s^{-\sigma_1}K^{(c)}(\Delta,s)\rho_0(s)|\le C_{c,\Delta}\,s^{-3/8}\min\bigl(1,s^{-(2c-1)/4}\bigr),
\end{equation}
which is integrable on $(0,\infty)$ for $c\ge2$ ($-\frac38>-1$ at $0$ and $-\frac38-\frac{2c-1}4\le-\frac98<-1$ at $\infty$). Together with the absolute integrability of $G(z)W(1-z/c)$ on $\operatorname{Re}z=\sigma_1$ this justifies Fubini in
\begin{equation}
 \widehat{f_W}(\Delta)=\frac1{2\pi i}\int_{\operatorname{Re}z=\sigma_1}G(z)W(1-z/c)\Bigl[\int_0^\infty s^{-z}K^{(c)}(\Delta,s)\rho_0(s)\,ds\Bigr]dz ,
\end{equation}
and Weber's integral gives the bracket $=(2\pi)^{2z-c}\frac{\Gamma(c-z)}{\Gamma(z)}\Delta^{z-c}$. With $w:=c-z$ (the line $\operatorname{Re}w=\frac58$; the orientation reversal of $z\mapsto c-z$ cancels the sign of $dz=-dw$) and $\mathcal H(w/c)=\mathcal H(1-w/c)$,
\begin{equation}
 \widehat{f_W}(\Delta)=\frac1{2\pi i}\int_{\operatorname{Re}w=5/8}(2\pi)^{-w}\Gamma(w)e^{c\mathcal H(1-w/c)}\,W(1-(1-w/c))\,\Delta^{-w}\,dw=f_{W(1-\cdot)}(\Delta)\qquad(\Delta>0),
\end{equation}
by the independence of the line. The multiplier $W(1-\cdot)$ satisfies (W1)--(W2), so by (a) $f_{W(1-\cdot)}$ is continuous on $[0,\infty)$ with value $W(0)$ at $0$. Since $f_W\in L^1(\rho_0)$, $|K^{(c)}|\le1$ and $K^{(c)}(\Delta,s)\to1$ as $\Delta\to0$, $\widehat{f_W}$ is continuous on $[0,\infty)$, so \eqref{mat:reflect} holds also at $\Delta=0$.
\end{proof}

With $k=2^{2/3}$, $c_s=(\pi^2/3)^{1/3}$, and the $m$-fold B-spline Laplace multiplier $M_\psi(w):=\bigl((1-e^{-c_s\delta_0 w/m})/(c_s\delta_0 w/m)\bigr)^m$ on $\operatorname{Re}w\ge0$ (compare \eqref{e28}), the first admissibility criterion covers all two-edge B-spline lifts of Airy Paley--Wiener seeds.

\begin{result}[admissibility of two-edge B-spline Mellin lifts]{Theorem}\label{ceo:O11ak}\label{thm:mellin-lift}
Fix \textbf{one} real $c\ge2$, a B-spline order $m\ge4$, and a width $\delta_0>0$. Let $X\in\mathcal G$ be real and suppose
\begin{equation}
 |X(-x)|\le C_X(1+x)^{-3/2}\quad(x\ge1).
 \label{ceo:O11ak.1}
\end{equation}
No rational-Airy basis, positive tail coefficient, sign of $\int X$ or fixed-seed seminorm bound is required; the constants may depend on the \emph{fixed} $c,X,m,\delta_0$, and no bound uniform in $c$ or the spline width is asserted. Define
\begin{equation}
 W_X(w)=M_\psi(w)\,\widetilde X(ic_sw),
 \quad
 \mathcal M_\sigma(z)=e^{c\mathcal H(1-z/c)}
     \Bigl[W_X\Bigl(\frac{c-z}{c^{2/3}}\Bigr)+\sigma W_X\Bigl(\frac z{c^{2/3}}\Bigr)\Bigr],
 \quad \sigma\in\{+1,-1\}.
 \label{ceo:O11ak.2}
\end{equation}
The function $\mathcal M_\sigma$ is holomorphic on $0<\operatorname{Re}z<c$ and continuous on $0\le\operatorname{Re}z\le c$, and $\mathcal M_\sigma(c-z)=\sigma\mathcal M_\sigma(z)$. The inverse Mellin lift
\begin{equation}
 L^\sigma_c[X](\Delta):=\frac1{2\pi i}\int_{\operatorname{Re}z=x_0}(2\pi)^{-z}\Gamma(z)\mathcal M_\sigma(z)\Delta^{-z}\,dz\qquad(\Delta>0,\ x_0\in(0,c))
\end{equation}
is independent of $x_0$ and real; it extends continuously to $[0,\infty)$ for every value $A_\sigma$ of \eqref{ceo:O11ak.8} below (including $A_\sigma=0$; at the endpoint the integrand is $A_\sigma/z+O(|z|^{-1/2})$ for fixed $\Delta>0$, as $z\to0$ within the closed strip; no meromorphic continuation is assumed); its Mellin transform is $\int_0^\infty L^\sigma_c[X](\Delta)\Delta^{z-1}d\Delta=(2\pi)^{-z}\Gamma(z)\mathcal M_\sigma(z)$ on $0<\operatorname{Re}z\le c$; and it satisfies
\begin{equation}
 \boxed{L^\sigma_c[X]\in L^1((0,\infty),\rho_0\,d\Delta),
 \quad
 \widehat{L^\sigma_c[X]}=\sigma L^\sigma_c[X],
 \quad
 L^\sigma_c[X](0)=W_X(c^{1/3})+\sigma k\int X ,}
 \label{ceo:O11ak.3}
\end{equation}
and obeys, \textbf{at that fixed $c$},
\begin{equation}
 \boxed{\bigl|(L^\sigma_c[X]\rho_0)(c\xi)\bigr|
 \le C_{c,X,\delta_0,m}\,\xi^{-1}[\log(\pi^2\xi)]^{-3/2}
  \quad(\xi\ge\xi_0(c,X)).}
 \label{ceo:O11ak.4}
\end{equation}
For real $F,D\in\mathcal G$ each satisfying \eqref{ceo:O11ak.1},
the pair lift $f_c[F,D]=f[F,D]$ uses the multiplier
$e^{c\mathcal H(1-z/c)}[W_F((c-z)/c^{2/3})+W_D(z/c^{2/3})]$
of \eqref{e1}. The lift is continuous and integrable, with the
density decay \eqref{ceo:O11ak.4}. The decomposition into
eigenfunctions and the Hankel relation are
\begin{equation}
 f_c[F,D]=\tfrac12L_c^+[F+D]+\tfrac12L_c^-[F-D],
 \qquad
 \widehat{f_c[F,D]}=f_c[D,F].
 \label{ceo:O11ak.15}
\end{equation}
The single-seed lift is $f_c[X,\sigma X]=L^\sigma_c[X]$,
and the lift of \ref{u1c:U3} is $f_c[F_0,-F_0]=L^-_c[F_0]$.
The two origin values of the pair are
\begin{equation}
 f_c[F,D](0)=W_F(c^{1/3})+W_D(0),\qquad
 \widehat{f_c[F,D]}(0)=W_D(c^{1/3})+W_F(0).
 \label{ceo:O11ak.16}
\end{equation}
For real $c$ the hat is the corresponding radial Hankel transform; when $d=2c$ is an integer it is the Euclidean Fourier transform on radial functions. The density tail and continuity follow by linearity, and the pair has the two-edge integral \eqref{e314} of \ref{u1c:U3}. Consequently its radial representative in $d=2c\in\mathbb N$ has the \textbf{logarithmically integrable} decay of \ref{gt:7.10}: with $\Delta=|x|^2/2$ and $\rho_0(c\xi)=(2\pi)^c(c\xi)^{c-1}/\Gamma(c)$, \eqref{ceo:O11ak.4} is equivalent to $|L^\sigma_c[X](\Delta)|\le C'_{c,X,\delta_0,m}\,\Gamma(c+1)(2\pi)^{-c}\Delta^{-c}[\log(\pi^2\Delta/c)]^{-3/2}$ for large $\Delta$ (the factor $\xi^{-1}/\rho_0(c\xi)$ equals $\Gamma(c+1)(2\pi)^{-c}\Delta^{-c}$), so $h(x)=L^\sigma_c[X](|x|^2/2)$ satisfies $|h(x)|\le C''_c|x|^{-d}(\log|x|)^{-3/2}$. This gives the function-class, Hankel/Fourier and integrability parts of the moving construction, not either global sign.
\end{result}

\begin{remarkx}[explicit form of \eqref{ceo:O11ak.4}]{Remark}\label{ceo:O11ak.rem}
For $\ell:=\log(\pi^2\xi)\ge2$ the proof of the tail gives $|\xi(L\rho_0)(c\xi)|\le c^{-1/3}(M_1\ell^{-3/2}+M_2\ell^{-2})$ with $M_1=\frac k{2\pi}C_X(2c_s)^{3/2}\|\mathcal K_c\|_1$ from the upper region of \eqref{ceo:O11ak.12} and $M_2$ the sum of the lower-region term $\frac k{2\pi}4c^{-5/3}\|X\|_1B_2$ and the dual term of \eqref{ceo:O11ak.14}, where $B_2$ is the integral of $|a_c''|+3|a_c'||R''|+|a_c||R'''|+3|a_c||R''|^2$ from the two integrations by parts. Since $\xi^{-1}/\rho_0(\Delta)=\Gamma(c+1)(2\pi)^{-c}\Delta^{-c}$ at $\Delta=c\xi$, $\ell\ge2$ is $\Delta\ge ce^2/\pi^2$, and $\ell\ge\frac12\log\Delta$ is $\Delta\ge c^2/\pi^4$ (as $\pi^2\Delta/c\ge\Delta^{1/2}$), we get for $\Delta\ge\max(ce^2/\pi^2,c^2/\pi^4)$
\begin{equation}
 |L^\sigma_c[X](\Delta)|\le 2^{3/2}c^{-1/3}(M_1+2^{-1/2}M_2)\,\frac{\Gamma(c+1)}{(2\pi)^c}\,\Delta^{-c}(\log\Delta)^{-3/2},
\end{equation}
and, for $h(x)=L^\sigma_c[X](|x|^2/2)$ on $\mathbb R^d$, $d=2c$, $|h(x)|\le2^{3/2}c^{-1/3}(M_1+2^{-1/2}M_2)\Gamma(c+1)\pi^{-c}|x|^{-d}(\log\frac{|x|^2}2)^{-3/2}$ for $|x|^2/2\ge\Delta_1(c):=\max(ce^2/\pi^2,c^2/\pi^4)$. 
\end{remarkx}

\begin{proof}[Proof of \ref{ceo:O11ak}, 1: Mellin inversion]
\ref{gt:3.1} gives
\begin{equation}
 \sup_{\operatorname{Re}w\ge0}|\widetilde X(ic_sw)|\le k\|X\|_1 .
 \label{ceo:O11ak.5}
\end{equation}
The positive B-spline Laplace multiplier satisfies $|M_\psi(w)|\le C_{\delta_0,m}(1+|w|)^{-m}$ on $\operatorname{Re}w\ge0$, being a product of factors $(1-e^{-tw})/(tw)$. Thus
\begin{equation}
 |W_X(w)|\le C_{X,\delta_0,m}(1+|w|)^{-m}\quad(\operatorname{Re}w\ge0).
 \label{ceo:O11ak.6}
\end{equation}
The left-tail assumption actually gives the endpoint exponent $1/2$.
For $\operatorname{Re}w\ge0$ and $0<|w|\le1$, use
$|e^{-c_swx}-1|\le\min(2,c_s|w|x)$ for $x\ge0$.
Continuity of $X$ extends \eqref{ceo:O11ak.1} to $x\ge0$
with an enlarged constant. Splitting the resulting bound
\[
 \int_0^\infty(1+x)^{-3/2}\min(2,c_s|w|x)\,dx
\]
at $x=|w|^{-1}$ gives $O(|w|^{1/2})$. The positive-$u$ piece
of the defining integral for $\widetilde X(ic_sw)$ changes by
$O(|w|)$ by the Airy growth bound, and both the cubic twist
and the spline multiplier are analytic at zero. Thus
\begin{equation}
 |W_X(w)-W_X(0)|\le C|w|^{1/2}\quad(\operatorname{Re}w\ge0,\ |w|\le1),
 \label{ceo:O11ak.7}
\end{equation}
with the fixed-parameter dependence in the statement. Now $\mathcal M_\sigma(z)=e^{c\mathcal H(1-z/c)}\widetilde W(1-z/c)$ with
\begin{equation}
 \widetilde W(\zeta):=W_X(c^{1/3}\zeta)+\sigma W_X(c^{1/3}(1-\zeta)),
\end{equation}
so $L^\sigma_c[X]=f_{\widetilde W}$ in the notation of \eqref{mat:lift}. The multiplier $\widetilde W$ is holomorphic on $S$, continuous on $\overline S$ and real-symmetric ($X$ is real), and \eqref{ceo:O11ak.6} gives $|\widetilde W(\sigma'+i\tau)|\le C(1+|\tau|)^{-m}$, so \textup{(W1)} of \ref{mat:T7} holds ($m\ge4$; no symbol gain is needed). Since $W_X$ is holomorphic near $c^{1/3}>0$, \eqref{ceo:O11ak.7} gives \textup{(W2)} with exponent $1/2$ at both ends, first in sufficiently small endpoint neighbourhoods and then up to radius $1/2$ by boundedness on the closed strip. Hence \ref{mat:T7}(a) shows that $L^\sigma_c[X]$ does not depend on $x_0$, is real and continuous on $[0,\infty)$ with $L^\sigma_c[X](0)=\widetilde W(1)=W_X(c^{1/3})+\sigma W_X(0)$. The symmetry $\mathcal H(1-\zeta)=\mathcal H(\zeta)$ gives $\mathcal M_\sigma(c-z)=\sigma\mathcal M_\sigma(z)$, and at the Mellin endpoint
\begin{equation}
 (2\pi)^{-z}\Gamma(z)\mathcal M_\sigma(z)=\frac{A_\sigma}{z}+O_{c,X,\delta_0,m}(|z|^{-1/2}),
 \quad
 A_\sigma=W_X(c^{1/3})+\sigma W_X(0),
 \label{ceo:O11ak.8}
\end{equation}
as $z\to0$ in the closed strip. This is the leading $1/z$ boundary singularity mentioned in the statement ($A_\sigma=L^\sigma_c[X](0)$), not necessarily a meromorphic pole: a square-root term in $W_X$, as in \ref{u1c:U1}, can give a $z^{-1/2}$ remainder. The Mellin-transform identity, the radial eigenidentity and $\widehat{L^\sigma_c[X]}(0)=\sigma L^\sigma_c[X](0)$ follow from \ref{mat:T7}(c) once the tail \eqref{ceo:O11ak.4} has put $L^\sigma_c[X]$ in $L^1(\rho_0)$, which is the next proof.
\end{proof}

\begin{proof}[Proof of \ref{ceo:O11ak}, 2: integrable right tail]
Write $\varsigma=c^{-1/3}$, $\xi_L=e^L/\pi^2$,
\begin{equation}
 \begin{gathered}R(\tau)=\int_0^\tau\Bigl[\log\frac{\tanh(\pi t/2)}{\pi t/2}+\frac{\pi^2t^2}{12}\Bigr]dt,\\
 a_c(\tau)=(1-i\tau)^{-1/2}e^{B_c(i\tau)}M_\psi(i\tau/\varsigma),\\
 \mathcal K_c(y)=\int_{\mathbb R}a_c(\tau)e^{ic(y\tau+R(\tau))}d\tau.\end{gathered}
 \label{ceo:O11ak.9}
\end{equation}
This is the kernel of \ref{ceo:O11ae}; its $L^1$ property is needed \emph{afresh for arbitrary fixed} $\delta_0>0$ (\eqref{ceo:O11ae.5} is uniform in $c$ only for $\delta_0=\kappa c^{-1/3}$). By the bound $|g_{\rm spl}^{(l)}(z)|\le C_l/(1+|z|)$ on $\operatorname{Re}z\ge0$ (proof of \ref{u1c:U2}(2)), applied to $M_\psi(i\tau/\varsigma)=g_{\rm spl}(ic_s\delta_0c^{1/3}\tau/m)^m$ (the amplitude $a_c$ carries no $\widetilde X$),
\begin{equation}
 |a_c^{(j)}(\tau)|\le C_{c,\delta_0,m,j}(1+|\tau|)^{-m-1/2}\quad(j=0,1,2),
 \label{ceo:O11ak.17}
\end{equation}
the derivatives of the gamma/Binet factor being bounded on the imaginary edge. Since $R'(\tau)=O((1+|\tau|)^2)$, $a_c$, $a_c'$ and $R'a_c$ lie in $L^2(\mathbb R)$ (for $m\ge4$), so $g_c(\tau):=a_c(\tau)e^{icR(\tau)}\in H^1(\mathbb R)$ at each fixed $c$. Plancherel, then Cauchy--Schwarz on low and high frequencies with an optimized splitting radius, gives
\begin{equation}
 \|\mathcal K_c\|_1\le Cc^{-1}\|g_c\|_2^{1/2}\|g_c'\|_2^{1/2}<\infty,
 \qquad
 \int_{\mathbb R}\mathcal K_c(y)\,dy=\frac{2\pi}{c}\,a_c(0)=\frac{2\pi}{c}
 \label{ceo:O11ak.10}
\end{equation}
(Fourier inversion for the continuous $H^1$ function $g_c$). Moreover $R'\ge0$. For $y\ge1$ the two integrations by parts of \eqref{ceo:O11ae.6}, now keeping the lower bound $y+R'\ge y$, give $|\mathcal K_c(y)|\le C_{c,\delta_0,m}y^{-2}$, and for $0\le y\le1$, $|\mathcal K_c(y)|\le\|a_c\|_1$; hence
\begin{equation}
 |\mathcal K_c(y)|\le C_{c,\delta_0,m}(1+y)^{-2}\quad(y\ge0).
 \label{ceo:O11ak.11}
\end{equation}
Indeed the terms contain $a_c''$, $a_c'R''$, $a_cR'''$, $a_c(R'')^2$, whose absolute integrals are finite because $a_c=O((1+|\tau|)^{-m-1/2})$, $R''=O(1+|\tau|)$, $R'''=O(1)$, $m\ge4$. No bound on $\mathcal K_c(y)$ for $y<0$ beyond $L^1$-integrability is needed.

Move the inversion line to $\operatorname{Re}z=c$ ($\beta=0$, justified here by \eqref{ceo:O11ak.6}); on $0\le\beta\le1/2$ the integrand is dominated by $C_{c,\xi}(1+|\tau|/\varsigma)^{-m}$ by \eqref{ceo:O11ak.6}. Put $F_\varsigma(X)=\varsigma^{-3}X_0(-X/\varsigma^2)$ for a \textbf{seed} $X_0$ ($X_0$ avoids confusion with the spatial variable $X$). The real-frequency inverse Airy twist and $c_s^3/12=\pi^2/36$ give the \textbf{exact formula}
\begin{equation}
 \xi_LI_{\rm main}[X_0](\xi_L)
  =\frac{k}{2\pi}\int_{\mathbb R}F_\varsigma(X)\,\mathcal K_c(L-c_sX)\,dX .
 \label{ceo:O11ak.12}
\end{equation}
The rescaled source is integrable and, by \eqref{ceo:O11ak.1}, bounded by $C_{c,X_0}X^{-3/2}$ as $X\to+\infty$; as $X\to-\infty$ it has Airy exponential decay. For $L\gg1$ split the $X$-integral at $X=L/(2c_s)$. On the upper region $|F_\varsigma(X)|\le C_cL^{-3/2}$; use $\|\mathcal K_c\|_1$. On the lower region $L-c_sX\ge L/2$; use \eqref{ceo:O11ak.11} and $\|F_\varsigma\|_1$. Thus
\begin{equation}
 \sup_{L\ge L_0}L^{3/2}\bigl|\xi_LI_{\rm main}[X_0](\xi_L)\bigr|<\infty\quad(L_0\gg1).
 \label{ceo:O11ak.13}
\end{equation}
The \emph{reflected} symbol $W_D(c^{1/3}-i\tau/\varsigma)$ lies on a positive half-plane line and has derivatives of all orders bounded by $C_{c,j}(1+|\tau|)^{-m}$ by Cauchy estimates and \eqref{ceo:O11ak.6}. Hence its full dual-edge amplitude, after including the smooth $e^{ic\int\log(\tanh(\pi t/2)/(\pi t/2))dt}$, has \textbf{two integrable $\tau$-derivatives} (extra logarithms are absorbed by the $m$-fold spline). Twice integrating by parts against $e^{icL\tau}$ gives
\begin{equation}
 \xi_LI_{\rm dual}[D](\xi_L)=O_{c,D}(L^{-2})=o_c(L^{-3/2}).
 \label{ceo:O11ak.14}
\end{equation}
Together \eqref{ceo:O11ak.13}--\eqref{ceo:O11ak.14} give \eqref{ceo:O11ak.4}.

\emph{Integrability, Mellin transform and radial eigenidentity.} Since $\rho_0(\Delta)$ is a constant times $\Delta^{c-1}$, the tail \eqref{ceo:O11ak.4} gives $|L^\sigma_c[X](\Delta)|\le C\Delta^{-c}(\log\Delta)^{-3/2}$ for large $\Delta$, and continuity bounds $L^\sigma_c[X]$ near $0$. Hence $L^\sigma_c[X]\in L^1(\rho_0)$, and \ref{mat:T7}(c) applies: $L^\sigma_c[X](\Delta)\Delta^{x-1}\in L^1(0,\infty)$ for every $x\in(0,c]$, the Mellin transform of $L^\sigma_c[X]$ is $(2\pi)^{-z}\Gamma(z)\mathcal M_\sigma(z)$ on $0<\operatorname{Re}z\le c$, and, because $\widetilde W(1-\zeta)=\sigma\widetilde W(\zeta)$, $\widehat{L^\sigma_c[X]}=f_{\sigma\widetilde W}=\sigma L^\sigma_c[X]$ on $[0,\infty)$.
\end{proof}

The second criterion applies to general strip multipliers that need not have the two-edge B-spline form of \ref{ceo:O11ak}, obtaining the logarithmic tail directly from $C^2$ regularity of the edge traces.

\begin{result}[general Mellin-strip admissibility via $C^2$ edge traces]{Lemma}\label{uct:admiss}
Fix one real $c\ge 2$ and an exponent $\alpha\in(0,1)$. Let $\widetilde W:\overline S\to\C$ ($\overline S=\{0\le\operatorname{Re}\zeta\le 1\}$) satisfy:
\begin{enumerate}
\tagitem{uct:M1}{(M1)} $\widetilde W$ is holomorphic on $S$, continuous on $\overline S$, real-symmetric ($\widetilde W(\bar\zeta)=\overline{\widetilde W(\zeta)}$), and obeys $|\widetilde W(\sigma+i\tau)|\le C_c(1+|\tau|)^{-2}$ uniformly on $\overline S$.
\tagitem{uct:M2}{(M2)} \emph{(Endpoint $\alpha$-H\"older continuity.)} $|\widetilde W(\zeta)-\widetilde W(0)|\le C_c|\zeta|^\alpha$ for $\zeta\in\overline S$, $|\zeta|\le\frac12$, and $|\widetilde W(\zeta)-\widetilde W(1)|\le C_c|1-\zeta|^\alpha$ for $\zeta\in\overline S$, $|1-\zeta|\le\frac12$.
\tagitem{uct:M3}{(M3)} \emph{(Edge $C^2$ regularity.)} Both edge traces $g_0(\tau):=\widetilde W(i\tau)$ and $g_1(\tau):=\widetilde W(1-i\tau)$ belong to $C^2(\R\setminus\{0\})$ and satisfy $|\partial_\tau^j(g_\iota(\tau)-g_\iota(0))|\le C_c|\tau|^{\alpha-j}$ for $0<|\tau|\le 1$ ($j=0,1,2$) and $|\partial_\tau^j g_\iota(\tau)|\le C_c(1+|\tau|)^{-2}$ for $|\tau|\ge\frac12$ ($j=0,1,2$).
\end{enumerate}
For $\Delta>0$ and $x_0\in(0,c)$, define $f:=f_{\widetilde W}$ by \eqref{mat:lift}:
\begin{equation}\label{uct:mellin-inv-gen}
 f(\Delta) := \frac{1}{2\pi i}\int_{\operatorname{Re}z=x_0} (2\pi)^{-z}\Gamma(z)\,e^{c\mathcal H(1-z/c)}\,\widetilde W(1-z/c)\,\Delta^{-z}\,dz.
\end{equation}
Then:
\begin{enumerate}
\item[(1)] $f$ is independent of $x_0\in(0,c)$, real-valued, and extends continuously to $[0,\infty)$ with $f(0)=\widetilde W(1)$.
\item[(2)] For every $\xi>0$ and every $\sigma\in[0,1)$,
\begin{equation}\label{uct:vert-rep}
 (f\rho_0)(c\xi) = \frac{1}{2\pi\xi}\int_{-\infty}^\infty K_0(\sigma+i\tau,\xi)\,\widetilde W(\sigma+i\tau)\,d\tau.
\end{equation}
Moreover, for all $\xi=e^L/\pi^2$ with $L\ge 4$,
\begin{equation}\label{uct:gen-tail}
 |(f\rho_0)(c\xi)| \le C_c'\,\xi^{-1}L^{-1-\alpha},
\end{equation}
so $f\in L^1((0,\infty),\rho_0\,d\Delta)$ and, when $d=2c\in\mathbb N$, the radial function $x\mapsto f(|x|^2/2)$ satisfies $|f(|x|^2/2)|\le C_c''(1+|x|)^{-d}(\log(2+|x|))^{-1-\alpha}$, which for $\alpha=\frac12$ is the logarithmic decay $(\log(2+|x|))^{-3/2}$ of \ref{gt:7.10}.
\item[(3)] (Reflection.) The normalized Mellin transform of $f$ is $\widetilde M_f(z)=e^{c\mathcal H(1-z/c)}\widetilde W(1-z/c)$ on $0<\operatorname{Re}z\le c$. The radial Hankel transform $\widehat f$ is the inverse Mellin lift \eqref{uct:mellin-inv-gen} of the reflected multiplier $\widetilde W_{\mathrm{refl}}(\zeta):=\widetilde W(1-\zeta)$, hence satisfies (1)--(2) with $\widehat f(0)=\widetilde W(0)$ and $\widehat f\in L^1((0,\infty),\rho_0\,d\Delta)$. In particular, if $\widetilde W(1-\zeta)=\varepsilon\widetilde W(\zeta)$ ($\varepsilon\in\{+1,-1\}$), then $f\in\mathcal A_c^\varepsilon$ with $\varepsilon f(0)=\widetilde W(0)$.
\end{enumerate}
\end{result}
\begin{proof}
(1) \ref{uct:M1} gives (W1) of \ref{mat:T7} (with $\eta=\frac32$) and \ref{uct:M2} gives (W2), so (1) is \ref{mat:T7}(a). (Parts (1) and (2) use \ref{uct:M2} only at $\zeta=1$, and \ref{uct:M3} only for the edge trace $g_0$, since the tail bound involves only the edge $\operatorname{Re}\zeta=0$ of the vertical representation at $\sigma=0$; \ref{uct:M2} at $\zeta=0$ and \ref{uct:M3} for $g_1$ enter only in (3), through the reflected multiplier.)

(2) The representation \eqref{uct:vert-rep} is \ref{mat:T7}(b). To prove \eqref{uct:gen-tail} for $L\ge 4$, set $p_c(\tau):=(1-i\tau)^{-1/2}e^{B_c(i\tau)}$ and $g(\tau):=p_c(\tau)\widetilde W(i\tau)$, so that $(f\rho_0)(c\xi)=\frac{1}{2\pi\xi}\int_\R g(\tau)e^{ic\PhiPh(\tau;L)}\,d\tau$. By \ref{mat:T1}(b), $|B_c(i\tau)|\le\frac{1}{6c}$ and $|\partial_\tau^j B_c(i\tau)|\le\frac{j!}{12c}$ ($j\ge 1$), so $p_c\in C^\infty(\R)$ with $p_c(0)=1$ and $|p_c^{(j)}(\tau)|\le C_j(1+|\tau|)^{-1/2}$ ($j=0,1,2$). Combining this with \ref{uct:M3} for $g_0=\widetilde W(i\cdot)$ yields $g\in C(\R)\cap C^2(\R\setminus\{0\})$ with
\begin{equation}
\begin{gathered}
 |\partial_\tau^j(g(\tau)-g(0))|\le C_c|\tau|^{\alpha-j}\quad(0<|\tau|\le 1,\;j=0,1,2),\\
 |\partial_\tau^j g(\tau)|\le C_c(1+|\tau|)^{-5/2}\quad(|\tau|\ge\tfrac12,\;j=0,1,2).
\end{gathered}
\end{equation}
Absorb the $L$-independent phase into the amplitude: put
\[
 \psi(\tau)=-\int_0^\tau m(t)\,dt,\qquad
 H_c(\tau)=g(\tau)e^{ic\psi(\tau)} .
\]
Then the integral is the ordinary Fourier integral
$\int H_c(\tau)e^{icL\tau}\,d\tau$. By \ref{mat:T4},
$\psi'=-m=O(\log(2+|\tau|))$, $\psi''=-m'$ is bounded, and $\psi$ is smooth at zero. Hence $H_c$ has the same local cusp bounds as $g$ for orders $j=0,1,2$, and away from zero its derivatives through order two are integrable (bounded by $C_c(1+|\tau|)^{-5/2}\log^2(2+|\tau|)$).

Choose a fixed smooth compactly supported cutoff $\chi$ equal to one on $[-1,1]$, and set $J=H_c-H_c(0)\chi$. The Fourier transform of $H_c(0)\chi$ is $O_c(L^{-2})$ by two integrations by parts. Put $d=(cL)^{-1}$ and use a smooth cutoff $\chi(\tau/d)$ for $J$. The part supported on $|\tau|\lesssim d$ has absolute integral $O_c(d^{1+\alpha})$ by the local cusp bound. On its complement the second derivative has $L^1$ norm $O_c(d^{\alpha-1}+1)$: near zero integrate $|\tau|^{\alpha-2}$ for $|\tau|\ge d$, the differentiated cutoff terms are $O_c(d^{\alpha-1})$, and away from zero use the integrable derivatives just proved. Two integrations by parts against $e^{icL\tau}$ therefore bound this part by $O_c(d^{1+\alpha})$. These integrations have no boundary terms (the cutoff removes the origin and the amplitudes and their first derivatives decay at infinity).
This proves \eqref{uct:gen-tail}. Since $\int_{e^4/\pi^2}^\infty\xi^{-1}(\log\pi^2\xi)^{-1-\alpha}\,d\xi=\int_4^\infty L^{-1-\alpha}\,dL<\infty$ and $f$ is bounded near $0$, we obtain $f\in L^1((0,\infty),\rho_0\,d\Delta)$; the radial decay follows from $\xi^{-1}/\rho_0(c\xi)=\Gamma(c+1)(2\pi)^{-c}\Delta^{-c}$ as in \ref{ceo:O11ak}.

(3) Since $f\in L^1((0,\infty),\rho_0\,d\Delta)$ by (2), \ref{mat:T7}(c) gives the Mellin transform of $f$ on $0<\operatorname{Re}z\le c$ and $\widehat f=f_{\widetilde W_{\mathrm{refl}}}$ with $\widehat f(0)=\widetilde W(0)$. Because $\widetilde W_{\mathrm{refl}}(\zeta)=\widetilde W(1-\zeta)$ again satisfies \ref{uct:M1}--\ref{uct:M3} with the two edge traces swapped, (1)--(2) apply to $\widehat f$ as well. The final clause is immediate.
\end{proof}

\section{Proofs for Section~\ref{sec:fourier-mellin}: the Mellin majorant and compactness in the Airy window}\label{app:mellin-proofs}

\subsection*{Proof of \ref{gt:7.4}}

(1) The Gaussian $g_b(\Delta)=e^{-2\pi b\Delta}$ ($b>0$) satisfies
$\widehat g_b=b^{-c}g_{1/b}$: integrating the Bessel power series
termwise gives the absolutely convergent exponential series
$b^{-c}\sum_{j\ge0}(-2\pi\Delta/b)^j/j!$.
By symmetry of the bounded Hankel kernel and Fubini,
$\int g\,g_b\rho_0=b^{-c}\int f\,g_{1/b}\rho_0$.
Integrate against $b^{c-z-1}\,db$ and substitute $b\mapsto1/b$
on the right. The Gamma integral gives
\begin{equation}
 \frac{\Gamma(c-z)}{(2\pi)^{c-z}}\int_0^\infty g(\Delta)\Delta^{z-1}\,d\Delta
 =\frac{\Gamma(z)}{(2\pi)^z}\int_0^\infty f(\Delta)\Delta^{c-z-1}\,d\Delta.
\end{equation}
All exchanges are absolute: writing $x=\Rp z\in(0,c)$, the two
integrated absolute pairings are bounded by constants times
$\int |g(\Delta)|\Delta^{x-1}d\Delta$ and
$\int |f(\Delta)|\Delta^{c-x-1}d\Delta$, respectively.
These are finite, using $|f|\le M[g]$, $|g|\le M[f]$ on $(0,1]$
and the weighted masses on $[1,\infty)$.
The same bounds give holomorphy in the open strip and continuity of
the normalized transforms at $\Rp z=c$. Rearranging the Gamma
identity proves \eqref{eq:hankel-mellin-pair}, which extends both
transforms continuously to $\Rp z=0$. In particular
$\Mt_f(0)=\Mt_g(c)=\int g\rho_0=f(0)$ since $K^{(c)}(0,s)=1$,
and similarly for $g$. The edge estimate follows from the defining
integral on $\Rp z=c$.

(2) The function
\[R(z):=(1-z)\tan(\pi z/2)/z=\dfrac{\Gamma((1+z)/2)\,\Gamma((3-z)/2)}{\Gamma((2+z)/2)\,\Gamma((2-z)/2)}\]
is holomorphic and zero-free on the closed strip. Use the logarithm real on $[0,1]$. Since $R(1-z)=1/R(z)$ and $\mathcal{H}(1)=0$, we get $\mathcal{H}(1-\zeta)=\mathcal{H}(\zeta)$. On $\zeta=-i\nu$, $\arg R(-it)=\arctan t$, which gives $\Rp\mathcal{H}=h_B$ on both edges. Uniqueness among harmonic functions of growth $o(e^{\pi|\nu|})$ identifies $\Rp\mathcal{H}$. Binet's bound $|\log\Gamma(z)-\mathrm{Stirling}(z)|\le 1/(12\,\Rp z)$ (\ref{mat:T1}(a), with the holomorphic logarithm of $\Gamma$) gives
\[\log(\Gamma(c)/|\Gamma(c(1+i\nu))|)\le c\,h_B(\nu)+\tf14\log(1+\nu^2)+1/(6c)\]
on both edges. The majorant then follows from Phragm\'en--Lindel\"of applied to $\Mt_f(c(1-\zeta))e^{-c\mathcal{H}(\zeta)}(1+\zeta)^{-1/2}$ (the Binet bound uses $\Rp z$, not $|z|$). Its growth hypothesis holds: $\int|f|\Delta^{x-1}d\Delta$ is bounded for $x\in[c/2,c]$, $|\Gamma(z)^{-1}|\le C(1+|\Ipp z|)^Ae^{\pi|\Ipp z|/2}$ there, the same holds on the whole strip by (1), and $|\mathcal H(\zeta)|\le C(1+|\zeta|)$; so the logarithm of the modulus is $O(1+|\Ipp\zeta|)$, far below the threshold $e^{a|\Ipp\zeta|}$, $a<\pi$, of a strip of width $1$. \qed

\subsection*{Proof of \ref{lem:radial-compactness}}

Write $\varsigma=c^{-1/3}$, $\sigma=1-\mu$ and $\Upsilon(\mu,\nu)$ for the exponent function of \ref{mat:T3}(4). The proof has four steps.

\emph{Step 1: inversion.} To justify inversion, put $B(z)=z\Gamma(z)\Mt_f(z)/(1+z)$. The factor $z/(1+z)$ removes the boundary pole of $\Gamma(z)$ at zero. On $\operatorname{Re}z=c$ the Mellin integral gives $B(z)=O_c(1)$. On $\operatorname{Re}z=0$, reflection and Stirling give $B(z)=O_c((1+|\operatorname{Im}z|)^{-c})$. The same arguments give boundedness throughout the strip, using the direct Mellin integral in its right half and the Gamma ratio $\Gamma(z)/\Gamma(c-z)$ in its left half. For real $t$, apply three lines to $B(z+it)e^{z^2}$. Its left edge has supremum $O_c((1+|t|)^{-c})$, by $1+|t|\le(1+|t+y|)(1+|y|)$ and the Gaussian in $y$. Its right edge has supremum $O_c(1)$. At $z=c\mu\in(0,c)$ this gives $|\Gamma(c\mu+it)\Mt_f(c\mu+it)|=O_{c,\mu}((1+|t|)^{-c(1-\mu)})$. Thus for $c(1-\mu)>1$ Fourier inversion in $\log\Delta$ yields
\begin{equation}\label{eq:mellin-inversion}
(f\rho_0)(c\xi)=\frac1{2\pi\xi}\int_\R
\frac{\Gamma(c(\mu+i\nu))}{\Gamma(c)}
(2\pi c\xi)^{c(1-\mu-i\nu)}\Mt_f(c(\mu+i\nu))\,d\nu .
\end{equation}
By Stirling and \ref{gt:7.4}(2), the modulus of the integrand is at most $CM_0(1+|\nu|)^{1/2}\mu^{-1/2}\exp(c[\Upsilon(\mu,\nu)+\sigma\log(2\pi\xi)])$.

\emph{Step 2: the deep lobe.} Let $\xi=1/\pi^2-a$ with $0<a\le 1/(2\pi^2)$, and take $\sigma=\min(\tf12,2\sqrt{3a})$.
Since $\log(x^{-1}\tan x)/x^2$ has nonnegative Taylor coefficients, on $(0,\pi/4]$ it is bounded by its endpoint value $(16/\pi^2)\log(4/\pi)<1.18/3$. Hence, as $S_0(\sigma)+\sigma\log(2\pi\xi)=\widetilde S_0(\sigma)+\sigma\log(\pi^2\xi)$ with $\widetilde S_0(\sigma)=\int_0^\sigma\log(\tan(\pi t/2)/(\pi t/2))\,dt$, and $\sigma\log(1-\pi^2a)\le-\pi^2a\sigma$, we have
\[S_0(\sigma)+\sigma\log(2\pi\xi)\le 1.18\pi^2\sigma^3/36-\pi^2a\sigma.\]
At $\sigma=2\sqrt{3a}$ this is at most $-(2\sqrt3\pi^2-\tf{1.18\pi^2}{36}24\sqrt3)a^{3/2}\le -20.7a^{3/2}$ for $a\le 1/48$. At $\sigma=\tf12$ it is at most $1.18\pi^2/288-(\pi^2/2)a\le -5a^{3/2}$ for $a\in[1/48,1/(2\pi^2)]$ (here $1.18\pi^2/288\simeq0.04044$ and $\pi^2/2\simeq4.935$), because $\psi(a):=1.18\pi^2/288-(\pi^2/2)a+5a^{3/2}$ has $\psi'\le-3.24$ there and $\psi(1/48)<-0.047$.

With \ref{mat:T3}(5) the $\nu$-integral is at most $CM_0(c\sigma)^{-1/2}e^{c(S_0+\sigma\log 2\pi\xi)}$ once $c\kappa_V\sigma\ge3$. On $|\nu|\le1$ the majorant is Gaussian. On $|\nu|>1$ the majorant above is at most $(1+|\nu|)^{1/2}|\nu|^{-2c\kappa_V\sigma}e^{-c\kappa_V\sigma}$ times the majorant's value at $\nu=0$, by \ref{mat:T3}(5), $\Upsilon(1-\sigma,0)-\Upsilon(1-\sigma,\nu)\ge2\kappa_V\sigma(\tf12+\log|\nu|)$ there, and its integral over $|\nu|>1$ is at most $Ce^{-c\kappa_V\sigma}\le C(c\sigma)^{-1/2}$ times that value. Here $\mu=1-\sigma\ge1/2$, so the prefactor $\mu^{-1/2}$ is bounded. The constants depend only on $\kappa_V$, not on $f$. At $a=r\varsigma^2$ this gives $|(f\rho_0)(c/\pi^2-rc^{1/3})|\le CM_0c^{-1/3}r^{-1/4}e^{-5r^{3/2}}$ for $C_{\kappa_V}c^{-4/3}\le r\le c^{2/3}/48$, where $\sigma=2\sqrt{3r}\,\varsigma$ and $c\kappa_V\sigma\ge3$. This includes the stated range $r\ge1$ for sufficiently large $c$; integration uses $d\Delta=c^{1/3}\,dr$.

The range $a\in[1/48,1/(2\pi^2)]$ has density at most $CM_0c^{-1/2}e^{-5c/48^{3/2}}$ over a $\Delta$-range of length at most $c$. On $\xi\le 1/(2\pi^2)$, with $\sigma=\tf12$, the exponent is at most $b+\tf12\log(\pi^2\xi)$, where $b=1.18\pi^2/288$. The prefactor $1/\xi$ in \eqref{eq:mellin-inversion} must be retained here; the same vertical-line bound gives
\[
 \int_0^{c/(2\pi^2)}|f|\rho_0
 \le CM_0c^{1/2}e^{bc}\int_0^{1/(2\pi^2)}
 (\pi^2\xi)^{c/2}\frac{d\xi}{\xi}
 \le CM_0c^{-1/2}e^{c(b-\frac12\log2)}.
\]
Since $b-\frac12\log2<-0.306$, this is $O(M_0e^{-0.30c})$. Both ranges contribute $O(M_0e^{-\kappa c})$. For $R\ge1$ the unsaturated portion is bounded by
\[
 CM_0\int_R^\infty r^{-1/4}e^{-5r^{3/2}}\,dr
 \le CM_0e^{-5R^{3/2}},
\]
using $r^{-1/4}\le r^{1/2}$ there. Hence
$\eta(R):=\int_0^{(c/\pi^2-Rc^{1/3})_+}|f|\rho_0\le CM_0\bigl(e^{-5R^{3/2}}+e^{-\kappa c}\bigr)$. This proves \eqref{eq:deep-lobe} and the mass bound.

\emph{Step 3: Airy rescaling.} Write $\Xi_c(s)=c^{1/3}(f_c\rho_0)(c/\pi^2+c^{1/3}s)$, so that $\Psi_{f,c}(u)=\beta_1^{-1}\Xi_c(-u/\beta_1)$.
Take $\mu=1-\varsigma$ and $w:=1+iv$ with $\nu=-\varsigma v$ (reversing the real integration variable), and put $W_c(w):=e^{-c\mathcal{H}(\varsigma w)}\Mt_{f_c}(c(1-\varsigma w))$, holomorphic on $0<\Rp w<\varsigma^{-1}$. By \ref{gt:7.4}(2), $|W_c(w)|\le M_0|1+\varsigma w|^{1/2}e^{1/(6c)}$. Then
\[\Xi_c(s)=(2\pi\xi_c)^{-1}\int K_c(1+iv,s)W_c(1+iv)\,dv,\]
with $\xi_c=1/\pi^2+\varsigma^2 s$ and $K_c(w,s)=\Gamma(c(1-\varsigma w))\,\Gamma(c)^{-1}(2\pi c\xi_c)^{c\varsigma w}e^{c\mathcal{H}(\varsigma w)}$. By the kernel identity of \ref{mat:T2}(1) (Stirling in Binet's form), $K_c(w,s)=K_0(\varsigma w,\xi_c)$ has the analytic logarithm $-\frac12\log(1-\varsigma w)+B_c(\varsigma w)+c[\widetilde S_0(\varsigma w)+\varsigma w\log(\pi^2\xi_c)]$ (real at $w=1$ for real $s$ and large $c$), where $\widetilde S_0'(z)=\log(\tan(\pi z/2)/(\pi z/2))$ is even in $z$. On each fixed compact subset of $\Rp w>0$, the logarithmic prefactor is $O(\varsigma)$ and Binet's bound gives $B_c(\varsigma w)=O(c^{-1})$ for large $c$. Expanding $\widetilde S_0(z)=\pi^2z^3/36+O(z^5)$ and $\log(\pi^2\xi_c)=\pi^2\varsigma^2s+O(\varsigma^4)$ therefore gives $\log K_c(w,s)=\pi^2w^3/36+\pi^2sw+O(\varsigma)$ locally uniformly in $w$, uniformly for $s$ in compact sets. For domination write $\zeta=\varsigma(1+iv)$ and $V_c=\varsigma^{-1}$. By the bound on $W_c$, the factor $(1-\zeta)^{-1/2}$ in $K_c$, and \ref{mat:T1}(b), the combined prefactor of $K_cW_c$ is at most $CM_0$: indeed $|1+\zeta|/|1-\zeta|\le3$ once $\varsigma\le1/2$. The real-axis phase at $w=1$ is uniformly bounded for $s$ in compact sets by the expansion just proved. Thus \ref{mat:T3}(5) at $\sigma=\varsigma$ gives
\[
 |K_c(1+iv,s)W_c(1+iv)|\le CM_0
 \begin{cases}
 e^{-\kappa_Vv^2},& |v|\le V_c,\\
 e^{-\kappa_V V_c^2}(|v|/V_c)^{-2\kappa_V V_c^2},& |v|>V_c.
 \end{cases}
\]
For all sufficiently large $c$, $2\kappa_V V_c^2\ge4$ and the tail is bounded by $C|v|^{-4}$, since $V_c^4e^{-\kappa_V V_c^2}$ is bounded. Consequently the whole integrand, even multiplied by $1+|v|$, has a common integrable majorant. The holomorphy strips of $W_c$ exhaust the right half-plane, and the displayed bound on $W_c$ gives local boundedness there. Montel's theorem and a diagonal subsequence along any sequence $c\to\infty$ give $W_{c_j}\to W$ locally uniformly on $\Rp w>0$, with $|W|\le M_0$. Dominated convergence then gives
\[\Xi_{c_j}(s)\to\Xi(s):=(\pi/2)\int_\R W(1+iv)\exp(\pi^2(1+iv)^3/36+\pi^2s(1+iv))\,dv,\]
locally uniformly. The variable $s$ enters only through $\xi_c$ ($W_c$ does not depend on it), and
$\partial_s\bigl(\xi_c^{-1}K_c(w,s)\bigr)=\xi_c^{-1}(w-\varsigma^2)\,\xi_c^{-1}K_c(w,s)$
because $c\varsigma^3=1$. The extra factor is $O(1+|v|)$ uniformly for $s$ in compact sets, so the integrable majorant above also justifies differentiation and passage to the limit under the integral.
Hence $\Xi_{c_j}'\to\Xi'$ locally uniformly as well.

\emph{Step 4: the limiting entire function.} Set $c_s=(\pi^2/3)^{1/3}$, so $\beta_1c_s=\pi^2$. With $\tilde w=c_sw$, shifting to the line $\Rp\tilde w=a>0$ gives the exact formula
\[
 F(z):=\beta_1^{-1}\Xi(-z/\beta_1)
 =\frac1{2\pi}\int_\R W((a+it)/c_s)
       \exp\bigl((a+it)^3/12-z(a+it)\bigr)\,dt .
\]
Between any two fixed positive vertical lines the horizontal segments vanish by Gaussian decay, uniformly for $z$ in compact sets; the same decay shows that $F$ is entire. Completing the square, with $z=x+iy$, gives
\[
 |F(z)|\le\frac{M_0}{\sqrt{\pi a}}
       \exp(a^3/12-ax+y^2/a).
\]
Write $p=\Rp\sqrt z$, $q=\operatorname{Im}\sqrt z$ (principal root),
and take $a=\max((1+|z|)^{-1},2p)$. If $a=2p>0$, the exponent
is $-\tf43\Rp z^{3/2}$. Otherwise $2p\le a=(1+|z|)^{-1}$, so
$|y|=2p|q|\le a\sqrt{|z|}$ and
$|\Rp z^{3/2}|=|p(p^2-3q^2)|\le3p|z|\le3/2$.
In this case $a^3/12\le1/12$, $a|x|\le1$, and
$y^2/a\le a|z|\le1$, whereas $e(z)\ge e^{-2}$. Since
$a^{-1/2}\le(1+|z|)^{1/2}$ in both cases,
$|F(z)|\le CM_0(1+|z|)^{1/2}e(z)$. Since $\Psi_{f,c_j}(u)=\beta_1^{-1}\Xi_{c_j}(-u/\beta_1)\to F(u)$ locally uniformly on $\R$ and $\int_{-\infty}^{\beta_1c_j^{2/3}/\pi^2}|\Psi_{f,c_j}(u)|\,du=M[f_{c_j}]$, $F$ is real entire and $\|F\|_1\le\liminf M[f_{c_j}]$ by Fatou's lemma. \qed

\section{Langer coordinate and real-axis transport}\label{app:langer}

Write $g_{\mathrm{tan}}(\zeta)=\log(\tan(\pi\zeta/2)/(\pi\zeta/2))$,
$\tilde S(\zeta)=\int_0^\zeta g_{\mathrm{tan}}(t)\,dt$,
$\PhiMel(\zeta;\xi)=\tilde S(\zeta)+\zeta\log(\pi^2\xi)$ and
$s(\xi)=-\log(\pi^2\xi)$. Following Langer's uniform turning-point
transformation~\cite{Olver1974} and its counterpart for integrals with
coalescing saddle points~\cite{CFU1957}, the estimates below turn the exact
Mellin inversion into the holomorphic local density used in
Section~\ref{sec:thresholds}.
\emph{The Langer chart and the envelope.} With the notation $g_{\mathrm{tan}}$, $\tilde S$, $\PhiMel$, $s$ of this subsection, let $\eta_{\mathrm D}(t):=\sum_{n\ge1}(-1)^{n-1}n^{-t}$ be the Dirichlet eta function ($\eta_{\mathrm D}(2)=\pi^2/12$ and $0<\eta_{\mathrm D}(2j+2)<1$, by the alternating-series bound). Put $h(z):=z\,(12g_{\mathrm{tan}}(z)/(\pi^2z^2))^{1/2}$, $V(z):=\tilde S(z)-zg_{\mathrm{tan}}(z)$, $\varrho:=0.035$, $q:=\varrho^2$, $\epsilon_h:=\frac6{\pi^2}\frac q{1-q}$, $\epsilon_E:=\frac{36}{5\pi^2}\frac q{1-q}$, $D:=\{|\xi-1/\pi^2|\le r_0\}$ with $0<r_0\le10^{-4}$, $w:=\pi^2\xi-1$, $w_0:=\pi^2r_0\le9.87\cdot10^{-4}$, $c_s:=(\pi^2/3)^{1/3}$ (so $\beta_1=\pi^2/c_s$), $\lambda:=\pi^2/(12c_s)=(\pi^2/24)^{2/3}$ and $\Wwin_c^2:=\tf12\beta_1r_0c^{2/3}$.

\begin{result}[the Langer chart on $D$]{Lemma}\label{gt:7.7b}\label{lem:langer-chart}
(0) For $|z|<1$: $g_{\mathrm{tan}}'(z)=\frac\pi{\sin\pi z}-\frac1z=2\sum_{j\ge0}\eta_{\mathrm D}(2j+2)z^{2j+1}$ and $g_{\mathrm{tan}}(z)=\sum_{j\ge0}\frac{\eta_{\mathrm D}(2j+2)}{j+1}z^{2j+2}$, all coefficients positive. Hence $\frac{12}{\pi^2}g_{\mathrm{tan}}(z)=z^2(1+\epsilon(z))$ with $\epsilon=\sum_{j\ge1}a_jz^{2j}$, $0<a_j\le\frac6{\pi^2}$, so $h$ is odd with real coefficients and $h'(0)=1$; and $\mathsf m(z)^3:=-\frac{18}{\pi^2}V(z)=z^3E(z)$ with $E(z)=\frac{36}{\pi^2}\sum_{j\ge0}\frac{\eta_{\mathrm D}(2j+2)}{2j+3}z^{2j}=1+\sum_{j\ge1}b_jz^{2j}$, $0<b_j\le\frac{36}{5\pi^2}$, and $\mathsf m:=zE^{1/3}$ is odd and real with $\mathsf m'(0)=1$. On $|z|\le\varrho$: $|\epsilon|\le\epsilon_h\le7.46\cdot10^{-4}$ and $|E-1|\le\epsilon_E\le8.95\cdot10^{-4}$.

For $\xi\in D$ let $s=s(\xi)=-\log(1+w)$, $w':=(2\sqrt3/\pi)\sqrt s$ (principal root; the cut $s\le0$ is $\xi\ge1/\pi^2$), and put $y:=\frac{\pi^2}{12}\mathsf m(\zeta_+)^2$, $\tu:=c^{2/3}c_s^{-1}y$. Then:
\begin{enumerate}
\item[(i)] For $\xi\in D$ off the cut, $\zeta_+:=h^{-1}(w')$ is the only root of $g_{\mathrm{tan}}(\zeta)=s$ with $|\zeta|<\varrho$ and $\Rp\zeta>0$; the roots of $g_{\mathrm{tan}}=s$ in $|\zeta|<\varrho$ are $\pm\zeta_+$ (coalescing to a double root at $s=0$), and $|\zeta_+|\le0.03467$. $\zeta_+$ is analytic on $D$ minus the cut, and $\zeta_+^2$ is analytic on $D$.
\item[(ii)] $|h'-1|\le1.2\cdot10^{-3}$ and $|\mathsf m'-1|\le9\cdot10^{-4}$ on $|z|\le\varrho$, so $h$ and $\mathsf m$ are univalent there. $\tu=c^{2/3}\lambda\,\mathsf m(\zeta_+)^2$ is analytic and injective on $D$, hence $d\tu/d\xi\ne0$ on $D$. It is the branch of $c^{2/3}[-\tf34\PhiMel(\zeta_+;\xi)]^{2/3}$ analytic on $D$; this is the principal branch for real $\xi<1/\pi^2$, but not on all of $D$, since the argument $3\arg\mathsf m(\zeta_+)$ of $-\tf34\PhiMel(\zeta_+;\xi)$, before reduction modulo $2\pi$, leaves $(-\pi,\pi)$ when $|\arg\mathsf m(\zeta_+)|>\pi/3$.
\item[(iii)] $|y+w|\le\theta|w|$ on $|w|\le w_0$, with $\theta:=1.9\cdot10^{-3}$. Hence $\tu(D)\supset\{|\tu|\le(1-\theta)\beta_1r_0c^{2/3}\}\supset\{|\tu|\le \Wwin_c^2\}$. On $|\tu|\le \Wwin_c^2$ moreover $|d\tu/d\xi|\ge0.99\,\beta_1c^{2/3}$ and $|\log\pi^2\xi|\le1.5\,c^{-2/3}|\tu|$.
\item[(iv)] $\tu$ is real on $D\cap\R$, strictly decreasing there, $\tu(1/\pi^2)=0$, and $\tu=\beta_1c^{2/3}(1/\pi^2-\xi)(1+O(\xi-1/\pi^2))$. Off the cut $\Rp\mathsf m(\zeta_+)>0$, $\mathsf m(\zeta_+)=(\tu/(c^{2/3}\lambda))^{1/2}$ (principal root), and $c\PhiMel(\zeta_+;\xi)=-\tf43\tu^{3/2}$ for $\tu\notin(-\infty,0]$. Explicitly $\zeta_+=(2\sqrt3/\pi)\sqrt s\,m_1(s)$ and $\tu=c^{2/3}(3/\pi^2)^{1/3}s\,n(s)$ with $m_1,n$ real-analytic on $|s|\le-\log(1-w_0)$, $m_1(0)=n(0)=1$.
\end{enumerate}
\end{result}
\begin{proof}
(0) The partial fractions $\frac\pi{\sin\pi z}=\frac1z+\sum_{n\ge1}\frac{(-1)^n2z}{z^2-n^2}$ give $g_{\mathrm{tan}}'(z)=2z\sum_{n\ge1}(-1)^{n-1}(n^2-z^2)^{-1}$; for $|z|<1$ expand $(n^2-z^2)^{-1}=\sum_jz^{2j}n^{-2j-2}$ and sum over $n$ first (absolute convergence), then integrate. $V'=-zg'$ and $zg'=2\sum_j\eta_{\mathrm D}(2j+2)z^{2j+2}$ give $E$; its $j=0$ coefficient is $\frac{36}{\pi^2}\cdot\frac{\pi^2}{12}\cdot\frac13=1$. The coefficient bounds give $|\epsilon|\le\frac6{\pi^2}\sum_{j\ge1}q^j$ and $|E-1|\le\frac{36}{5\pi^2}\sum_{j\ge1}q^j$ on $|z|\le\varrho$. We use repeatedly the \emph{binomial bound}: for $|x|<1$ and $0<\alpha<1$ the coefficients $\binom\alpha k(-1)^k$, $k\ge1$, are negative, so $|(1+x)^\alpha-1|\le1-(1-|x|)^\alpha$.

(i) $|s|\le-\log(1-|w|)\le s_{\max}:=-\log(1-w_0)\le9.875\cdot10^{-4}$, so $|w'|\le0.034650$. On $|\zeta|=\varrho$, $|h(\zeta)-\zeta|\le\varrho(1-\sqrt{1-\epsilon_h})=:\delta_h\le1.31\cdot10^{-5}$, and $|w'|+\delta_h<\varrho$; Rouch\'e (compare $h-w'$ with $\zeta-w'$) gives exactly one root of $h=w'$ in $|\zeta|<\varrho$, and likewise for $h=-w'$. Since $h^2=\frac{12}{\pi^2}g_{\mathrm{tan}}$, the roots of $g_{\mathrm{tan}}=s=\frac{\pi^2}{12}w'^2$ in the disc are exactly $\pm\zeta_+$ because $h$ is odd; at $s=0$ these coincide at zero, with multiplicity two since $h'(0)=1$. From $|h(\zeta)|\ge|\zeta|\sqrt{1-\epsilon_h}$, $|\zeta_+|\le|w'|/\sqrt{1-\epsilon_h}\le0.03467$. The same Rouch\'e count holds for every $|w'|<\varrho-\delta_h$, so $h^{-1}$ is analytic and odd there, with real coefficients; it maps $i\R$ to $i\R$, and $\Rp(h^{-1})'=\Rp h'/|h'|^2>0$ by (ii). For $\Rp w'>0$ integrating $(h^{-1})'$ along the horizontal segment from $i\Ipp w'$ to $w'$ gives $\Rp h^{-1}(w')>0$. As $h^{-1}(w)^2$ is even, it is an analytic function of $w^2=\frac{12}{\pi^2}s$ on $|s|<\frac{\pi^2}{12}(\varrho-\delta_h)^2$ (which is $\ge1.0067\cdot10^{-3}$), which contains $|s|\le s_{\max}$; so $\zeta_+^2$ is analytic on $D$.

(ii) $h'=(1+\epsilon)^{1/2}+\zeta\epsilon'/(2(1+\epsilon)^{1/2})$ with $|\zeta\epsilon'|\le\sum_j2ja_jq^j\le\frac{12}{\pi^2}\frac q{(1-q)^2}$, so $|h'-1|\le(1-\sqrt{1-\epsilon_h})+\frac{12q}{\pi^2(1-q)^2\,2\sqrt{1-\epsilon_h}}\le1.2\cdot10^{-3}$. Likewise $\mathsf m'=E^{1/3}+\zeta E'/(3E^{2/3})$ and $|\mathsf m'-1|\le(1-(1-\epsilon_E)^{1/3})+\frac{72q}{5\pi^2(1-q)^2\,3(1-\epsilon_E)^{2/3}}\le9\cdot10^{-4}$. So $\Rp h',\Rp\mathsf m'>0$ on the convex disc, and $\Rp\frac{\mathsf m(a)-\mathsf m(b)}{a-b}=\int_0^1\Rp\mathsf m'(b+t(a-b))\,dt>0$ for $a\ne b$ (Noshiro--Warschawski); the same for $h$. If $g_{\mathrm{tan}}(\zeta_+)=s$, then $\PhiMel(\zeta_+;\xi)=\tilde S(\zeta_+)-s\zeta_+=V(\zeta_+)$, and $-\tf34V=\frac{\pi^2}{24}\mathsf m^3$ with $\lambda^{3/2}=\pi^2/24$, which gives $\tu=c^{2/3}\lambda\mathsf m(\zeta_+)^2$. As $\mathsf m^2=\zeta^2E^{2/3}$ is an analytic function of $\zeta^2$, $\tu$ is analytic on $D$ by (i), and it does not depend on the choice of the root $\pm\zeta_+$. Injectivity: if $\tu(\xi_1)=\tu(\xi_2)$ with roots $\zeta_i$ of $g_{\mathrm{tan}}=s_i$ in the disc, then $\mathsf m(\zeta_1)=\pm\mathsf m(\zeta_2)=\mathsf m(\pm\zeta_2)$, so $\zeta_1=\pm\zeta_2$, so $s_1=g_{\mathrm{tan}}(\zeta_1)=g_{\mathrm{tan}}(\zeta_2)=s_2$ ($g_{\mathrm{tan}}$ even), and $\xi_1=\xi_2$ since $s$ is injective on $|w|<1$. An injective analytic function has nonvanishing derivative.

(iii) $y=\frac{\pi^2}{12}\zeta_+^2E^{2/3}$ and $s=\frac{\pi^2}{12}\zeta_+^2(1+\epsilon)$, so $y-s=\frac{\pi^2}{12}\zeta_+^2(E^{2/3}-1-\epsilon)$. With $\frac{\pi^2}{12}|\zeta_+|^2\le\frac{|s|}{1-\epsilon_h}$, $|s|\le\frac{|w|}{1-w_0}$ and $|s+w|\le\frac{|w|^2}{2(1-|w|)}$,
\begin{equation}|y+w|\le|y-s|+|s+w|\le|w|\Bigl[\frac{(1-(1-\epsilon_E)^{2/3})+\epsilon_h}{(1-\epsilon_h)(1-w_0)}+\frac{w_0}{2(1-w_0)}\Bigr]\le1.84\cdot10^{-3}|w|\le\theta|w|.\end{equation}
$Y(w):=y(\xi(w))$ is analytic on a neighbourhood of $|w|\le w_0$ by (i). For $|y_0|<(1-\theta)w_0$ and $|w|=w_0$, $|{-w}-y_0|>\theta w_0\ge|Y(w)+w|$, so by Rouch\'e $Y=y_0$ has exactly one solution in $|w|<w_0$; by compactness the image also contains $|y_0|\le(1-\theta)w_0$. Since $\tu=c^{2/3}c_s^{-1}y$ and $\beta_1=\pi^2/c_s$, $|\tu|\le \Wwin_c^2$ is $|y|\le w_0/2$. There $|w|\le|y|/(1-\theta)\le0.501w_0$, so the circle of radius $0.4w_0$ about $w$ lies in $|w'|\le0.91w_0$, where $|Y(w')+w'|\le0.91\theta w_0$; Cauchy's estimate gives $|Y'(w)+1|\le2.3\theta<0.005$, hence $|d\tu/d\xi|=c^{2/3}c_s^{-1}\pi^2|Y'(w)|\ge0.99\beta_1c^{2/3}$. Finally $|\log\pi^2\xi|=|s|\le\frac{|w|}{1-w_0}\le\frac{|y|}{(1-\theta)(1-w_0)}=\frac{c_s|\tu|}{(1-\theta)(1-w_0)c^{2/3}}\le1.5\,c^{-2/3}|\tu|$ ($c_s\simeq1.4873$).

(iv) For real $\xi$ with $s>0$, $\zeta_+>0$ and $\tu>0$; for $s<0$, $\zeta_+\in i\R$, $\mathsf m(\zeta_+)\in i\R$ and $\tu<0$. So $\tu$ is real, continuous and injective on $D\cap\R$, hence strictly monotone, and decreasing by these signs. $\mathsf m(i\R)\subset i\R$ and $\Rp\mathsf m'>0$ give, as in (i), $\Rp\mathsf m(\zeta)>0$ for $\Rp\zeta>0$; so $\mathsf m(\zeta_+)$ is the principal root of $\tu/(c^{2/3}\lambda)$ and $c\PhiMel(\zeta_+)=cV(\zeta_+)=-\tf43c\lambda^{3/2}\mathsf m^3=-\tf43\tu^{3/2}$. The expansion follows from $h^{-1}(w')=w'+O(w'^3)$, $E=1+O(\zeta^2)$, hence $y=s+O(s^2)=-w+O(w^2)$. For the explicit forms, $h^{-1}(w')=w'\varphi(w'^2)$ with $\varphi$ real-analytic, $\varphi(0)=1$ ($h^{-1}$ odd with real coefficients), so $m_1(s)=\varphi(\frac{12}{\pi^2}s)$; and $\tu=c^{2/3}c_s^{-1}\frac{\pi^2}{12}\zeta_+^2E(\zeta_+)^{2/3}=c^{2/3}c_s^{-1}s\,m_1(s)^2E^{2/3}$, with $E$ even, so $n=m_1^2E^{2/3}$.
\end{proof}

\paragraph{Certificate-free rational check of the Langer constants.}
For completeness, all decimal margins in \ref{gt:7.7b}
follow from rational comparisons; no interval subdivision or
numerical root enclosure is needed.  Use
$9869/1000<\pi^2<987/100$ (for example from the
classical rational bounds on $\pi$), $q=(7/200)^2=49/40000$,
and $w_0\le\pi^2/10^4<987/10^6$.  The geometric series in
part~(0) give
\begin{equation}
  \epsilon_h\le\frac6{9869/1000}\frac{49}{39951}
      <0.000746,\qquad
  \epsilon_E\le\frac{36}{5(9869/1000)}
       \frac{49}{39951}<0.000895.
\end{equation}
Since $-\log(1-t)\le t+t^2/(2(1-t))$ for $0\le t<1$,
\begin{equation}
 |w'|^2=\frac{12}{\pi^2}|s|
 \le\frac{12}{10^4}
       \left(1+\frac{987/10^6}{2(1-987/10^6)}\right)
 <(0.034650)^2.
\end{equation}
The identity $1-\sqrt{1-t}=t/(1+\sqrt{1-t})$
and $\sqrt{1-t}\ge1-t$ imply
\begin{equation}
 \delta_h\le\frac{7}{200}\frac{\epsilon_h}{2-\epsilon_h}
       <0.0000131,\qquad
 |\zeta_+|\le0.034650
       \left(1+\frac{\epsilon_h}{2(1-\epsilon_h)}\right)
       <0.03467.
\end{equation}
Thus $|w'|+\delta_h<0.035$, as required for
Rouch\'e's theorem.  Differentiating the two convergent
power series and using the same bounds gives
\begin{equation}
 \begin{split}
 |h'-1|&\le\frac{\epsilon_h}{2-\epsilon_h}
       +\frac6{\pi^2}\frac{q}{(1-q)^2(1-\epsilon_h)}
       <0.001121<0.0012,\\
 |\mathsf m'-1|&\le\frac{\epsilon_E}{3(1-\epsilon_E)}
       +\frac{24}{5\pi^2}
        \frac{q}{(1-q)^2(1-\epsilon_E)}
       <0.000897<0.0009.
 \end{split}
\end{equation}
For the distortion in part~(iii), the mean-value bound
$1-(1-t)^{2/3}\le 2t/[3(1-t)]$ yields
\begin{equation}
 \frac{\frac{2\epsilon_E}{3(1-\epsilon_E)}+\epsilon_h}
      {(1-\epsilon_h)(1-w_0)}
 +\frac{w_0}{2(1-w_0)}
 <0.00184<\theta=0.0019.
\end{equation}
The Cauchy estimate there then gives
$|Y'(w)+1|\le2.3\theta<0.005$, hence
$|d\tilde u/d\xi|\ge0.99\beta_1c^{2/3}$.
Finally $c_s=(\pi^2/3)^{1/3}<1.488$ and
$1.488/[(1-\theta)(1-987/10^6)]<1.5$, proving the
remaining logarithm bound.  Every displayed comparison
reduces to arithmetic of the preceding rational bounds
(and positive powers).

\emph{Two elementary analytic inequalities.} With $\zeta=\sigma+i\tau$:
\begin{itemize}
\item[(V)] $\Rp g_{\mathrm{tan}}'(\sigma+i\tau)\ge\frac{\pi^2}{12}\sigma$ for $\sigma\in(0,0.04]$ and $|\tau|\le\tf13$. \emph{Proof:} By partial fractions (\ref{gt:7.7b}(0)), $\Rp g_{\mathrm{tan}}'(\sigma+i\tau)/\sigma=2\sum_{n\ge1}(-1)^{n-1}t_n$ with $t_n=(n^2-a)/((n^2+b)^2+d)$, where $a:=\sigma^2+\tau^2\le\frac1{625}+\frac19<\frac18$, $b:=\tau^2-\sigma^2\in[-\frac1{625},\frac19]$, and $d:=4\sigma^2\tau^2\le\frac4{5625}$. As a function of $u=n^2\ge1$, $t(u)=(u-a)/((u+b)^2+d)$ has numerator of $t'(u)$ equal to $-(u-a)^2+(a+b)^2+d=-(u-a)^2+4\tau^2a\le-(1-\frac18)^2+\frac49\cdot\frac18<0$, so $t_n$ is strictly positive and strictly decreasing for $n\ge1$. By Leibniz's alternating-series bound, $\Rp g_{\mathrm{tan}}'/\sigma\ge2(t_1-t_2)$. On the box, $t_1\ge\frac{1-1/625-1/9}{(1+1/9)^2+4/5625}=\frac{44919}{62536}>0.7182$ and $t_2\le\frac{4}{(4-1/625)^2}<0.2503$, whence $2(t_1-t_2)>0.935>\frac56>\frac{\pi^2}{12}$ (since $\pi^2<10$).
\item[(C)] $\partial_\sigma\Rp\PhiMel(\sigma\pm i/3;\xi)=\Rp g_{\mathrm{tan}}(\sigma\pm i/3)+\log|\pi^2\xi|\le -0.07$ for $\sigma\in[0,0.1]$ and all $\xi\in D$, complex included (as $\Rp(\zeta\log\pi^2\xi)=\sigma\log|\pi^2\xi|-\tau\arg\pi^2\xi$, only $|\pi^2\xi|\le1+w_0$ enters). \emph{Proof:} By \ref{gt:7.7b}(0), $g_{\mathrm{tan}}(\zeta)=\sum_{j\ge0}\frac{\eta_{\mathrm D}(2j+2)}{j+1}\zeta^{2j+2}$ with $\eta_{\mathrm D}(2)=\frac{\pi^2}{12}$ and $0<\eta_{\mathrm D}(2j+2)<1$. At $\zeta=\sigma\pm i/3$ ($\sigma\in[0,0.1]$): $|\zeta|^2=\sigma^2+\frac19\le\frac{109}{900}$, $\Rp(\zeta^2)=\sigma^2-\frac19\le-\frac{91}{900}$, and $\Rp(\zeta^4)=\sigma^2(\sigma^2-\frac23)+\frac1{81}\le\frac1{81}$. Hence
\begin{equation}
\begin{aligned}
&\Rp g_{\mathrm{tan}}(\sigma\pm\tfrac i3)+\log|\pi^2\xi|\le-\frac{\pi^2}{12}\cdot\frac{91}{900}+\frac1{162}+\frac13\frac{(109/900)^3}{1-109/900}+\pi^2\cdot10^{-4}\\&<-0.0830+0.0062+0.0007+0.0010=-0.0751<-0.07.
\end{aligned}
\end{equation}
\end{itemize}

\begin{result}[local density and the envelope \eqref{e71}]{Lemma}\label{gt:7.7c}\label{lem:langer-density}
Let $\vep=\pm1$, $f\in\gA_c^\vep$ with $M[f]=1$, $c\ge2$, $0<r_0\le10^{-4}$, $\sigma_*:=\tf1{10}$. Put $\mathsf J_\xi(\zeta):=(1-\zeta)^{-1/2}e^{B_c(\zeta)}e^{c\PhiMel(\zeta;\xi)}\widetilde W_c(\zeta)$ with $\widetilde W_c(\zeta)=e^{-c\mathcal H(\zeta)}\Mt_f(c(1-\zeta))$, and define, for every $c\ge2$, $(f\rho_0)_{\mathrm{loc}}(c\xi):=(2\pi\xi)^{-1}\int_{|\tau|\le1/3}\mathsf J_\xi(\sigma_*+i\tau)\,d\tau$ and $\tPs(\tu):=-c\,\xi'(\tu)(f\rho_0)_{\mathrm{loc}}(c\xi(\tu))$. If moreover $c>10$ and $\xi>0$ is real, then $\mathsf J_\xi(\sigma_*+i\cdot)\in L^1(\R)$ (the Phragm\'en--Lindel\"of bound $|\mathsf J_\xi(\sigma_*+i\tau)|\le C(1+|\tau|)^{-c\sigma_*}$ of the proof of \ref{lem:radial-compactness}, with $c\sigma_*>1$), and \ref{mat:T2} (eq.~\eqref{e32}) gives, for real $\xi>0$, $(f\rho_0)(c\xi)=(2\pi\xi)^{-1}\int_\R \mathsf J_\xi(\sigma_*+i\tau)\,d\tau$, of which $(f\rho_0)_{\mathrm{loc}}$ is the piece $|\tau|\le\tf13$. (For $c\sigma_*\le1$ this full-line form can fail: $\mathsf J_\xi(\sigma_*+i\cdot)$ need not be integrable. Parts (a)--(c) use only the compact integral and hold for every $c\ge2$.)
\begin{enumerate}
\item[(a)] $(f\rho_0)_{\mathrm{loc}}(c\xi)$ is holomorphic in $\xi\in D$, and $\tPs$ is holomorphic on $|\tu|\le \Wwin_c^2$, real on $\R$, with $c|\xi'(\tu)|\le1.011\,c^{1/3}/\beta_1$ there.
\item[(b)] For $\xi\in D$ off the cut, with $\zeta_+=\sigma_++i\tau_+$: $\Rp\PhiMel(\sigma_++i\tau;\xi)\le\Rp\PhiMel(\zeta_+;\xi)-\frac{\pi^2}{24}\sigma_+(\tau-\tau_+)^2$ for $|\tau|\le\tf13$; in particular $\Rp\PhiMel(\sigma_+\pm\tf i3;\xi)\le\Rp\PhiMel(\zeta_+;\xi)-0.0366\,\sigma_+$.
\item[(c)] There is an absolute $C_0$ (independent of $c$, $f$ and $\vep$) such that
\begin{equation}
|\tPs(\tu)|\le C_0\,e(\tu)\,(\Rm\sqrt{\tu})^{-1/2}\qquad\text{on }|\tu|\le \Wwin_c^2,\ \text{off the cut }\tu\le 0,\label{e71}
\end{equation}
where $e(u)=\exp(-\frac43\operatorname{Re}u^{3/2})$ is the Airy weight of Appendix~\ref{app:airy}.
\end{enumerate}
\end{result}
\begin{proof}
(a) The local integral is over a compact segment of a function analytic in $\xi\in D$ ($\log\pi^2\xi$ is analytic there), so it is holomorphic. By \ref{gt:7.7b}(ii)--(iii), $\xi(\tu)$ is holomorphic on $|\tu|\le \Wwin_c^2$, and $c|\xi'(\tu)|\le c^{1/3}/(0.99\beta_1)\le1.011c^{1/3}/\beta_1$. For real $\xi$, $\mathsf J_\xi(\sigma_*-i\tau)=\overline{\mathsf J_\xi(\sigma_*+i\tau)}$ ($f$ is real), so $(f\rho_0)_{\mathrm{loc}}$ is real, and $\tu$ is real exactly on $D\cap\R$ (\ref{gt:7.7b}(iv)).

(b) $|\tau_+|\le|\zeta_+|\le0.03467$ and $0<\sigma_+\le0.03467\le0.04$ (\ref{gt:7.7b}(i)). Let $\varphi(\tau):=\Rp\PhiMel(\sigma_++i\tau;\xi)$. Then $\varphi'(\tau)=-\Ipp\PhiMel'(\sigma_++i\tau)=-\Ipp(g_{\mathrm{tan}}(\sigma_++i\tau)-s)$ vanishes at $\tau_+$, and $\varphi''=-\Rp g_{\mathrm{tan}}'(\sigma_++i\tau)\le-\frac{\pi^2}{12}\sigma_+$ by (V) ($\PhiMel''=g_{\mathrm{tan}}'$ does not depend on $\xi$). Taylor's formula gives the bound, and at $\tau=\pm\tf13$, $\frac{\pi^2}{24}(\tf13-0.03467)^2>0.0366$ (using the rational lower bound for $\pi^2$ above).

(c) \emph{Contour.} $\mathsf J_\xi$ is holomorphic on the closed rectangle $\sigma_+\le\Rp\zeta\le\sigma_*$, $|\Ipp\zeta|\le\tf13$ ($g_{\mathrm{tan}}$ is analytic on $|\zeta|<1$, $\widetilde W_c$ on the open strip, and $\sigma_+>0$ off the cut), so the local integral equals the integral over $\Rp\zeta=\sigma_+$, $|\tau|\le\tf13$, plus two horizontal connectors at $\tau=\pm\tf13$. On the rectangle $|(1-\zeta)^{-1/2}|\le1.06$, $|e^{B_c}|\le e^{0.2/c}$ (\ref{mat:T1}(b)) and $|\widetilde W_c|\le e^{1/(6c)}|1+\zeta|^{1/2}\le1.08\,e^{1/(6c)}\le2$ (\ref{gt:7.4}(2), which holds for either sign). By \ref{gt:7.7b}(iv), $e^{c\Rp\PhiMel(\zeta_+;\xi)}=e(\tu)$.
\emph{Vertical segment.} By (b), $\int_{|\tau|\le1/3}e^{c\Rp\PhiMel(\sigma_++i\tau)}d\tau\le e(\tu)\int_\R e^{-\frac{\pi^2}{24}c\sigma_+(\tau-\tau_+)^2}d\tau=(24/\pi)^{1/2}(c\sigma_+)^{-1/2}e(\tu)$.
\emph{Connectors.} By (b) and (C), $c\Rp\PhiMel(\sigma\pm\tf i3)\le c\Rp\PhiMel(\zeta_+)-0.0366c\sigma_+-0.07c(\sigma-\sigma_+)$ for $\sigma\in[\sigma_+,\sigma_*]$, so each connector is $\le e(\tu)e^{-0.0366c\sigma_+}/(0.07c)\le C(c\sigma_+)^{-1/2}e(\tu)$.
\emph{Size of $\sigma_+$.} $\mathsf m$ is odd and real, so $\Rp\mathsf m(i\tau_+)=0$ and $\Rp\mathsf m(\zeta_+)=\int_0^{\sigma_+}\Rp\mathsf m'(x+i\tau_+)\,dx\le1.001\,\sigma_+$ (\ref{gt:7.7b}(ii)). By \ref{gt:7.7b}(iv), $\Rp\mathsf m(\zeta_+)=c^{-1/3}\lambda^{-1/2}\Rm\sqrt{\tu}$, hence $(c\sigma_+)^{-1/2}\le1.001^{1/2}\lambda^{1/4}c^{-1/3}(\Rm\sqrt{\tu})^{-1/2}$.
\emph{Assembly.} With (a) and $1/(2\pi|\xi|)\le\pi/(2(1-w_0))\le1.58$, $|\tPs(\tu)|\le1.011\beta_1^{-1}c^{1/3}\cdot1.58\cdot1.06\,e^{0.2/c}\cdot2\cdot C(c\sigma_+)^{-1/2}e(\tu)\le C_0e(\tu)(\Rm\sqrt{\tu})^{-1/2}$; nothing here depends on $f$ or $\vep$ beyond $M[f]=1$.
\end{proof}

\begin{result}[Langer-disc chart, envelope, transport, and effective $C^1$ stability]{Proposition}\label{gt:7.7p}\label{prop:langer-transport}
Let $\vep\in\{\pm1\}$, $r_0\in(0,10^{-4}]$, $D$, $\tu$, $\Wwin_c$ and $\tPs$ be as in \ref{gt:7.7b} and \ref{gt:7.7c}, and let $f_c\in\gA_c^\vep$ with $M[f_c]=1$ . Put $r_\oo:=Cc^{1/3}e^{-2\cdot 10^{-3}c}$. Then for $c\ge c_1$:
\begin{enumerate}
\item[(a)] \emph{(Envelope)} $\tPs$ satisfies \eqref{e71} on $|\tu|\le \Wwin_c^2$ off the cut (\ref{gt:7.7c}).
\item[(b)] \emph{(Pointwise transport)} $|\tPs(\tu)+c\,\xi'(\tu)(f_c\rho_0)(c\xi(\tu))|\le r_\oo$ for real $\tu\in[-\Wwin_c^2,\Wwin_c^2]$, so $\tPs\ge -r_\oo$ wherever $f_c\ge 0$.
\item[(c)] \emph{(Integrated transport)} $\int_{-R'}^{\Wwin_c^2}\tPs\,d\tu=\int_0^{\Delta(-R')}f_c\rho_0+O(ce^{-\kappa c})$ for $0\le R'\le \Wwin_c^2$, where $\Delta(-R'):=c\,\xi(-R')$ and $\kappa>0$ depends only on $r_0$ (Step~1 below).
\item[(d)] \emph{(Effective uniform $C^1$ stability across the cut)} For every $R_1\ge1$ there is an effective constant $C_1(R_1)$ (and threshold $c_A(R_1)$) such that every normalised $f_c\in\gA_c^\vep$ has $|\tPs'|\le C_1(R_1)$ on $\bar D(0,R_1)$ and $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\tPs|\le 1+O(ce^{-\kappa c})$. Moreover, the following $C^1$ convergence bounds are effective. For each
tolerance $\eta>0$, \ref{teb:quant_c1} supplies effective (compactness-free) thresholds
$c_1'(\eta,R_1)$ and $c_1'(\eta,A_1,R_{\mathrm{off}},R_1)$,
respectively, beyond which the $C^1$ error is at most $\eta$.
\begin{itemize}
\item for every one-level $\vep$-feasible violator ($\tx:=\tu(T_c/c)-a_1>0$), $\tx\le C_{\mathrm{log}}c^{-1/3}\log c$, $\tPs\to f_*/(2L_*)$ uniformly in $C^1(\bar D(0,R_1))$ with effective threshold, and $\tPs(a_1+\tx/2)\ge\Ai'(a_1)^2\tx/(8L_*)-r_\oo$;
\item for every fixed $A_1<|a_1|/\beta_1$ ($u_1:=z_1(\al)=-\beta_1A_1>a_1$, $z_2:=z_2(\al)\in(a_2,a_1)$) and $R_{\mathrm{off}}\ge0$, and every two-level $\vep$-feasible violator ($f_c(T_{1,c})\ge0$ with $T_{1,c}=c/\pi^2+A_1c^{1/3}+r_c$, $|r_c|\le R_{\mathrm{off}}$, $f_c\ge0$ on $[T_2,\oo)$, $\tx:=\tu(T_2/c)-z_2>0$), $\tx\le C_{\mathrm{log}}c^{-1/3}\log c$, $|\tu(T_{1,c}/c)-u_1|\le(\beta_1R_{\mathrm{off}}+1)c^{-1/3}$, $\tPs\to G_\al:=g_\al/\|g_\al\|_1$ uniformly in $C^1(\bar D(0,R_1))$ with effective threshold, $\tPs(z_2+\tx/2)\ge\kappa_\al\tx-r_\oo$ ($\kappa_\al:=|G_\al'(z_2)|/4$), and $\tPs'\ge\lambda_\al:=G_\al'(u_1)/2>0$ on $[u_1-\eta_0,u_1+\eta_0]$.
\end{itemize}
\end{enumerate}
Every constant and threshold in (a)--(c), and $C_1(R_1)$, $c_A(R_1)$ in (d), is effective: it comes from the explicit estimates (V), (C), (T) and Steps 0--2, and depends only on $r_0$ and on the absolute constants of the cited lemmas. The thresholds $c_1'$ and the convergence rates in the two itemised parts of (d) are inherited from \ref{teb:quant_c1}, the cases $(P,Q)=(1,0)$ and $(\cos\al,-\sin\al)$ of \ref{teb:quant_c1_hb}. They depend effectively on the tolerance $\eta$ and $R_1$ (in the second part also on $\al,A_1,R_{\mathrm{off}}$), on the data $b,C_0,\kappa,D_1$ and the rates $d_c=D_1c^{-1/3}$, $\eta_{\mathrm{tr}}=O(ce^{-\kappa c})$ supplied by Steps 1--2$'$, and, through \ref{teb:quant_c1_hb}, on the effective good-radius and non-vanishing constants of \ref{gt:1.0} and \ref{gt:1.0p} and the explicit error terms of DLMF 9.7. No numerical value of any of them is evaluated here.
\end{result}

\begin{proof}[Proof of \ref{gt:7.7p}.]
Normalise $M[f_c]=1$ and fix $\sigma_*=1/10$, $\rho_1=1/3$ and $r_0\in(0,10^{-4}]$ (\ref{gt:7.7b} and \ref{gt:7.7c} hold for every such $r_0$). Every step below is elementary and analytic (including (V), (C) above and (T) in Step 0).

\emph{Step 0 (local approximant).}
\begin{itemize}
\item Take $c_1>10$, so that $c\sigma_*>1$ and the inversion formula in \ref{lem:radial-compactness} converges absolutely on $\Rp\zeta=\sigma_*$ ($\zeta:=1-z/c$; \ref{gt:7.7c}), and large enough that the majorant of \ref{gt:7.4}(2) and \ref{mat:T3}(5) is integrable on $|\Ipp\zeta|\ge1/3$ ($c>140$ suffices). Split it into $|\Ipp\zeta|\le\rho_1$ and the rest. The first piece, $(f\rho_0)_{\mathrm{loc}}(c\xi)$ of \ref{gt:7.7c}, is holomorphic in $\xi$ on the disc $D=\{|\xi-1/\pi^2|\le r_0\}$.
\item \emph{Analytic tail bound \textup{(T)}.} By \ref{mat:T2}(1) and \ref{mat:T3}(5), for real $\xi\in D$, $\Upsilon(1-\sigma_*,\tau)+\sigma_*\log(2\pi\xi)=\Rp\tilde S(\sigma_*+i\tau)+\sigma_*\log(\pi^2\xi)$, and it decreases in $|\tau|$ by \ref{mat:T3}(5). Integrating \ref{gt:7.7b}(0) termwise gives $\tilde S(\zeta)=\sum_{j\ge0}\frac{\eta_{\mathrm D}(2j+2)}{(j+1)(2j+3)}\zeta^{2j+3}$. At $\zeta=\frac1{10}+\frac i3$: $|\zeta|^2=\frac{109}{900}$, $\Rp(\zeta^3)=\sigma_*^3-3\sigma_*\tau^2=-\frac{97}{3000}$, and $\Rp(\zeta^5)=\sigma_*^5-10\sigma_*^3\tau^2+5\sigma_*\tau^4<0.00508$, so
\begin{equation}
\begin{aligned}
&\Rp\tilde S(\tfrac1{10}+\tfrac i3)+\tfrac1{10}\log(\pi^2\xi)\le-\frac{\pi^2}{36}\cdot\frac{97}{3000}+\frac{0.00508}{10}+\frac1{21}\frac{(109/900)^{7/2}}{1-109/900}\\&\quad+\frac{\pi^2}{10}\cdot10^{-4}<-0.0082<-8\cdot10^{-3}.
\end{aligned}
\end{equation}
To integrate this bound over the unbounded tail, use monotonicity on $1/3\le|\tau|\le1$, and for $|\tau|\ge1$ integrate \ref{mat:T3}(4) starting at $1$. Thus
\[
 \Rp\PhiMel(\sigma_*+i\tau;\xi)\le
 -0.008-2\kappa_V\sigma_*\log_+|\tau|
 \qquad (|\tau|\ge1/3).
\]
The nonexponential factor of $\mathsf J_\xi$ is uniformly bounded on this line, by \ref{mat:T1}(b), \ref{gt:7.4}(2), and the bounded ratio $|1+\zeta|/|1-\zeta|$. Consequently the tail is bounded by
\[
 Ce^{-0.008c}\left(1+\int_1^\infty t^{-2c\kappa_V\sigma_*}\,dt\right)
 \le Ce^{-0.008c}
\]
for $2c\kappa_V\sigma_*\ge3/2$ (in particular $c\ge140$), uniformly in real $\xi\in D$. In particular the weaker bound $|(f\rho_0)_{\mathrm{tail}}(c\xi)|\le Ce^{-2\cdot10^{-3}c}$ holds as claimed.
\end{itemize}

\emph{Step 1 (Langer coordinate, envelope and transport).}
\begin{itemize}
\item \emph{Chart and envelope.} \ref{gt:7.7b} (for every $0<r_0\le10^{-4}$) gives the saddle $\zeta_+$ ($g_{\mathrm{tan}}(\zeta_+)=s$, $\Rp\zeta_+>0$ off the cut, $|\zeta_+|\le0.03467$) and the Langer coordinate $\tu=c^{2/3}\lambda\,\mathsf m(\zeta_+)^2=\beta_1c^{2/3}(1/\pi^2-\xi)(1+O(|\xi-1/\pi^2|))$, analytic and univalent on $D$, real-decreasing on $\R$, with $c\PhiMel(\zeta_+)=-\tf43\tu^{3/2}$ and image containing $|\tu|\le \Wwin_c^2:=\tf12\beta_1r_0c^{2/3}$. \ref{gt:7.7c} gives $\tPs$, holomorphic on $|\tu|\le \Wwin_c^2$ and real on $\R$, with the envelope \eqref{e71} (part (a)); its factor $(\Rm\sqrt{\tu})^{-1/2}$ is integrable across the cut, it has edge-loss exponent $0$, and its constant $C_0$ does not depend on $c$.
\item \emph{Transport.} For real $\tu\in[-\Wwin_c^2,\Wwin_c^2]$, $\xi(\tu)$ is real (\ref{gt:7.7b}(iii)--(iv)), so Step 0 and $c|\xi'|\le1.011c^{1/3}/\beta_1$ give $|\tPs(\tu)+c\,\xi'(\tu)(f\rho_0)(c\xi(\tu))|\le r_\oo:=Cc^{1/3}e^{-2\cdot10^{-3}c}$, which is (b). Integrating over $[-R',\Wwin_c^2]$ and substituting $\Delta=c\xi(\tu)$ (decreasing in $\tu$), $\int_{-R'}^{\Wwin_c^2}\tPs\,d\tu=\int_{\Delta(\Wwin_c^2)}^{\Delta(-R')}f\rho_0\,d\Delta+O(\Wwin_c^2r_\oo)$. At $\tu=\Wwin_c^2$ one has $y=w_0/2$, and $|y+w|\le\theta|w|$ gives $1/\pi^2-\xi\ge r_0/(2(1+\theta))$, so $\Delta(\Wwin_c^2)\le c/\pi^2-0.49\,r_0c$ and \ref{lem:radial-compactness} gives $\int_0^{\Delta(\Wwin_c^2)}|f|\rho_0\le C\bigl(e^{-5(0.49\,r_0)^{3/2}c}+e^{-\kappa_0c}\bigr)$, with $\kappa_0$ the constant of that lemma; this is $O(e^{-\kappa c})$ with $\kappa:=\min(\kappa_0,5(0.49\,r_0)^{3/2})$. This is (c), the integral $\int_{\tu\ge-R'}$ being over $[-R',\Wwin_c^2]$.
\end{itemize}

\emph{Step 2 (one-level effective $C^1$ stability and slope).}
\begin{itemize}
\item \emph{Uniform bound across the cut.} Let $R_1\ge1$ and $c\ge c_A(R_1)$. For every normalised $f_c\in\gA_c^{\vep}$ (either sign), $|\tPs(\tu)|\le 3e^{1.5R_1+1.37R_1^2}$ on $|\tu|\le R_1$, cut included. (\ref{lem:radial-compactness} treats real $s$ only, so the complex-disc bound is proved here from the local piece alone.) \emph{Contour.} The integrand of $(f\rho_0)_{\mathrm{loc}}$ is holomorphic on $c^{-1/3}\le\Rp\zeta\le\sigma_*$, $|\Ipp\zeta|\le\tf13$, so the integral on $\Rp\zeta=\sigma_*$ equals the integral on $\Rp\zeta=c^{-1/3}$ plus two horizontal connectors; on this rectangle $|(1-\zeta)^{-1/2}|\le1.06$, $|e^{B_c}|\le e^{0.2/c}$ (\ref{mat:T1}(b)) and $|\widetilde W_c|\le1.1$ (\ref{gt:7.4}(2), either sign). \emph{The point.} For $|\tu|\le R_1$ \ref{gt:7.7b}(iii) gives $|\log\pi^2\xi|\le1.5\,c^{-2/3}R_1$. \emph{Vertical line.} With $\varphi(\tau):=\Rp\PhiMel(c^{-1/3}+i\tau;\xi)$: $\varphi'(0)=-\Ipp\log\pi^2\xi$, and $\varphi''\le-\frac{\pi^2}{12}c^{-1/3}$ on $|\tau|\le\tf13$ by (V) ($\sigma\le0.04$, i.e.\ $c\ge15625$), so $\varphi(\tau)\le\varphi(0)+|\tau|\,|\Ipp\log\pi^2\xi|-\frac{\pi^2}{24}c^{-1/3}\tau^2$. Also $c\varphi(0)\le0.3+1.5R_1$, because $g_{\mathrm{tan}}(x)\le\frac{\pi^2}{12}x^2/(1-x^2)$ on $(0,1)$ and $c\,c^{-1/3}c^{-2/3}=1$. With $\tau=c^{-1/3}v$, $\int e^{c\varphi}d\tau\le c^{-1/3}e^{0.3+1.5R_1}\int e^{1.5R_1|v|-\frac{\pi^2}{24}v^2}dv\le5.53\,c^{-1/3}e^{0.3+1.5R_1+1.368R_1^2}$. \emph{Connectors.} At $\tau=\pm\tf13$, $c\varphi\le0.3+1.5R_1+0.5c^{1/3}R_1-\frac{\pi^2}{216}c^{2/3}\le-c^{2/3}/30$ for $c\ge c_A(R_1)$, and along the connector $\partial_\sigma\Rp\PhiMel\le-0.07$ by (C), which holds for all complex $\xi\in D$, so the connectors are $O(e^{-c^{2/3}/30})$. \emph{Assembly.} With $c|\xi'(\tu)|\le1.011\,c^{1/3}/\beta_1$ (\ref{gt:7.7c}(a)) and $1/(2\pi|\xi|)\le\pi/(2(1-w_0))<1.58$ on all of $D$ one gets the stated bound. Cauchy's estimate on circles of radius $1$ gives $|\tPs'|\le3e^{1.5R_1+1.37R_1^2}$ on $|\tu|\le R_1-1$; applying the bound with radius $R_1+1$ gives the claimed derivative estimate on the closed disc of radius $R_1$. With $R_1=4.4$ in the value bound this covers $[a_1-1,a_1+1]\subset\{|\tu|\le3.34\}$.
\item \emph{Quantitative stability without compactness.} For any normalised one-level $\vep$-feasible violator ($\tu_1:=\tu(T_c/c)=a_1+\tx$, $\tx>0$), Step 1 and the previous item verify hypotheses \ref{teb:Q1} (type~\textup{(I)}) and \ref{teb:Q2} of \ref{teb:quant_c1} at $\al=0$: $\tPs\ge-r_\oo$ on $[-\Wwin_c^2,\tu_1]$ by (b); $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\tPs|\le\int|f_c|\rho_0+2\Wwin_c^2r_\oo=1+O(c e^{-\kappa c})$; $\int_{\tu_1}^{\Wwin_c^2}(\tPs)_-\ge\int_{\Delta(\Wwin_c^2)}^{T_c}(f_c)_-\rho_0-2\Wwin_c^2r_\oo\ge\frac12-O(ce^{-\kappa c})$ (using $\int_0^{T_c}(f_c)_-\rho_0\ge\frac12$ and \ref{lem:radial-compactness} for $\int_0^{\Delta(\Wwin_c^2)}|f_c|\rho_0$); and for $-R'<\tu_1$, $\int_{-R'}^{\Wwin_c^2}\tPs=\int_0^{\Delta(-R')}f_c\rho_0+O(ce^{-\kappa c})\le\int_0^\oo f_c\rho_0+O(ce^{-\kappa c})\le O(ce^{-\kappa c})$ by (c) and $f_c\ge0$ on $[\Delta(-R'),\oo)\subset[T_c,\oo)$. \ref{teb:quant_c1}(1)--(2) immediately gives effective uniform $C^1(\bar D(0,R_1))$ convergence $\tPs\to f_*/(2L_*)$, $\tx\le C_{\mathrm{log}}c^{-1/3}\log c$, and $\tPs(a_1+\tx/2)\ge\Ai'(a_1)^2\tx/(8L_*)-r_\oo$, with no compactness argument.
\end{itemize}

\emph{Step 2$'$ (two-level effective $C^1$ stability and slopes, with offset $|r_c|\le R_{\mathrm{off}}$).} Fix $A_1<|a_1|/\beta_1$ and $R_{\mathrm{off}}\ge0$, put $u_1:=z_1(\al)=-\beta_1A_1>a_1$, $z_2:=z_2(\al)\in(a_2,a_1)$, $T_{1,c}:=c/\pi^2+A_1c^{1/3}+r_c$ ($|r_c|\le R_{\mathrm{off}}$), $\tu_{1,c}:=\tu(T_{1,c}/c)=u_1-\beta_1r_cc^{-1/3}+O_{A_1,R_{\mathrm{off}}}(c^{-2/3})$ (so $|\tu_{1,c}-u_1|\le(\beta_1R_{\mathrm{off}}+1)c^{-1/3}$ for effective large $c$, by \ref{gt:7.7b}(iii)--(iv)), and $\tu_{2,c}:=\tu(T_2/c)=z_2+\tx$ with $\tx>0$ for a violator ($f_c\in\gA_c^\vep$, $M[f_c]=1$, $\vep f_c(0)\le0$, $f_c(T_{1,c})\ge0$, $f_c\ge0$ on $[T_2,\oo)$). Pointwise transport (b) gives $\tPs(\tu_{1,c})\ge-r_\oo$; every remaining condition of \ref{teb:Q1}--\ref{teb:Q2} holds exactly as in Step 2 (with $D_1=\beta_1R_{\mathrm{off}}+1$). Applying \ref{teb:quant_c1}(1)--(2) at $\al\ne0$ yields effective uniform $C^1(\bar D(0,R_1))$ convergence $\tPs\to G_\al$, $\tx\le C_{\mathrm{log}}c^{-1/3}\log c$, $\tPs(z_2+\tx/2)\ge\kappa_\al\tx-r_\oo$ ($\kappa_\al:=|G_\al'(z_2)|/4$), and $\tPs'\ge\lambda_\al:=G_\al'(u_1)/2>0$ on $[u_1-\eta_0,u_1+\eta_0]$, with no compactness argument.
\end{proof}

\subsection{Boundary values and angular estimates}
\begin{result}[Langer coordinate and angle comparability]{Lemma}\label{u1cl:langer}
For the Langer chart of \ref{gt:7.7b} put $\kappa_\zeta=2/c_s$, $c_s=(\pi^2/3)^{1/3}$. For $|\tilde u|\le \Wwin_c^2$, $\ulIm\tilde u\ge 0$, $\tilde u\notin(-\infty,0]$:
\begin{equation}\zeta_+=\kappa_\zeta c^{-1/3}\sqrt{\tilde u}\;q(\tilde uc^{-2/3}),\end{equation}
with $q$ analytic, with real Taylor coefficients, $q(0)=1$ and $|q(w)-1|\le C_q|w|$ on $|w|\le\tfrac12\beta_1r_0$. For $\tilde u=a'^2e^{i(\pi-2\varphi')}$ ($a'=|\tilde u|^{1/2}$, $\varphi'\in(0,\pi/2]$):
\begin{equation}|\zeta_+|=\kappa_\zeta c^{-1/3}a'(1+\delta_1),\qquad\ulRe\zeta_+=\kappa_\zeta c^{-1/3}a'\sin\varphi'\,(1+\delta_2),\qquad|\delta_1|,|\delta_2|\le10^{-3};\end{equation}
the first also holds on the band, with $a'=\tilde v^{1/2}$. On the band $\tilde u=-\tilde v<0$ (limit from $\ulIm\tilde u>0$) one has $\zeta_+=i\tau_0$ with
\begin{equation}\tau_0=\kappa_\zeta c^{-1/3}\sqrt{\tilde v}\,q(-\tilde vc^{-2/3}),\qquad m(\tau_0)=\log(\pi^2\xi),\quad m(\tau):=\log\frac{\pi\tau/2}{\tanh(\pi\tau/2)}.\end{equation}
\end{result}
\begin{proof}
\ref{gt:7.7b}(iv) ($g_{\mathrm{tan}}=\widetilde S_0'$) gives, with $s=-\log\pi^2\xi$, $\zeta_+=(2\sqrt3/\pi)\sqrt s\,m_1(s)$ and $\tilde u=c^{2/3}c_{\mathrm s}^{-1}s\,n(s)$, with $m_1,n$ real-analytic and $m_1(0)=n(0)=1$. By \ref{gt:7.7b}(iii) the chart maps $D$ onto a neighbourhood of $|\tilde u|\le \Wwin_c^2$, i.e.\ $s\mapsto w:=\tilde uc^{-2/3}=c_{\mathrm s}^{-1}s\,n(s)$ has an analytic inverse on $|w|\le\frac12\beta_1r_0$ (here $w$ is the $c$-free variable). Inverting gives $\zeta_+=\kappa_\zeta c^{-1/3}\sqrt{\tilde u}\,q(w)$ with $w=\tilde uc^{-2/3}$ and $q=m_1n^{-1/2}\circ s(w)$ analytic on $|w|\le\frac12\beta_1r_0$ with real coefficients ($m_1,n$ real-analytic), independent of $c$ and $r_0$; $q(0)=1$ gives $|q(w)-1|\le C_q|w|$ there.  The odd map $\mathsf m$ of \ref{gt:7.7b} satisfies $\mathsf m(\zeta_+)=\kappa_\zeta c^{-1/3}\sqrt{\tilde u}$ (principal root), so $|\mathsf m(\zeta_+)|=\kappa_\zeta c^{-1/3}a'$ and $\ulRe\mathsf m(\zeta_+)=\kappa_\zeta c^{-1/3}a'\sin\varphi'$. By \ref{gt:7.7b}(i)--(ii), $|\zeta_+|\le0.03467<0.035$ and $|\mathsf m'-1|\le9\cdot10^{-4}$ on $|z|\le0.035$. Integrating $\mathsf m'$ along $[0,\zeta_+]$ ($\mathsf m(0)=0$) gives $|\mathsf m(\zeta_+)-\zeta_+|\le9\cdot10^{-4}|\zeta_+|$; integrating along $[i\tau_+,\zeta_+]$ with $\ulRe\mathsf m(i\tau_+)=0$ ($\mathsf m$ odd and real) gives $(1-9\cdot10^{-4})\sigma_+\le\ulRe\mathsf m(\zeta_+)\le(1+9\cdot10^{-4})\sigma_+$. Hence $|\delta_1|,|\delta_2|\le9\cdot10^{-4}/(1-9\cdot10^{-4})\le10^{-3}$; on the band the first bound follows by continuity, and $g_{\mathrm{tan}}(i\tau_0)=-m(\tau_0)=s=-\log\pi^2\xi$.
\end{proof}

\begin{result}[edge representation and strip Poisson identity]{Lemma}\label{u1cl:rep}\label{lem:hankel-boundary}
Let $dm(\xi)=c(f\rho_0)(c\xi)\,d\xi$, $\zeta_0=\sigma_0+i\eta_0$ in the strip, and $\PhiPh(\tau;\xi):=\tau\log(\pi^2\xi)-\int_0^\tau m$. For $0\le\ulRe\zeta<1$,
\begin{equation}\label{u1cl:weighted-mellin}\widetilde W_c(\zeta)=(1-\zeta)^{1/2}e^{-B_c(\zeta)}e^{-c\widetilde S_0(\zeta)}\int_0^\infty(\pi^2\xi)^{-c\zeta}dm(\xi);\end{equation}
in particular $\widetilde W_c(i\tau)=a_0(\tau)\int_0^\infty e^{-ic\PhiPh(\tau;\xi)}\,dm(\xi)$ with $a_0(\tau):=(1-i\tau)^{1/2}e^{-B_c(i\tau)}$. Putting $H(\zeta):=c^{5/6}(\zeta(1-\zeta))^{5/2}e^{-\zeta(1-\zeta)}\widetilde W_c(\zeta)$, \ref{teb:kernel}(a) gives $H(\zeta_0)=\int_\R Q(\tau)H(i\tau)\,d\tau$ with $Q(\tau)=p(\tau-\eta_0)+\vep\,p_1(\tau+\eta_0)$.
\end{result}
\begin{proof}
By definition of $\widetilde M_f$, $\widetilde M_f(c(1-\zeta))=(2\pi)^{-c\zeta}\frac{\Gamma(c)}{\Gamma(c(1-\zeta))}\int(f\rho_0)(\Delta)\Delta^{-c\zeta}d\Delta$. Inverting \ref{mat:T2}(1) with $\Delta=c\xi$ yields $(2\pi)^{-c\zeta}\frac{\Gamma(c)}{\Gamma(c(1-\zeta))}\Delta^{-c\zeta}=e^{c\mathcal H(\zeta)}(1-\zeta)^{1/2}e^{-B_c(\zeta)}e^{-c\widetilde S_0(\zeta)}(\pi^2\xi)^{-c\zeta}$, and $e^{c\mathcal H}$ cancels in $\widetilde W_c$. At $\zeta=i\tau$, $\widetilde S_0(i\tau)=-i\int_0^\tau m$ (\ref{mat:T4}) gives $e^{-c\widetilde S_0(i\tau)}(\pi^2\xi)^{-ic\tau}=e^{-ic\PhiPh}$. By \ref{gt:7.4}, $H$ is bounded and continuous on $0\le\ulRe\zeta\le1$ with $H(1-\zeta)=\vep H(\zeta)$, so \ref{teb:kernel}(a) applies.
\end{proof}

\emergencystretch=4em
\section{Two-edge bootstrap: from local Airy stability to a bounded remainder}\label{teb:sec}

This appendix proves the analytic engine that turns the local Airy
picture into a bound at finite $c$. After the Langer change of
variable, a feasible test is represented by a function $\widetilde\Psi$,
holomorphic on the disc $|\tilde u|\le \Wwin_c^2=2b^2c^{2/3}$ and real
on the real axis. On the real axis $\widetilde\Psi$ is, to leading
order, the Airy extremal for the quadrature at hand (one Airy level,
two Clark levels, or a polynomial Hermite--Biehler configuration).
The sign constraint holds to the left of a cutoff, the
\emph{threshold} $\tilde u_T$, which need not be a sign change. The
test is a \emph{violator} if the threshold lies above the
corresponding Airy node $u_*$, at displacement $\tilde x=\tilde
u_T-u_*>0$. The bounded-remainder results need $K:=c^{1/3}\tilde x$
to stay bounded.
\ifdefined\cftHasPaperI
In this paper the tests are Hankel eigenfunctions, including the
negative projection of a Cohn--Elkies pair, and the engine gives the
lower half of the bounded remainder of \ref{thm:hb-thresholds}; its
use is in Section~\ref{sec:thresholds}.
\fi
\ifdefined\cftHasPaperII
In this paper the tests are crossing tests of the modular bootstrap, and the engine gives the bounded remainder in the central-charge expansion of the spinless gap; its use is outlined in Section~\ref{sec:mechanism}, and the verification of its hypotheses for the Virasoro and related problems is in the supplement~\cite{modular-supplement}.
\fi

The argument has four parts. (i) Local stability (\ref{teb:quant_c1} and \ref{teb:quant_c1_hb}) shows, from an a-priori envelope and the sign and mass data of the test, that $\widetilde\Psi$ converges in $C^1$ to the Airy extremal on compact sets, which fixes its slope at the first node. (ii) The bootstrap (\ref{teb:bootstrap}) evaluates the quadrature of Appendix~\ref{app:airy} on a large good circle for a contour shifted by $\ell$; it turns a bound $L$ on the envelope of $\widetilde\Psi$ near the circle into a bound $K=O(1+\log L)$ on the displacement. (iii) The Mellin band reduction (\ref{teb:mellin}), built on the Poisson representation by the two edges of the Mellin strip $0<\operatorname{Re}\zeta<1$ (\ref{teb:kernel}) and an oscillatory-integral lemma (\ref{teb:edge-osc}), shows that the envelope is bounded in terms of the band moments $B_1,B_2$ of the test. (iv) Together these close the loop: $L\le C(1+\log L)$ forces $L$, and then $K$, to be bounded (\ref{teb:mellin_o1}). All estimates apply to both signs of the strip reflection.

\subsection*{Local stability at the Airy nodes and the shifted-contour bootstrap}

The hypotheses on $\widetilde\Psi$ come in two groups. The first (hypothesis \ref{teb:Q1} below) is an a-priori envelope: $\widetilde\Psi$ is bounded by a multiple of the weight $e$ times a negative power of $\operatorname{Re}\sqrt u$ (the distance to the cut in the unfolded variable $u=-z^2$ of Appendix~\ref{app:airy}). Two forms occur in the applications, called type~(I) and type~(II); type~(II) allows an extra factor $e^{\upsilon_c\operatorname{Re}\sqrt u}$ with $\upsilon_c\to0$ and a different power of $|u|$, and is the form available for fixed-weight problems, with the bound near the cut now derived from either envelope. The second group (hypothesis \ref{teb:Q2}) is the real-axis information coming from the sign constraint and the normalization of the test: $\widetilde\Psi$ is nonnegative, up to an exponentially small error, to the left of the threshold, has total variation about $1$, and its negative part to the right of the threshold carries mass about $\tfrac12$.

Fix a level parameter: either \emph{one level} ($\alpha=0$, $\psi_0:=\Ai$, Airy nodes $z_n:=a_n$, weights $w_n^*:=\Ai'(a_n)^2$, threshold node $u_*:=a_1$, node gap $\delta_*:=a_1-a_2>0$, target extremal $G_0:=f_*/(2L_*)$ with $f_*(u):=\Ai(u)^2/(a_1-u)$ and $L_*:=\int_{a_1}^\infty\Ai^2/(u-a_1)=\frac12\|f_*\|_1$), or \emph{two levels} ($\alpha\in(-\pi/2,\pi/2]\setminus\{0\}$, $\psi_\alpha:=\cos\alpha\,\Ai-\sin\alpha\,\Ai'$, Clark nodes $z_n:=z_n(\alpha)$ of $\psi_\alpha$ from \ref{gt:1.0}, weights $w_n^*:=K(z_n,z_n)$, prescribed lobe node $u_1:=z_1(\alpha)>a_1$, threshold node $u_*:=z_2(\alpha)\in(a_2,a_1)$, node gap $\delta_*:=z_2(\alpha)-z_3(\alpha)>0$, target extremal $G_\alpha:=g_\alpha/\|g_\alpha\|_1$ with $g_\alpha(u):=\psi_\alpha(u)^2/((u-u_1)(u-z_2))$). The weight is $e(u)=\exp(-\tfrac43\operatorname{Re}u^{3/2})$ of Appendix~\ref{app:airy}, so that $|e(u)|=e(u)$ (the modulus is kept in formulas below for emphasis).

These two cases are the Hermite--Biehler pairs $(P,Q)=(1,0)$ and $(P,Q)=(\cos\alpha,-\sin\alpha)$ (with $m_0=1,2$), and the stability statement is proved once for all Hermite--Biehler pairs: \ref{teb:quant_c1_hb} below is the single proof, and \ref{teb:quant_c1} (Airy/Clark) and \ref{teb:quant_c1_near} (near-threshold tests) are its special cases. Fix real polynomials $P,Q$, not both zero, such that $Q+iP$ is a Hermite--Biehler polynomial (a nonzero constant or all roots in $\C_-$), and put $N:=P\Ai+Q\Ai'$, $M:=P\Bi+Q\Bi'$, $D:=P(P+Q')-Q(P'+uQ)$, $p:=\deg P$, $q:=\deg Q$ ($\deg 0:=-\infty$), and $m_0:=\max(2p+1,2q+2)\ge 1$. Let $t_1>t_2>\cdots$ be the real, simple zeros of $N$, with weights $w_n^*:=N'(t_n)^2/D(t_n)>0$ and good-circle contour bound $|P_{N,R}(H)-I_R(H)|\le C_N\oint_{|u|=R}|H|/|e|\,|du|$ from \ref{gt:1.0p} and \ref{gt:1.0pp}, and put $u_*:=t_{m_0}\le a_1<0$ (\ref{ap:thmB}), $\delta_*:=t_{m_0}-t_{m_0+1}>0$, $p_N(z):=\prod_{j=1}^{m_0}(t_j-z)$, $h_N(z):=N(z)^2/p_N(z)$ (the profile $G_N$ of \eqref{eq:hb-profile}), and $\overline G_N:=h_N/\|h_N\|_1$ (the $L^1$-normalized target extremal). For $(1,0)$: $N=\Ai$, $m_0=1$, $t_n=a_n$, and $\overline G_N=G_0$ above, since $f_*=h_N$. For $(\cos\alpha,-\sin\alpha)$: $N=\psi_\alpha$, $m_0=2$, $t_n=z_n(\alpha)$, $t_1=u_1$, $t_2=u_*$ and $\overline G_N=G_\alpha$; the weights agree, since at a zero $t$ of $N$ one has $N'(t)=sD(t)$ and $s^2D(t)=K(t,t)$ for some $s\ne0$ (proof of \ref{gt:1.0pp}(1)).

\begin{result}[quantitative Hermite--Biehler $C^1$ stability without compactness in $c$]{Proposition}\label{teb:quant_c1_hb}\label{prop:hb-local-stability}
Let $(P,Q)$, $N$, $m_0$, $t_j$, $w_n^*$, $u_*=t_{m_0}$, $\delta_*$, $\overline G_N$ be as above. Fix $b,C_0,\kappa>0$ and let $d_c\ge0$ tend to zero (for fixed offsets take $d_c=\max(D_1,K_1)c^{-1/3}$, with fixed $D_1,K_1\ge0$). Consider any family of functions $\widetilde\Psi$ indexed by $c\ge c_0$, holomorphic on $|u|\le \Wwin_c^2:=2b^2c^{2/3}$ and real on $\R$, with a threshold $\tilde u_T\ge t_{m_0}-d_c$ in the real chart (a \emph{violator} if $\tilde x:=\tilde u_T-t_{m_0}>0$), satisfying:
\begin{enumerate}
\tagitem{teb:Q1}{(Q1)} \emph{(A-priori envelope.)} On $|u|\le \Wwin_c^2$, $u\notin(-\infty,0]$, $\widetilde\Psi$ obeys either type~\textup{(I)} ($|\widetilde\Psi(u)|\le C_0|e(u)|(\operatorname{Re}\sqrt u)^{-1/2}$) or type~\textup{(II)} ($|\widetilde\Psi(u)|\le C_0|e(u)|e^{\upsilon_c\operatorname{Re}\sqrt u}|u|^{-1/2}(\operatorname{Re}\sqrt u)^{-1}$ with $0\le\upsilon_c\le C_0c^{-1/3}\log c$).
\tagitem{teb:Q2N}{(Q2$_N$)} \emph{(Real-axis transport, mass, and prescribed nodes.)} On $[-\Wwin_c^2,\Wwin_c^2]$, $\widetilde\Psi\ge-r_\infty$ on $[-\Wwin_c^2,\tilde u_T]$ with $0\le r_\infty\le C_0c^{1/3}e^{-\kappa c}$; $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\widetilde\Psi|\le 1+\eta_{\mathrm{tr}}$, $\int_{\tilde u_T}^{\Wwin_c^2}\widetilde\Psi_-\ge\frac12-\eta_{\mathrm{tr}}$, and $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\le\eta_{\mathrm{tr}}$ for all $0\le R'\le \Wwin_c^2$ with $-R'<\tilde u_T$, where $0\le\eta_{\mathrm{tr}}=o(1)$. Moreover, for each $1\le j\le m_0-1$ there is a point $\tilde u_{j,c}\in\R$ with $|\tilde u_{j,c}-t_j|\le d_c$ and $\widetilde\Psi(\tilde u_{j,c})\ge-r_\infty$.
\end{enumerate}
Put $\delta_c=\max(4\upsilon_c,40\pi\log \Wwin_c/\Wwin_c)$ (with $\upsilon_c=0$ in type~\textup{(I)}) and $E_c=\delta_c+d_c+\eta_{\mathrm{tr}}$. The multiplicative constants in (1)--(3) depend effectively only on $(C_0,P,Q)$ (and on $R_1$ in (1)); the parameters $b$ and $\kappa$ enter only the threshold ``$c$ large'' and $E_c$, and the thresholds additionally depend on the moduli of convergence of $d_c,\eta_{\mathrm{tr}}$. No compactness in $c$ is needed:
\begin{enumerate}
\item[\textup{(1)}] \emph{(Quantitative $C^1$ convergence.)} For every fixed $R_1\ge1$, $\|\widetilde\Psi-\overline G_N\|_{C^1(\bar D(0,R_1))}\le C(R_1)E_c^{1/6}$ for all sufficiently large $c$. The same rate holds in $L^1$ after extending the real-disc density by zero. In particular fixed offsets and exponentially small transport slack give $O_{R_1}(c^{-1/18}(\log c)^{1/6})$.
\item[\textup{(2)}] \emph{(Effective local $C^1$ stability and $\theta$-slope lower bound for violators.)} Put $\kappa_*:=|\overline G_N'(t_{m_0})|/4>0$ and $C_1:=1+\max_{1\le j\le m_0}\sup_{[t_j-1,t_j+1]}|\overline G_N'|$. There are effective $\eta_0=\eta_0(P,Q)\in(0,\min(\delta_*,\frac12)]$ and $c_1'$ such that every violator with $c\ge c_1'$ satisfies $\tilde x\le CE_c\le\eta_0$ for an effective $C$ (in particular $\tilde u_T\in[-|t_{m_0}|-1,0)$), $|\widetilde\Psi'|\le C_1$ on $\bigcup_{j=1}^{m_0}[t_j-1,t_j+1]$, $\widetilde\Psi'\le-2\kappa_*$ on $[t_{m_0},t_{m_0}+\eta_0]$, and, for every $\theta\in(0,1)$,
\begin{equation}
\widetilde\Psi(t_{m_0}+\theta\tilde x)\ \ge\ 2\kappa_*(1-\theta)\tilde x-r_\infty.
\end{equation}
\item[\textup{(3)}] \emph{(Slopes at the nodes, for every admissible threshold.)} With $\kappa_*,\eta_0,c_1'$ as in \textup{(2)}: for $c\ge c_1'$ and every threshold $\tilde u_T\ge t_{m_0}-d_c$ satisfying \ref{teb:Q2N} (violator or not), $|\widetilde\Psi'|\le1+\sup_{[t_j-1,t_j+1]}|\overline G_N'|$ on $[t_j-1,t_j+1]$ ($1\le j\le m_0$), $\widetilde\Psi'\le-2\kappa_*$ on $[t_{m_0}-\eta_0,t_{m_0}+\eta_0]$, and $(-1)^{m_0-j+1}\widetilde\Psi'\ge\lambda_j:=|\overline G_N'(t_j)|/2>0$ on $[t_j-\eta_0,t_j+\eta_0]$ ($1\le j<m_0$).
\end{enumerate}
\end{result}

\begin{proof}
Write $F=\widetilde\Psi$, $\Wwin=\Wwin_c$, $\delta=\delta_c$, $E_c=\epsilon$, $m=m_0$, $h=h_N$ and $\omega_j=1/w_j^*$. All constants may depend on the fixed data. The asymptotics of \ref{gt:1.0p} give $\omega_j\asymp X_j^{-1/2}$, $X_j=1+|t_j|$, $m-2\kappa_N=3/2$, where $\kappa_N=p-1/4$ for $p>q$ and $q+1/4$ otherwise. In particular $|h(-x)|\le C(1+x)^{-3/2}$ for $x\ge0$, and $h$ has exponential decay on the positive ray.

\emph{1. Shifted nodal bound.}
Both envelopes give $|F(u)|\le C(1+|u|)^{1/2}e(u)$ for $|u|\le \Wwin^2-1$ with $\upsilon_c\sqrt{|u|+1}\le1$. Indeed, take logarithmic subharmonic means on the disc of radius $\rho=\frac12(1+|u|)^{-1/2}$. The logarithm of $e$ varies there by $O(1)$. Off the cut $\operatorname{Re}\sqrt v\ge|\operatorname{Im}v|/(2\sqrt{|v|})$, and the average of $\log(1/|\operatorname{Im}v|)$ is at most $\log(1/\rho)+C$. The type~(I) bound is thus $C(1+|u|)^{1/4}\rho^{-1/2}e(u)$, and type~(II) is $C\rho^{-1}e(u)$. This also gives uniform Cauchy bounds on every fixed compact disc. On the positive ray $u\ge3$ the original envelopes imply $|F(u)|\le C e^{-u^{3/2}}$ for large $c$. The negative-mass condition therefore forces $\tilde u_T\le U_0$ for some fixed effective $U_0$.

Take a good radius $R_b\in[\Wwin^2/2,\Wwin^2/2+1]$, $a=\sqrt{R_b}$, $k=\lceil4\log \Wwin\rceil$, and apply \ref{gt:1.0pp}(2) to $H(u)=(1+u/R_b)^{k+1}F(u+\delta)$. On the upper circle set $s=\sin\varphi$, $u=R_b e^{i(\pi-2\varphi)}$; then $\operatorname{Re}\sqrt u=as$, $|1+u/R_b|=2s$, $|e(u+\delta)|/e(u)\le e^{-2\delta as}$. Type~(II) also has $\upsilon_c\operatorname{Re}\sqrt{u+\delta}-2\delta as\le1-\frac32\delta as$, since $\operatorname{Re}\sqrt{u+\delta}\le as+O(\delta/a)$ and $\delta\ge4\upsilon_c$. In either type extract
\[
 (2s)^k e^{-\delta as}\le (2k/(e\delta a))^k.
\]
The remaining arc integral is $O(\Wwin^{3/2})$ in type~(I) (weight $s^{1/2}$), and $O(1)$ in type~(II) (weight $1$). The choice of $\delta,k$ makes the defect $O(\Wwin^{-6})$, including the reflected arc.

On the line write $W(v)=(1+(v-\delta)/R_b)^{k+1}$. It is increasing on the integration interval. Split at $\tilde u_T$: on its left the replacement of $W$ by $W(\tilde u_T)$ costs at most $2R_b W(U_0)r_\infty$, by the sign constraint; on its right the replacement costs $O((k+1)/R_b)$, by the variation bound on bounded intervals and exponential positive-ray decay. More explicitly, there $|W(v)-W(\tilde u_T)|\le C(k+1)(1+|v|)R_b^{-1}\exp((k+1)(1+|v|+U_0)/R_b)$, integrable against that decay. Apply the signed-integral hypothesis at $R'=R_b-\delta$.
The positive-axis envelope on the real diameter gives
$\int_{R_b+\delta}^{\Wwin^2}|F(v)|\,dv\le Ce^{-R_b^{3/2}}$.
After removing this part of the diameter integral, we obtain
$I_{R_b}(H)\le C(\eta_{\rm tr}+(k+1)/R_b+R_b r_\infty+e^{-R_b^{3/2}})$. Since $t_j+\delta<\tilde u_T$ for $j>m$ and all large $c$, these samples are $\ge-r_\infty$. For the first $m$ nodes the fixed-disc derivative bound and their assumed signs give $F(t_j+\delta)\ge-r_\infty-C(\delta+d_c)$ (at the terminal node use $\tilde u_T$ if $t_m+\delta>\tilde u_T$). The factors $w_j=(1+t_j/R_b)^{k+1}$ are bounded above and below at the first $m$ nodes, and $0<w_j\le1$ for the remaining nodes inside the circle. Dropping nonnegative terms, using $\sum_{|t_j|<R_b}w_j\omega_j=O(R_b)$ (the number of nodes per unit length is $O(\sqrt{1+|u|})$ and $\omega_j=O(X_j^{-1/2})$), and shifting the first $m$ nodes back by the fixed-disc derivative bound yields
\begin{equation}\label{teb:node-small}
 |F(t_j)|\le C\epsilon\quad(j\le m),\qquad
 \sum_{j>m,\ |t_j|<R_b}w_j\omega_j\bigl(F(t_j+\delta)+r_\infty\bigr)\le C\epsilon.
\end{equation}

\emph{2. Finite-disc Hardy bounds.}
\emph{Conventions (Steps~2--3).} $C$ denotes an effective constant depending only on $(C_0,P,Q)$ (the precise dependence is recorded after this list), through the constants $c_N,C_N,R_0$ of \ref{gt:1.0p} ($c_N$ is its $c$ in (1)), the separation constant $\sigma$ of \ref{gt:1.0p}(3) (so $t_j-t_{j+1}\ge\sigma X_j^{-1/2}$ and $\mathcal N(T):=\#\{j:|t_j|\le T\}\le CT^{3/2}$) and the DLMF~9.7 error constants; absolute numbers are written out. ``$c$ large'' means $\epsilon\le\epsilon_0$ for an effective $\epsilon_0$; since $\epsilon\ge40\pi\log \Wwin/\Wwin$ this forces $\Wwin\ge \Wwin_0$, and with it $\upsilon_c$, $r_\infty$ and $\Wwin^{-1}$ as small as needed. Write $y=\operatorname{Im}z$, $P_y(x)=y/(\pi(x^2+y^2))$, $B(z_0,\rho)$ for open discs, $D_+=\{|z|<\Wwin,\ y>0\}$ and $\mathcal C_{\Wwin}=\{\Wwin e^{i\varphi}:0\le\varphi\le\pi\}$. The principal parts of $F/h$ below are written $\Pi_j$ (not $P_j$) to avoid the polynomial $P$. We use four textbook facts (e.g.\ Ransford, \emph{Potential Theory in the Complex Plane}, Ch.~2 and~4).
\begin{itemize}
\item[(H1)] If $g$ is holomorphic near $\bar D_+$, then $|g|$ is subharmonic and $|g(z)|\le\int_{\partial D_+}|g|\,d\omega_z$, with $\omega_z$ the harmonic measure of $D_+$.
\item[(H2)] For Borel $E\subset(-\Wwin,\Wwin)$, $\omega_z(E)\le\int_EP_y(x-t)\,dt$: the difference is harmonic in $D_+$ with nonnegative boundary values.
\item[(H3)] For Borel $E\subset\mathcal C_{\Wwin}$, $\omega_z(E)=\pi_z(E)-\pi_{\bar z}(E)$, with $\pi_z$ the Poisson measure of $|\zeta|<\Wwin$ (the right side is harmonic, odd under conjugation, with boundary values $1_E$ on $\mathcal C_{\Wwin}$). As $|\zeta-\bar z|^2-|\zeta-z|^2=4y\operatorname{Im}\zeta$, its density with respect to $|d\zeta|$ is $\frac{\Wwin^2-|z|^2}{2\pi \Wwin}\,\frac{4y\operatorname{Im}\zeta}{|\zeta-z|^2|\zeta-\bar z|^2}\le\frac{32\,y}{\pi \Wwin^2}$ for $|z|\le \Wwin/2$.
\item[(H4)] If $f$ is holomorphic near $\bar B(z_0,\rho)$, then $|f(z_0)|\le(\pi\rho^2)^{-1}\int_{B(z_0,\rho)}|f|\,dA$ and $|f^{(\ell)}(z_0)|\le\ell!\,\rho^{-\ell}\sup_{|z-z_0|=\rho}|f|$.
\end{itemize}

\emph{Dependence of the constants.} Every constant $C$ (and $c$, $C_K$, $b_*$, $K_{\mathrm{ker}}$, $C_M$, \dots) in Steps~1--4 depends only on $C_0$ and $(P,Q)$, together with $R_1$ in conclusion~(1) and the fixed radius $M$ below. Through $(P,Q)$ they depend on: the constants $c_N,C_N,R_0$ and the separation and counting constants of \ref{gt:1.0p}; the gap $\delta_*$, which fixes $c_*$, $C_2=376c_*^{-2}$ and $C_3=422c_*^{-2}$ in \eqref{teb:node-deriv} (the radius $c_*X_j^{-1/2}$ of the local discs is chosen below $\delta_*/4$ so that they stay to the left of the threshold, and below $\frac1{60}$ so that they lie in $B_j$); the point $w_0=t_m-\frac12\delta_*$; and the fixed-disc derivative bounds of Step~1. The parameters $b$ and $\kappa$, the moduli of convergence of $d_c$ and $\eta_{\rm tr}$, and the size of the offsets enter only through the thresholds ``$c$ large'' ($\epsilon\le\epsilon_0$, $\delta\le\frac14c_*(1+2r)^{-1/2}$, $d_c+\delta<\frac12\delta_*$, $r_\infty r^{3/2}\le\epsilon$, $\Wwin\ge \Wwin_0$), and through $\epsilon=E_c$ itself, in which $d_c$ appears linearly. In particular, for $d_c=\max(D_1,K_1)c^{-1/3}$ the constants in (1)--(3) do not depend on $D_1,K_1$; only $E_c\le\max(D_1,K_1)c^{-1/3}+\delta_c+\eta_{\rm tr}$ and the thresholds $c_1'$ do. The summability constant in \eqref{teb:budget-sum} is uniform in $r$ and in the family, because it involves only $\int|J|\le2$, the geometric sums $\sum_jd_j^2$, $\sum_jX_j^{-1/2}\le Cr$ and $\mathcal K\le K_{\mathrm{ker}}$, the last depending only on the separation constant $\sigma'=\sigma/2$ and on $d_*$ (see the end of Step~2(c)).

\emph{(2a) Boundary values.} Let $\lambda=\Wwin^{-1/2}$, $\mu:=\lambda \Wwin=\Wwin^{1/2}$, $\Omega(z):=(1-z^2/\Wwin^2)^2z\,e^{4iz^3/3+i(\upsilon_c+\lambda)z}$, and $J(z):=\Omega(z)F(-z^2)$, holomorphic on $|z|\le \Wwin$. For $y\ge0$ the principal branch gives $\operatorname{Re}(-z^2)^{3/2}=-\operatorname{Im}z^3$, so $|e^{4iz^3/3}|\,e(-z^2)=1$ and
\begin{equation}\label{teb:J-mod}
|J(z)|=|1-z^2/\Wwin^2|^2\,|z|\,\frac{|F(-z^2)|}{e(-z^2)}\,e^{-(\upsilon_c+\lambda)y}\qquad(y\ge0).
\end{equation}
\emph{Diameter.} For real $x$, $e(-x^2)=1$, and $v=x^2$ gives $\int_{-\Wwin}^{\Wwin}|J|\,dx=\int_0^{\Wwin^2}(1-v/\Wwin^2)^2|F(-v)|\,dv\le\int|F|\le1+\eta_{\rm tr}\le2$ by (Q2$_N$). \emph{Arc.} For $z=\Wwin e^{i\varphi}$: $|1-z^2/\Wwin^2|=2\sin\varphi$, $\operatorname{Re}\sqrt{-z^2}=\Wwin\sin\varphi=y$. The envelope (Q1) and \eqref{teb:J-mod} give (the factor $e^{\upsilon_cy}$ of type~(II) cancels $e^{-\upsilon_cy}$)
\[
|J|\le4C_0\Wwin^{1/2}(\sin\varphi)^{3/2}e^{-\mu\sin\varphi}\ \text{(type (I))},\qquad
|J|\le4C_0\Wwin^{-1}\sin\varphi\,e^{-\mu\sin\varphi}\ \text{(type (II))}.
\]
With $\sin\varphi\ge\frac2\pi\min(\varphi,\pi-\varphi)$ and $\mu=\Wwin^{1/2}$:
$\int_{\mathcal C_{\Wwin}}|J||dz|\le8C_0\Wwin^{3/2}\Gamma(\tfrac52)(\tfrac{\pi}{2\mu})^{5/2}\le33C_0\Wwin^{1/4}$ in type~(I), and $\le8C_0(\frac\pi{2\mu})^2\le20C_0\Wwin^{-1}$ in type~(II). Hence $\|J\|_{\mathcal C_{\Wwin}}\le40C_0\Wwin^{1/4}$ in both types. \emph{Poisson bound.} By (H1)--(H3), for $|z|\le \Wwin/2$, $y>0$,
\begin{equation}\label{teb:J-poisson}
|J(x+iy)|\le\int_{-\Wwin}^{\Wwin}P_y(x-t)|J(t)|\,dt+\vartheta_{\Wwin}y,\qquad\vartheta_{\Wwin}:=\tfrac{32}{\pi}\cdot40C_0\Wwin^{-7/4}\le410C_0\Wwin^{-7/4}.
\end{equation}

\emph{(2b) A good circle.} Fix $r_0\le r\le \Wwin^{2/3}$ ($r_0\ge10$ effective) and let $\mathcal A_r=\{\sqrt r\le|z|\le\sqrt{2r},\ y>0\}$. Integrating \eqref{teb:J-poisson} over $\mathcal A_r$, with $\int_{\mathbb R}P_y(x-t)\,dx=1$ for each $y\le\sqrt{2r}$ and $\int_{\mathcal A_r}y\,dA=\frac23(2^{3/2}-1)r^{3/2}\le1.22\,r^{3/2}$,
\[
\int_{\mathcal A_r}|J|\,dA\le2\sqrt{2r}+1.22\,\vartheta_{\Wwin}r^{3/2}\le3\sqrt r\qquad(c\text{ large; }\vartheta_{\Wwin}r\le410C_0\Wwin^{-13/12}).
\]
On $\mathcal A_r$: $|1-z^2/\Wwin^2|^2\ge(1-2r/\Wwin^2)^2\ge\frac34$ and $e^{-(\upsilon_c+\lambda)y}\ge e^{-(\upsilon_c+\lambda)\sqrt{2r}}\ge\frac12$ (as $\lambda\sqrt{2r}\le\sqrt2\Wwin^{-1/6}$ and $\upsilon_c\sqrt{2r}\le C\Wwin^{-2/3}\log \Wwin$), so \eqref{teb:J-mod} gives $|z|\,|F(-z^2)|/e(-z^2)\le\frac83|J(z)|$. The map $u=-z^2$ takes $\{|z|=\rho,\ y\ge0\}$ once around $|u|=\rho^2$, with $|du|=2\rho|dz|$, so $\oint_{|u|=\rho^2}\frac{|F|}{e}|du|\le\frac{16}3\int_{|z|=\rho,\,y\ge0}|J||dz|$; hence
\[
\int_{\sqrt r}^{\sqrt{2r}}\Bigl(\oint_{|u|=\rho^2}\frac{|F|}{e}|du|\Bigr)d\rho\le\frac{16}3\int_{\mathcal A_r}|J|\,dA\le16\sqrt r.
\]
Let $T=\cos$ if $p>q$ and $T=\sin$ otherwise, $\mathcal L_{\cos}=\pi\mathbb Z$, $\mathcal L_{\sin}=\frac\pi2+\pi\mathbb Z$. The proof of \ref{gt:1.0p}(1)--(2) uses only $R\ge R_0$ and $\operatorname{dist}(\frac23R^{3/2}-\frac\pi4,\mathcal L_T)\le\frac\pi4$, so every $R=\rho^2\ge R_0$ with this property is a good radius of $N$. The phase $\phi(\rho)=\frac23\rho^3-\frac\pi4$ increases by $\Delta\phi=\frac23(2^{3/2}-1)r^{3/2}\ge1.21\,r^{3/2}$ on $[\sqrt r,\sqrt{2r}]$ with $\phi'=2\rho^2\le4r$, so at least $\Delta\phi/\pi-2$ complete windows $\{\operatorname{dist}(\phi,\mathcal L_T)\le\pi/4\}$ lie inside, each of $\rho$-length $\ge\pi/(8r)$: the good $\rho$ have measure $\ge\Delta\phi/(8r)-\pi/(4r)\ge\sqrt r/10$ for $r\ge10$. Dividing the integral above by this measure gives a good radius $R=\rho^2\in[r,2r]$ of $N$ with
\begin{equation}\label{teb:ml_circ}
\oint_{|u|=R}|F(u)|/e(u)\,|du|\le160 .
\end{equation}

\emph{(2c) Local budgets at the band nodes.} Put $d_*=\frac1{20}$, $c_*=\min(\frac1{60},\frac14\delta_*)$ (fixed, unrelated to the large parameter) and let $X_0\ge2$ be effective, so large that the statements below hold for $X_j\ge X_0$. For $j>m$ with $X_j\ge X_0$ and $|t_j|\le2r$ put $x_j=\sqrt{|t_j|}\ (\ge X_j^{1/2}/\sqrt2)$, $d_j=d_*/X_j$, $B_j=B(x_j,2d_j)$ and
\[
b_j=d_j^{-1}\int_{B_j\cap\{y>0\}}|J|\,dA+r_\infty X_j^{-1/2};
\]
for $X_j<X_0$ put $b_j=b_*:=\max(1,C_K/46)$, where $C_K$ bounds $|F|$ on $|u|\le X_0+2$ by Step~1. On $B_j$: $|\operatorname{Im}z^3|\le3(x_j+2d_j)^2\,2d_j+8d_j^3\le7d_*$ (as $x_j^2d_j<d_*$), $(\upsilon_c+\lambda)|y|\le0.01$, $|z|\ge0.9x_j$, so $|\Omega(z)|\ge\frac34\cdot0.9x_j\,e^{-\frac43(7d_*)-0.01}\ge0.4\,x_j$. Thus $f(z):=F(-z^2)=J/\Omega$ is holomorphic on $B_j$, $|f(\bar z)|=|f(z)|$ ($F$ real), and
\[
\int_{B_j}|f|\,dA=2\int_{B_j\cap\{y>0\}}|f|\,dA\le5x_j^{-1}d_jb_j .
\]
By (H4), for $|z_0-x_j|\le d_j$: $|f(z_0)|\le\frac{5b_j}{\pi d_jx_j}\le\frac{5\sqrt2}{\pi d_*}X_j^{1/2}b_j\le46X_j^{1/2}b_j$. If $|v-t_j|\le2c_*X_j^{-1/2}$ and $z_0=\sqrt{-v}$ ($\operatorname{Re}z_0\ge0$), then $|z_0-x_j|=|v-t_j|/|z_0+x_j|\le2c_*X_j^{-1/2}/x_j\le2\sqrt2c_*/X_j\le d_j$. So $|F|\le46X_j^{1/2}b_j$ on $\{|v-t_j|\le2c_*X_j^{-1/2}\}$, and Cauchy's estimate on discs of radius $c_*X_j^{-1/2}$ gives
\begin{equation}\label{teb:local-budget}
|F^{(\ell)}(v)|\le46\,\ell!\,c_*^{-\ell}X_j^{(\ell+1)/2}b_j\quad(0\le\ell\le2,\ |v-t_j|\le c_*X_j^{-1/2}),
\end{equation}
which for $X_j<X_0$ holds by Step~1 and Cauchy with the same constants. \emph{Summability.} Let $|t_j|\le2r$, $X_j\ge X_0$. Since $|z|\le\sqrt{2r}+2d_j\le \Wwin/2$ on $B_j$, \eqref{teb:J-poisson} applies there and gives
\[
\sum_jb_j\le\int|J(t)|\,\mathcal K(t)\,dt+\tfrac{16}3\vartheta_{\Wwin}\sum_jd_j^2+r_\infty\sum_jX_j^{-1/2}+\#\{j:X_j<X_0\}\,b_*,
\]
with $\mathcal K(t):=\sum_jd_j^{-1}\int_{B_j\cap\{y>0\}}P_y(x-t)\,dA$ (sums over the nodes just described), where $\int_{B_j\cap\{y>0\}}y\,dA=\frac{16}3d_j^3$ was used. Here $\sum_jd_j^2\le d_*^2\sum_jX_j^{-2}\le C$, $\sum_jX_j^{-1/2}\le C\,r$ (as $\mathcal N(T)\le CT^{3/2}$), so these terms are $\le C+Cr_\infty r$. For $\mathcal K$: if $|x_j-t|<4d_j$ the summand is $\le d_j^{-1}\int_0^{2d_j}\!\!\int P_y(x-t)\,dx\,dy\le2$, and at most $1+C$ indices qualify. Indeed, \ref{gt:1.0p}(3) gives $\sigma X_j^{-1/2}\le t_j-t_{j+1}\le\sigma^{-1}X_j^{-1/2}$ for $X_j\ge X_0$; after increasing $X_0$ so that the upper gap bound is at most $1$, we have $x_j,x_{j+1}\le X_j^{1/2}$ and $x_{j+1}-x_j=(|t_{j+1}|-|t_j|)/(x_j+x_{j+1})$, this gives $x_{j+1}-x_j\ge\sigma'X_j^{-1}$ with $\sigma'=\sigma/2$, so consecutive $x_j$ are $\sigma'/X_j$-separated. Every qualifying $x_j$ lies within $4d_j\le\frac15$ of $t$ and has $x_j\ge1$, so the corresponding $X_j$ lie in $[X,5X]$ for some $X\ge X_0$; the qualifying centres lie in an interval of length $\le8d_*/X$, whence their number is at most $1+8d_*\cdot5/\sigma'=1+2/\sigma'$. If $|x_j-t|\ge4d_j$ then $P_y(x-t)\le8d_j/(\pi|x_j-t|^2)$ on $B_j$ and the summand is $\le16d_j^2/|x_j-t|^2$, which sums to $\le C$: for $|x_j-t|\ge1$ by $\sum d_j^2\le C$; and for $|x_j-t|<1$ because then the $X_j$ lie in $[X,5X]$ again, the nearest such index on each side contributes at most $1$, and the $\ell$-th nearest on that side ($\ell\ge2$) is at distance $\ge(\ell-1)\sigma'/(5X)$ while $d_j\le d_*/X$, so the terms are $\le16\cdot25\,d_*^2\ell^{-2}\sigma'^{-2}\cdot4$ and sum to a constant depending on $\sigma'$ only. So $\mathcal K\le K_{\mathrm{ker}}=K_0(\sigma')$ and, by the diameter bound,
\begin{equation}\label{teb:budget-sum}
\sum_{j>m,\,|t_j|\le2r}b_j\le C\qquad\text{uniformly in }r_0\le r\le \Wwin^{2/3}.
\end{equation}

\emph{3. One-subtraction reconstruction.}
Put $r=\epsilon^{-2/3}$. For $c$ large, $r_0\le r\le(\Wwin/(40\pi\log \Wwin))^{2/3}\le \Wwin^{2/3}$, so Step~2 applies; let $R\in[r,2r]$ be the radius of \eqref{teb:ml_circ}. All nodes with $|t_j|<R$ have $X_j\le1+2r$, and for $c$ large
\[
\delta\le\tfrac14c_*(1+2r)^{-1/2},\qquad w_j\ge\tfrac12\ (|t_j|<R),\qquad r_\infty r^{3/2}\le\epsilon,\qquad d_c+\delta<\tfrac12\delta_*
\]
($\delta\le\epsilon=r^{-3/2}$; $w_j=(1+t_j/R_b)^{k+1}\ge1-4r(k+1)/\Wwin^2$). Write $v_j=F(t_j+\delta)+r_\infty$ for $j>m$. Then $v_j\ge0$ because $t_j+\delta\le t_{m+1}+\delta<\tilde u_T$, and $\omega_j\ge c_\omega X_j^{-1/2}$ by \ref{gt:1.0p}(3), so \eqref{teb:node-small} gives
\begin{equation}\label{teb:S1}
S_1:=\sum_{j>m,\,|t_j|<R}X_j^{-1/2}v_j\le C\epsilon,\qquad S_2:=\sum_{j>m,\,|t_j|<R}X_jb_j\le(1+2r)\sum b_j\le Cr\quad\text{by \eqref{teb:budget-sum}.}
\end{equation}

\emph{(3a) Derivatives at the band nodes.} We use: \emph{(H5) if $g\in C^2[x-s,x+s]$, $g\ge0$, $|g''|\le M$ and $0\le g(x)\le Ms^2/2$, then $|g'(x)|\le\sqrt{2Mg(x)}$.} Indeed, take $\eta=\mp1$ according to $\pm g'(x)>0$ (any $\eta$ if $g'(x)=0$) and $0\le\tau\le s$: $0\le g(x+\eta\tau)\le g(x)-|g'(x)|\tau+M\tau^2/2$. If $|g'(x)|>Ms$, then $\tau=s$ gives $|g'(x)|s\le g(x)+Ms^2/2\le Ms^2$, a contradiction; so $\tau=|g'(x)|/M\le s$ is admissible and gives the claim ($M>0$ w.l.o.g.). Apply (H5) to $g=F+r_\infty$, $x=t_j+\delta$, $s=\frac12c_*X_j^{-1/2}$ and $M=C_2X_j^{3/2}b_j$, $C_2=376c_*^{-2}$: the interval lies in $\{|v-t_j|\le c_*X_j^{-1/2}\}$ (as $\delta\le\frac14c_*X_j^{-1/2}$) and in $(-\Wwin^2,\tilde u_T)$ (since $t_j\le t_m-\delta_*$, $c_*\le\frac14\delta_*$, $d_c+\delta<\frac12\delta_*$ and $\tilde u_T\ge t_m-d_c$), so $g\ge0$ there by (Q2$_N$); $|g''|\le92c_*^{-2}X_j^{3/2}b_j\le M$ by \eqref{teb:local-budget}; and $v_j\le|F(t_j+\delta)|+r_\infty\le47X_j^{1/2}b_j\le Ms^2/2$ (using $r_\infty\le X_j^{1/2}b_j$, by definition of $b_j$). Hence $|F'(t_j+\delta)|\le\sqrt{2C_2}\,X_j^{3/4}\sqrt{b_jv_j}$. Taylor's formula from $t_j+\delta$ back to $t_j$ with \eqref{teb:local-budget} ($|F''|\le92c_*^{-2}X_j^{3/2}b_j$), and $\delta|F'(t_j+\delta)|\le\frac12\bigl(v_j+2C_2\delta^2X_j^{3/2}b_j\bigr)$ (arithmetic--geometric mean), give, with $C_3:=422c_*^{-2}$ and $|F(t_j+\delta)|\le v_j+r_\infty$,
\begin{equation}\label{teb:node-deriv}
|F'(t_j)|\le C_3\bigl(X_j^{3/4}\sqrt{b_jv_j}+\delta X_j^{3/2}b_j\bigr),\qquad|F(t_j)|\le2v_j+r_\infty+C_3\delta^2X_j^{3/2}b_j\quad(j>m,\ |t_j|<R).
\end{equation}

\emph{(3b) Principal parts.} Put $\Theta:=F/h$ and use $p_N$ as defined above, so $h=N^2/p_N$ has simple zeros at $t_i$ ($i\le m$), double zeros at $t_j$ ($j>m$) and no others (all zeros of $N$ are real, \ref{gt:1.0pp}(1)). Thus $\Theta$ is meromorphic on $|z|<R$ with principal part $\Pi_j=c_{1,j}/(z-t_j)$ at $t_j$, $j\le m$, $c_{1,j}=F(t_j)/h'(t_j)$, so $|c_{1,j}|\le C\epsilon$ by \eqref{teb:node-small}; and for $j>m$, writing $h=(z-t_j)^2h_j$,
\[
\Pi_j=\frac{c_{2,j}}{(z-t_j)^2}+\frac{c_{1,j}}{z-t_j},\quad c_{2,j}=\frac{F(t_j)}{h_j(t_j)},\quad c_{1,j}=\frac{F'(t_j)}{h_j(t_j)}-c_{2,j}\frac{h_j'}{h_j}(t_j),
\]
with $h_j(t_j)=N'(t_j)^2/p_N(t_j)$ and $\frac{h_j'}{h_j}(t_j)=\frac{N''(t_j)}{N'(t_j)}+\sum_{i\le m}\frac1{t_i-t_j}$. For $X_j\ge X_0$: $N'(t_j)^2\asymp X_j^{2\kappa_N+1}$ (\ref{gt:1.0p}(3) and the exact degree $2\kappa_N+\frac12$ of $D$), $|p_N(t_j)|\asymp X_j^m$ and $m-2\kappa_N=\frac32$, so $|h_j(t_j)|\ge c_hX_j^{-1/2}$; and $N''/N'=D'/D$ at $t_j$. Indeed, with $(\Ai,\Ai')(t_j)=s(-Q,P)(t_j)$ and $\Ai''=u\Ai$, differentiating $N'=(P'+uQ)\Ai+(P+Q')\Ai'$ once more gives $N''=(P''+Q+2uQ'+uP)\Ai+(2P'+uQ+Q'')\Ai'$, and substitution gives exactly $N'(t_j)=sD(t_j)$ and $N''(t_j)=sD'(t_j)$, with $D=P(P+Q')-Q(P'+uQ)$ as in \ref{gt:1.0pp}. Since $D$ is a polynomial with $|D(t_j)|\asymp X_j^{\deg D}$ and $\deg D'\le\deg D-1$, $|N''/N'|(t_j)=|D'/D|(t_j)\le CX_j^{-1}$. Also $\sum_{i\le m}|t_i-t_j|^{-1}\le CX_j^{-1}$, so $|\frac{h_j'}{h_j}(t_j)|\le CX_j^{-1}$. Therefore
\[
|c_{2,j}|\le CX_j^{1/2}|F(t_j)|,\qquad|c_{1,j}|\le C\bigl(X_j^{1/2}|F'(t_j)|+X_j^{-1/2}|F(t_j)|\bigr)
\]
(for the finitely many $X_j<X_0$ these hold with $C$ enlarged). \emph{Basis functions.} For $\ell=1,2$ and $j>m$, with $M\ge|w_0|$ fixed,
\[
\|h/(\cdot-t_j)^\ell\|_{L^1(\mathbb R)}+\sup_{B(0,M)}|h/(\cdot-t_j)^\ell|\le C_MX_j^{-1};
\]
and $\|h/(\cdot-t_j)\|_1+\sup_{B(0,M)}|h/(\cdot-t_j)|\le C_M$ for $j\le m$. Indeed, for $X_j\ge X_0$: $|h(u)|\le CX_j^{-1/2}|u-t_j|^2$ for $|u-t_j|\le c_*X_j^{-1/2}$ (since $|N(u)|\le|u-t_j|\sup|N'|$ and $|p_N|\gtrsim X_j^m$); $|h(u)|\le CX_j^{-3/2}$ for $|u-t_j|\le|t_j|/2$ (decay $|h(-x)|\le C(1+x)^{-3/2}$); and $|u-t_j|\ge|t_j|/2$ elsewhere, so $\int|h|/|u-t_j|^\ell\le CX_j^{-1/2}X_j^{-(3-\ell)/2}+CX_j^{-3/2}(X_j^{1/2}+\log X_j)+C\|h\|_1X_j^{-\ell}\le CX_j^{-1}$. On $B(0,M)$ and $|t_j|\ge2M$, $|u-t_j|\ge|t_j|/2$ and $|h|\le C_M$. Let $S_R:=h\sum_{|t_j|<R}\Pi_j$. By the bounds on $c_{1,j},c_{2,j}$, the basis-function bounds (for $X_j<X_0$ they hold with $C_M$ in place of $C_MX_j^{-1}$) and \eqref{teb:node-deriv},
\[
\|S_R\|_{L^1(\mathbb R)}+\sup_{B(0,M)}|S_R|\le C_M\Bigl(\epsilon+\sum_{j>m,\,|t_j|<R}\bigl[X_j^{-1/2}|F'(t_j)|+|F(t_j)|\bigr]\Bigr).
\]
Now $\sum X_j^{-1/2}|F'(t_j)|\le C_3\bigl(\sum X_j^{1/4}\sqrt{b_jv_j}+\delta S_2\bigr)\le C(\sqrt{S_1S_2}+\delta S_2)$ by Cauchy--Schwarz ($X^{1/4}\sqrt{bv}=(X^{-1/4}\sqrt v)(X^{1/2}\sqrt b)$), and $\sum|F(t_j)|\le2(1+2r)^{1/2}S_1+r_\infty\mathcal N(2r)+C_3\delta^2(1+2r)^{3/2}\sum b_j$. With \eqref{teb:S1}, $\delta\le\epsilon$ and $r=\epsilon^{-2/3}$,
\begin{equation}\label{teb:SR}
\|S_R\|_1+\sup_{B(0,M)}|S_R|\le C_M\bigl(\epsilon+\sqrt{\epsilon r}+\delta r+\epsilon\sqrt r+\delta^2r^{3/2}+r_\infty r^{3/2}\bigr)\le C_M\epsilon^{1/6},
\end{equation}
the terms after the first being $\epsilon^{1/6},\ \le\epsilon^{1/3},\ \epsilon^{2/3},\ \le\epsilon,\ \le\epsilon$. (The exponent is the balance of $\sqrt{\epsilon r}$ against the $r^{-1/4}$ of Step~4.)

\emph{(3c) The subtracted Cauchy formula.} Fix $w_0=(t_m+t_{m+1})/2$, where $h(w_0)>0$ and $F(w_0)\ge-r_\infty$ ($w_0<t_m-d_c\le\tilde u_T$), and let $R\ge4|w_0|$. The function $\Theta-\sum_{|t_j|<R}\Pi_j$ is holomorphic on $|z|<R$, so for $|w|<R$, $w\ne w_0$, Cauchy's formula for $\bigl(g(w)-g(w_0)\bigr)/(w-w_0)$ gives
\begin{equation}\label{teb:ml_id}
F(w)=a_0h(w)+S_R(w)+E_R(w),\qquad a_0=\Bigl(\Theta-\sum\Pi_j\Bigr)(w_0),
\end{equation}
\[
E_R(w)=\frac{(w-w_0)h(w)}{2\pi i}\oint_{|\zeta|=R}\frac{\Theta(\zeta)\,d\zeta}{(\zeta-w_0)(\zeta-w)} .
\]
Here $\Theta$ replaces $\Theta-\sum\Pi_j$ in $E_R$ because each $\Pi_j(\zeta)/((\zeta-w_0)(\zeta-w))$ is rational, $O(|\zeta|^{-3})$, with all poles inside $|\zeta|=R$, hence has zero integral over $|\zeta|=R$ (let the radius tend to $\infty$). The scalar $a_0$ is real ($F,h$ real on $\mathbb R$). From \eqref{teb:ml_id} at $w_0$: $a_0h(w_0)=F(w_0)-S_R(w_0)$, so $|a_0|\le C$ (since $F(w_0)=O(1)$ by Step~1 and $S_R(w_0)=O(\epsilon^{1/6})$ by \eqref{teb:SR}) and $a_0\ge-C\epsilon^{1/6}$. For $|\zeta|=R$ (a good circle of $N$): $|N|^2\ge c_N^2R^{2\kappa_N}e$ and $|p_N(\zeta)|\le(2R)^m$ give $|h(\zeta)|\ge cR^{-3/2}e(\zeta)$, so $|\Theta|\le CR^{3/2}|F|/e$; for $|w|\le R/2$, $|\zeta-w_0|,|\zeta-w|\ge R/2$, and \eqref{teb:ml_circ} yields
\begin{equation}\label{teb:ER}
|E_R(w)|\le\frac{|w-w_0||h(w)|}{2\pi}\cdot\frac{4}{R^2}\cdot CR^{3/2}\cdot160\le CR^{-1/2}|w-w_0||h(w)|\qquad(|w|\le R/2).
\end{equation}
Thus $F=a_0h+S_R+E_R$ with \eqref{teb:SR}--\eqref{teb:ER}, $R\ge r=\epsilon^{-2/3}$, which is what Step~4 uses.

\emph{4. Normalisation and slopes.}
Integrate on $[-\sqrt r,\sqrt r]$: the $E_R$ contribution is $O(r^{-1/4})$ by the real-axis decay of $h$, and the omitted $h$ mass is $O(r^{-1/4})$. The negative-mass condition (whose integration starts at the bounded threshold) and positive-ray decay give negative mass at least $1/2-\eta_{\rm tr}-O(e^{-r^{3/4}})$ on that interval, while total variation is at most $1+\eta_{\rm tr}$. Since $h\ge0$ on $(-\infty,t_m]$ and $\int h=0$ by \ref{gt:1.0pp}(3), its negative mass is $\|h\|_1/2$. The approximation just proved forces $a_0=\|h\|_1^{-1}+O(\epsilon^{1/6})$ (first use the negative mass for the lower bound, then total variation for the upper bound). This proves the compact sup estimate, hence the $C^1$ estimate by Cauchy on a slightly larger compact. It also proves the $L^1$ estimate on the central interval, and the upper bound on total variation bounds the mass outside that interval by $O(\epsilon^{1/6})$, including after extension by zero.

The first $m$ zeros of $\overline G_N$ are simple with derivative signs $(-1)^{m-j+1}$. Choose $\eta_0>0$ small enough that $|\overline G_N'|\ge(3/4)|\overline G_N'(t_j)|$ with this sign on $[t_j-\eta_0,t_j+\eta_0]$, and $\eta_0\le\min(\delta_*,1/2)$. The compact $C^1$ bound yields (3), and with it the slope bounds of (2). For a violator use $F(t_m)=O(\epsilon)$ and $F'\le-2\kappa_*$ near $t_m$; at a point $t_m+C\epsilon$ with $C$ sufficiently large the value is $<-r_\infty$, so $\tilde x<C\epsilon$. Integration of that slope from $t_m+\theta\tilde x$ to $\tilde u_T$, where $F\ge-r_\infty$, gives (2).
\end{proof}

\begin{result}[quantitative Airy/Clark $C^1$ stability without compactness in $c$]{Proposition}\label{teb:quant_c1}\label{prop:airy-local-stability}
Fix $\alpha$ as above, $b,C_0,\kappa>0$, and $D_1\ge0$. Consider any family of functions $\widetilde\Psi$ indexed by $c\ge c_0$, holomorphic on $|u|\le \Wwin_c^2:=2b^2c^{2/3}$ and real on $\R$, with violator threshold $\tilde u_T=u_*+\tilde x$, $\tilde x>0$, satisfying \ref{teb:Q1} of \ref{teb:quant_c1_hb} and
\begin{enumerate}
\tagitem{teb:Q2}{(Q2)} \emph{(Real-axis transport and mass.)} On $[-\Wwin_c^2,\Wwin_c^2]$, $\widetilde\Psi\ge-r_\infty$ on $[-\Wwin_c^2,\tilde u_T]$ with $0\le r_\infty\le C_0c^{1/3}e^{-\kappa c}$; $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\widetilde\Psi|\le1+\eta_{\mathrm{tr}}$, $\int_{\tilde u_T}^{\Wwin_c^2}\widetilde\Psi_-\ge\frac12-\eta_{\mathrm{tr}}$, and $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\le\eta_{\mathrm{tr}}$ for all $0\le R'\le \Wwin_c^2$ with $-R'<\tilde u_T$, where $\eta_{\mathrm{tr}}\le C_0ce^{-\kappa c}$. If $\alpha\ne0$, there is also a point $\tilde u_{1,c}$ with $|\tilde u_{1,c}-u_1|\le D_1c^{-1/3}$ and $\widetilde\Psi(\tilde u_{1,c})\ge-r_\infty$.
\end{enumerate}
Then, with all constants and thresholds depending effectively on $(b,C_0,\kappa,D_1,\alpha)$---using no compactness, Montel, or contradiction argument:
\begin{enumerate}
\item[\textup{(1)}] \emph{(Quantitative $C^1$ convergence.)} For every $\varepsilon>0$ and $R_1\ge1$ there is an effective threshold $c_1(\varepsilon,R_1)$ such that $\|\widetilde\Psi-G_\alpha\|_{C^1(\bar D(0,R_1))}\le\varepsilon$ for all $c\ge c_1(\varepsilon,R_1)$; quantitatively the error is $O_{R_1}(c^{-1/18}(\log c)^{1/6})$.
\item[\textup{(2)}] \emph{(Effective hypothesis \ref{teb:B2}.)} There are effective $\eta_0=\eta_0(\alpha)\in(0,\min(\delta_*,\frac12)]$, $C_{\mathrm{log}}$, and $c_1'$ such that for every violator with $c\ge c_1'$: $\tilde x\le C_{\mathrm{log}}c^{-1/3}\log c\le\eta_0$; $|\widetilde\Psi'|\le C_1:=1+\sup_{[u_*-1,u_*+1]}|G_\alpha'|$ on $[u_*-1,u_*+1]$; $\widetilde\Psi(u_*+\tilde x/2)\ge\kappa_*\tilde x-r_\infty$ with $\kappa_*:=|G_\alpha'(u_*)|/4>0$ ($\kappa_*=\Ai'(a_1)^2/(8L_*)$ for $\alpha=0$); and, if $\alpha\ne0$, $\widetilde\Psi'\ge\lambda_\alpha:=G_\alpha'(u_1)/2>0$ on $[u_1-\eta_0,u_1+\eta_0]$.
\end{enumerate}
\end{result}

\begin{proof}
For $\alpha=0$ take $(P,Q)=(1,0)$ ($m_0=1$, no prescribed node, $K_1=0$); for $\alpha\ne0$ take $(P,Q)=(\cos\alpha,-\sin\alpha)$ ($m_0=2$, $t_1=u_1$, and \ref{teb:Q2} is \ref{teb:Q2N} with the single node $\tilde u_{1,c}$). Then (1) is \ref{teb:quant_c1_hb}(1). Conclusion (2) is \ref{teb:quant_c1_hb}(2) at $\theta=\frac12$ ($2\kappa_*(1-\theta)=\kappa_*$) together with the bound $|\widetilde\Psi'|\le1+\sup_{[u_*-1,u_*+1]}|G_\alpha'|$ and, for $\alpha\ne0$, the signed slope $\lambda_1=\lambda_\alpha$ at $u_1$ from \ref{teb:quant_c1_hb}(3) (here $m_0-1+1=2$, so $\widetilde\Psi'\ge\lambda_\alpha$).
\end{proof}

\begin{remarkx}[near-threshold tests at one level]{Remark}\label{teb:quant_c1_near}
Let $\alpha=0$ and let $\widetilde\Psi$ satisfy \ref{teb:Q1} and \ref{teb:Q2} of \ref{teb:quant_c1}, except that the threshold $\tilde u_T\in\R$ is not required to exceed $a_1$: instead $\tilde u_T\ge a_1-K_1c^{-1/3}$ for a fixed $K_1\ge0$ (in particular $|\tilde u_T-a_1|\le K_1c^{-1/3}$ is allowed, so $\tilde u_T\le a_1$ is allowed; $\widetilde\Psi\ge-r_\infty$ on $[-\Wwin_c^2,\tilde u_T]$ still holds, hence $\widetilde\Psi(\tilde u_T)\ge-r_\infty$). Then, with constants now also depending on $K_1$, conclusion \textup{(1)} of \ref{teb:quant_c1} holds, and there are effective $\eta_0\in(0,\min(\delta_*,\frac12)]$ and $c_1'$ such that for $c\ge c_1'$
\[
 |\widetilde\Psi'|\le C_1:=1+\sup_{[a_1-1,a_1+1]}|G_0'|\ \text{ on }[a_1-1,a_1+1],\qquad \widetilde\Psi'\le-2\kappa_*=-\frac{\Ai'(a_1)^2}{4L_*}\ \text{ on }[a_1-\eta_0,a_1+\eta_0].
\]
Nothing is claimed about $\tilde x=\tilde u_T-a_1$ for non-violators. This is \ref{teb:quant_c1_hb}(1) and (3) for $(P,Q)=(1,0)$, $m_0=1$ with $d_c=K_1c^{-1/3}$.
\end{remarkx}

\begin{result}[abstract two-edge Riesz--Airy--Poisson bootstrap]{Theorem}\label{teb:bootstrap}\label{thm:strip-feedback}
Fix $\alpha$ as above, $b>0$, $C_D\ge1$, and a family of pairs $(\widetilde\Psi,dm)$ indexed by $c\ge c_2$, where $\widetilde\Psi$ is holomorphic on $|\tilde u|\le \Wwin_c^2:=2b^2c^{2/3}$ and real on $\R$, $dm$ is a real Borel measure on $(0,\infty)$ with $\int|dm|=1$, $\tilde u=\tilde u(\xi)$ is a real-decreasing chart map (inverse $\Delta(\tilde u)$), and $T=\Delta(\tilde u_T)$ is a threshold with $\tilde x:=\tilde u_T-u_*>0$ (\emph{violator}) and $K:=c^{1/3}\tilde x$ (the near-threshold alternative in (6) below replaces the violator condition). Let $R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$ be a good radius of $\Ai$ ($\alpha=0$, \ref{gt:1.0p}) or $\psi_\alpha$ ($\alpha\ne0$, \ref{gt:1.0}), with $a:=\sqrt R\ge bc^{1/3}$, and define the nonnegative band moments
\begin{equation}
B_1:=\frac1R\int_T^{\Delta(-R)}(-\tilde u)\,dm,\qquad B_2:=\int_{\Delta(-R)}^\infty dm.
\end{equation}
Put $\varphi_0:=C_Dc^{-1/12}$ and $\mathcal D:=\{\tilde u':\operatorname{Im}\tilde u'\ge0,\ R-1\le|\tilde u'|\le R+1,\ \sin\varphi'\ge\varphi_0\}$ ($\tilde u'=|\tilde u'|e^{i(\pi-2\varphi')}$, $\varphi'\in(0,\pi/2]$). Say that $(\widetilde\Psi,dm)$ satisfies $(\mathrm{Env}_L)$ ($L\ge1$) if
\begin{equation}
|\widetilde\Psi(\tilde u')|\le L\,|e(\tilde u')|\,(\operatorname{Re}\sqrt{\tilde u'})^{-1/2}\,|\tilde u'|^{-5/4}\,(\sin\varphi')^{-1}\qquad(\tilde u'\in\mathcal D).
\label{teb:env}
\end{equation}
Assume that there exist constants $C_0,C_1,\kappa_*,\kappa,\eta_0>0$ and $D_1\ge0$ (independent of $c$ and the violator) and an a-priori envelope class of type \textup{(I)} or \textup{(II)} below such that for every violator with $c\ge c_2$:
\begin{enumerate}
\tagitem{teb:B1}{(B1)} \emph{(A-priori envelope and transport.)} On $|\tilde u|\le \Wwin_c^2$, $\tilde u\notin(-\infty,0]$, either:
\begin{itemize}
\item[\textup{(I)}] $|\widetilde\Psi(\tilde u)|\le C_0|e(\tilde u)|(\operatorname{Re}\sqrt{\tilde u})^{-1/2}$ (set $k_0:=9$), or
\item[\textup{(II)}] $|\widetilde\Psi(\tilde u)|\le C_0|e(\tilde u)|e^{\upsilon_c\operatorname{Re}\sqrt{\tilde u}}|\tilde u|^{-1/2}(\operatorname{Re}\sqrt{\tilde u})^{-1}$ with $0\le\upsilon_c\le C_0c^{-1/3}\log c$ (set $k_0:=5$).
\end{itemize}
Moreover, $dm\ge0$ on $[T,\infty)$, $\int dm\le0$, $|\widetilde\Psi(v)\,dv-\nu|\le r_\infty\,dv$ as an inequality of total-variation measures on $I=[-\Wwin_c^2,\Wwin_c^2]$, where $\nu=(\Delta^{-1})_*(dm|_{\Delta(I)})$ is the pushforward of the physical signed measure (in particular it has no atoms in the chart), with $r_\infty\le C_0c^{1/3}e^{-\kappa c}$, and $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\,dv=\int_0^{\Delta(-R')}dm+O(ce^{-\kappa c})$ for $0\le R'\le \Wwin_c^2$.
\tagitem{teb:B2}{(B2)} \emph{(Local $C^1$ stability.)} $\tilde x\le\min(\delta_*,\eta_0,\tfrac12)$ (in particular $\tilde u_T\in[-|u_*|-1,0)$), $|\widetilde\Psi'|\le C_1$ on $[u_*-1,u_*+1]$, and $\widetilde\Psi(u_*+\tilde x/2)\ge\kappa_*\tilde x-r_\infty$. If $\alpha\ne0$, there is in addition a point $\tilde u_{1,c}$ with $|\tilde u_{1,c}-u_1|\le D_1c^{-1/3}$, $\widetilde\Psi(\tilde u_{1,c})\ge-r_\infty$, and $\widetilde\Psi'\ge0$ on $[u_1-\eta_0,u_1+\eta_0]$ (if $\alpha=0$, set $D_1:=0$).
\end{enumerate}
Consider also the feedback hypothesis (for a constant $C_{\mathrm{fb}}\ge1$, without loss of generality, independent of $c$ and the violator):
\begin{enumerate}
\tagitem{teb:B3}{(B3)} \emph{(Two-edge feedback.)} Every violator with $c\ge c_2$ satisfies $(\mathrm{Env}_{L'})$ for $L':=C_{\mathrm{fb}}\bigl(c^{1/3}(B_1+B_2)+1\bigr)$.
\end{enumerate}
Then, enlarging $c_2$ if necessary (depending only on the constants above and $\alpha$), \ref{teb:B1} gives existence of the least $L=L(\widetilde\Psi)\ge1$ satisfying $(\mathrm{Env}_L)$ with $1\le L\le Cc^\gamma$, \ref{teb:B1}--\ref{teb:B2} imply \textup{(1)} below, and \ref{teb:B1}--\ref{teb:B3} imply \textup{(2)--(3)} below (with $C_X,C_*,L_\sharp,K_{\mathrm{bs}}$ depending only on the constants above and $\alpha$):
\begin{enumerate}
\item[\textup{(1)}] $B_1+B_2\le C_X(1+\log L)\,c^{-1/3}$;
\item[\textup{(2)}] $L\le C_*(1+\log L)$, hence $L\le L_\sharp$;
\item[\textup{(3)}] $K=c^{1/3}(\tilde u_T-u_*)\le K_{\mathrm{bs}}$;
\item[\textup{(4)}] \emph{(All-level Hermite--Biehler extension.)} More generally, let $(P,Q)$, $N=P\Ai+Q\Ai'$, $m_0$, real simple zeros $t_1>t_2>\cdots$ ($u_*:=t_{m_0}\le a_1<0$, $\delta_*:=t_{m_0}-t_{m_0+1}>0$), weights $w_n^*:=N'(t_n)^2/D(t_n)>0$, and good-circle bound $|P_{N,R}(H)-I_R(H)|\le C_N\oint_{|u|=R}|H|/|e|\,|du|$ ($R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$ good for $N$) be as in \ref{teb:quant_c1_hb} (which fixes the notation $N$, $t_j$, $w_n^*$, $\kappa_*$), and replace \ref{teb:B2} by \textlabel{teb:B2HB}{(B2$_{\mathrm{HB}}$)}\ref{teb:B2HB}: $\tilde x:=\tilde u_T-t_{m_0}\in(0,\min(\delta_*,\eta_0,\frac12)]$, $|\widetilde\Psi'|\le C_1$ on $\bigcup_{j\le m_0}[t_j-1,t_j+1]$, $\widetilde\Psi(t_{m_0}+\theta\tilde x)\ge2\kappa_*(1-\theta)\tilde x-r_\infty$ for all $\theta\in(0,1)$, and $|\tilde u_{j,c}-t_j|\le D_1c^{-1/3}$ with $\widetilde\Psi(\tilde u_{j,c})\ge-r_\infty$ ($1\le j<m_0$). Then \ref{teb:B1}+\ref{teb:B2HB} imply \textup{(1)}, and \ref{teb:B1}+\ref{teb:B2HB}+\ref{teb:B3} imply \textup{(2)} and $K=c^{1/3}(\tilde u_T-t_{m_0})\le K_{\mathrm{bs}}$.
\item[\textup{(5)}] \emph{Vacuum error and weak feedback.} In either setting,
allow $\int dm\le\eta_{\mathrm{vac}}$ with
$0\le\eta_{\mathrm{vac}}\le C_{\mathrm{vac}}c^{-1/3}$ in \ref{teb:B1}.
In the Hermite--Biehler setting it suffices to assume the terminal slope
at one fixed $\theta\in(0,\tfrac12]$ with
$2\theta C_1\sum_{j<m_0}1/w_j^*\le\kappa_* /(4w_{m_0}^*)$.
Then \textup{(1)} holds and $K\le C(1+\log L)$ (with constants also depending on $C_{\mathrm{vac}}$ and the chosen $\theta$).
If, additionally, every violator satisfies $(\mathrm{Env}_{L'})$ with
$L'=C_{\mathrm{fb}}(c^{1/3}(B_1+B_2)+\Upsilon_c)$ for a
deterministic $\Upsilon_c\ge1$, then
$L\le C'\Upsilon_c$ and $K\le C''(1+\log\Upsilon_c)$.
\item[\textup{(6)}] \emph{Near-threshold one-level tests.} For $\alpha=0$ replace $\tilde x>0$ and (B2) by $|\tilde u_T-a_1|\le K_1c^{-1/3}$ with fixed $K_1$ and $|\widetilde\Psi'|\le C_1$ on $[a_1-1,a_1+1]$. Assume (B1), which includes $\int dm\le0$, and (B3) for these tests. Then (1)--(2) hold, with constants also depending on $K_1$. No terminal slope is required.
\end{enumerate}
\end{result}

\begin{proof}
Set $\eta_{\mathrm{vac}}=0$ in the original hypotheses (and keep the stated allowance in (5)). Under \ref{teb:B1}, the ratio of the a-priori bound to the weight in \eqref{teb:env} on $\mathcal D$ is $\le C c^{5/6}$ in type~(I) and $\le Cc^{1/3}e^{\upsilon_c \Wwin_c}\le Cc^{1/3+C'b}$ in type~(II); hence $1\le L\le Cc^\gamma$ for a fixed $\gamma>0$, so $\log L=O(\log c)$.

For (6) take $D_1=0$, $\eta_0=\min(\delta_*/2,1/2)$; the threshold is negative and lies in a fixed bounded interval for large $c$, so the following arc and line estimates apply to it as well.

For any $\ell\in(0,\min(\delta_*,\eta_0,\tfrac12)]$ and integer
$1\le k\le R/5$, set $H(u)=(1+u/R)^{k+1}\widetilde\Psi(u+\ell)$ and
$I_R(H)=\int_{-R}^{R}H$. Use the Airy, Clark or Hermite--Biehler
quadrature on its good circle, as in \ref{ap:thmD}
and \ref{gt:1.0pp}. In each case the node sum $P_R(H)$ obeys
\[
 |P_R(H)-I_R(H)|\le C_N\,\mathrm{Arc},\qquad
 \mathrm{Arc}=\oint_{|u|=R}\frac{|H(u)|}{|e(u)|}\,|du| .
\]
We estimate the three pieces.

\emph{Arc.} Parametrise $|u|=R$ on $\operatorname{Im}u>0$ by $u=Re^{i(\pi-2\varphi)}$, $\varphi\in(0,\pi/2)$ (lower half by conjugation). Then $|1+u/R|=2\sin\varphi$, $|du|=2a^2\,d\varphi$, $\operatorname{Re}\sqrt u=a\sin\varphi$; by \ref{ap:E3} among the standard inputs of \ref{ap:thmD}, $|e(u+\ell)|\le|e(u)|e^{-2\ell a\sin\varphi}$ and $\operatorname{Re}\sqrt{u+\ell}\ge a\sin\varphi$; moreover $|u+\ell|\in[R-1,R+1]$ and the angle $\varphi'$ of $u+\ell$ satisfies $\sin\varphi'\ge\sin\varphi$.
\begin{itemize}
\item On the covered arc $\sin\varphi\ge\varphi_0$ we have
$u+\ell\in\mathcal D$. The envelope gives
\begin{equation}
 \frac{|H|}{|e|}\le
 CL\,2^{k+1}a^{-3}(\sin\varphi)^{k-1/2}e^{-2\ell a\sin\varphi}.
\end{equation}
Use $2\varphi/\pi\le\sin\varphi\le\varphi$ and integrate
$\varphi^{k-1/2}e^{-s\varphi}$ with $s=4\ell a/\pi$. This gives
\begin{equation}
\mathrm{Arc}_{\mathrm{cov}}\le C_aL\,a^{-1}\,2^{k+1}\Gamma(k+\tfrac12)\Bigl(\frac{\pi}{4\ell a}\Bigr)^{k+1/2}.
\label{teb:arccov}
\end{equation}
\item On the uncovered wedge $\sin\varphi<\varphi_0$: in type~(I), $|H|/|e|\le C_0(2\sin\varphi)^{k+1}(a\sin\varphi)^{-1/2}$ integrates (with $\varphi\le\frac\pi2\sin\varphi$) to $\mathrm{Arc}_{\mathrm{unc}}\le C_a^{k+3/2}a^{3/2}\varphi_0^{k+3/2}\le C_a'^{k+3/2}c^{1/2-(k+3/2)/12}$; in type~(II), $\operatorname{Re}\sqrt{u+\ell}\le a\sin\varphi+O(\ell/a)=O(c^{1/4})$ makes $\upsilon_c\operatorname{Re}\sqrt{u+\ell}=O(c^{-1/12}\log c)=O(1)$, so $|H|/|e|\le C(2\sin\varphi)^{k+1}a^{-2}(\sin\varphi)^{-1}$ integrates to $\mathrm{Arc}_{\mathrm{unc}}\le C_a'^{k+1}\varphi_0^{k+1}=C_a'^{k+1}c^{-(k+1)/12}$. Once $c\ge(C_a')^{12}$ (so $C_a'c^{-1/12}\le1$), every $k\ge k_0$ obeys $\mathrm{Arc}_{\mathrm{unc}}\le C_{\mathrm{unc}}\,c^{-3/8}\ll c^{-1/3}$ with $C_{\mathrm{unc}}:=(C_a')^{k_0+3/2}$ independent of $k$ (since $\frac12-\frac{9+3/2}{12}=-\frac38$ in type~(I) and $-\frac{5+1}{12}=-\frac12<-\frac38$ in type~(II)).
\end{itemize}

\emph{Line.} Put $W(v):=(1+(v-\ell)/R)^{k+1}$, $B_1^{(k)}:=\int_T^{\Delta(-R+\ell)}\min(1,\frac{(k+1)\tilde v}{R})\,dm\ge0$ ($\tilde v:=-\tilde u$) and $B_2':=\int_{\Delta(-R+\ell)}^\infty dm\ge0$. There are no atoms at the splitting points in the chart by \ref{teb:B1}. Splitting $[T,\Delta(-R)]=[T,\Delta(-R+\ell)]\cup(\Delta(-R+\ell),\Delta(-R)]$ (since $\Delta$ is decreasing), using $\tilde v/R\le\min(1,(k+1)\tilde v/R)$ on the first interval and $\tilde v/R\le1$ on the second, and combining the second with $B_2=\int_{\Delta(-R)}^\infty dm$ yields $B_1+B_2\le B_1^{(k)}+B_2'$. Writing $I_R(H)=\int_{-R+\ell}^{R+\ell}\widetilde\Psi-\int_{-R+\ell}^{R+\ell}(1-W)\widetilde\Psi$: by \ref{teb:B1}, $\int_{-R+\ell}^{R+\ell}\widetilde\Psi\le\int dm-B_2'+O(e^{-R^{3/2}})+O(ce^{-\kappa c})\le-B_2'+\eta_{\mathrm{vac}}+O(ce^{-\kappa' c})$ (for $v\in[R+\ell,\Wwin_c^2]$, $|\widetilde\Psi|\le Ce^{-v^{3/2}}$ in both types; $\kappa'=\min(\kappa,b^3)>0$). On the band $v<\tilde u_T<0$, $1-W\ge(1-e^{-1})\min(1,(k+1)\tilde v/R)$ and $\widetilde\Psi\,dv\ge\nu-r_\infty\,dv$, giving $-\int_{\mathrm{band}}(1-W)\widetilde\Psi\le-0.63B_1^{(k)}+Rr_\infty$. On the lobe $v\in[\tilde u_T,0]$, $|1-W|\le C(k+1)/R$ and $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\widetilde\Psi|\le1+O(\Wwin_c^2r_\infty)$; on $v\in(0,1]$ use the same total-variation bound, since $|W-1|\le C(k+1)/R$ there; on $v\in[1,R+\ell]$, $|W-1|\le\frac{(k+1)(v+1)}{R}e^{(k+1)(v+1)/R}$ with $(k+1)(v+1)/R\le v/2$ for $v\ge1$ ($k\le R/5$), while $|\widetilde\Psi|\le C(1+v)^{-1/4}e^{-v^{3/2}}$ (absorbing $e^{\upsilon_c\sqrt v}$ in type~(II)), giving $\le C(k+1)/R$. Hence
\begin{equation}
I_R(H)\le-0.63\,B_1^{(k)}-B_2'+\eta_{\mathrm{vac}}+\frac{C_a(k+1)}{R}+Rr_\infty+O(ce^{-\kappa' c}).
\label{teb:line}
\end{equation}

\emph{Nodes.} We use $t_n,w_n^*$ for the nodes and weights of
the chosen rule, and $m$ for the terminal index. This is $m=1$ for
Airy and $m=2$ for Clark under \ref{teb:B2}, and $m=m_0$ under
\ref{teb:B2HB}. Write $w_n=(1+t_n/R)^{k+1}$. For
$k=O(\log c)$ the factors at $n\le m$ lie in $[3/4,5/4]$,
while $0<w_n\le1$ for $n>m$ with $|t_n|<R$. By \ref{gt:1.0p}(3), each large-index inverse weight is comparable to the adjacent node gap, so $\sum_{|t_n|<R}w_n/w_n^*=O(R)$, using $k=O(\log c)$ at the finitely many positive nodes.
Take $0<\ell\le\min(\delta_*,\eta_0,\tfrac12)$ with
$\ell\ge D_1 c^{-1/3}$. For $n>m$, $t_n+\ell\le u_*<\tilde u_T$,
so $\widetilde\Psi(t_n+\ell)\ge-r_\infty$ by transport. In (6), $m=1$ and instead $a_n+\ell\le a_1-\delta_*/2<\tilde u_T$ for $n\ge2$ and large $c$.
At the terminal node, comparison with the value at $\tilde u_T$
when $t_m+\ell>\tilde u_T$ gives
$\widetilde\Psi(t_m+\ell)\ge-r_\infty-C_1\ell$ for a violator. In (6) the same argument gives $-r_\infty-C_1(\ell+K_1c^{-1/3})$; for the first shift $\ell=\lambda k c^{-1/3}$ chosen below this is $-r_\infty-O(\ell)$.
Under \ref{teb:B2} the prescribed Clark node, when present, contributes
at least $-r_\infty$ before weighting, by monotonicity.
Under \ref{teb:B2HB} the mean-value theorem gives
$\widetilde\Psi(t_j+\ell)\ge-r_\infty-2C_1\ell$ for $j<m$.

Thus the two node estimates, with constants depending on the fixed data, are
\begin{equation}
 P_R(H)\ge-C_N\ell-C_NRr_\infty,\qquad
 P_R(H)\big|_{\ell=\theta\tilde x}\ge a_N\tilde x-C_NRr_\infty
 \quad(a_N>0).
 \label{teb:nodes}
\end{equation}
Here $P_R$ denotes the corresponding quadrature on the good circle.
For the second estimate take $\theta=1/2$ under \ref{teb:B2}.
Under \ref{teb:B2HB}, choose and fix $\theta\in(0,\tfrac12]$ satisfying the inequality in (5); it exists because there are only finitely many prescribed nodes. The terminal contribution
before the transport error is at least
$3\kappa_*\tilde x/(4w_m^*)$. The total loss at prescribed sites
is at most $(5/2)C_1\theta\tilde x\sum_{j<m}1/w_j^*$.
The restriction on $\theta$ in \textup{(5)} makes the difference
at least $\kappa_*\tilde x/(4w_m^*)$.
The transport errors are bounded by $r_\infty$ times the node-weight sum $O(R)$ above.
The second estimate is used only when $\theta\tilde x$
is in the allowed range of shifts, and is not needed in (6). The first estimate holds for (6) with the first shift chosen below.

\emph{Band mass and terminal displacement.}
By Legendre's duplication formula $\Gamma(k+\frac12)=\sqrt\pi\,(2k)!/(4^kk!)$. The Stirling ratio $s_n:=n!/(\sqrt{2\pi n}\,(n/e)^n)$ decreases in $n$, so $\Gamma(k+\frac12)=\sqrt{2\pi}\,(s_{2k}/s_k)\,k^ke^{-k}\le\sqrt{2\pi}\,k^ke^{-k}$ for every integer $k\ge1$. Whenever $\ell a\ge\frac{\pi}{2}k$, we have $\frac{\pi}{4\ell a}\le\frac1{2k}$, so \eqref{teb:arccov} simplifies for every $k\ge1$ to
\begin{equation}
2^{k+1}\Gamma(k+\tfrac12)\Bigl(\frac{\pi}{4\ell a}\Bigr)^{k+1/2}\le\sqrt{2\pi}\,k^ke^{-k}\cdot2^{k+1}(2k)^{-k-1/2}=2\sqrt\pi\,k^{-1/2}e^{-k}\le4e^{-k}.
\label{teb:stirling}
\end{equation}
Put $\varsigma=c^{-1/3}$ and
$k=\max(k_0,\lceil\log L\rceil)$. Whenever $\ell a\ge\pi k/2$,
\eqref{teb:arccov} and \eqref{teb:stirling} now give
$\mathrm{Arc}_{\mathrm{cov}}\lesssim\varsigma$.
Also $\mathrm{Arc}_{\mathrm{unc}}=O(c^{-3/8})$,
$(k+1)/R=O(\varsigma^2\log c)$, and
$\eta_{\mathrm{vac}}=O(\varsigma)$, including $\eta_{\mathrm{vac}}=0$.

First choose $\ell=\lambda k\varsigma$ with
$\lambda=\max(\pi/(2b),D_1/k_0)$.
This satisfies the shift restrictions for large $c$.
Combining the first bound in \eqref{teb:nodes} with
\eqref{teb:line} and the arc bounds gives
\[
 B_1+B_2\le B_1^{(k)}+B_2'
 \ \lesssim\ (k+1)\varsigma .
\]
For (6) this already proves (1), and the closure below gives (2). In the other cases, if $K\le\max(D_1/\theta,\pi k/(2b\theta))$ then
$K=O(k+1)$. Otherwise use $\ell=\theta\tilde x$,
which satisfies both $\ell\ge D_1\varsigma$ and $\ell a\ge\pi k/2$.
The second bound in \eqref{teb:nodes}, the same arc estimates and
\eqref{teb:line} with the nonpositive band terms dropped give
$a_N\tilde x\lesssim\varsigma$. This proves $K=O(1+\log L)$
without feedback.

\emph{Closure.}
By minimality of $L$, the feedback in \textup{(5)} now gives
$L\le C(1+\log L+\Upsilon_c)$. For large enough $L$ the logarithmic
term is at most $L/2$, so $L\lesssim\Upsilon_c$. Substituting in the
displacement estimate gives $K=O(1+\log\Upsilon_c)$.
With $\eta_{\mathrm{vac}}=0$ and $\Upsilon_c=1$, this also proves
\textup{(1)--(4)} under their respective hypotheses and \textup{(1)--(2)} for (6).
\end{proof}

\subsection*{Band reduction and Mellin transport}

The band reduction is built from two elementary estimates for functions on the Mellin strip: the Poisson representation by the two edges of the strip, with bounds on its kernel (\ref{teb:kernel}), and an estimate for oscillatory integrals along an edge (\ref{teb:edge-osc}).

\begin{result}[strip Poisson representation and kernel bounds]{Lemma}\label{teb:kernel}\label{lem:strip-poisson}
For $\zeta_0=\sigma_0+i\eta_0$ with $0<\sigma_0<1$ and $\rho:=|\zeta_0|$, define the edge Poisson kernels on the strip $0<\operatorname{Re}\zeta<1$ by
\begin{equation}
p(s):=\frac{\tfrac12\sin\pi\sigma_0}{\cosh\pi s-\cos\pi\sigma_0},\qquad
p_1(s):=\frac{\tfrac12\sin\pi\sigma_0}{\cosh\pi s+\cos\pi\sigma_0}.
\label{teb:kernels}
\end{equation}
\begin{enumerate}
\item[(a)] Both kernels are positive, even and unimodal on $\R$, with exact masses $\int_\R p=1-\sigma_0$ and $\int_\R p_1=\sigma_0$. For any bounded holomorphic function $H$ on $0<\operatorname{Re}\zeta<1$, continuous up to the boundary, satisfying $H(1-\zeta)=\varepsilon H(\zeta)$ ($\varepsilon\in\{\pm1\}$),
\begin{equation}
H(\zeta_0)=\int_\R Q(\tau)\,H(i\tau)\,d\tau,\qquad Q(\tau):=p(\tau-\eta_0)+\varepsilon\,p_1(\tau+\eta_0).
\label{teb:poisson}
\end{equation}
\item[(b)] Assume $0<\sigma_0\le0.04$, and put $r:=\sqrt{s^2+\sigma_0^2}$ and $\mathcal Q(\tau):=p(\tau-\eta_0)+p_1(\tau+\eta_0)\ge|Q(\tau)|$. Then:
\begin{itemize}
\item[\textup{(K1)}] $p(s)\le\sigma_0e^{-\pi|s|/2}/r^2$, and $p(0)=\tfrac12\cot(\pi\sigma_0/2)\le1/(\pi\sigma_0)$;
\item[\textup{(K2)}] $|p'(s)|\le\pi(1+1/r)\,p(s)$;
\item[\textup{(K3)}] $p_1(s)\le\pi\sigma_0e^{-\pi|s|}$ and $|p_1'(s)|\le\pi\,p_1(s)$;
\item[\textup{(K4)}] $\mathrm{TV}_\R(Q)\le\cot(\pi\sigma_0/2)+\pi\sigma_0\le1/\sigma_0$;
\item[\textup{(Q-a)}] $\mathcal Q\le1/\sigma_0$ on $\R$, and $\int_J|Q'|\le1/\sigma_0$ for every interval $J$;
\item[\textup{(Q-b)}] for $|\tau|\ge2\rho$ (so $|\tau\mp\eta_0|\ge|\tau|/2$), $\mathcal Q(\tau)\le4\sigma_0(1+\tau^{-2})e^{-\pi|\tau|/4}$ and $|Q'(\tau)|\le\pi(1+2/|\tau|)\mathcal Q(\tau)$; hence on any block $J=[s,2s]\subset\{|\tau|\ge2\rho\}$, $q_J:=\sup_{\pm J}\mathcal Q\le4\sigma_0(1+s^{-2})e^{-\pi s/4}$ and $v_J:=\int_{\pm J}|Q'|\le2\pi(s+2)q_J$.
\end{itemize}
\end{enumerate}
\end{result}

\begin{proof}
(a) Put $\theta:=\pi\sigma_0\in(0,\pi)$ and $K(\zeta):=\pi i\bigl[(e^{i\pi(\zeta-\zeta_0)}-1)^{-1}-(e^{i\pi(\zeta+\bar\zeta_0)}-1)^{-1}\bigr]$. The poles of the two terms are $\zeta_0+2k$ and $-\bar\zeta_0+2k$ ($k\in\mathbb Z$); since $0<\sigma_0<1$, the only one in the closed strip $0\le\operatorname{Re}\zeta\le1$ is $\zeta_0$, and it is a simple pole of $K$ with residue $1$. Apply Cauchy's formula to $HK$ on the rectangle with vertices $\pm iT$, $1\pm iT$ ($H$ is holomorphic inside and continuous on the closed rectangle). On the horizontal sides $|e^{i\pi(\zeta-\zeta_0)}|=|e^{i\pi(\zeta+\bar\zeta_0)}|=e^{\mp\pi(T\mp\eta_0)}$ at $\operatorname{Im}\zeta=\pm T$, so $K=O(e^{-\pi(T-|\eta_0|)})$ there, and since $H$ is bounded these sides contribute $o(1)$ as $T\to\infty$. On the vertical sides put $s=\tau-\eta_0$ and $a=e^{-\pi s}$. At $\zeta=i\tau$ the two exponentials are $ae^{\mp i\theta}$, and
\begin{equation}
\frac1{ae^{-i\theta}-1}-\frac1{ae^{i\theta}-1}=\frac{2ia\sin\theta}{a^2-2a\cos\theta+1}=\frac{i\sin\theta}{\cosh\pi s-\cos\theta},
\end{equation}
so $K(i\tau)=-\pi\sin\theta/(\cosh\pi s-\cos\theta)$. At $\zeta=1+i\tau$ the exponentials are $-ae^{\mp i\theta}$ and the same computation gives $K(1+i\tau)=\pi\sin\theta/(\cosh\pi s+\cos\theta)$. Traversing the left edge downward and the right edge upward, and letting $T\to\infty$ (the integrals converge absolutely, as $H$ is bounded and $p,p_1\in L^1$),
\begin{equation}
H(\zeta_0)=\frac1{2\pi i}\oint HK\,d\zeta=\int_\R p(\tau-\eta_0)H(i\tau)\,d\tau+\int_\R p_1(\tau-\eta_0)H(1+i\tau)\,d\tau.
\end{equation}
The masses are $\int_\R(\cosh x\mp\cos y)^{-1}dx=2(\pi-y)/\sin y$ resp.\ $2y/\sin y$ for $y=\pi\sigma_0$ (as a check, $H\equiv1$ gives total mass $1$). Substituting $H(1+i\tau)=\varepsilon H(-i\tau)$ and $\tau\mapsto-\tau$ in the second integral gives \eqref{teb:poisson}.

(b) Write $x=\pi s$ and $y=\pi\sigma_0\le0.04\pi<0.126$, so $\pi r=\sqrt{x^2+y^2}$ and $p'(s)/p(s)=-\pi\sinh x/(\cosh x-\cos y)$.
\begin{itemize}
\item \emph{(K1):} Clearly $p(0)=\frac{\sin y}{2(1-\cos y)}=\frac12\cot(y/2)\le1/y=1/(\pi\sigma_0)$. For $|x|\le2$, $\cosh x-1\ge x^2/2$ and $1-\cos y\ge\frac12y^2(1-y^2/12)\ge0.998\,y^2/2$, so $\cosh x-\cos y\ge0.998\,(x^2+y^2)/2$; with $\sin y\le y$ and $e<2.72<3.13<0.998\pi$,
\begin{equation}
p(s)\le\frac{y}{0.998\,(x^2+y^2)}=\frac{\sigma_0}{0.998\,\pi r^2}\le\frac{e}{0.998\pi}\,\frac{\sigma_0e^{-|x|/2}}{r^2}<\frac{\sigma_0e^{-|x|/2}}{r^2}.
\end{equation}
For $|x|\ge2$, $\cos y\le1$ gives $p(s)\le\frac{y}{2(\cosh x-1)}$. Now $(\cosh x-1)e^{-|x|/2}=\frac12(1-e^{-|x|})^2e^{|x|/2}$. On $(0,\infty)$, $t\mapsto e^{t/2}/t^2$ attains its unique minimum at $t=4$, with value $e^2/16$; since $1-e^{-|x|}\ge1-e^{-2}$ for $|x|\ge2$,
\begin{equation}
(\cosh x-1)e^{-|x|/2}\ge\frac{(e-e^{-1})^2}{32}\,x^2>0.172\,x^2.
\end{equation}
Meanwhile $(x^2+y^2)/(2\pi)\le\frac{1+(0.04\pi/2)^2}{2\pi}x^2<0.160\,x^2$, whence $\frac{y}{2(\cosh x-1)}\le\frac{\pi ye^{-|x|/2}}{x^2+y^2}=\frac{\sigma_0e^{-|x|/2}}{r^2}$.
\item \emph{(K2):} If $|x|\ge y$, then $\sqrt{x^2+y^2}\le\sqrt2\,|x|<\frac\pi2|x|$, so $\frac{\sinh|x|}{\cosh x-\cos y}\le\frac{\sinh|x|}{\cosh x-1}=\coth(|x|/2)\le1+\frac2{|x|}\le1+\frac\pi{\sqrt{x^2+y^2}}$. If $|x|<y$, then $\sinh|x|\le|x|\cosh y\le1.008\,|x|$ and $\cosh x-\cos y\ge0.998\,(x^2+y^2)/2$, so $\frac{\sinh|x|}{\cosh x-\cos y}\le\frac{2.03\,|x|}{x^2+y^2}\le\frac{1.02}{y}<\frac\pi{\sqrt{x^2+y^2}}$ (as $1.02\sqrt2<\pi$).
\item \emph{(K3):} $\cosh x+\cos y\ge\cosh x\ge\frac12e^{|x|}$, $\sin y\le y$, and $|\sinh x|\le\cosh x+\cos y$.
\item \emph{(K4):} Unimodality gives $\mathrm{TV}_\R(p)=2p(0)=\cot(\pi\sigma_0/2)$ and $\mathrm{TV}_\R(p_1)=2p_1(0)=\frac{\sin y}{1+\cos y}\le y=\pi\sigma_0$ (as $\cos y>0$). Using $t\cot t\le1$ on $(0,\pi/2)$, $\sigma_0\cot(\pi\sigma_0/2)+\pi\sigma_0^2\le\frac2\pi+\pi(0.04)^2<0.65<1$.
\item \emph{(Q-a)--(Q-b):} (Q-a) follows from $p\le p(0)\le1/(\pi\sigma_0)$, $p_1\le\pi\sigma_0/2$ and (K4). For $|\tau|\ge2\rho$, $|\tau\mp\eta_0|\ge|\tau|/2$ and $r\ge|\tau|/2$, so (K1)--(K3) give $\mathcal Q(\tau)\le4\sigma_0\tau^{-2}e^{-\pi|\tau|/4}+\pi\sigma_0e^{-\pi|\tau|/2}\le4\sigma_0(1+\tau^{-2})e^{-\pi|\tau|/4}$ and $|Q'(\tau)|\le\pi(1+2/|\tau|)\mathcal Q(\tau)$; integrating over $\pm J$ of total length $2s$ gives $v_J\le2s\cdot\pi(1+2/s)q_J=2\pi(s+2)q_J$.
\end{itemize}
\end{proof}

\begin{result}[oscillatory edge estimate]{Lemma}\label{teb:edge-osc}
Let $w=w(\tau)\in C^1((0,\infty))$ satisfy $w'(\tau)>0$, let a real phase $\phi\in C^2(w((0,\infty)))$ have monotone first derivative $\phi'(w)$, and fix $\tau_0\ge0$, $A>0$, $b_0>0$, and $N\in\R$. Suppose that
\begin{equation}
 |\phi'(w(\tau))|\ge b_0\min(\tau^2,1)\quad(\tau>2\tau_0),\qquad
 |\phi'(w(\tau))|\ge b_0\min(\tau_0^2,1)\quad(0<\tau<\tau_0/2),
\end{equation}
and $|\phi''(w(\tau))|\ge b_0\tau_0/(1+\tau_0^3)$ on $\tau_0/2\le\tau\le2\tau_0$ when $\tau_0>0$. Let the amplitude $h:(0,\infty)\to\C$ be continuous and of locally bounded variation, vanish for $\tau\le2Ac^{-1/3}$, and satisfy
\begin{equation}
 \sup_{J}|h|+\mathrm{TV}_J(h)\le M s^{5/2}(1+s)^N e^{-s^2}
 \qquad(J\subseteq[s,2s],\ s>0).
\end{equation}
Then for $c\ge1$,
\begin{equation}\label{teb:edge-osc-est}
 \left|\int_{\tau>0} h(\tau)\,e^{ic\phi(w(\tau))}\,dw(\tau)\right|
 \le C M\left(c^{-1}+c^{-1/2}\min(\tau_0^2,1)
                      \mathbf 1_{\{\tau_0>Ac^{-1/3}\}}\right),
\end{equation}
where $C$ depends only on $b_0$ and $N$. Here the integral is the improper Riemann--Stieltjes integral $\lim_{a\downarrow0,\,b\to\infty}\int_a^b h(\tau)e^{ic\phi(w(\tau))}\,dw(\tau)$, which exists; no growth bound on $w'$ is assumed. When $hw'\in L^1((0,\infty))$ (for instance if $w'$ grows at most polynomially, as in every application below) it coincides with the Lebesgue integral $\int_0^\infty h(\tau)w'(\tau)e^{ic\phi(w(\tau))}\,d\tau$.
\end{result}
\begin{proof}
On each compact $[a,b]\subset(0,\infty)$ the substitution $u=w(\tau)$ turns the integral into $\int_{w(a)}^{w(b)}(h\circ w^{-1})(u)e^{ic\phi(u)}\,du$, so $w'$ does not enter the estimates below. Each bound below holds for every subinterval of a dyadic block with the same constant, and the dyadic bounds are summable, so the truncated integrals are Cauchy as $a\downarrow0$, $b\to\infty$; the limit exists and obeys the same bound. Since $w=w(\tau)$ is strictly increasing and $C^1$, $h\circ w^{-1}$ is continuous and of locally bounded variation on $w((0,\infty))$, with the same supremum and total variation on $w(J)$ as $h$ on $J$.
For any compact interval on which $\phi'$ is monotone and
$|\phi'|\ge\lambda>0$, the first-derivative van der Corput
estimate~\cite{Stein1993} bounds the integral by
$C(c\lambda)^{-1}(\sup|h|+\mathrm{TV}(h))$.
For $|\phi''|\ge\lambda>0$, the
second-derivative estimate gives
$Cc^{-1/2}\lambda^{-1/2}(\sup|h|+\mathrm{TV}(h))$.
Split $(0,\infty)$ at $\tau_0/2$ and $2\tau_0$
(the middle interval is empty when $\tau_0=0$), and subdivide
$(2\tau_0,\infty)$ and $(0,\tau_0/2)$ into dyadic intervals $[2^k\tau_0,2^{k+1}\tau_0]$ ($k\ge1$ resp.\ $k\le-2$; for $\tau_0=0$, into $[2^k,2^{k+1}]$, $k\in\mathbb Z$).

On the upper region $\tau>2\tau_0$, the first-derivative
bound and the amplitude hypothesis give, after summing,
\begin{equation}
 \frac{CM}{c}
 \sum_{\text{dyadic }s}
 \frac{s^{5/2}(1+s)^N e^{-s^2}}{\min(s^2,1)}
 \le\frac{CM}{c}.
\end{equation}
Indeed, $(1+s)^N\le2^{\max(N,0)}$ on $s\le1$, so the summands are $O(s^{1/2})$ for $s\le1$
(a convergent geometric sum toward zero), and are
summable by Gaussian decay for $s\ge1$.
If $\tau_0>0$, the lower region $0<\tau<\tau_0/2$ has
$|\phi'|\ge b_0\min(\tau_0^2,1)$.
The sum of its dyadic amplitude bounds is at most
$CM\min(\tau_0^{5/2},1)$: for $\tau_0\le1$
use $(1+s)^N\le2^{\max(N,0)}$ and the geometric sum in $s^{5/2}$, and for
$\tau_0\ge1$ use the global Gaussian sum.
Dividing by $b_0\min(\tau_0^2,1)$ yields $CM/c$,
since $\tau_0^{5/2}/\tau_0^2=\tau_0^{1/2}\le1$
when $\tau_0\le1$.

For $\tau_0>0$, cover the middle interval
$[\tau_0/2,2\tau_0]=[\tau_0/2,\tau_0]\cup[\tau_0,2\tau_0]$ by two dyadic
blocks. Its amplitude supremum and total variation
are at most
$CM\tau_0^{5/2}(1+\tau_0)^{\max(N,0)}(1+\tau_0/2)^{\min(N,0)}e^{-\tau_0^2/4}$.
The second-derivative lower bound therefore gives
\begin{equation}
 \frac{CM}{\sqrt c}\,
 \tau_0^2(1+\tau_0^3)^{1/2}
 (1+\tau_0)^{\max(N,0)} e^{-\tau_0^2/4}
 \le \frac{CM}{\sqrt c}\min(\tau_0^2,1).
\end{equation}
If $\tau_0\le Ac^{-1/3}$, this middle interval is
contained in $\{\tau\le2Ac^{-1/3}\}$, on which $h=0$;
hence the middle term is absent. The remaining
bounds prove \eqref{teb:edge-osc-est}, with constants
depending only on $b_0$ and $N$.
\end{proof}

\begin{result}[unified strip band reduction and Mellin two-edge feedback]{Proposition}\label{teb:mellin}\label{prop:mellin-feedback}
Let $0<\xi_*<\infty$ (used only in the pure Mellin specialisation and in \ref{teb:MS3}), $M\ge0$, and $b,\kappa_\zeta,A_0,C_W,C_a,C_\nu,C_\tau,\kappa_{\mathrm{sub}},c_1,c_2>0$ be fixed constants with $2\kappa_\zeta b<0.035$, and let $(\widetilde\Psi,dm)$ be a family of strip densities indexed by $c\ge c_2'$ and $\varepsilon\in\{\pm1\}$, with $\Wwin_c^2=2b^2c^{2/3}$, $R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$, $\rho_R:=\kappa_\zeta c^{-1/3}\sqrt R$ (so $\rho_R=\kappa_\zeta b(1+O(c^{-2/3}))$ and $2\rho_R\le0.035$ for large $c$), annulus $\mathfrak A:=\{\rho_R/3\le|\zeta|\le2\rho_R\}$, sector $\mathfrak S:=\{\zeta\in\mathfrak A:\operatorname{Re}\zeta\ge c^{-1/12}|\zeta|\}$, and band moments $B_1,B_2\ge0$ at threshold $T$ as in \ref{teb:bootstrap}. Assume:
\begin{enumerate}
\tagitem{teb:MS1}{(MS1)} \emph{(Strip symmetry and growth.)} $\widetilde W_c(\zeta)$ is holomorphic on $0<\operatorname{Re}\zeta<1$, continuous on $0\le\operatorname{Re}\zeta\le1$, $\widetilde W_c(1-\zeta)=\varepsilon\widetilde W_c(\zeta)$, and $|\widetilde W_c(\zeta)|\le C_W(1+|\zeta|)^M$.
\tagitem{teb:MS2}{(MS2)} \emph{(Edge kernel, damping, and dispersion.)} On $\zeta=i\tau$, $\widetilde W_c(i\tau)=\int_0^\infty\mathcal K(\tau,\xi)\,dm(\xi)$ in the physical coordinate $\xi$ of the band moments, with $\int|dm|=1$ and $dm\ge0$ on $\{\xi\ge T\}$. Optionally on a set $E_{\mathrm{sub}}\subseteq(0,T)$ where the kernel is exponentially damped (the sub-Cardy set in the modular application), $|\mathcal K(\tau,\xi)|\le C_ae^{-\kappa_{\mathrm{sub}}c}$ uniformly in $\tau\in\R$ ($\kappa_{\mathrm{sub}}>0$; take $E_{\mathrm{sub}}=\varnothing$ when none is needed). For $\xi\notin E_{\mathrm{sub}}$,
\begin{equation}
 \mathcal K(\tau,\xi)=a_0(\tau)a_2(\xi)\,e^{c(R_0(\tau;\xi)-i\PhiPh(\tau;\xi))},
\end{equation}
where $|a_2(\xi)|\le C_a$, $|a_0(\tau)|+|a_0'(\tau)|\le C_a(1+|\tau|)^M$, $R_0(\tau;\xi)\le0$ is continuous, even in $\tau$ and unimodal on $\tau>0$ for each $\xi$, and $\PhiPh(-\tau;\xi)=-\PhiPh(\tau;\xi)$ is odd in $\tau$. In an increasing coordinate $w=\nu(\tau)\in C^2([0,\infty))$ with $\nu(0)=0$, $0<1/\nu'(\tau)\le C_\nu$, $1/\nu'$ absolutely continuous, and $\int_0^\infty|(1/\nu')'(\tau)|\,d\tau\le C_\nu$, one has $\partial_w\PhiPh(\tau;\xi)=\mu(\xi)-m(\tau)$ for $\tau>0$, where $m\in C^1([0,\infty))$ is strictly increasing with $m(0)=0$ and obeys
\begin{equation}
 m(\tau)-m(\tau/2)\ge c_1\min(\tau^2,1),\qquad \frac{m'(\tau)}{\nu'(\tau)}\ge c_2\frac{\tau}{1+\tau^3}\qquad(\tau>0).
\end{equation}
\emph{(Pure Mellin specialization, with a constant $C_2>0$: $E_{\mathrm{sub}}=\varnothing$, $a_2\equiv1$, $R_0\equiv0$, $\nu(\tau)=\tau$, $\mu(\xi)=\log(\xi/(c\xi_*))$, and $\PhiPh(\tau;\xi)=\tau\log(\xi/(c\xi_*))-\int_0^\tau m(t)\,dt$ with
\begin{equation}
m(\tau)-m(\tau/2)\ge c_1\frac{\tau^2}{1+\tau^2},\qquad c_2\frac{\tau}{1+\tau^2}\le m'(\tau)\le C_2\frac{\tau}{1+\tau^2}\qquad(\tau>0),
\label{teb:mbounds}
\end{equation}
which satisfies \ref{teb:MS2} with $c_1\mapsto c_1/2$ and $c_2\mapsto c_2/2$: for $\tau<1$, $\frac{\tau}{1+\tau^2}\ge\frac12\frac{\tau}{1+\tau^3}$ (and without the factor $\frac12$ for $\tau\ge1$), so $m'\ge c_2\frac{\tau}{1+\tau^2}$ gives $m'/\nu'\ge\frac{c_2}2\frac{\tau}{1+\tau^3}$.)} The lower dyadic increment bound implies $m(2^n)\ge m(1)+nc_1$, so $m$ is unbounded. Let $\tau_0(\xi)\ge0$ be the unique root of $m(\tau_0)=\mu(\xi)$ when $\mu(\xi)>0$ and $\tau_0(\xi):=0$ when $\mu(\xi)\le0$.
\end{enumerate}
Consider also, for vertical-contour Mellin instances (with constants $0<r_0<\xi_*$ and $\sigma_*,\rho_1,\kappa_0,\kappa_2>0$), the local saddle hypothesis:
\begin{enumerate}
\tagitem{teb:MS3}{(MS3)} \emph{(Langer chart and local Mellin contour.)} Here $\xi$ denotes the scaled Mellin coordinate, so $\Delta(\tilde u)=c\xi(\tilde u)$, and the inverse chart $\xi(\tilde u)$ is holomorphic on a neighbourhood of $|\tilde u|\le\Wwin_c^2$ with image in $D=\{|\xi-\xi_*|\le r_0\}$. Assume $\sigma_*<1$ and $\widetilde\Psi(\tilde u)=-c\xi'(\tilde u)(2\pi\xi)^{-1}\int_{|\tau|\le\rho_1}F_\xi(\sigma_*+i\tau)\,d\tau$ with $c|\xi'(\tilde u)|\le C_a c^{1/3}$ on $|\tilde u|\le \Wwin_c^2$ and $F_\xi(\zeta)=K_{\mathrm{pre}}(\zeta)e^{c\PhiMel(\zeta;\xi)}\widetilde W_c(\zeta)$, where $F_\xi$ is holomorphic on a neighbourhood of the closed rectangle between the two vertical contours below, and $|K_{\mathrm{pre}}|\le C_a$ on $0<\operatorname{Re}\zeta\le\sigma_*$, $|\operatorname{Im}\zeta|\le\rho_1$. For $|\tilde u|\le \Wwin_c^2$ in the closed upper half-plane off $(-\infty,0]$ ($\tilde u=a'^2e^{i(\pi-2\varphi')}$, $0<\varphi'\le\pi/2$), the saddle $\zeta_+=\sigma_++i\tau_+$ ($0<\sigma_+<\sigma_*$, $|\tau_+|\le\rho_1/2$) satisfies $e^{c\operatorname{Re}\PhiMel(\zeta_+;\xi)}=|e(\tilde u)|$,
\begin{equation}
|\zeta_+|=\kappa_\zeta c^{-1/3}a'(1+\delta_1),\qquad \sigma_+=\kappa_\zeta c^{-1/3}a'\sin\varphi'(1+\delta_2)\qquad(|\delta_1|,|\delta_2|\le10^{-2}),
\end{equation}
with $\operatorname{Re}\PhiMel(\sigma_++i\tau;\xi)\le\operatorname{Re}\PhiMel(\zeta_+;\xi)-\kappa_0\sigma_+(\tau-\tau_+)^2$ for $|\tau|\le\rho_1$ and $\partial_\sigma\operatorname{Re}\PhiMel(\sigma\pm i\rho_1;\xi)\le-\kappa_2$ for $\sigma\in[\sigma_+,\sigma_*]$. On the band $\tilde u=-\tilde v<0$, $\tau_0(c\xi)=\kappa_\zeta c^{-1/3}\sqrt{\tilde v}(1+\delta_1)$, and at the physical threshold $T$ the stationary point satisfies $\tau_0(T)\le A_0c^{-1/3}$. In these expressions $\tau_0$ takes the physical argument of \ref{teb:MS2}; equivalently the stationary point in the scaled Mellin variable is $\tau_0^{\rm Mel}(\xi)=\tau_0(c\xi)$.
\end{enumerate}
Then for all sufficiently large $c$ (depending only on the constants above), with constants $C_Y,C_B\ge1$ also depending only on them:
\begin{enumerate}
\item[\textup{(1)}] \emph{(Universal strip band reduction, from \ref{teb:MS1}--\ref{teb:MS2} alone.)} Suppose \ref{teb:MS1}--\ref{teb:MS2} hold, $\tau_0(\xi)\le A_0c^{-1/3}$ on $\{\xi<T\}\setminus E_{\mathrm{sub}}$, and $\tau_0(\xi)^2\le C_\tau c^{-2/3}\tilde v$ on the near band $\{T\le\xi\le\Delta(-R)\}$ (with $\tilde v:=-\tilde u(\xi)$ and $\Delta$ the inverse Langer chart of \ref{teb:bootstrap}; here $\xi$ is the physical coordinate on which $\Delta$ is defined, and it coincides with the energy $t$ in the modular application) (under \ref{teb:MS3} the near-band estimate follows on the chart, and the subthreshold estimate follows if $\mu(\xi)$ is nondecreasing below the threshold, or may be checked separately). Then for every $\zeta_0=\rho e^{i\psi}\in\mathfrak S$,
\begin{equation}
|\widetilde W_c(\zeta_0)|\le C_Yc^{-5/6}\,\frac{c^{1/3}(B_1+B_2)+c^{-1/6}}{\cos\psi}\le C_Yc^{-5/6}\Bigl[\frac{c^{1/3}(B_1+B_2)}{\cos\psi}+c^{-1/12}\Bigr].
\label{teb:wbound}
\end{equation}
\item[\textup{(2)}] \emph{(Mellin window lemma, under \ref{teb:MS1} and \ref{teb:MS3}.)} If \ref{teb:MS1} and \ref{teb:MS3} hold and $|\widetilde W_c(\zeta)|\le\Lambda c^{-5/6}/\cos\psi_\zeta$ on $\mathfrak S$ ($\Lambda\ge1$), then $\widetilde\Psi$ satisfies $(\mathrm{Env}_{C_B\Lambda})$ on $\mathcal D$ ($\varphi_0=2c^{-1/12}$).
\item[\textup{(3)}] \emph{(Mellin two-edge feedback, under \ref{teb:MS1}--\ref{teb:MS3} and the two stationary-point bounds of (1).)} Hypothesis \ref{teb:B3} of \ref{teb:bootstrap} holds with $C_D=2$ (so $\varphi_0=2c^{-1/12}$) and $C_{\mathrm{fb}}=C_BC_Y$ (taking $C_Y\ge1$), by setting $\Lambda:=C_Y\bigl(c^{1/3}(B_1+B_2)+1\bigr)$ in~\textup{(2)}.
\end{enumerate}
\end{result}

\begin{proof}
\emph{(1) Band reduction.} Set $H(\zeta):=c^{5/6}(\zeta(1-\zeta))^{5/2}e^{-\zeta(1-\zeta)}\widetilde W_c(\zeta)$ (principal power; $\operatorname{Re}\zeta(1-\zeta)=\sigma(1-\sigma)+\tau^2>0$ off $\{0,1\}$). By \ref{teb:MS1}, $H$ is bounded and continuous on $0\le\operatorname{Re}\zeta\le1$ with $H(1-\zeta)=\varepsilon H(\zeta)$, and \ref{teb:kernel}(a) gives $H(\zeta_0)=\int_\R Q(\tau)H(i\tau)\,d\tau$ with $Q(\tau)=p(\tau-\eta_0)+\varepsilon p_1(\tau+\eta_0)$. Put $\mathcal A_0(\tau):=c^{5/6}(i\tau(1-i\tau))^{5/2}e^{-\tau^2-i\tau}$ and $\mathcal A(\tau):=\mathcal A_0(\tau)a_0(\tau)$.

Let $\chi(\tau):=\min\{1,\max\{0,\,|\tau|c^{1/3}/(2A_0)-1\}\}$, the even continuous piecewise-linear ramp, nondecreasing on $\tau>0$, with $\chi=0$ on $|\tau|\le2A_0c^{-1/3}$ and $\chi=1$ on $|\tau|\ge4A_0c^{-1/3}$. Split $H(\zeta_0)=\int_\R Q(1-\chi)H(i\tau)\,d\tau+I_{\mathrm{sub}}+\int_{\xi\notin E_{\mathrm{sub}}}\mathcal J_\chi(\xi)\,dm(\xi)$, where $I_{\mathrm{sub}}:=\int_{E_{\mathrm{sub}}}\int_\R\chi Q\mathcal A_0\mathcal K\,d\tau\,dm(\xi)$ and $\mathcal J_\chi(\xi):=\int_\R\chi Q\mathcal A a_2(\xi)e^{c(R_0(\tau;\xi)-i\PhiPh(\tau;\xi))}\,d\tau$ (Fubini by $Q\in L^1$, Gaussian decay of $\mathcal A_0,\mathcal A$, the uniform polynomial bound on $\mathcal K$ from \ref{teb:MS2}, and $\int|dm|=1$).
\begin{itemize}
\item \emph{Core and sub-Cardy tail:} on $|\tau|\le4A_0c^{-1/3}$, $|\mathcal A_0(\tau)|\le Cc^{5/6}|\tau|^{5/2}\le C_{A_0}$ and $|\widetilde W_c(i\tau)|\le C$ by \ref{teb:MS1}, so $|H(i\tau)|\le C'$ uniformly in $c$; with $|Q|\le1/\sigma_0$ (\ref{teb:kernel}(Q-a)), $|\int Q(1-\chi)H|\le Cc^{-1/3}/\sigma_0$. On $E_{\mathrm{sub}}$, $\|Q\|_1\le1$ and $|\mathcal K|\le C_ae^{-\kappa_{\mathrm{sub}}c}$ give $|I_{\mathrm{sub}}|\le Cc^{5/6}e^{-\kappa_{\mathrm{sub}}c}\ll c^{-1/6}/\sigma_0$.
\item \emph{Oscillatory integral.} For $\xi\notin E_{\mathrm{sub}}$ and $\tau>0$, write $d\tau=(1/\nu'(\tau))\,dw$ with $w=\nu(\tau)$, phase $\phi(w):=-\PhiPh(\tau(w);\xi)$, and amplitude $h(\tau):=\chi(\tau)Q(\tau)\mathcal A(\tau)a_2(\xi)e^{cR_0(\tau;\xi)}/\nu'(\tau)$. On every block $J\subseteq[s,2s]$ ($s>0$), $\sup_J\chi+\mathrm{TV}_J(\chi)\le2$ ($\chi$ is monotone with values in $[0,1]$), $\sup_J|Q|+\mathrm{TV}_J(Q)\le2/\sigma_0$ (\ref{teb:kernel}(Q-a)), $\sup_J(1/\nu')+\mathrm{TV}_J(1/\nu')\le2C_\nu$, and unimodality of $R_0(\cdot;\xi)\le0$ gives $\sup_J(e^{cR_0})+\mathrm{TV}_J(e^{cR_0})\le3$ independently of $c$ and $\xi$, while $|\mathcal A(\tau)|$ and $|\mathcal A'(\tau)|$ yield $\sup_J|\mathcal A|+\mathrm{TV}_J(\mathcal A)\le Cc^{5/6}s^{5/2}(1+s)^{M+9/2}e^{-s^2}$. By the variation product rule, $\sup_J|h|+\mathrm{TV}_J(h)\le(Cc^{5/6}/\sigma_0)s^{5/2}(1+s)^{M+9/2}e^{-s^2}$. Moreover $\phi'(w)=m(\tau)-\mu(\xi)$ is strictly increasing with $\phi''(w)=m'(\tau)/\nu'(\tau)\ge c_2\tau/(1+\tau^3)$: if $\mu(\xi)>0$ ($m(\tau_0)=\mu(\xi)$), then $\phi'(w)\ge m(\tau)-m(\tau/2)\ge c_1\min(\tau^2,1)$ on $\tau>2\tau_0$, $-\phi'(w)\ge m(\tau_0)-m(\tau_0/2)\ge c_1\min(\tau_0^2,1)$ on $0<\tau<\tau_0/2$, and $\phi''(w)\ge(c_2/16)\tau_0/(1+\tau_0^3)$ on $[\tau_0/2,2\tau_0]$; if $\mu(\xi)\le0$ ($\tau_0=0$), then $\phi'(w)\ge m(\tau)\ge m(\tau)-m(\tau/2)\ge c_1\min(\tau^2,1)$ for all $\tau>0$. Reflecting $\tilde\tau=-\tau>0$ gives the identical bounds on $\tau<0$ (as $R_0$ is even and $\PhiPh$ is odd in $\tau$). \ref{teb:edge-osc} therefore yields $|\mathcal J_\chi(\xi)|\le(Cc^{5/6}/\sigma_0)\bigl(c^{-1}+c^{-1/2}\min(\tau_0(\xi)^2,1)\mathbf 1_{\{\tau_0(\xi)>A_0c^{-1/3}\}}\bigr)$ uniformly in $\xi\notin E_{\mathrm{sub}}$.
\item \emph{Integration against $dm$.} The stationary indicator vanishes on $\{\xi<T\}\setminus E_{\mathrm{sub}}$, so it integrates only against $dm\ge0$ on $\{\xi\ge T\}$. Using $\tau_0^2\le C_\tau c^{-2/3}\tilde v\le C'\tilde v/R$ on $\tilde v\le R$ and $\min(\tau_0^2,1)\le1$ on $\tilde v>R$ gives
\begin{equation}
 |H(\zeta_0)|\le \frac{C}{\sigma_0}\bigl(c^{1/3}(B_1+B_2)+c^{-1/6}\bigr).
\end{equation}
\end{itemize}
On $\mathfrak A$, the prefactor of $\widetilde W_c$ in $H$ has modulus $\asymp c^{5/6}\rho_R^{5/2}\asymp c^{5/6}|\zeta_0|^{5/2}\asymp c^{5/6}$ (as $\rho_R\asymp|\zeta_0|\asymp1$), and $\sigma_0=|\zeta_0|\cos\psi\asymp\cos\psi$, giving the first inequality in \eqref{teb:wbound}; $\cos\psi\ge c^{-1/12}$ on $\mathfrak S$ gives the second.

\emph{(2) Window lemma.} For $\tilde u'\in\mathcal D$ ($\sin\varphi'\ge2c^{-1/12}$), shift the local integral of \ref{teb:MS3} from $\operatorname{Re}\zeta=\sigma_*$ to $\operatorname{Re}\zeta=\sigma_+$ plus connectors at $\tau=\pm\rho_1$. Set $h_w^2:=\kappa_0^{-1}\log c/(c\sigma_+)$. Since $c\sigma_+|\zeta_+|^2\ge c(\rho_R/2)^3c^{-1/12}\gg\log c$, we have $h_w\le|\zeta_+|/4$ for large $c$. On $|\tau-\tau_+|\le h_w$, $|\zeta|\in[\frac12|\zeta_+|,\frac32|\zeta_+|]\subset[\rho_R/3,2\rho_R]$ (as $|\zeta_+|/\rho_R\in[0.98,1.02]$) and $\operatorname{Re}\zeta=\sigma_+\ge\frac{1-10^{-2}}{1+10^{-2}}|\zeta_+|\sin\varphi'\ge1.96c^{-1/12}|\zeta_+|\ge c^{-1/12}|\zeta|$, so $\zeta\in\mathfrak S$ with $\cos\psi_\zeta\ge\frac23\sigma_+/|\zeta_+|\ge0.65\sin\varphi'$. Thus $|\widetilde W_c|\le C\Lambda c^{-5/6}/\sin\varphi'\le C'\Lambda|\tilde u'|^{-5/4}(\sin\varphi')^{-1}$ on the window, whose Gaussian integral against $c|\xi'|\le C_ac^{1/3}$ contributes $\le C\Lambda|e(\tilde u')|(\operatorname{Re}\sqrt{\tilde u'})^{-1/2}|\tilde u'|^{-5/4}(\sin\varphi')^{-1}$ (using $c^{1/3}(c\sigma_+)^{-1/2}\asymp(\operatorname{Re}\sqrt{\tilde u'})^{-1/2}$). Outside $|\tau-\tau_+|\le h_w$, $|\widetilde W_c|\le C$; scaling the Gaussian and using $\int_A^\infty e^{-s^2}\,ds\le e^{-A^2}/(2A)$ at $A=\sqrt{\log c}$ shows that these tails contribute $\le C|e|(\operatorname{Re}\sqrt{\tilde u'})^{-1/2}c^{-1}$, absorbed into $|\tilde u'|^{-5/4}\ge Cc^{-5/6}$. On the connectors, $\operatorname{Re}c\PhiMel\le\operatorname{Re}c\PhiMel(\zeta_+)-\kappa_0(\rho_1/2)^2c\sigma_+-\kappa_2c(\sigma-\sigma_+)$ with $c\sigma_+\gtrsim c^{11/12}$, contributing $O(e^{-\kappa'c^{11/12}}|e|)$.

\emph{(3)} Enlarging $C_Y\ge1$ if needed, the first inequality in \eqref{teb:wbound} gives $|\widetilde W_c(\zeta_0)|\le\Lambda c^{-5/6}/\cos\psi$ on $\mathfrak S$ with $\Lambda:=C_Y\bigl(c^{1/3}(B_1+B_2)+1\bigr)\ge1$ (for $c\ge1$). Applying~\textup{(2)} delivers $(\mathrm{Env}_{C_B\Lambda})$ on $\mathcal D$ with $\varphi_0=2c^{-1/12}$ ($C_D=2$), which is \ref{teb:B3} with $C_{\mathrm{fb}}=C_BC_Y$.
\end{proof}

\begin{result}[Mellin-strip $O(1)$ lower remainder at one and two levels]{Corollary}\label{teb:mellin_o1}\label{cor:mellin-feedback}
Let a Mellin-strip instance (for either sign $\varepsilon\in\{\pm1\}$, and for either one level $\alpha=0$ or two levels $\alpha\in(-\pi/2,\pi/2]\setminus\{0\}$) satisfy \ref{teb:B1}--\ref{teb:B2} of \ref{teb:bootstrap} (with $C_D=2$) and \ref{teb:MS1}--\ref{teb:MS3} of \ref{teb:mellin} together with the two stationary-point bounds of its clause (1), with chart expansion $\tilde u(\xi)=\beta c^{2/3}(\xi_*-\xi)(1+O(\xi-\xi_*))$ ($\beta>0$) on $|\xi-\xi_*|\le r_0$. For thresholds in this chart, $K=c^{1/3}(\tilde u_T-u_*)\le K_{\mathrm{bs}}$ uniformly for $c\ge c_2$, and hence
\begin{equation}
T\ge\xi_*c+\frac{|u_*|}{\beta}c^{1/3}-C.
\end{equation}
\end{result}
\begin{proof}
By \ref{teb:mellin}(3), hypothesis \ref{teb:B3} of \ref{teb:bootstrap} holds with $C_D=2$ and $C_{\mathrm{fb}}=C_BC_Y$. Hence \ref{teb:bootstrap}(3) gives $K=c^{1/3}(\tilde u_T-u_*)\le K_{\mathrm{bs}}$ for every violator with $c\ge c_2$ (and $K\le0$ for non-violators). For thresholds in the chart, write $T=c\xi(\tilde u_T)$. If $K\le0$, the decreasing inverse gives $T\ge c\xi(u_*)$, so it suffices to estimate at $K=0$. Otherwise $0<K\le K_{\mathrm{bs}}$, and $\tilde u_T=u_*+Kc^{-1/3}$ stays in a fixed bounded interval. The stated chart expansion, its monotonicity, and its inverse on the window imply uniformly for bounded $u$ that $\xi(u)-\xi_*=O(c^{-2/3})$ and $c\xi(u)=c\xi_*-c^{1/3}u/\beta+O(c^{-1/3})$. Indeed, first bracket $u$ by the chart values at $\xi_*\pm A c^{-2/3}$ for a sufficiently large fixed $A$, then substitute the resulting distance estimate into the expansion. Applying this to $u=u_*+Kc^{-1/3}$ (or $u=u_*$ for non-violators), with $-u_*=|u_*|$, gives
\begin{equation}
T\ge\xi_*c+\frac{|u_*|}{\beta}c^{1/3}-\frac{\max(K,0)}{\beta}-O(c^{-1/3})\ge\xi_*c+\frac{|u_*|}{\beta}c^{1/3}-C.\qedhere
\end{equation}
\end{proof}

\providecommand{\dsh}{d_{\mathrm s}}
\newcommand{\Rl}{\operatorname{Re}}
\newcommand{\Seff}{S_{\mathrm{eff}}}
\newcommand{\cs}{c_s}
\newcommand{\tw}{\tilde w}
\newcommand{\wt}{\widetilde}
\newcommand{\RAi}{\mathcal R_{\mathrm{Ai}}}
\newcommand{\bl}{\bigl}\newcommand{\br}{\bigr}\newcommand{\Bl}{\Bigl}\newcommand{\Br}{\Bigr}
\newcommand{\er}[1]{\eqref{e#1}}
\emergencystretch=6em

\section{Mellin lifts of rational Airy seeds}\label{sec:u1c}
The upper bound in \ref{u1cl:multilevel} uses seeds with two properties.
They approximate the canonical extremal on the Airy scale and
have controlled algebraic tails after smoothing. We prove that their
Mellin lifts are admissible and retain the required signs.
The twisted transform in \ref{gt:3.1} and the kernel identities of
Appendix~\ref{mat:sec} will be used throughout. The Airy asymptotics
are those of \cite[§9.7]{DLMF}, and the oscillatory integral estimates
are applications of van der Corput's lemma \cite[Chapter~VIII]{Stein1993}.

\emph{Pairs.} For seeds $F,D\in\mathcal{R}_{\Ai}$ let $f[F,D]$ be the function with Mellin multiplier $e^{c\mathcal{H}(\zeta)}[W_F(\zeta/\varsigma)+W_D((1-\zeta)/\varsigma)]$, as in \eqref{e39}. The $\sigma$-lift ($\sigma=\pm 1$, \ref{gt:7.4}) of $F$ is $f[F,\sigma F]$; the lift of \ref{u1c:U3} is $f[F,-F]$. The Cohn--Elkies functions of Section~\ref{sec:ce-main} are pairs by linearity: with a positive seed $S$ and a moment-zero seed $Q$, $\hat h_c=f[S,S-2Q]$ and $-h_c=f[2Q-S,-S]$. By the endpoint inversion in \ref{ceo:O11ak}, \eqref{e314} holds for every pair:
\begin{equation}\begin{split}
c^{1/3}(f[F,D]\rho_0)(c\xi)&=I_{\mathrm{main}}[F](\xi)+I_{\mathrm{dual}}[D](\xi),\\
I_{\mathrm{main}}[F]&:=(2\pi\xi)^{-1}\int_{\R}K_0(i\varsigma v,\xi)\,W_F(iv)\,dv,\\
I_{\mathrm{dual}}[D]&:=(2\pi\xi)^{-1}\int_{\R}K_0(i\varsigma v,\xi)\,W_D(c^{1/3}-iv)\,dv,
\end{split}\label{e1}\end{equation}
with $K_0(i\tau,\xi)=(1-i\tau)^{-1/2}e^{B_c(i\tau)}e^{ic\PhiPh(\tau;L)}$.

\emph{Bounded families and scope.} A family of seeds is \emph{bounded}
if its coefficients in a fixed finite rational--Airy basis
are bounded. The square-root expansion and symbol estimates of
\ref{u1c:U1} and \ref{u1c:U2} are then uniform over the family. They are asserted for this
rational--Airy class, not for arbitrary moving cardinal or
coherent-square families.
For general Airy seeds with an $O(|u|^{-3/2})$ negative tail,
\ref{ceo:O11ak} gives continuity, integrability, the origin
values and the fixed-$c$ decay of the lift. Reflection interchanges
$f[F,D]$ and $f[D,F]$, so $D=\sigma F$ gives the eigenfunction
$f[F,\sigma F]\in\mathcal A_c^\sigma$.
The window and band estimates in \ref{u1c:U3}(2)--(3) use the
rational--Airy hypotheses. Unless indicated, the constants in
this section depend only on the spline order $m$, the bounds on
the seed families and the constants in hypothesis (H), uniformly
in $\delta_0\in(0,2]$, $\delta$, $K$ and $c$.

\subsection{Rational-Airy seeds}

The elementary seeds span a space $\RAi\subset\mathcal G$ of real linear combinations of two forms (finite-dimensional for each fixed choice of $(\theta,z_a,z_b)$; the constants below are linear in the coefficients in a fixed finite basis):
\begin{equation}
\begin{gathered}f_1(u):=\frac{\Ai(u)^2}{u-a_1},\qquad G_{\theta,z_a,z_b}(u):=\frac{\psi_\theta(u)^2}{(u-z_a)(u-z_b)}\\(\psi_\theta:=\cos\theta\,\Ai-\sin\theta\,\Ai',\ \psi_\theta(z_a)=\psi_\theta(z_b)=0),\end{gathered}\label{e21}
\end{equation}
where $z_a,z_b\in\R$ are real zeros of $\psi_\theta$ and may
coincide. Write $g_1(u)=\Ai(u)^2/(u-a_1)^2=G_{0,a_1,a_1}(u)$
and $g_1'(u)=\Ai'(u)^2/(u-a_1')^2=G_{\pi/2,a_1',a_1'}(u)$.
Here $a_1'$ is the largest zero of $\Ai'$ and the prime in
$g_1'$ identifies the seed built from $\Ai'$.
Every $F_0\in\RAi$ is real entire, lies in $\mathcal G\cap L^2(\R)$,
and has the following representation away from the removable
poles of its rational factors.
\begin{equation}
F_0(u)=R_{00}(u)\Ai(u)^2+R_{01}(u)\Ai(u)\Ai'(u)+R_{11}(u)\Ai'(u)^2,\label{e22}
\end{equation}
where $R_{00},R_{01},R_{11}$ are real rational functions whose poles lie inside $[-R_*,R_*]$ ($R_*\ge 4$) and satisfy as $u=-x\to\infty$ ($|x|\ge R_0:=R_*+2$, for all $\arg x$):
\begin{equation}
R_{00}(-x)=\beta_{00}\,x^{-1}+O(|x|^{-2}),\qquad R_{01}(-x)=O(|x|^{-2}),\qquad R_{11}(-x)=\beta_{11}\,x^{-2}+O(|x|^{-3}),\label{e23}
\end{equation}
with real leading coefficients $\beta_{00},\beta_{11}\in\R$; we put $\beta_\infty(F_0):=\beta_{00}+\beta_{11}$. Specifically, $\beta_\infty(-f_1)=1$, $\beta_\infty(g_1)=0$, $\beta_\infty(g_1')=1$, and $\beta_\infty(G_{\theta,z_a,z_b})=\sin^2\theta$. More generally, let $\RAi^{\mathrm{gen}}$ denote the space of all real entire functions $F_0$ admitting a representation \er{22}--\er{23}. Every $F_0\in\RAi^{\mathrm{gen}}$ lies in $\mathcal G\cap L^1(\R)$ (by DLMF 9.7.5--9.7.6 and 9.2.12, $|F_0(z)|\le C(1+|z|)^{-3/2}|e(z)|$ outside $|z|\le R_0$, and $F_0(-x)=O(x^{-3/2})$ as $x\to+\infty$); the square-root, lift and smoothing estimates and \ref{u1co:O6} all hold verbatim for every bounded family in $\RAi^{\mathrm{gen}}$ (see the remark at the end of \ref{u1c:U2}).

\subsubsection*{The square-root term of $\wt F_0(i\tw)$ at $\tw=0$}

\begin{result}[leading tail and square-root expansion of $\wt F_0(i\tw)$ on the closed right half-plane]{Lemma}\label{u1c:U1}
Let $F_0\in\RAi^{\mathrm{gen}}$, put $\gamma_*:=\frac{k}{\sqrt\pi}\beta_\infty(F_0)=\frac{2^{2/3}}{\sqrt\pi}(\beta_{00}+\beta_{11})$, and let
\begin{equation}
F_{\mathrm{lead}}(u):=\frac{\beta_\infty(F_0)}{2\pi}\,\mathbf 1_{u<0}\,\frac{1-e^{u}}{(-u)^{3/2}}\in L^1(\R).\label{u1c:Flead}
\end{equation}
With principal square roots on $\C\setminus(-\infty,0)$:
\begin{enumerate}
\item for $\Rl\tw\ge 0$, $k\int_\R F_{\mathrm{lead}}(u)e^{\tw u}\,du=\gamma_*\bl[(1+\tw)^{1/2}-\tw^{1/2}\br]$;
\item for $\Rl\tw\ge 0$ and $|\tw|\le 3$, $\tw\mapsto\wt F_0(i\tw)=k e^{-\tw^3/12}\int_\R F_0(u)e^{\tw u}\,du$ satisfies
\begin{equation}
\wt F_0(i\tw)=\wt F_0(0)-\gamma_*\,\tw^{1/2}+\mathcal R_0(\tw),\qquad|\mathcal R_0(\tw)|\le C_0|\tw|,\label{e24}
\end{equation}
with $\wt F_0(0)=k\int_\R F_0(u)\,du$.
\end{enumerate}
The constant $C_0$ is bounded by a constant times the size of the coefficients of $F_0$ in a fixed finite-dimensional subspace of $\RAi^{\mathrm{gen}}$ (for example a basis of $\RAi$) and on $R_*$, so it is uniform over bounded families in such a subspace.
\end{result}

\subsubsection*{High-frequency $|\omega|^{-5/2-r}$ symbol decay on $\R$ and in $\Rl w\ge 0$}

\begin{result}[High-frequency $|\omega|^{-5/2-r}$ decay and dual-line bounds]{Lemma}\label{u1c:U2}
Let $F_0\in\RAi$ (or, more generally, $F_0\in\RAi^{\mathrm{gen}}$).
\begin{enumerate}
\item \textbf{(Boundary decay on $\R$.)} $\wt F_0$ is $C^\infty$ on $\R\setminus\{0\}$, and for every integer $r\ge 0$ there exists $C_r(F_0)>0$ such that
\begin{equation}
|\partial_\omega^r\wt F_0(\omega)|\le C_r(F_0)\,|\omega|^{-5/2-r}\qquad(\forall|\omega|\ge \cs).\label{e27}
\end{equation}
\item \textbf{(Right half-plane and smoothed multiplier bounds.)} For every integer $m\ge 1$ and $\delta_0\in(0,4]$, let $\psi_m:=(\delta_0^{-1}m\mathbf 1_{[0,\delta_0/m]})^{*m}$ be the $m$-fold B-spline probability density on $[0,\delta_0]$, and define on $\Rl w\ge 0$:
\begin{equation}
M_\psi(w):=\int_0^{\delta_0}e^{-\cs wt}\psi_m(t)\,dt=\Biggl(\frac{1-e^{-\cs\delta_0 w/m}}{\cs\delta_0 w/m}\Biggr)^m,\qquad W(w):=M_\psi(w)\,\wt F_0(i\cs w).\label{e28}
\end{equation}
Then $|\wt F_0(i\cs w)|\le C_*(F_0)|1+w|^{-5/2}$ for all $\Rl w\ge 0$. Moreover, for $r\in\{0,1,2\}$ there exist constants $C_{m,r}(F_0)>0$, independent of $\delta_0\in(0,4]$ and $c\ge 2$, such that
\begin{equation}
|\partial_v^r W(iv)|\le C_{m,r}(F_0)\,|v|^{-5/2-r}(1+\delta_0|v|)^{-(m-r)}\qquad(\forall|v|\ge 1),\label{e29}
\end{equation}
\begin{equation}
|\partial_v^r W(c^{1/3}-iv)|\le C_{m,r}(F_0)\,(c^{2/3}+v^2)^{-5/4}\Bl(1+\delta_0\sqrt{c^{2/3}+v^2}\Br)^{-(m-r)}\qquad(\forall v\in\R,\ c\ge 2).\label{e210}
\end{equation}
\end{enumerate}
\end{result}

The proofs of \ref{u1c:U1} and \ref{u1c:U2} are given in \cite{SoftEdgeSupplement}, \suppsection{sec:proof-rational-lift}. For $\RAi^{\mathrm{gen}}$, \ref{mat:T6} and \ref{cegt:GT1s} supply \er{27}, and Phragm\'en--Lindel\"of with \ref{gt:3.1} then gives \er{29}--\er{210}; consequently \ref{u1c:U3}, \ref{u1co:O1}--\ref{u1co:O5} and \ref{u1co:O6} hold verbatim for bounded families in $\RAi^{\mathrm{gen}}$.

\subsection{Exact Mellin lifting}

\subsubsection*{Mellin-strip kernel and elementary phase inequalities}

Let $c\ge 2$ be real, $\varsigma:=c^{-1/3}$, and suppose $\wt M_{f_c}(z)$ is holomorphic on $0<\Rl z<c$ and continuous on $0\le\Rl z\le c$. Set $\zeta:=1-z/c=\sigma+i\tau$ ($0\le\sigma\le 1$, $\tau\in\R$) and $\wt W_c(\zeta):=e^{-c\mathcal H(\zeta)}\wt M_{f_c}(c(1-\zeta))$. The following facts are proved in Appendix~\ref{mat:sec} and recalled here without proof.
\begin{itemize}
\item \textbf{Binet remainder} (\ref{mat:T1}, \eqref{e31}). With $B_{\mathrm{Bin}}$ Binet's function and $B_c(\zeta):=B_{\mathrm{Bin}}(c(1-\zeta))-B_{\mathrm{Bin}}(c)$ ($\Rl\zeta<1$): $|B_{\mathrm{Bin}}(w)|\le\frac1{12\Rl w}$ for $\Rl w>0$, and $|B_c|\le\frac1{6c}$, $|\partial_\zeta^rB_c|\le\frac{r!}{12c}$ ($r\ge1$) for all $\Rl\zeta\le0$.
\item \textbf{Exact kernel} (\ref{mat:T2}, \eqref{e32}--\eqref{e33}). With the actual Mellin transform on the line $\operatorname{Re}z=c(1-\sigma)$, $0\le\sigma<1$, assuming weighted integrability and continuity at the evaluation point, whenever $K_0(\sigma+i\cdot,\xi)\wt W_c(\sigma+i\cdot)\in L^1(\R)$: $(f_c\rho_0)(c\xi)=\frac{1}{2\pi\xi}\int_\R K_0(\sigma+i\tau,\xi)\,\wt W_c(\sigma+i\tau)\,d\tau$, with $K_0(\zeta,\xi):=(1-\zeta)^{-1/2}e^{B_c(\zeta)}\exp(c\,\PhiMel(\zeta;\xi))$, $\PhiMel(\zeta;\xi):=\wt S_0(\zeta)+\zeta\log(\pi^2\xi)$ and $\wt S_0(\zeta):=\int_0^\zeta\log\bigl(\frac{\tan(\pi t/2)}{\pi t/2}\bigr)\,dt$.
\item \textbf{Four elementary properties of $\wt S_0$ and $\PhiMel$} used in \ref{u1c:U3} (\ref{mat:T4}(b)--(d) and \ref{mat:T3}(2)). (i) $\wt S_0(i\tau)\in i\R$, so $|K_0(i\tau,\xi)|\le e^{1/(6c)}(1+\tau^2)^{-1/4}$; $\wt S_0(\zeta)=\frac{\pi^2}{36}\zeta^3+\wt R_5(\zeta)$ with $|\wt R_5(i\tau)|\le\frac{\pi^4}{240}|\tau|^5<2|\tau|^5$ and $|e^{c\wt R_5(i\tau)}-1|\le 2c|\tau|^5$ \eqref{e34}; and $|(1-ix)^{-1/2}-(1+\frac12 ix)|\le\frac38x^2$ for real $x$. (ii) $\sup_{c\ge 2,\ |w|\le 2/\sqrt3}|c\,\wt S_0(\varsigma w)|<1.1$ \eqref{e35}. (iii) For $\xi>1/\pi^2$, $L:=\log(\pi^2\xi)$ and $\PhiPh(\tau):=-i\PhiMel(i\tau;\xi)=\tau L+\int_0^\tau\log\frac{\tanh(\pi u/2)}{\pi u/2}\,du$ one has $\PhiPh'(\tau)\ge\frac12L$ for $|\tau|\le\tau_*(\xi)$, with $\tau_*=\sqrt L/\pi$ ($L\le1$) and $e^{(L-1)/2}/\pi$ ($L>1$) (\eqref{e36}--\eqref{e37}). (iv) $|\PhiPh''(\tau)|\le\min(\frac{\pi^2}{6}|\tau|,\frac1{|\tau|})$ and $|\PhiPh'''(\tau)|\le\frac{\pi^2}{3}$ for all $\tau\ne0$.
\end{itemize}

\subsubsection*{Exact lifting of rational-Airy seeds (\ref{u1c:U3})}

Admissibility, continuity at zero, Hankel reflection, and the logarithmic right tail for general two-edge B-spline lifts are proved in \ref{ceo:O11ak} (Appendix~\ref{mat:admiss-sec}). We specialize to rational-Airy seeds to obtain the window asymptotic and the positive tail floor.

\begin{result}[Mellin-strip lifting of rational-Airy seeds]{Lemma}\label{u1c:U3}\label{lem:rational-lift}
Let $F_0\in\RAi$ satisfy $\beta_\infty(F_0)>0$, $\int_\R F_0(u)\,du<0$, and suppose there exist $u_0\in\R$ and $0<c_{\mathrm{fl}}\le C_{\mathrm{fl}}$ such that
\begin{equation}
c_{\mathrm{fl}}(1+|u|)^{-3/2}\le F_0(u)\le C_{\mathrm{fl}}(1+|u|)^{-3/2}\qquad(\forall u\le u_0).\label{e38}
\end{equation}
Fix an integer $m\ge 4$ and $\delta_0\in(0,4]$, define $M_\psi(w)$ and $W(w)$ on $\Rl w\ge 0$ by \er{28}, and define on $0\le\Rl z\le c$ ($\zeta=1-z/c$, $\varsigma=c^{-1/3}$):
\begin{equation}
\wt M_{f_c}(z):=e^{c\mathcal H(\zeta)}\Bl[W\Bl(\frac\zeta\varsigma\Br)-W\Bl(\frac{1-\zeta}{\varsigma}\Br)\Br]=e^{c\mathcal H(1-z/c)}\Bl[W(c^{-2/3}(c-z))-W(c^{-2/3}z)\Br].\label{e39}
\end{equation}
For real $c\ge 2$ and $\Delta>0$, set $f_c(\Delta):=\frac{1}{2\pi i}\int_{\Rl z=x_0}(2\pi)^{-z}\Gamma(z)\wt M_{f_c}(z)\Delta^{-z}\,dz$ ($x_0\in(0,c)$). Then:
\begin{enumerate}
\item \textbf{(Membership $f_c\in\mathcal A_c$ for all $c\ge 2$.)} This part uses only $F_0\in\RAi$: none of $\beta_\infty(F_0)>0$, $\int F_0<0$ and \eqref{e38} enters, and $\int F_0=0$ is allowed. $f_c$ is the lift $L^-_c[F_0]=f_c[F_0,-F_0]$ of \ref{ceo:O11ak} (the multiplier \eqref{e39} is \eqref{ceo:O11ak.2} with $X=F_0$, $\sigma=-1$). Indeed $F_0$ is real and lies in $\mathcal G$, and it satisfies the hypothesis \eqref{ceo:O11ak.1}: by \eqref{e22}--\eqref{e23} and DLMF 9.7.9--9.7.10, $|\Ai(-x)|\le Cx^{-1/4}$ and $|\Ai'(-x)|\le Cx^{1/4}$ for $x\ge 1$, so for $x\ge R_0$
\begin{equation}|F_0(-x)|\le C(x^{-1}x^{-1/2}+x^{-2}x^{-1/4}x^{1/4}+x^{-2}x^{1/2})\le C'x^{-3/2},\end{equation}
while $F_0$ is bounded on $[-R_0,-1]$. Hence \ref{ceo:O11ak} gives: $f_c$ is independent of $x_0\in(0,c)$, extends continuously to $[0,\infty)$ with
\begin{equation}
f_c(0)=-W(0)+W(c^{1/3})=-k\int_\R F_0(u)\,du+O(c^{-(2m+5)/6}\delta_0^{-m}),\label{e310}
\end{equation}
satisfies $M[f_c]=\int_0^\infty|f_c(s)|\rho_0(s)\,ds<\infty$ (with the decay $|(f_c\rho_0)(c\xi)|\le C_c\xi^{-1}(\log\pi^2\xi)^{-3/2}$, \eqref{ceo:O11ak.4}), has Mellin transform $\wt M_{f_c}(z)$ on $0<\Rl z\le c$, and obeys $\hat f_c(\Delta)=-f_c(\Delta)$ for all $\Delta\ge 0$; hence $f_c\in\mathcal A_c$. The first equality in \eqref{e310} is \eqref{ceo:O11ak.3} ($W(0)=\wt F_0(0)=k\int F_0$ since $M_\psi(0)=1$), and the $O(\cdot)$ is \eqref{e210} at $v=0$ for $W(c^{1/3})$. The actual Mellin transform on $\operatorname{Re}z=c$ and \ref{u1c:U2}(2) allow the absolutely convergent endpoint inversion (\ref{mat:T2}(2)), giving the two-edge representation
\begin{equation}
c^{1/3}(f_c\rho_0)(c\xi)=\frac{c^{1/3}}{2\pi\xi}\int_\R K_0(i\tau,\xi)\Bl[W\Bl(\frac{i\tau}{\varsigma}\Br)-W\Bl(c^{1/3}-\frac{i\tau}{\varsigma}\Br)\Br]\,d\tau.\label{e314}
\end{equation}
The same holds verbatim for the $\sigma$-lift $f_c[F_0,\sigma F_0]=L^\sigma_c[F_0]$ of \ref{gt:7.4} and for every pair $f_c[F,D]$ with $F,D\in\RAi$ (by \eqref{ceo:O11ak.15}).
\item \textbf{($\tau$-smoothed window limit and intermediate-band estimate.)} The function $F_\psi(u):=\int_0^{\delta_0}F_0(u+t)\psi_m(t)\,dt$ lies in $\mathcal G$ with $\wt F_\psi(\omega)=W(-i\omega/\cs)$, satisfies $\frac12 c_{\mathrm{fl}}(1+\delta_0)^{-3/2}(1+|u|)^{-3/2}\le F_\psi(u)\le C_{\mathrm{fl}}(1+\delta_0)^{3/2}(1+|u|)^{-3/2}$ for all $u\le u_0-\delta_0$, and as $c\to\infty$ (fixed $F_0,\delta_0$):
\begin{equation}
c^{1/3}(f_c\rho_0)\Bl(\frac{c}{\pi^2}+c^{1/3}s\Br)\longrightarrow k\beta_1F_\psi(-\beta_1 s)\qquad\text{locally uniformly in }s\in\R.\label{e311}
\end{equation}
Moreover, setting $\Seff(\xi):=\frac{c^{2/3}}{\pi^2}\log(\pi^2\xi)$ for $\xi>\frac{1}{\pi^2}$ and $s_{\min}:=\max\bl(0,\frac{-u_0+\delta_0}{\beta_1}\br)$, there exists $C_{\mathrm{win}}(F_0,m)>0$ (independent of $\delta_0\in(0,4]$ and $c\ge 2$) such that for all $\xi$ with $\Seff(\xi)\ge s_{\min}$:
\begin{equation}\begin{gathered}
\Bl|c^{1/3}(f_c\rho_0)(c\xi)-\frac{k\beta_1}{\pi^2\xi}F_\psi(-\beta_1 \Seff(\xi))\Br|\\\le\frac{C_{\mathrm{win}}(F_0,m)}{\xi}\Bl[c^{-1/3}\delta_0^{-1}(1+\Seff(\xi))^{-3/2}+c^{-2/3}\delta_0^{-7/2}+c^{-1}+\delta_0^{-m}c^{-(2m+3)/6}\Br].\end{gathered}\label{e312}
\end{equation}
\item \textbf{(Global band tail.)} Put $\gamma_0:=\cs^{1/2}\gamma_*=\frac{2^{2/3}}{\sqrt\pi}\cs^{1/2}\beta_\infty(F_0)>0$. There exist constants $C_1(F_0,m)\ge 16\cdot 4^{4m/(2m-3)}$ and $C_2(F_0,m)\ge 2000\cdot 4^{6m/(2m-3)}$ (independent of $\delta_0\in(0,4]$) such that for $S_1:=C_1(F_0,m)\delta_0^{-4m/(2m-3)}\ge 16$ and all $c\ge C_2(F_0,m)\delta_0^{-6m/(2m-3)}\ge 2000$, at every $\xi$ with $\Seff(\xi)\ge S_1$ one has
\begin{equation}
c^{1/3}(f_c\rho_0)(c\xi)=\frac{\gamma_0}{2\sqrt\pi\,\xi}(\pi^2\Seff(\xi))^{-3/2}(1+\mathcal E_{\mathrm{tail}}(\xi,c))>0,\qquad|\mathcal E_{\mathrm{tail}}(\xi,c)|\le\frac12.\label{e313}
\end{equation}
Furthermore, for every fixed $c\ge 2$ and fixed $(F_0,\delta_0)$, \er{313} holds with $\mathcal E_{\mathrm{tail}}(\xi,c)\to 0$ as $\xi\to\infty$.
\end{enumerate}
\end{result}

The proofs of parts (2) and (3) of \ref{u1c:U3} are given in \cite{SoftEdgeSupplement}, \suppsection{sec:proof-rational-lift}.

\subsection{Airy integrals and a positive floor}
\begin{result}[Airy integrals and a positive floor]{Lemma}
\label{u1c:U4a}\label{lem:airy-seed-floor}
For the elementary seeds $f_1,g_1,g_1'$,
\begin{enumerate}
\item $\int_{\mathbb R}f_1=0$, $\int_{\mathbb R}g_1=1$ and
$\int_{\mathbb R}g_1'=|a_1'|$.
\item For every $b>0$, $S_b=g_1+g_1'-b f_1$ satisfies
$S_b(u)\ge C_b(1+|u|)^{-3/2}$ for $u\le a_1$, with $C_b>0$,
and $\beta_\infty(S_b)=1+b$. Also $g_1+g_1'>0$ on $\mathbb R$.
\end{enumerate}
\end{result}
\begin{proof}
The Airy quadrature gives the integral of $f_1$. The Airy kernel
satisfies $\int_{\mathbb R}K(u,x)^2\,du=K(x,x)$, with
$K(u,a_1)=\Ai'(a_1)\Ai(u)/(u-a_1)$ and
$K(u,a_1')=-\Ai(a_1')\Ai'(u)/(u-a_1')$.
Since $K(x,x)=\Ai'(x)^2-x\Ai(x)^2$, this gives the other two integrals.
The two squares $g_1,g_1'$ have no common zero. Also $-f_1\ge0$
on $(-\infty,a_1]$. At $u=-x\to-\infty$ the leading terms of
$-b f_1+g_1'$ are $x^{-3/2}/\pi$ times $b\sin^2\vartheta+\cos^2\vartheta$,
where $\vartheta=2x^{3/2}/3+\pi/4$, by the Airy asymptotics.
This gives the tail bound and the coefficient $\beta_\infty$.
Compactness gives the positive floor on the remaining bounded interval.
\end{proof}

\subsection{Smoothing and the near-node floor}

\textbf{Hypothesis (H)} on a seed $F$ with parameter $\delta\in(0,\tfrac 12]$ and threshold $u_0=u_0(\delta)\in[z_{\mathrm{lo}},z_{\mathrm{cut}}]$ ($z_{\mathrm{cut}}<0$): there are $\delta$-independent constants $c_{\mathrm{lin}},c_{\mathrm{osc}}>0$, $C_r\ge 0$, $y_1\ge 25$ and a phase constant $\vartheta_c$ with
\begin{equation}
F(-y)\ge c_{\mathrm{lin}}\,\delta(1+y)^{-3/2}\ \ (y\ge|u_0|),\qquad F(-y)\ge c_{\mathrm{osc}}\,y^{-3/2}(\cos\vartheta(y)+r(y))^2\ \ (y\ge y_1),
\end{equation}
where $\vartheta(y):=(2/3)y^{3/2}+\vartheta_c$ and $|r(y)|\le C_r y^{-1/2}$.

\begin{result}[B-spline averaging of an oscillating floor]{Lemma}\label{u1co:O0}
Fix an integer $m\ge 1$, $\delta_0\in(0,2]$ and $\psi_m(t)=\delta_0^{-1}\psi_{m,1}(t/\delta_0)$, $\psi_{m,1}:=(m\mathbf 1_{[0,1/m]})^{*m}$, which is symmetric about $\tfrac12$, unimodal and positive on $(0,1)$ (and continuous for $m\ge2$); put $b_m:=\psi_{m,1}(\tfrac14)=\min_{[1/4,3/4]}\psi_{m,1}>0$. Let $x\ge 3$ and $F\ge 0$ on $[-x,-x+\delta_0]$, and suppose that on $J:=[x-\tfrac34\delta_0,\,x-\tfrac14\delta_0]$
\begin{equation}F(-y)\ge c_{\mathrm{osc}}\,y^{-3/2}\bigl(\cos\vartheta(y)+r(y)\bigr)^2,\qquad\vartheta(y)=\tfrac23y^{3/2}+\vartheta_c,\qquad \rho:=\sup_J|r|^2\le\tfrac{1}{64\sqrt2}\min\bigl(\tfrac18\delta_0^2x,\,1\bigr).\end{equation}
Then, with $F_\psi(u)=\int_0^{\delta_0}F(u+t)\psi_m(t)\,dt$,
\begin{equation}F_\psi(-x)\ge\frac{b_mc_{\mathrm{osc}}}{1024\sqrt2}\,x^{-3/2}\min(1,\delta_0^2x).\end{equation}
\end{result}

\begin{proof}
Since $F\ge 0$, only $t\in[\delta_0/4,3\delta_0/4]$ is kept; there $y=x-t\in J$ and $y\ge x/2$ (as $x\ge 3$, $\delta_0\le 2$), so $y^{-3/2}\ge x^{-3/2}$ and $\psi_m\ge b_m/\delta_0$. Pulling these lower bounds on the weight out against the nonnegative factor $(\cos\vartheta+r)^2$ and then using $(A+B)^2\ge A^2/2-B^2$, $F_\psi(-x)\ge(b_mc_{\mathrm{osc}}/\delta_0)x^{-3/2}\bigl[\tfrac12\int_J\cos^2\vartheta\,dy-\int_Jr^2\,dy\bigr]$. Since $d\vartheta=y^{1/2}dy$ and $y\le x$, $\int_J\cos^2\vartheta\,dy\ge x^{-1/2}\int\cos^2\theta\,d\theta$ over an interval of length $\ell=\int_Jy^{1/2}dy\ge(\delta_0/2)(x/2)^{1/2}$. By $\int_{\vartheta_a}^{\vartheta_a+\ell}\cos^2\theta\,d\theta\ge\frac{\ell}{16}\min(\ell^2,1)$ ({Lemma\nobreakspace  {}S2.4}), $\tfrac12\int_J\cos^2\vartheta\,dy\ge(\delta_0/(64\sqrt2))\min(\delta_0^2x/8,1)$, while $\int_Jr^2\le\tfrac12\delta_0\rho$, which by the hypothesis on $\rho$ is at most half of this. Hence $F_\psi(-x)\ge(b_mc_{\mathrm{osc}}/\delta_0)x^{-3/2}\cdot\frac{\delta_0}{128\sqrt2}\min(\delta_0^2x/8,1)$.
\end{proof}

\begin{result}[floor with smoothing gain]{Lemma}\label{u1co:O1}
If $F$ satisfies (H) and $\delta_0=\beta_1\delta/2$, there are $c_1,c_2>0$ such that for all $\delta\in(0,\tfrac 12]$ and $x\ge|u_0|+\delta_0$,
\begin{equation}F_\psi(-x)\ge(1+x)^{-3/2}\bigl[c_1\delta+c_2\min(1,\delta_0^2x)\bigr].\label{e2}\end{equation}
\end{result}

\begin{proof}
For $t\in[0,\delta_0]$, $y:=x-t\ge|u_0|$ and $y\le x$, so the first half of (H) gives $F_\psi(-x)\ge c_{\mathrm{lin}}\delta(1+x)^{-3/2}$. Put $X_*:=\max(2y_1+4,\,256\sqrt 2\,C_r^2,\,32\cdot 2^{1/4}C_r)$ and $b_m$ as in \ref{u1co:O0}.
\begin{itemize}
\item If $x\ge X_*/\delta_0$, then $x\ge X_*/2\ge y_1+2$ (as $\delta_0\le 2$), so $x\ge 3$ and $J\subset[x-\tfrac32,x]\subset[\max(x/2,y_1),\infty)$, and $F\ge 0$ on $[-x,-x+\delta_0]$ since $x-\delta_0\ge|u_0|$. On $J$, $|r|^2\le C_r^2/y\le 2C_r^2/x$, so (as $\delta_0\le 2$) $\rho\le 2C_r^2/x\le\min(2C_r^2X_*^{-2}\delta_0^2x,\,4C_r^2/X_*)\le(64\sqrt 2)^{-1}\min(\delta_0^2x/8,1)$ by the choice of $X_*$. \ref{u1co:O0} gives $F_\psi(-x)\ge(b_mc_{\mathrm{osc}}/(1024\sqrt 2))\,x^{-3/2}\min(\delta_0^2x,1)\ge(b_mc_{\mathrm{osc}}/(1024\sqrt 2))(1+x)^{-3/2}\min(\delta_0^2x,1)$.
\item If $x<X_*/\delta_0$, then $\min(1,\delta_0^2x)\le X_*\delta_0=\beta_1X_*\delta/2$, and the linear floor alone gives \eqref{e2} with $c_1:=c_{\mathrm{lin}}/2$ and any $c_2\le c_{\mathrm{lin}}/(\beta_1X_*)$; together with the preceding case,
\begin{equation}c_2:=\min\bigl(c_{\mathrm{lin}}/(\beta_1X_*),\,b_mc_{\mathrm{osc}}/(2048\sqrt 2)\bigr).\end{equation}
\end{itemize}
Averaging the two lower bounds for $x\ge X_*/\delta_0$ gives \eqref{e2}.
\end{proof}

\subsection{Symbol bounds and the far band}

In the estimates below write $L=\log(\pi^2\xi)$ and $S=\Seff(\xi)=L/(\pi^2\varsigma^2)$, allowing negative $S$ in fixed Airy windows.

\begin{result}[symbol bounds]{Lemma}\label{u1co:O2}
Let $F\in\mathcal{R}_{\Ai}$, $\delta_0\in(0,2]$, $c\ge 2$ and $0\le r\le m$ be an integer. Then \eqref{e29} holds at this $r$: $|\partial_v^rW_F(iv)|\le C|v|^{-5/2-r}(1+\delta_0|v|)^{-(m-r)}$ for $|v|\ge 1$. And for all $\tau\in\R$,
\begin{equation}
\bigl|\partial_\tau^r\bigl[\tilde F(ic_sc^{1/3}(1-i\tau))\bigr]\bigr|\le 2^{r+5/2}\,r!\,C_*(F)\,c^{-5/6}(1+\tau^2)^{-5/4}.
\end{equation}
\end{result}

\begin{proof}
Step 4 of the proof of \ref{u1c:U2} derives \eqref{e29} from \eqref{e27} and $|g_{\mathrm{spl}}^{(l)}(z)|\le C_l(1+|z|)^{-1}$, both valid at every order, so it gives every $r\le m$. For the second bound, let $w_0:=c^{1/3}(1-i\tau)$. On the disc $D(w_0,\tfrac 12c^{1/3})\subset\{\operatorname{Re}w\ge\tfrac 12c^{1/3}\}$ we have $|1+w|\ge|w_0|-\tfrac 12c^{1/3}\ge\tfrac 12|w_0|$, so $|\tilde F(ic_sw)|\le 2^{5/2}C_*c^{-5/6}(1+\tau^2)^{-5/4}$ there. Cauchy's estimate at $w_0$ with radius $\tfrac 12c^{1/3}$, and $|dw_0/d\tau|=c^{1/3}$, give the claim.
\end{proof}

\emph{Phase facts.} Put $\tilde x:=\pi\tau_0(L)/2$, so $\ell(\tilde x)=L$. The following are \ref{mat:T4}(e) of the toolkit (recalled without proof; the function $g(x):=x\ell'(x)=1-2x/\sinh 2x$ of the notation above is written $\gamma$ there).
\begin{itemize}
\item (P1) $\tau_0(L)>\frac{2\sqrt 3}{\pi}L^{1/2}$ for all $L>0$, and $\tau_0(L)>\frac 2\pi\tanh(\sqrt 3)\,e^L>0.59\,e^L$ for $L>1$.
\item (P2) $\PhiPh'(\tau;L)\ge g(\tilde x/2)\log 2$ for $|\tau|\le\tau_0/2$, and $-\PhiPh'(\tau;L)\ge g(\tilde x)\log(3/2)$ for $|\tau|\ge 3\tau_0/2$, where $g$ is increasing and $g(x)\ge\min(x^2/3,\,0.149)$; so both bounds are $\ge\nu(L):=\log(3/2)\min(L/4,\,0.149)$. Also $-\PhiPh'(\tau;L)\ge c_3\min(\tau^2,1)$ for $|\tau|\ge 3\tau_0/2$, with $c_3>0$ absolute.
\item (P3) $|\PhiPh''(\tau)|=\pi(1/y-1/\sinh y)\ge\pi^2|\tau|/(6+\pi^2\tau^2)$ with $y=\pi|\tau|$; so on $3\tau_0/8\le|\tau|\le 2\tau_0$, $|\PhiPh''|\ge\mu(\tau_0):=\frac 3{16}\cdot\frac{\pi^2(3\tau_0/8)}{6+\pi^2(3\tau_0/8)^2}\asymp\tau_0/(1+\tau_0^2)$.
\item (P4) $|\PhiPh''(\tau)|\le\min(\pi^2|\tau|/6,\,1/|\tau|)$ and $|\PhiPh'''|\le\pi^2/3$; $\PhiPh'(\tau;L)\ge L-\log(1+\pi|\tau|/2)$; on $[0,\tau_0/2]$, $\int|\PhiPh''|\le L$.
\end{itemize}

\emph{Cutoffs.} Fix an even $\chi\in C_c^\infty((-1,1))$ with $0\le\chi\le 1$ and $\chi=1$ on $[-\tfrac 34,\tfrac 34]$. For a scale $\tilde\tau>0$ put $\chi_{\mathrm{in}}(\tau):=\chi(2\tau/\tilde\tau)$, $\chi_{\mathrm{out}}(\tau):=1-\chi(\tau/(2\tilde\tau))$ and $\chi_{\mathrm{mid}}:=1-\chi_{\mathrm{in}}-\chi_{\mathrm{out}}$. Their supports lie in $|\tau|\le\tilde\tau/2$, $|\tau|\ge 3\tilde\tau/2$ and $3\tilde\tau/8\le|\tau|\le 2\tilde\tau$ respectively. Every product of these cutoffs with $\chi_U(\tau/\tau_*)$ (the cutoff of the proof of \ref{u1c:U3}(3)) or with $1-\chi_U(\tau/\tau_*)$ has $r$-th derivative $\le C|\tau|^{-r}$ on its support.

\begin{result}[dual term and high band]{Lemma}\label{u1co:O3}
Let $F,D$ range over bounded families, with $\beta_\infty(F)\ge\beta_{\min}>0$, and write $\mathcal A_F(\xi):=\frac{\gamma_0(F)}{2\sqrt\pi\,\xi}(\pi^2\Seff(\xi))^{-3/2}$ ($\gamma_0(F)=\cs^{1/2}\frac{2^{2/3}}{\sqrt\pi}\beta_\infty(F)$).

(1) For $|\partial_\tau^r a|\le A(1+\tau^2)^{-3/2}$, $0\le r\le 2$, $c\ge 1$, and $L>0$ with $cL^{3/2}\ge 1$,
\begin{equation}\label{u1co:dual-phase}
 \left|\int_\R a(\tau)e^{ic\PhiPh(\tau;L)}d\tau\right|
 \le CA c^{-1/2}\min(L^{-1/4},L^{-3/2}).
\end{equation}
Consequently, for $\delta_0\in(0,2]$, $c\ge 2$, and $\xi$ with $S\ge 1$,
\begin{equation}|I_{\mathrm{dual}}[D](\xi)|\le C\xi^{-1}(1+\delta_0c^{1/3})^{-m}c^{-1}\min(L^{-1/4},L^{-3/2}).\label{e3}\end{equation}

(2) Let $\delta_0=\beta_1K\varsigma/2$ with $K\ge 1$, $M_1\ge 1$ and $c\ge\max(2000,8K^3)$ (so $\delta=K\varsigma\le\tfrac 12$ and $\delta_0\le\beta_1/4<2$). Then for $S\ge\max(100,M_1K^{-2}c^{2/3})$,
\begin{equation}|I_{\mathrm{main}}[F](\xi)-\mathcal{A}_F(\xi)|\le C_{\mathrm{HB}}\bigl[M_1^{-m/2}+K^{-m}+S^{-1/2}\bigr]\mathcal{A}_F(\xi).\label{e4}\end{equation}
Moreover, for any fixed $K>0$ and $L_0>0$, if $L\ge L_0$ and $c\ge c_0(K,L_0)$, then $|I_{\mathrm{main}}[F](\xi)|\le C_{L_0}(1+K^{-m})\xi^{-1}c^{-1}$, with $C_{L_0}$ depending on $L_0$ and the family.
\end{result}

\subsection{The intermediate band}

\begin{result}[cubic normal form of the edge phase]{Lemma}\label{u1co:O4}
For $L\in(0,0.002]$ write $\PhiPhL(\tau):=\PhiPh(\tau;L)$, which is holomorphic and odd on $|\tau|<1$. Define $\tilde\alpha=\tilde\alpha(L)$ by $(4\sqrt 3/(3\pi))\tilde\alpha^{3/2}=\PhiPh(\tau_0(L);L)$, and put $\kappa_0:=\tilde\alpha/L$, $\PhiMod(\theta):=\tilde\alpha\theta-\pi^2\theta^3/36$ and $\theta_0:=(2\sqrt 3/\pi)\tilde\alpha^{1/2}$, so that $\PhiMod$ has its critical points at $\pm\theta_0$ and $\PhiMod(\theta_0)=\PhiPhL(\tau_0)$.

(1) $1<\kappa_0\le 1+L/4$.

(2) There is a unique holomorphic $\tau(\cdot)=\tau(\cdot;L):D(0,0.22)\to D(0,0.45)$ with $\PhiPhL(\tau(\theta))=\PhiMod(\theta)$ and $\tau(0)=0$. It is odd, real and strictly increasing on the real axis, with $\tau'(0)=\kappa_0$ and $\tau(\pm\theta_0)=\pm\tau_0$. $H(\theta):=\theta^{-3}(\tau(\theta)-\kappa_0\theta)$ satisfies $|H|\le\frac14$ on $D(0,0.22)$ and $|\partial^jH|\le\frac14\,j!\,25^j$ on $|\theta|\le 0.18$.

(3) On the real axis, $0.95<\tau(\theta)/\theta<1.05$ for $0.08\le|\theta|\le 0.2$, and $0.59<\tau(\theta)/\theta<1.42$ for $0<|\theta|\le 0.08$. In particular $\tau(0.18)<0.19$ and $\tau(0.135)>0.128>2\tau_0(L)$, and $-\PhiPh'(\tau;L)\ge 0.011$ for $|\tau|\ge 0.128$.
\end{result}

\begin{result}[window translation and middle band]{Lemma}\label{u1co:O5}
Let $F,D$ range over bounded families and $\delta_0\in(0,2]$.

(1) For $S_{\mathrm{w}}\ge 1$, $c\ge 200$ and $|S|\le S_{\mathrm{w}}$,
\begin{equation}\Bigl|I_{\mathrm{main}}[F](\xi)+I_{\mathrm{dual}}[D](\xi)-\frac{k\beta_1}{\pi^2\xi}F_\psi\Bigl(-\beta_1S-\frac{\varsigma}{2c_s}\Bigr)\Bigr|\le C(S_{\mathrm{w}})\,\xi^{-1}\bigl[c^{-2/3}+(1+\delta_0c^{1/3})^{-m}c^{-1/2}\bigr].\label{e5}\end{equation}

(2) For $100\le S\le 0.002c^{2/3}/\pi^2$ (so $0<L\le 0.002$; this range is non-empty only for $c\ge 3.46\cdot 10^8$ ), with $\tilde v:=\kappa_0(L)\beta_1S$,
\begin{equation}\Bigl|I_{\mathrm{main}}[F](\xi)-\frac{k\beta_1}{\pi^2\xi}F_\psi\Bigl(-\tilde v-\frac{\varsigma}{2c_s}\Bigr)\Bigr|\le C_{\mathrm{mid}}\,\xi^{-1}\bigl[S^{-3/2}\varsigma^2S+c^{-5/2}\bigr].\label{e6}\end{equation}
\end{result}

The translation by $-\varsigma/(2c_s)$ is the factor $(1-i\tau)^{-1/2}$ of $K_0$: $(1-\varsigma w)^{-1/2}=e^{\varsigma w/2}(1+O(\varsigma^2|w|^2))$. It is of the order of the margin $c_1\delta$ of \eqref{e2}, so it is kept exactly.
The proofs of \ref{u1co:O3}, \ref{u1co:O4}, and \ref{u1co:O5} are given in \cite{SoftEdgeSupplement}, \suppsection{sec:proof-band-estimates}.

\begin{result}[positivity at $\delta=Kc^{-1/3}$]{Proposition}\label{u1co:O6}
Fix $m\ge 4$. Let $\{(F_p,D_p)\}_{p\in\mathcal{P}}$ be bounded families of pairs, each $p$ with a width $\delta(p)\in(0,\tfrac 12]$, such that $\beta_\infty(F_p)\ge\beta_{\min}>0$ and $F_p$ satisfies (H) with $p$-independent constants and $u_0(p)\in[z_{\mathrm{lo}},z_{\mathrm{cut}}]$. The conclusion also holds if only $F_p$ is a bounded rational--Airy
family and $D_p$ is admissible with the reflected estimates
\eqref{e3} and $|I_{\mathrm{dual}}[D_p]|\lesssim \xi^{-1}c^{-1/2}$
on each fixed Airy window, uniformly in $K\ge1$.
The main term in \eqref{e5} uses $D=0$ in that case.
Put $s_{\min}(p):=(|u_0(p)|+\delta_0)/\beta_1$. There are $K_*$ and, for every $K\ge K_*$, $c_*(K)$ such that for real $c\ge c_*(K)$ and every $p$ with $\delta(p)=Kc^{-1/3}$,
\begin{equation}c^{1/3}(f[F_p,D_p]\rho_0)(c\xi)>0\qquad\text{whenever } S_{\mathrm{eff}}(\xi)\ge s_{\min}(p).\label{e9}\end{equation}
The thresholds have the form $c_*(K)=\max(c_{**},8K^3)$ with $c_{**}$ independent of $K\ge K_*$.
\end{result}

\begin{proof}
Quantifiers in the order $M_1\to S_{\mathrm{w}}\to K_*\to c_*(K)$.
\begin{itemize}
\item \emph{Choices.} Take $M_1$ with $C_{\mathrm{HB}}M_1^{-m/2}\le 1/8$ and $S_{\mathrm{w}}:=\max(100,\,|z_{\mathrm{lo}}|/\beta_1+2,\,64C_{\mathrm{HB}}^2)$. Choose $K_*\ge\max(1,\pi(500M_1)^{1/2})$ so large that $C_{\mathrm{HB}}K_*^{-m}\le 1/8$ and that the two middle-band ratios below are $\le 1/4$. Then choose $c_{**}\ge 2000$ so large that the $c$-dependent terms below are small at $K=K_*$; each of the displayed bounds on them decreases in $K$ (the exact suprema in $c$ need not be monotone, which the argument does not use), so $c_*(K):=\max(c_{**},8K^3)$ works for every $K\ge K_*$ ($8K^3$ gives $\delta(p)=Kc^{-1/3}\le\tfrac 12$ and dominates $(K/S_{\mathrm{w}})^3$ and $K^3/M_1$). Put $\delta_0=\beta_1K\varsigma/2$.
\item \emph{High band, $S\ge\max(S_{\mathrm{w}},\,M_1K^{-2}c^{2/3})$.} \eqref{e4} gives $I_{\mathrm{main}}\ge\tfrac 58\mathcal{A}_F$, using $C_{\mathrm{HB}}S^{-1/2}\le 1/8$. The phase hypothesis of \eqref{e3} follows from $cL^{3/2}=(\pi^2 S)^{3/2}\ge1$. Comparing \eqref{e3} with $\mathcal{A}_F\ge c(\beta_{\min})\,\xi^{-1}c^{-1}L^{-3/2}$ (proof of \ref{u1co:O3}(2)) gives $|I_{\mathrm{dual}}|\le CK^{-m}\min(L^{5/4},1)\mathcal{A}_F\le\mathcal{A}_F/8$ for $K\ge K_*$. So the sum is $\ge\mathcal{A}_F/2>0$.
\item \emph{Middle band, $S_{\mathrm{w}}\le S\le M_1K^{-2}c^{2/3}$.} Here $L\le\pi^2M_1K^{-2}\le 0.002$. Let $x:=\tilde v+\varsigma/(2c_s)\in[\beta_1S,\,1.01\beta_1S+1]\subset[|u_0|+\delta_0,\infty)$. By \eqref{e2}, with $\delta_0^2x\ge(\beta_1^3/4)K^2\varsigma^2S\ge K^2\varsigma^2S$, the reference satisfies $R\ge c_4\xi^{-1}S^{-3/2}[K\varsigma+\min(1,K^2y)]$, where $y:=\varsigma^2S\le M_1K^{-2}$.
\begin{itemize}
\item Error of \eqref{e6} relative to $R$: $y/[K\varsigma+\min(1,K^2y)]+c^{-5/2}S^{3/2}/(K\varsigma)\le C(K^{-2}+M_1K^{-2})+CM_1^{3/2}K^{-4}c^{-7/6}$.
\item Dual \eqref{e3} relative to $R$: by \eqref{e3}, $|I_{\mathrm{dual}}|\le C\xi^{-1}K^{-m}c^{-1}L^{-1/4}=C\xi^{-1}K^{-m}S^{-3/2}y^{5/4}$. Its ratio to $R$ is $\le CK^{-m}y^{5/4}/\min(1,K^2y)\le CK^{-m}\max(K^{-5/2},(M_1K^{-2})^{5/4})$.
\end{itemize}
Here too $S\ge1$ gives $cL^{3/2}\ge1$ as required in \eqref{e3}. For $K\ge K_*$ and $c\ge c_*(K)$ both ratios are $\le 1/4$, so $c^{1/3}f\rho_0\ge R/2>0$.
\item \emph{Window, $s_{\min}(p)\le S\le S_{\mathrm{w}}$.} With $x_0:=\beta_1S+\varsigma/(2c_s)\ge|u_0|+\delta_0$, \eqref{e2} gives $F_\psi(-x_0)\ge c_1K\varsigma(2+\beta_1S_{\mathrm{w}})^{-3/2}$. This beats the window error $O(c^{-2/3}+c^{-1/2})$ from \eqref{e5} and the assumed reflected bound for $c\ge c_*(K)$.
\end{itemize}
The three bands cover $S\ge s_{\min}(p)$.
\end{proof}

\subsection{Uniform threshold estimates}

\begin{result}[A Hankel seed with prescribed integral]{Lemma}
\label{lem:hb-seed-mass}
For fixed Hermite--Biehler data and $v$ in a fixed bounded subset
of $[0,\infty)$, there is a bounded rational--Airy family $F_\delta$
with $\int F_\delta=-v\delta$. Uniformly as $\delta\downarrow0$ it
equals $G_N+O(\delta)$ in a fixed finite span, satisfies \textup{(H)}
at $u_0=t_{m_0}-O(\delta)$, and has $\beta_\infty$ bounded below.
Also $F_\delta(u)\ge\delta/2$ on $|u-t_j|\le\beta_1\delta$ for
$j<m_0$. The sign and symbol bounds persist after adding
$r_\delta g_1$ with $r_\delta=o(\delta)$, and the integral then
changes by $r_\delta$.
The same assertions hold with $G_N$ replaced by
\[
 G_J(u)=\frac{N(u)^2}{\prod_{j\in J}(t_j-u)},\qquad |J|=m_0,
 \qquad t_*=\min_{j\in J}t_j,
\]
the terminal node $t_{m_0}$ replaced by $t_*$, and the prescribed sites
replaced by any fixed finite set $S$ of nodes other than $t_*$.
\end{result}
\begin{proof}
Use the general notation $G_J,t_*,S$ (the original case is
$J=\{1,\ldots,m_0\}$ and $S=\{t_1,\ldots,t_{m_0-1}\}$).
Define the terminal cardinal $H_J(u)=G_J(u)/(t_*-u)$.
Both functions are entire and in $\RAi^{\mathrm{gen}}$ by the
rational asymptotics checked below. Also $t_*\le t_{m_0}\le a_1$.
The positive quadrature of \ref{gt:1.0pp} gives
\[
 \int_{\mathbb R}G_J=0,\qquad
 I_J:=\int_{\mathbb R}H_J=\frac{D(t_*)}{\prod_{j\in J:\ t_j\ne t_*}(t_j-t_*)}>0 .
\]
Indeed $G_J$ vanishes at every node and $H_J$ is zero at all but the terminal
node. Choose $b>0$ small enough that $S_b$ from \ref{lem:airy-seed-floor}
is positive at each prescribed site in $S$. This is possible
because $g_1+g_1'$ is strictly positive there. For $S=\emptyset$ take $b=1$.

On fixed neighborhoods of the prescribed sites, write $s>0$ for a common
lower bound for $S_b$ and $A_G$ for a common upper bound for $|G_J'|$.
Choose $\gamma_2>0$ with $\gamma_2s>\beta_1 A_G+1$ if there are
prescribed sites, and take $\gamma_2=1$ otherwise. Put
\[
 \gamma_1=\frac{\gamma_2\int_{\mathbb R} S_b+v}{I_J},\qquad
 F_\delta=G_J-\gamma_1\delta H_J+\gamma_2\delta S_b+r_\delta g_1,\qquad
 u_0=t_*-2\gamma_1\delta .
\]
The integral of $F_\delta$ is $-v\delta+r_\delta$.
For $u\le u_0$, the first two terms together are at least $G_J(u)/2$.
Since $S_b\ge g_1$ on $u\le a_1$, the $o(\delta)g_1$ correction
leaves at least half the positive floor from $\gamma_2\delta S_b$.

For the oscillatory part, the leading term of $N(-y)$ is its $P\Ai$
term if $p>q$, and its $Q\Ai'$ term if $p\le q$. After factoring the
leading power of $y$ the other term is $O(y^{-1/2})$. Dividing the
square by $\prod_{j\in J}(t_j+y)=y^{m_0}(1+O(y^{-1}))$ gives the
oscillatory part of \textup{(H)} with amplitude a positive multiple of
the square of the leading coefficient. Expanding the square also puts $G_J$ in $\RAi^{\mathrm{gen}}$.
The mixed coefficient is $O(x^{-2})$ in both cases, and dividing
by the extra terminal factor gives $H_J\in\RAi^{\mathrm{gen}}$.
The elementary seed $S_b$ belongs to $\RAi$. In the notation of
\eqref{e23}, $\beta_\infty(G_J)$ is the square of the leading
coefficient of $P$ or $Q$, respectively, and
$\beta_\infty(H_J)=0$. Hence $\beta_\infty(F_\delta)$ is uniformly
bounded below and the family is bounded in its fixed rational--Airy span.

For $|u-t_j|\le\beta_1\delta$ with $t_j\in S$, the first term is
bounded below by $-\beta_1 A_G\delta$. The cardinal term is
$O(\delta^2)$ since $H_J(t_j)=0$, and the correction $r_\delta g_1$ is $o(\delta)$ because $g_1$ is bounded near $t_j$ (whether or not $t_j\le a_1$).
The choice of $\gamma_2$ makes the sum at least $\delta/2$.
\end{proof}

\begin{result}[all-level $+O(1)$ upper remainder for Hermite--Biehler configurations]{Theorem}\label{u1co:O9p}\label{thm:hb-construction}\label{thm:one-level-lift}\label{thm:two-level-lift}
Let $P,Q$ be real polynomials, not both zero, such that $Q+iP$ is a Hermite--Biehler polynomial (either a nonzero constant or all its roots lie in the open lower half-plane $\mathbb C_-$). Put $N:=P\Ai+Q\Ai'$, $D:=P(P+Q')-Q(P'+uQ)$, $p:=\deg P$, $q:=\deg Q$ (with $\deg 0:=-\infty$), and $m_0:=\max(2p+1,2q+2)\ge 1$. Let $t_1>t_2>\cdots$ be the real, simple zeros of $N$ (\ref{gt:1.0pp}); then $t_{m_0}\le a_1<0$. (Thus $m_0$ is the level $m$ of \ref{thm:hb-thresholds}; in this appendix $m$ denotes the order of the B-spline smoothing, and $\sigma$ the Fourier eigenvalue $\varepsilon$.) Fix $R_{\mathrm{off}}\ge 0$, an integer spline order $m\ge 4$, and a sign $\sigma\in\{\pm 1\}$. Then there are effective-in-principle constants $K_{m_0}=K_{m_0}(P,Q,R_{\mathrm{off}},m)>0$ (at most linear in $R_{\mathrm{off}}$) and $c_{m_0}=c_{m_0}(P,Q,R_{\mathrm{off}},m)\ge 2$ such that for every real $c\ge c_{m_0}$ there is an explicit $f_c\in\mathcal A_c^\sigma$ satisfying:
\begin{enumerate}
\item $\sigma f_c(0)<0$. For either sign an exact-origin witness is obtained by the origin correction in \ref{gt:7.9b};
\item if $m_0\ge 2$, $f_c>0$ on $[c/\pi^2-(t_j/\beta_1)c^{1/3}-R_{\mathrm{off}},\,c/\pi^2-(t_j/\beta_1)c^{1/3}+R_{\mathrm{off}}]$ for every $1\le j\le m_0-1$;
\item $f_c>0$ on $[c/\pi^2+(|t_{m_0}|/\beta_1)c^{1/3}+K_{m_0},\,\infty)$.
\end{enumerate}
In particular, for every choice of prescribed levels $T_{j,c}=c/\pi^2-(t_j/\beta_1)c^{1/3}+r_{j,c}$ with $|r_{j,c}|\le R_{\mathrm{off}}$ ($1\le j\le m_0-1$), the optimal $m_0$-level threshold satisfies
\begin{equation}
T_{m_0}^{\mathrm{opt},\sigma}(c;T_{1,c},\dots,T_{m_0-1,c})\ \le\ \frac{c}{\pi^2}+\frac{|t_{m_0}|}{\beta_1}c^{1/3}+K_{m_0}.
\end{equation}
More generally, take $J,t_*,S$ as in \ref{lem:hb-seed-mass}.
For any prescribed shells with coordinates
$T_{j,c}=c/\pi^2-(t_j/\beta_1)c^{1/3}+r_{j,c}$, $t_j\in S$,
and $R_c=\max_{t_j\in S}|r_{j,c}|=o(c^{1/3})$
(with $R_c=0$ if $S=\emptyset$), there is a witness of either
eigenvalue with $f_c(0)=0$ and strict signs at all these sites
and on the terminal ray starting at
\[
 \frac{c}{\pi^2}-\frac{t_*}{\beta_1}c^{1/3}+O(1+R_c).
\]
\end{result}

\begin{proof}
Use \ref{lem:hb-seed-mass} with $v=1$, $r_\delta=0$ and lift
$f_c=f[F_\delta,\sigma F_\delta]$ at $\delta=Kc^{-1/3}$.
Choose $K$ large enough for \ref{u1co:O6}.
For large $c$ its sufficient condition
$S_{\mathrm{eff}}\ge(|u_0|+\delta_0)/\beta_1$ holds on the required
half-line with $K_{m_0}=O(K)$.
The origin formula and \ref{u1c:U2} give
$\sigma f_c(0)=-k\delta+O(K^{-m}c^{-5/6})<0$.

Enlarge $S_{\mathrm{w}}$ in \ref{u1co:O6} (chosen before $K_*$) to at least $\max_j|t_j|/\beta_1+2$, so that every prescribed site lies in the fixed Airy window on which \eqref{e5} holds.
At a prescribed site the center in \eqref{e5} is
$t_j+O((1+R_{\mathrm{off}})c^{-1/3})$.
Increasing $K$ by at most a constant times $1+R_{\mathrm{off}}$
puts it within $\delta_0=\beta_1\delta/2$ of $t_j$.
Every spline sample is then in the interval where
\ref{lem:hb-seed-mass} gives the floor $\delta/2$.
The error in \eqref{e5} is $o(\delta)$, proving the signs.
For the exact-origin witness apply \ref{gt:7.9b}, preserving the signs at every constrained point.

For the more general assertion use the same proof with $G_J,t_*,S$
from \ref{lem:hb-seed-mass} and $K=K(c)=K_{\mathrm{lift}}(1+R_c)$ for a
sufficiently large fixed $K_{\mathrm{lift}}$. Here $\delta=Kc^{-1/3}\to0$,
and the uniform condition $c\ge\max(c_{**},8K^3)$ of
\ref{u1co:O6} holds eventually. The site-centre error
$O((1+R_c)c^{-1/3})$ is at most $\delta_0$ and the window
error in \eqref{e5} is $O(c^{-1/2}+c^{-2/3})=o(\delta)$.
Finally $S_{\mathrm{eff}}=(|u_0|+\delta_0)/\beta_1$
corresponds to $\Delta=(c/\pi^2)\exp(\pi^2 c^{-2/3}(|u_0|+\delta_0)/\beta_1)$,
which equals $c/\pi^2-(t_*/\beta_1)c^{1/3}+O(K)$ since
$u_0=t_*-O(\delta)$ and $\delta\to0$.
The origin correction is unchanged.
\end{proof}

\section{The positive Fourier source}\label{ceo:sec}

The Cohn--Elkies lift of {Theorem\nobreakspace  {}S4.13} needs a positive Fourier
source of small mass whose negative tail still carries a coefficient of
order one at the macroscopic scale where the reflected Mellin integral is
stationary. Translating an Airy square to the left keeps it in the class
$\mathcal G$, by the monotonicity of the Airy envelope under real
translation (\ref{ap:E3}), and moves its mass onto the negative axis
without any oscillating phase. The source is a positive superposition of
such translates, with a weight that decays like $y^{-3/2}$ beyond a moving
scale. This appendix constructs it, proves the estimates that the lift
uses, and gives the exact kernel form of the main Mellin edge.

Throughout, $g_1(u)=\Ai(u)^2/(u-a_1)^2$ is the fixed Airy square of
\ref{lem:airy-seed-floor}, with $\int g_1=1$, and
$\phi_1(t)=\Ai(t+a_1)/\Ai'(a_1)$ is the first Dirichlet eigenfunction on
$t\ge0$: $\phi_1(0)=0$, $\phi_1'(0)=1$, $\phi_1>0$ on $(0,\infty)$, and
$\phi_1$ decays faster than any exponential. For a seed $X$,
$W_X(w)=M_{\psi,c}(w)\widetilde X(ic_sw)$.

\begin{result}[Gaussian form of the Airy-square transform]{Lemma}\label{ceo:gauss}
For $\operatorname{Re}y>0$ and real $t,s$,
\begin{equation}
\int_{\mathbb R}
\operatorname{Ai}(u+t)\operatorname{Ai}(u+s)
e^{yu}\,du
=\frac1{\sqrt{4\pi y}}
\exp\!\left(\frac{y^3}{12}
-\frac y2(t+s)
-\frac{(t-s)^2}{4y}\right),
\label{ceo:O11n.7}
\end{equation}
with the principal square root, and
\begin{equation}
\widetilde g_1(iy)
=\frac{k}{\sqrt{4\pi y}}
\int_0^\infty\!\!\int_0^\infty
\phi_1(t)\phi_1(s)
e^{-y(t+s)/2-(t-s)^2/(4y)}
\,dt\,ds .
\label{ceo:gauss.1}
\end{equation}
Consequently there are constants $0<b_g\le C_g$ with
\begin{equation}
|\widetilde g_1(iz)|\le C_g(1+|z|)^{-9/2}\quad(\operatorname{Re}z\ge0),
\qquad
\widetilde g_1(ix)\ge b_g(1+x)^{-9/2}\quad(x\ge0).
\label{ceo:gauss.2}
\end{equation}
\end{result}

\begin{proof}
First take $y>0$ real and put $\delta=(t-s)/2$. After recentering $u$ at $-(t+s)/2$, the left side of \eqref{ceo:O11n.7} is $e^{-y(t+s)/2}$ times the inner product of the real $L^2$ functions $e^{yu/2}\Ai(u+\delta)$ and $e^{yu/2}\Ai(u-\delta)$. The bilateral Laplace identity $\int_{\mathbb R}\Ai(u+\delta)e^{pu}\,du=e^{p^3/3-p\delta}$ for $\operatorname{Re}p>0$, followed by Plancherel with $p=y/2+i\omega$, gives the inner product as
\[
 \frac{e^{y^3/12}}{2\pi}\int_{\mathbb R}e^{-y\omega^2-2i\omega\delta}\,d\omega
 =\frac{e^{y^3/12-\delta^2/y}}{\sqrt{4\pi y}} .
\]
This proves the identity for real $y>0$. Both sides are holomorphic for $\operatorname{Re}y>0$: for the integral this follows by local dominated convergence with the Airy decay at $+\infty$ and exponential damping at $-\infty$, and for the right side the square root is the principal one there. The identity theorem gives \eqref{ceo:O11n.7} throughout the half-plane.

The Airy kernel identity $\int_0^\infty\Ai(u+t)\Ai(v+t)\,dt=(\Ai(u)\Ai'(v)-\Ai'(u)\Ai(v))/(u-v)$ at $v=a_1$ gives $\Ai(u)/(u-a_1)=\int_0^\infty\Ai(u+t)\phi_1(t)\,dt$, so $g_1(u)e^{yu}$ is a double integral over $(t,s)\in(0,\infty)^2$. The triple integral converges absolutely: $\Ai$ is bounded on $\mathbb R$ and $|\Ai(u+t)|\le Ce^{-\frac23u^{3/2}}$ for $u,t\ge0$, while $\phi_1$ decays rapidly and $e^{u\operatorname{Re}y}$ decays as $u\to-\infty$. Fubini, \eqref{ceo:O11n.7} and the factor $ke^{-y^3/12}$ of the twist give \eqref{ceo:gauss.1}.

For $|z|\ge1$, $\operatorname{Re}z>0$, set $A_z(t,s)=\phi_1(t)\phi_1(s)e^{-(t-s)^2/(4z)}$. Its mixed derivatives through order two in each variable, including the boundary traces, have uniformly integrable majorants by the rapid decay of $\phi_1$ and its derivatives, $|z|^{-1}\le1$ and $\operatorname{Re}(1/z)\ge0$. Since $A_z$ vanishes on both axes, integrating twice in each variable against $e^{-z(t+s)/2}$ bounds the double integral in \eqref{ceo:gauss.1} by $C|z|^{-4}$ (the remaining integrals and corner term are uniformly bounded). The prefactor gives $C|z|^{-9/2}$. Extend to the imaginary axis by continuity; for $|z|\le1$ use \ref{gt:3.1}. For the lower bound at real $x\ge1$, the integrand of \eqref{ceo:gauss.1} is positive; restrict to $0\le t,s\le1/x$, where $e^{-x(t+s)/2}\ge e^{-1}$, $e^{-(t-s)^2/(4x)}\ge e^{-1/4}$ and $\phi_1(t)\ge bt$ (as $\phi_1(t)/t$ is continuous and positive on $[0,1]$). This gives $\widetilde g_1(ix)\ge bx^{-9/2}$. On $[0,1]$, $\widetilde g_1(ix)=ke^{-x^3/12}\int g_1e^{xu}du$ is continuous and positive.
\end{proof}

\begin{result}[the convolution source]{Lemma}\label{ceo:conv}
Fix $p\in(\frac12,1)$, $\lambda,\gamma>0$, $0<\theta\le1$, and a smooth nondecreasing $\eta:\mathbb R\to[0,1]$ with $\eta=0$ on $(-\infty,1]$ and $\eta=1$ on $[2,\infty)$. Put $\varsigma=c^{-1/3}$, $h=\lambda\varsigma^2$, $\varrho(t)=(t/(1+t))^p$ for $t\ge0$, and
\begin{equation}
 w_h(y)=\eta(y)\,\frac{\varrho(hy)}{y^{3/2}},\qquad
 w_c(y)=\gamma\varsigma e^{-y}+\theta w_h(y)\quad(y>0),\qquad
 S_c(u)=\int_0^\infty w_c(y)\,g_1(u+y)\,dy .
 \label{ceo:conv.1}
\end{equation}
Write $\mathcal Lw(z)=\int_0^\infty w(y)e^{-zy}\,dy$ for $\operatorname{Re}z\ge0$. The constants below depend on $p,\lambda,\gamma,\eta$ and, where indicated, on $\kappa,m,L_F$, but not on $c\ge2$ or $\theta$.
\begin{enumerate}
\item \emph{(Class, sign and mass.)} $S_c\in\mathcal G$, $S_c(u)>0$ for every real $u$,
\begin{equation}
 \int_{\mathbb R}S_c=\int_0^\infty w_c=\bigl(\gamma+\theta B_p\sqrt\lambda\bigr)\varsigma+O(\varsigma^{2p}),
 \qquad B_p=\int_0^\infty\frac{t^{p-3/2}}{(1+t)^p}\,dt,
 \label{ceo:conv.2}
\end{equation}
and on every fixed compact interval $U$, $S_c\ge b_U\varsigma$ with $b_U>0$.
\item \emph{(Negative tail.)} For $x\ge0$, $S_c(-x)\le C(1+x)^{-3/2}$; for $x\ge4$, $S_c(-x)\ge b\,\theta\,\varrho(hx)\,x^{-3/2}$ with $b>0$.
\item \emph{(Product formula.)} For $\operatorname{Re}z\ge0$, $\widetilde S_c(iz)=\widetilde g_1(iz)\,\mathcal Lw_c(z)$.
\item \emph{(Fourier symbols.)} $W_{S_c}$ satisfies \eqref{cegt:eqGT1}, $W_{S_c}(0)=O(1)$ and $W_{S_c}(iv)-W_{S_c}(0)=O(|v|^{1/2})$ for $|v|\le1$, uniformly in $c\ge2$ and in the spline width $0\le\delta_0\le2$.
\item \emph{(Reflected line.)} For $j=0,1,2$ and $\tau\in\mathbb R$,
$|\partial_\tau^j\widetilde S_c(ic_s\varsigma^{-1}(1-i\tau))|\le C_j\varsigma^{13/2}(1+\tau^2)^{-11/4}$.
\item \emph{(Pre-edge.)} $|W_{S_c}(w)|\le C\varsigma(1+|w|)^{-11/2}$ for $\operatorname{Re}w\ge0$. For real $x>0$, $W_{S_c}(x)>0$ and $|W_{S_c}(w)|\le CW_{S_c}(x)$ whenever $\operatorname{Re}w\ge x/2$; hence $|W_{S_c}(x+iy)-W_{S_c}(x)|\le C(|y|/x)W_{S_c}(x)$ for $|y|\le x/4$.
\item \emph{(Far transfer.)} Fix $L_F>0$, $\kappa>0$ and $m\ge4$, and let the spline width be $\delta_0=\kappa\varsigma$. Uniformly for $L\ge L_F$ and $c\ge c_0(L_F)$, with $\xi=e^L/\pi^2$,
\begin{equation}
 c\,\xi\,I_{\rm main}[S_c](\xi)
 =\frac{k\theta}{c_s}\,\frac{\varrho(\lambda L/c_s)}{(L/c_s)^{3/2}}
 +O_{\kappa,m,L_F}\bigl(c^{-1/2}(1+L)^{-3/2}\bigr).
 \label{ceo:conv.3}
\end{equation}
The leading term is at least $b_F(1+L)^{-3/2}$ for $L\ge L_F$, where $b_F=k\theta\sqrt{c_s}\,\varrho(\lambda L_F/c_s)$ does not depend on $\kappa$.
\end{enumerate}
\end{result}

\begin{proof}
We use three facts about $g_1$: $|g_1(z)|\le C(1+|z|)^{-5/2}e(z)$ on $\mathbb C$ (from $|\Ai(z)|^2\le C(1+|z|)^{-1/2}e(z)$ and the removable pole at $a_1$), so that $g_1(u)\le C(1+|u|)^{-5/2}$ on $\mathbb R$ and $M_1:=\int|u|g_1(u)\,du<\infty$; $g_1\ge0$ vanishes only at the zeros $a_n$, $n\ge2$; and $\int g_1=1$. On the weight, $w_h=0$ on $(0,1]$, $0\le w_h(y)\le y^{-3/2}$, and, uniformly in $h>0$,
\begin{equation}
 |\partial_y^rw_h(y)|\le C_ry^{-3/2-r}\qquad(y\ge1,\ r\ge0).
 \label{ceo:conv.4}
\end{equation}
Indeed, with $u=t/(1+t)$ one has $t\partial_tu=u(1-u)$, so $(t\partial_t)^r\varrho=\varrho P_r(u)$ for polynomials $P_r$, which are bounded on $[0,1]$; hence $(y\partial_y)^r[\varrho(hy)]$ is bounded uniformly in $h$, and the derivatives of $\eta$ are bounded and supported in $[1,2]$. Finally $\|w_h\|_1\le\int_0^\infty y^{-3/2}\min(hy,1)^p\,dy=C_p\sqrt h$, so $\|w_c\|_1\le C\varsigma$.

(1) By \ref{ap:E3}, $e(z+y)\le e(z)$ for $y\ge0$, so $|S_c(z)|\le C\|w_c\|_1e(z)$; the integral converges locally uniformly, so $S_c$ is real entire, and $\|S_c\|_1=\|w_c\|_1$. Thus $S_c\in\mathcal G$. Since $w_c>0$ on $(0,\infty)$ and $g_1>0$ off a discrete set, $S_c>0$ on $\mathbb R$. Moreover $S_c\ge\gamma\varsigma \check g_1$ with $\check g_1(u)=\int_0^\infty e^{-y}g_1(u+y)\,dy$ continuous and positive, which gives the compact floor. Fubini and $\int g_1=1$ give $\int S_c=\int w_c$. Substituting $t=hy$, $\int w_h=\sqrt h\int_0^\infty\eta(t/h)t^{p-3/2}(1+t)^{-p}dt$, and the region $t\le2h$, where $\eta(t/h)\ne1$, contributes at most $\sqrt h\int_0^{2h}t^{p-3/2}dt=O(h^p)$. With $\sqrt h=\sqrt\lambda\,\varsigma$ this is \eqref{ceo:conv.2}.

(2) Write $S_c(-x)=\int_{-x}^\infty w_c(x+v)g_1(v)\,dv$. Since $w_c(y)\le C(1+y)^{-3/2}$, the part $v\ge-x/2$ is at most $C(1+x/2)^{-3/2}$, and on $-x\le v\le-x/2$ we have $g_1(v)\le C(1+x/2)^{-5/2}$ against $\|w_c\|_1\le C$. For the lower bound restrict to $|v|\le1$: for $x\ge4$, $x+v\ge3$, so $\eta(x+v)=1$, $(x+v)^{-3/2}\ge(4/5)^{3/2}x^{-3/2}$ and $\varrho(h(x+v))\ge\varrho(3hx/4)\ge(3/4)^p\varrho(hx)$. Hence $S_c(-x)\ge(3/4)^p(4/5)^{3/2}\theta\varrho(hx)x^{-3/2}\int_{-1}^1g_1$.

(3) For $\operatorname{Re}z\ge0$, $\iint w_c(y)|g_1(v)|e^{\operatorname{Re}z\,(v-y)}\,dy\,dv\le\|w_c\|_1\int|g_1(v)|e^{v\operatorname{Re}z}dv<\infty$, so substituting $v=u+y$ in $ke^{-z^3/12}\int S_c(u)e^{zu}du$ gives the product.

(4) By (3) at $z=ic_sv$, $W_{S_c}(iv)=W_{g_1}(iv)\,\widehat w_c(c_sv)$ with $\widehat w_c(q)=\mathcal Lw_c(iq)$. The fixed seed $g_1\in\mathcal R_{\Ai}$ satisfies \ref{cegt:GT1} (\ref{mat:T6}), so $W_{g_1}$ obeys \eqref{cegt:eqGT1}, is bounded, and is $\frac12$-H\"older at $0$, uniformly in $\delta_0\in[0,2]$. By Leibniz it suffices to show, uniformly in $h>0$ and for $k\le3$,
\begin{equation}
\begin{gathered}
 |\widehat w_c|\le C,\qquad
 |\partial_q^k\widehat w_c(q)|\le C|q|^{-k-1}\ \ (|q|\ge1),\\
 |\partial_q^k\widehat w_c(q)|\le C|q|^{1/2-k}\ \ (0<|q|\le c_s,\ k\ge1),\qquad
 |\widehat w_c(q)-\widehat w_c(0)|\le C|q|^{1/2}.
\end{gathered}
 \label{ceo:conv.5}
\end{equation}
Indeed, for $|v|\ge1$ the factor bounds $|v|^{-5/2-i}$ and $|v|^{-(k-i)}$ multiply to $|v|^{-5/2-k}$; for $|v|\le1$ the mixed terms give $|v|^{1/2-i}|v|^{1/2-(k-i)}\le|v|^{1/2-k}$; and the H\"older bound follows from those of the two factors. The term $\gamma\varsigma/(1+iq)$ of $\widehat w_c$ obeys \eqref{ceo:conv.5} by inspection. For $w_h$, work first with $\mathcal Lw_h(\delta+iq)$, $0<\delta\le1$, where $\partial_q^k\mathcal Lw_h(\delta+iq)=\int(-iy)^kw_h(y)e^{-(\delta+iq)y}dy$. For $|q|\ge1$, integrate by parts $k+1$ times against $e^{-(\delta+iq)y}$: there are no boundary terms since $y^kw_h$ vanishes on $(0,1]$, and \eqref{ceo:conv.4} bounds the result by $|q|^{-k-1}\int_1^\infty Cy^{-5/2}dy$. For $0<|q|\le c_s$ and $k\ge1$, split with a fixed cutoff $\chi(|q|y)$, $\chi=1$ on $[0,1]$ and $\chi=0$ on $[2,\infty)$: the inner part is at most $\int_1^{2/|q|}y^{k-3/2}dy\le C|q|^{1/2-k}$, and in the outer part $k+1$ integrations by parts (each derivative of $\chi(|q|y)$ costs $|q|\lesssim y^{-1}$ on its support) give $|q|^{-k-1}\int_{1/|q|}^\infty Cy^{-5/2}dy=C|q|^{1/2-k}$. The same integrations by parts give these bounds for every $k\ge1$, uniformly in $\delta$. The bound for $k+1$ is a Lipschitz bound in $\delta$ for $\partial_q^k\mathcal Lw_h(\delta+iq)$ on $|q|\ge r>0$, so for $k\le3$ these functions converge locally uniformly on $q\ne0$ as $\delta\downarrow0$ (for $k=0$ this is also dominated convergence); hence $\widehat w_h\in C^3(\R\setminus\{0\})$ with $\partial_q^k\widehat w_h=\lim_{\delta\downarrow0}\partial_q^k\mathcal Lw_h(\delta+iq)$ (the case $k=3$ uses the bound for $k=4$), and \eqref{ceo:conv.5} passes to the limit for $\widehat w_h$. Finally $|\widehat w_h(q)-\widehat w_h(0)|\le\int_1^\infty y^{-3/2}\min(|q|y,2)\,dy\le6|q|^{1/2}$ and $|\widehat w_h|\le\|w_h\|_1\le2$.

(5)--(6) The derivative argument for \eqref{ceo:conv.4}, retaining the factor $\varrho(hy)$, gives $|w_h'(y)|\le C y^{-5/2}\varrho(hy)$ for $y\ge1$, hence $\|w_h'\|_1\le Ch^p=O(\varsigma)$ since $p>1/2$. Integration by parts, using $w_c(0+)=\gamma\varsigma$, gives $|\mathcal Lw_c(z)|\le C\varsigma/|z|$ for $\operatorname{Re}z\ge0$, $z\ne0$. Together with $\|w_c\|_1\le C\varsigma$, (3) and \eqref{ceo:gauss.2} this yields $|\widetilde S_c(iz)|\le C\varsigma(1+|z|)^{-11/2}$. On the disc of radius $c_s/(2\varsigma)$ about $z(\tau)=c_s\varsigma^{-1}(1-i\tau)$, $\operatorname{Re}z>0$ and $|z|\ge|z(\tau)|/2$; Cauchy's estimates, including the chain-rule factors $(c_s/\varsigma)^j$, give (5). Multiplication by the probability spline gives the first bound in (6). For real $x>0$ the twist, the spline and $S_c$ are positive, so $W_{S_c}(x)>0$. If $\operatorname{Re}w\ge x/2$, then by monotonicity in the real part, $|W_{S_c}(w)|\le M_{\psi,c}(x/2)\,C(1+x/2)^{-9/2}\,\mathcal Lw_c(c_sx/2)$. Here $M_{\psi,c}(x/2)\le2^mM_{\psi,c}(x)$, $(1+x/2)^{-9/2}\le C\widetilde g_1(ic_sx)$ by \eqref{ceo:gauss.2}, and
\begin{equation}
 \mathcal Lw_c(c_sx/2)\le\frac{2\gamma\varsigma}{1+c_sx}+\theta e^{-c_sx/2}\|w_h\|_1
 \le C\frac{\gamma\varsigma}{1+c_sx}\le C\mathcal Lw_c(c_sx),
\end{equation}
using $\|w_h\|_1\le C\sqrt\lambda\,\varsigma$. Hence $|W_{S_c}(w)|\le CW_{S_c}(x)$. Cauchy's estimate on the disc $|w-x|\le x/2$ gives $|W_{S_c}'|\le4CW_{S_c}(x)/x$ on $|w-x|\le x/4$, which is the variation bound.

(7) This part uses \ref{ceo:O11ae} below and the kernel estimates \ref{cepf:FG3} and \ref{cepf:PF3} of Appendix~\ref{cepf:sec}, whose proofs do not use the present lemma. By \eqref{ceo:O11ae.7} and \eqref{cepf:FG.3a}, $c\xi I_{\rm main}[S_c](\xi)=k\,(T_cF_\varsigma)(L)$ with $F_\varsigma(X)=\varsigma^{-3}S_c(-X/\varsigma^2)$. Substituting $y=Y/\varsigma^2$ in \eqref{ceo:conv.1} gives the exact convolution
\begin{equation}
 F_\varsigma=W_\varsigma*\rho_\varsigma,\qquad
 W_\varsigma(Y)=\varsigma^{-3}w_c(Y/\varsigma^2)\mathbf 1_{Y>0},\qquad
 \rho_\varsigma(Z)=\varsigma^{-2}g_1(-Z/\varsigma^2),
\end{equation}
with $\|\rho_\varsigma\|_1=1$, $\|W_\varsigma\|_1=\varsigma^{-1}\|w_c\|_1\le C$, and, as $h/\varsigma^2=\lambda$,
\begin{equation}
 W_\varsigma(Y)=\theta\,\eta(Y/\varsigma^2)\frac{\varrho(\lambda Y)}{Y^{3/2}}+\gamma\varsigma^{-2}e^{-Y/\varsigma^2}\qquad(Y>0).
\end{equation}
Fix a smooth $\chi_L(Y)=\bar\chi(c_sY/L)$ with $0\le\bar\chi\le1$, $\bar\chi=0$ on $(-\infty,\frac14]$ and $\bar\chi=1$ on $[\frac12,\infty)$, and split $W_\varsigma=g+h_1$ with $g=\chi_LW_\varsigma$.

\emph{Smooth part.} For $c\ge c_0(L_F)$, $Y\ge L/(4c_s)$ implies $Y/\varsigma^2\ge2$, so $\eta=1$ on the support of $g$. There, by \eqref{ceo:conv.4} for $\varrho$ and since $\chi_L^{(r)}=O(L^{-r})$ is supported where $Y\asymp L$, $|g^{(r)}(Y)|\le C_rY^{-3/2-r}+C_{r,N}\varsigma^NY^{-N}$ for $r\le6$, whence $\|g^{(r)}\|_2\le C_rL^{-1-r}$ for $L\ge L_F$. The function $g*\rho_\varsigma$ lies in $L^1\cap H^1$, and $\widehat{g*\rho_\varsigma}(\omega)=\widehat g(\omega)m_\varsigma(\omega)$ with $m_\varsigma(\omega)=\int g_1(u)e^{i\varsigma^2u\omega}du$, so $|m_\varsigma|\le1$ and $|m_\varsigma(\omega)-1|\le M_1\varsigma^2|\omega|$. By \eqref{cepf:FG.3b} and Fourier inversion ($\widehat g\in L^1$ by \eqref{cepf:FG.3c}),
\begin{equation}
 T_c(g*\rho_\varsigma)(L)-\frac{g(L/c_s)}{c_s}
 =\frac1{2\pi}\int\bigl(a_c(w/c)e^{icR(w/c)}m_\varsigma(c_sw)-1\bigr)\widehat g(c_sw)e^{iLw}\,dw .
\end{equation}
Since $|a_c|\le1$ (proof of \ref{cepf:FG3}), $a_c(0)=1$ with $a_c'$ bounded by \eqref{ceo:O11ae.3}, and $R(\tau)=O(\tau^5)$ near $0$, the bracket is at most $C_\kappa(|w|c^{-2/3}+|w|^5c^{-4})$ for $|w|\le c$; for $|w|\ge c$ it is at most $2\le2|w|/c$, so the same bound holds for all real $w$. By \eqref{cepf:FG.3c} applied to $g^{(j)}$, $\int|w|^j|\widehat g(c_sw)|\,dw\le C\|g^{(j)}\|_2^{1/2}\|g^{(j+1)}\|_2^{1/2}\le CL^{-3/2-j}$ for $j=1,5$. So the difference is $O_\kappa(c^{-2/3}L^{-5/2}+c^{-4}L^{-13/2})$. Also $g(L/c_s)=W_\varsigma(L/c_s)=\theta\varrho(\lambda L/c_s)(L/c_s)^{-3/2}+O(c^{-N}L^{-N})$.

\emph{Omitted part.} $h_1=(1-\chi_L)W_\varsigma\ge0$ is supported in $0<Y\le L/(2c_s)$ with $\|h_1\|_1\le C$. On $X\le3L/(4c_s)$ (including $X<0$), $L-c_sX\ge L/4\ge L_F/4$, so \ref{cepf:PF3} gives $|\mathcal K_c(L-c_sX)|\le C_\kappa c^{-2}L^{-2}$, and this region contributes $O_\kappa(c^{-1}L^{-2})$ to $T_c(h_1*\rho_\varsigma)$. On $X>3L/(4c_s)$, every $Y$ in the support of $h_1$ has $X-Y\ge L/(4c_s)$, and $\rho_\varsigma(Z)\le C\varsigma^{-2}(Z/\varsigma^2)^{-5/2}=Cc^{-1}Z^{-5/2}$ for $Z>0$; so $h_1*\rho_\varsigma\le Cc^{-1}L^{-5/2}$ there, and with $c\|\mathcal K_c\|_1\le C_\kappa c^{1/2}$ \eqref{ceo:O11ae.5} this region contributes $O_\kappa(c^{-1/2}L^{-5/2})$.

Adding the pieces and using $L\ge L_F$ gives \eqref{ceo:conv.3}. The floor follows since $\varrho$ is increasing and $(L/c_s)^{-3/2}\ge c_s^{3/2}(1+L)^{-3/2}$.
\end{proof}

\begin{result}[the exact Mellin main-edge kernel]{Lemma}\label{ceo:O11ae}
Fix $m\ge4$ and a fixed smoothing parameter $\kappa>0$. Put $\varsigma=c^{-1/3}$, $\delta_0=\kappa\varsigma$, $\xi_L=e^L/\pi^2$, and let $G\in\mathcal G$ be any real seed satisfying \eqref{ceo:O11ak.1}. With $a_c$, $R$ of \eqref{ceo:O11ae.2} and the kernel $\mathcal K_c$ of \eqref{ceo:O11ae.4}: \eqref{ceo:O11ae.3} holds, $R'\ge0$ on $\mathbb R$, $\|\mathcal K_c\|_{L^1}\le Cc^{-1/2}$ \eqref{ceo:O11ae.5}, $\sup_{y\ge d}|\mathcal K_c(y)|\le C_dc^{-2}$ \eqref{ceo:O11ae.6}, and the exact Mellin main-edge integral of \ref{u1c:U3}, (\ref{e314}), is the kernel integral \eqref{ceo:O11ae.7}.
\end{result}

\begin{proof}
On the imaginary Mellin edge define
\begin{equation}
 a_c(\tau):=(1-i\tau)^{-1/2}e^{B_c(i\tau)}M_{\psi,c}(i\tau/\varsigma),
\quad
 R(\tau):=\int_0^\tau\Bigl[\log\frac{\tanh(\pi t/2)}{\pi t/2}+\frac{\pi^2t^2}{12}\Bigr]dt.
 \label{ceo:O11ae.2}
\end{equation}
The B-spline support is $\delta_0=\kappa\varsigma$, so $M_{\psi,c}(i\tau/\varsigma)=g_{\rm spl}(ic_s\kappa\tau/m)^m$ is independent of $c$. For fixed $\kappa,m$, the bound (\ref{e31}) of \ref{u1c:U3}'s section and the B-spline bounds give
\begin{equation}
 \sup_{c\ge2}\bigl(\|a_c\|_{H^2(\mathbb R)}+\|R'a_c\|_{L^2}\bigr)<\infty,
 \qquad a_c(0)=1.
 \label{ceo:O11ae.3}
\end{equation}
Moreover $R'(\tau)\ge0$ for \textbf{all real $\tau$} (\ref{mat:T4}(b) of the toolkit), because $\log(\tanh x/x)+x^2/3>0$ for $x>0$, and $R'(\tau)=O((1+|\tau|)^2)$.

Define the scalar oscillatory kernel
\begin{equation}
 \mathcal K_c(y):=\int_{\mathbb R}a_c(\tau)e^{ic[y\tau+R(\tau)]}d\tau.
 \label{ceo:O11ae.4}
\end{equation}
Write $g_c(\tau)=a_c(\tau)e^{icR(\tau)}$. By \eqref{ceo:O11ae.3}, $\|g_c\|_2\le C$ and $\|g_c'\|_2\le Cc$. The Fourier--Sobolev inequality $\|\widehat g\|_1\le C\|g\|_2^{1/2}\|g'\|_2^{1/2}$ (\ref{mat:T5}, eq.~\eqref{cepf:FG.3c}) yields
\begin{equation}
 \boxed{\|\mathcal K_c\|_{L^1(\mathbb R)}=c^{-1}\|\widehat g_c\|_1\le Cc^{-1/2}.}
 \label{ceo:O11ae.5}
\end{equation}
For fixed $d>0$, $y+R'(\tau)\ge d$ when $y\ge d$. Two integrations by parts in \eqref{ceo:O11ae.4}, using \eqref{ceo:O11ae.3} and the fixed B-spline's higher derivatives, give
\begin{equation}
 \sup_{y\ge d}|\mathcal K_c(y)|\le C_dc^{-2}.
 \label{ceo:O11ae.6}
\end{equation}

The twisted transform definition $\widetilde F(-\Omega)=ke^{i\Omega^3/12}\int F(u)e^{i\Omega u}du$, $c_s^3/12=\pi^2/36$, and the imaginary-edge identity $\PhiPh(\tau;L)=L\tau-\pi^2\tau^3/36+R(\tau)$ give, by Fubini (all absolute values are controlled by $\|G\|_{L^1}$ and the $L^1$ B-spline kernel),
\begin{equation}
 \boxed{\xi_LI_{\rm main}^{(c)}[G](\xi_L)
 =\frac{k}{2\pi}\int_{\mathbb R}F_\varsigma(X)\,\mathcal K_c(L-c_sX)\,dX,}
 \label{ceo:O11ae.7}
\end{equation}
where $F_\varsigma(X)=\varsigma^{-3}G(-X/\varsigma^2)$. Indeed $du=\varsigma^{-2}dX$, $G(-X/\varsigma^2)=\varsigma^3F_\varsigma(X)$ and the main prefactor $\varsigma^{-1}$ of \ref{u1c:U3} cancel.

\end{proof}

\section{Mellin transfer away from the Airy edge}\label{cepf:sec}

\subsection{The Mellin multiplier and the positive-argument kernel}

Fix $c_s=(\pi^2/3)^{1/3}$, $\kappa>0$ and an integer $m\ge4$ (the value of $m$ enters only through $C_{\kappa,m}$). Let $a_c$, $R$ and $\mathcal K_c(y)=\int a_c(\tau)e^{ic(y\tau+R(\tau))}d\tau$ be the amplitude, phase and kernel of (\ref{ceo:O11ae.2}) and (\ref{ceo:O11ae.4}), with $\varsigma=c^{-1/3}$. Recalled from there, uniformly in $c\ge2$: $R$ is real with $R'\ge0$, $R'(\tau)=O((1+|\tau|)^2)$, $R''=O(1+|\tau|)$, $R'''=O(1)$ and $R(\tau)=O(\tau^5)$ near $0$; $a_c(0)=1$, $\sup_c\|a_c\|_{H^2}<\infty$ (\ref{ceo:O11ae.3}); and $|a_c^{(j)}(\tau)|\le C_{\kappa,m}(1+|\tau|)^{-m-1/2}$ for $j\le2$ (\ref{ceo:O11ak}, the bound \eqref{ceo:O11ak.17} and its proof), uniformly in $c$ because $\delta_0=\kappa\varsigma$ makes the spline factor independent of $c$; on compact $\tau$-sets every derivative of $a_c$ is bounded uniformly in $c$ (the Binet factor $B_c$ has $|\partial^rB_c|=O_r(1/c)$ by Cauchy's estimates). For $f$ on $\R$ put
\begin{equation}
 (T_cf)(L)=\frac{c}{2\pi}\int f(X)\mathcal K_c(L-c_sX)\,dX .
 \label{cepf:FG.3a}
\end{equation}
By (\ref{ceo:O11ae.7}), $c\,\xi_LI_{\rm main}[G]=k\,(T_cF_\varsigma)(L)$ with $F_\varsigma(X)=\varsigma^{-3}G(-X/\varsigma^2)$ and $\xi_L=e^L/\pi^2$, for every seed $G$ of \ref{ceo:O11ae}.

\begin{result}{Lemma}\label{cepf:FG3}
For every $f\in H^1(\R)$, with constant $1/c_s$ independent of $c$, $\kappa$ and $m$,
\begin{equation}
 \|T_cf\|_\infty\le c_s^{-1}\|f\|_2^{1/2}\|f'\|_2^{1/2}.
 \label{cepf:FG.3}
\end{equation}
\end{result}

\begin{proof}
The Binet comparison in \ref{mat:T1}(b) and the probability spline give $|a_c(\tau)|\le(1+\tau^2)^{-1/4}\le1$, and $R$ is real. With $\widehat f(\xi)=\int f(X)e^{-iX\xi}dX$ and $w=c\tau$, the \emph{exact} multiplier representation is
\begin{equation}
 \widehat{T_cf}(w)=a_c(w/c)e^{icR(w/c)}\widehat f(c_sw),
 \quad\text{i.e.}\quad
 (T_cf)(L)=\frac1{2\pi}\int a_c(w/c)e^{icR(w/c)}\widehat f(c_sw)e^{iLw}dw .
 \label{cepf:FG.3b}
\end{equation}
For $f\in L^1(\R)\cap H^1(\R)$ this is Fubini in \eqref{cepf:FG.3a} and the definition of $\mathcal K_c$, since $|f(X)a_c(\tau)|$ is integrable on $\R^2$ ($a_c=O((1+|\tau|)^{-m-1/2})$, \eqref{ceo:O11ak.17}). For general $f\in H^1(\R)$, $f$ is bounded and $\mathcal K_c\in L^1$ \eqref{ceo:O11ae.5}, so \eqref{cepf:FG.3a} converges absolutely; take Schwartz $g_n\to f$ in $H^1$. Then $\|g_n-f\|_\infty\le(2\pi)^{-1}\|\widehat{g_n}-\widehat f\|_1\to0$ by \eqref{cepf:FG.3c}, so $T_cg_n(L)\to T_cf(L)$, while the right side of \eqref{cepf:FG.3b} for $g_n$ converges to that for $f$ because $a_c$ is bounded and $\|\widehat{g_n}-\widehat f\|_1\to0$; hence \eqref{cepf:FG.3b} holds for $f$. Therefore $\|T_cf\|_\infty\le\sup|a_c|\,(2\pi c_s)^{-1}\|\widehat f\|_1$. With this normalization of $\widehat f$, the Fourier--Sobolev inequality $\|\widehat f\|_1\le2\pi\,\|f\|_2^{1/2}\|f'\|_2^{1/2}$ ($f\in H^1(\R)$; \ref{mat:T5}, eq.~\eqref{cepf:FG.3c} there) gives \eqref{cepf:FG.3}.

\end{proof}

The derivative falls on the \emph{actual oscillatory input} $f$, not merely its envelope. \eqref{cepf:FG.3c} is the Fourier--Sobolev inequality used in (\ref{ceo:O11ae.5}) and (\ref{ceo:O11ak.10}).

\begin{result}[positive-argument kernel]{Lemma}\label{cepf:PF3}
For every $y_0>0$ there is $C=C_{\kappa,m,y_0}$ with
\begin{equation}
 |\mathcal K_c(y)|\le C\,c^{-2}y^{-2}\qquad(y\ge y_0,\ c\ge2). \label{cepf:PF.3}
\end{equation}
\end{result}

\begin{proof}
The phase $\phi(\tau)=y\tau+R(\tau)$ has $\phi'=y+R'\ge y$, since $R'\ge0$. Two integrations by parts in $\tau$ (no boundary terms: the amplitude decays) gain $(ic)^{-2}$ and leave $\int e^{ic\phi}$ against
\[
 \frac{a_c''}{\phi'^2}
 -\frac{3a_c'R''+a_c R'''}{\phi'^3}
 +\frac{3a_c(R'')^2}{\phi'^4}.
\]
The first integration has boundary factor $a_c/\phi'$, and the second has boundary factor $(a_c/\phi')'/\phi'$; both vanish at infinity by the stated decay bounds. Since $\phi'^{-j}\le y_0^{-(j-2)}y^{-2}$ for $j\ge2$, $y\ge y_0$, each term is bounded by $C_{y_0}y^{-2}$ times an integrable majorant: since $m\ge4$, $a_c^{(j)}=O((1+|\tau|)^{-m-1/2})$, $R''=O(1+|\tau|)$ and $R'''=O(1)$ bound each of the four numerators by a constant times $(1+|\tau|)^{-2}$, and $\int(1+|\tau|)^{-2}d\tau=2$. So $C$ depends on $m$ and $\kappa$ only through the constant $C_{\kappa,m}$ of the decay bound. For $y_0$ fixed this refines (\ref{ceo:O11ae.6}) by the factor $y^{-2}$.
\end{proof}

The positive source of {Theorem\nobreakspace  {}S4.13} is transferred beyond the Airy window with these two lemmas alone (\ref{ceo:conv}(7)).

\providecommand{\cgtOak}{\ref{ceo:O11ak}}
\providecommand{\cgtOtwo}{\ref{u1co:O2}}
\providecommand{\cgtOthree}{\ref{u1co:O3}}
\providecommand{\cgtOfive}{\ref{u1co:O5}}
\providecommand{\cgtGlab}[2]{\csname cft@setlabel\endcsname{#1}\label{#2}}
\section{Fourier transfer estimates}\label{cegt:sec}

This appendix turns symbol estimates for a seed pair into signs of its Mellin lift (\cgtOak{}). It is used by {Theorem\nobreakspace  {}S4.13}. Throughout, $\varsigma=c^{-1/3}$, $L=\log(\pi^2\xi)$ and $S=L/(\pi^2\varsigma^2)$; the spline has fixed integer order $m\ge4$ and width $\delta_0=\kappa\varsigma$. In the two-edge formula the main and reflected seeds are $(S_c,D_c)$ for $\widehat h_c$ and $(F_c,-S_c)$ for $-h_c$, with $D_c=-F_c$ and a positive source $S_c$, and the common profile normalization is $c^{1/3}\rho_0(c\xi)$.

\subsection{Fixed Airy windows}

Let $G\in\mathcal G$ range over a family bounded in $L^1$ whose untapered transform satisfies the conclusion of \ref{cegt:GT1} at $\delta_0=0$; this holds for every family satisfying the hypotheses of \ref{cegt:GT1}. Every seed in $\mathcal G$ obeys the Airy Paley--Wiener bound $\|\widetilde G\|_{H^\infty}\le k\|G\|_1$ of \ref{gt:3.1}. Apply Phragm\'en--Lindel\"of to $(1+w)^{5/2}\widetilde G(ic_sw)$ in the right half-plane, using the analytic branch of $(1+w)^{5/2}$ there. The vertical-boundary estimate is the untapered bound \eqref{cegt:eqGT1} with $j=0$ for $|v|\ge1$ and boundedness for $|v|\le1$; the Paley--Wiener bound gives polynomial interior growth. Phragm\'en--Lindel\"of gives the uniform bound $|\widetilde G(ic_sw)|\le C(1+|w|)^{-5/2}$ for $\Re w\ge0$. This is the symbol bound needed on the shifted contour in the proof of \cgtOfive(1), which uses only this bound on the seed and the probability spline. In particular for fixed $S_{\max}$,
\begin{equation}\label{cegt:fixed-window}
 \xi I_{\rm main}[G](\xi)=\frac{k}{c_s}
 G_\psi\!\left(-\beta_1 S-\frac{\varsigma}{2c_s}\right)
 +O_{S_{\max}}(\varsigma^2)
 \qquad (|S|\le S_{\max}).
\end{equation}
\par\textbf{Absolute reflected integration.} If a reflected seed $G$ satisfies $|\widetilde G(ic_s\varsigma^{-1}(1-i\tau))|\le B\varsigma^{\beta}(1+\tau^2)^{-1/4}$ on the reflected line, its contribution to $\xi I_{\rm dual}[G](\xi)$ in the window is $O_{\kappa,m}(B\varsigma^{\beta-1})$. For $\kappa\ge1$ this improves to $O_m(\kappa^{-m}B\varsigma^{\beta-1})$, uniformly in $\kappa$: with $E=1-i\tau$ and $\beta_\kappa=c_s\kappa/m$, the spline multiplier is bounded by $(2/\beta_\kappa)^m|E|^{-m}$, which makes the bound integrable, and the kernel prefactor is $\varsigma^{-1}$.

\subsection{Reflected seeds on the dual line}

\begin{result}[reflected seeds on the dual line]{Lemma}\label{cegt:GT2b}
Let $G\in\mathcal G$ satisfy \eqref{ceo:O11ak.1}, and suppose that its untapered transform on the reflected line obeys
\begin{equation}
 \big|\partial_\tau^j\widetilde G\big(ic_s\varsigma^{-1}(1-i\tau)\big)\big|\le A(1+\tau^2)^{-1/4}\qquad(j=0,1,2,\ \tau\in\mathbb R).
 \label{cegt:GT2b.1}
\end{equation}
Then for $S\ge1$,
\begin{equation}
 c\,\xi\,\big|I_{\rm dual}[G](\xi)\big|\le C_\kappa\,\varsigma^{-5/2}A\min(L^{-1/4},L^{-3/2}),
 \label{cegt:GT2b.2}
\end{equation}
and for $\kappa\ge1$ one may take $C_\kappa=C\kappa^{-m}$ with $C$ independent of $\kappa$.
\end{result}

\begin{proof}
On the reflected line put $E=1-i\tau$. The spline factor is $\mu(\tau)=M_\psi(\varsigma^{-1}E)=E_1(\beta_\kappa E)^m$ with $\beta_\kappa=c_s\kappa/m$ and $E_1(\zeta)=\int_0^1e^{-\zeta s}\,ds=(1-e^{-\zeta})/\zeta$; it does not depend on $\varsigma$. On $\Re\zeta=\beta_\kappa$, $|E_1^{(l)}(\zeta)|\le1$ from the integral, and $|E_1^{(l)}(\zeta)|\le C_l|\zeta|^{-1}$ from one integration by parts in $s$, for $l\le2$. Hence $|\partial_\tau^j\mu(\tau)|\le C_{\kappa,m}(1+|\tau|)^{-m}$ for $j\le2$.

For $\kappa<1$, apply the phase estimate \eqref{u1co:dual-phase} to the amplitude $\mu(\tau)\widetilde G(ic_s\varsigma^{-1}E)$ times $(1-i\tau)^{-1/2}e^{B_c(i\tau)}$, whose $C^2$ bounds are $C_\kappa A(1+\tau^2)^{-3/2}$ by Leibniz and $m\ge3$ (here $m\ge4$ is fixed). For $\kappa\ge1$ use the binomial expansion in \cgtOthree(1): expanding $(1-e^{-\beta_\kappa E})^m$ writes the spline as a sum of terms $\beta_\kappa^{-m}E^{-m}e^{-j\beta_\kappa E}$, and including $(1-i\tau)^{-m-1/2}e^{B_c(i\tau)}$ the amplitude has the weight required by \eqref{u1co:dual-phase}. The expansion has shifts $L_j\ge L$ and coefficient sum $O(\kappa^{-m})$. In both cases the kernel prefactor $c^{1/3}$ of \eqref{e314} and the factor $c$ turn the bound $CA'c^{-1/2}$ of \eqref{u1co:dual-phase} into \eqref{cegt:GT2b.2}.
\end{proof}

\subsection{Fourier sign after the Airy window}\label{cegt:GT3}

The post-edge sign needs four properties of the positive source: symbol bounds in the shrinking band, a positive floor in the fixed windows and on the moving scale $x\asymp h^{-1}$, and a positive far transfer. The convolution source of \ref{ceo:conv} has them (see the proof of {Theorem\nobreakspace  {}S4.13}).

\begin{result}[Post-edge Fourier sign]{Proposition}
\label{thm:ce-post-edge}
Fix $1/2<p<1$ and $\lambda>0$, put $h=\lambda\varsigma^2$, and let $S_c\in\mathcal G$ be nonnegative seeds, bounded in $L^1$, with $S_c(-x)\le C(1+x)^{-3/2}$ for $x\ge0$, such that:
\begin{enumerate}
\item[(a)] $W_{S_c}$ satisfies \eqref{cegt:eqGT1}, $W_{S_c}(0)=O(1)$ and $W_{S_c}(iv)-W_{S_c}(0)=O(|v|^{1/2})$ for $|v|\le1$, uniformly in $c$ and $0\le\delta_0\le2$;
\item[(b)] on every fixed compact interval $S_c\ge b\varsigma$, and $S_c(-x)\ge b\min(1,hx)^px^{-3/2}$ for $x\ge x_1$, with $b,x_1>0$ independent of $c$;
\item[(c)] for every $L_F>0$ there is $b_F>0$, independent of $\kappa\ge1$, such that for each fixed $\kappa\ge1$, $c\xi I_{\rm main}[S_c](\xi)\ge(b_F-E_c)(1+L)^{-3/2}$ for all $L\ge L_F$, with $E_c\to0$ as $c\to\infty$.
\end{enumerate}
Let $D_c$ be any admissible dual seed with the reflected
$C^2$ bound $C\varsigma^{5/2}(1+\tau^2)^{-1/4}$ on
$\widetilde D_c(ic_s\varsigma^{-1}(1-i\tau))$.
If $C$ is independent of $\kappa\ge1$, then for $\kappa$ sufficiently
large and fixed, and any fixed $U>0$, the lift $f[S_c,D_c]$ is positive
on $\Delta\ge(c/\pi^2)e^{-\pi^2U\varsigma^2}$ for all large $c$.
\end{result}

\begin{proof}
For $S\ge S_*$ and $L\le L_F$ with $L_F>0$ sufficiently small, apply \ref{cegt:GT2a} to the seed $S_c$, which satisfies its hypotheses by (a). The reference at the phase-matched argument in \ref{cegt:GT2a} is at least $bL^pS^{-3/2}$ by (b), since the spline samples $x\asymp S$ and $hx\asymp L$ there. The normalized main error relative to that floor is $O(L^{1-p}+c^{-3/2}L^{3/2-p})$.

For any dual in \ref{thm:ce-post-edge}, \ref{cegt:GT2b} with $A=C\varsigma^{5/2}$ gives, for $\kappa\ge1$ and $S\ge1$,
\begin{equation}
 c\xi |I_{\rm dual}[D_c](\xi)|\le C\kappa^{-m}\min(L^{-1/4},L^{-3/2}).
 \label{cegt:GT3a}
\end{equation}
In particular, the reflected error relative to the normalized small-$L$ floor $L^{p-3/2}$ is $O(\kappa^{-m}L^{5/4-p})$. The constants of \ref{cegt:GT2a} are uniform for spline widths at most $2$ and the reference floor for widths at most $1$ and large fixed $S_*$, so $L_F$ is fixed independently of the later choice of $\kappa\ge1$.

The constants are chosen in the order $S_*\to L_F\to\kappa\to c$. First fix $S_*\ge100$ large enough that \ref{cegt:GT2a} applies for $S\ge S_*$ and the phase-matched argument lies beyond $x_1$ of (b). Then choose $L_F\in(0,0.002]$ small enough that the relative main error $O(L_F^{1-p})$ of \ref{cegt:GT2a}, and the small-$L$ reflected bound $O(L_F^{5/4-p})$ for $\kappa\ge1$, are both subordinate to the moving-source floor; this choice can be made \textbf{independently of $\kappa$}. Let $b_F$ be the constant of (c) for this $L_F$. If $C$ is the constant of \eqref{cegt:GT3a}, put $C_{L_F}=2^{3/2}C\max(1,L_F^{-1/4})$. Then the choice $\kappa=\max(1,(4C_{L_F}/b_F)^{1/m})$ bounds the reflected error by $b_F(1+L)^{-3/2}/4$ for $L\ge L_F$. Finally take $c$ large enough that $E_c\le b_F/4$ in (c), that the remaining relative main error $O(c^{-3/2}L_F^{3/2-p})$ is subordinate to the moving-source floor, and that all overlap conditions for \ref{cegt:GT2a} and \eqref{cegt:GT3a} hold for this $\kappa$. Then $f[S_c,D_c]>0$ both on $S\ge S_*,\,0<L\le L_F$ and throughout $L\ge L_F$. In any fixed window $-U\le S\le S_*+1$, the
main-edge formula \eqref{cegt:fixed-window} for $S_c$, which applies by (a), has a floor
$\gtrsim\varsigma$ by the compact floor in (b).
The reflected term is $O_\kappa(\varsigma^{3/2})$ by absolute
integration of the assumed bound against the spline and the kernel
prefactor, as in the fixed-window estimate above.
Since $\varsigma^2=o(\varsigma)$ and $\varsigma^{3/2}=o(\varsigma)$, the fixed-window floor dominates both errors, including at $S=-U$. The union of the three regions is $S\ge-U$, which is exactly the stated ray in $\Delta=c\xi$.
\end{proof}

\section{Additional Cohn--Elkies profile information}\label{sec:ce-projection-mass}

For a Cohn--Elkies Hankel pair write $p_c=(\widehat h_c+h_c)/2$ and $q_c=(\widehat h_c-h_c)/2$, as in Section~\ref{sec:ce-shells}. The following equivalent two-profile formulation also records an origin-value bound; the one-profile LP suffices for the main threshold theorems.

\begin{result}[The eigenprojection normalization]{Corollary}
\label{cor:ce-projection-mass}
Under \ref{thm:ce-physical-profile}, write $S_0$ for the limiting set $S$ of
that theorem (renamed, since $S$ denotes $P_\infty+Q_\infty$ here). With $f_c=\widehat h_c-h_c$,
the ratios $M[p_c]/M[q_c]$ and $h_c(0)/M[f_c]$ stay bounded. In the
normalization $M[f_c]=1$, every sequence has a subsequence with profile limits
$P_\infty,Q_\infty$ for $p_c,q_c$. Put $S=P_\infty+Q_\infty$ and $H=P_\infty-Q_\infty$.
Then
\begin{equation}\label{eq:ce-laplace-constraint}
\begin{gathered}
 S\ge0,\qquad \|2Q_\infty\|_1\le1,\qquad \int 2Q_\infty\le0,\qquad
 \int_v^\infty(2Q_\infty)_-=\tfrac12,\\
 H|_{S_0}\le0,\qquad H|_{(-\infty,v]}\le0,\qquad \mathscr L_y(H)\ge0\quad(y\ge0).
\end{gathered}
\end{equation}
Along the extracted subsequence the negative parts of the normalized difference profiles converge in $L^1$ to $(2Q_\infty)_-$. The escaping positive mass is $-\int 2Q_\infty$, so the full normalized difference profiles converge in $L^1$ if and only if $\int 2Q_\infty=0$. Moreover
\begin{equation}\label{eq:ce-origin-floor}
 \liminf_{c\to\infty}\frac{h_c(0)}{M[f_c]}
 \ge\|S\|_1\ge\sup_{y>0}\mathscr L_y(2Q_\infty).
\end{equation}
The system \eqref{eq:ce-laplace-constraint} is feasible in $\mathcal G$
exactly when there is a weak witness for $S_0$ at $v$. Every such witness takes
positive values arbitrarily far to the right.
\end{result}
\begin{proof}
In the physical normalization, $M[f_c]$ is bounded away from zero. Otherwise
$(h_c)_-\le |f_c|$ would imply $H\ge0$ on a subsequence, contradicting the
ray sign and analyticity of the nonzero limit. Also $M[f_c]\le2$.
Extract simultaneous projection limits after rescaling to $M[f_c]=1$
and, on a further subsequence, let the physical normalization's $M[f_c]$
converge to a positive constant. The signs and Laplace bounds for $H$
then follow from \ref{thm:ce-physical-profile}. The function $f_c$ has
zero signed mass $\int_0^\infty f_c(\Delta)\rho_0(\Delta)\,d\Delta=0$ since $f_c(0)=0$ and $\widehat f_c=-f_c$.
In the linear Airy coordinate the negative part of the normalized difference profile has mass $1/2$ and is supported in $u\ge v-o(1)$. Local uniform convergence and the deep-lobe bound of \ref{lem:radial-compactness} give tightness of this part and hence $L^1$ convergence to $(2Q_\infty)_-$, of mass $1/2$ on $[v,\infty)$. The positive parts have mass $1/2$, and by local uniform convergence their mass on $[-R,R]$ tends to $\int_{-R}^R(2Q_\infty)_+$. So the positive mass outside $[-R,R]$ tends to $1/2-\int_{-R}^R(2Q_\infty)_+\ge0$ as $c\to\infty$ along the subsequence, and then, as $R\to\infty$, to $1/2-\int(2Q_\infty)_+=-\int2Q_\infty\ge0$. Hence $\int2Q_\infty\le0$ and $\|2Q_\infty\|_1=1+\int2Q_\infty\le1$. Vanishing of this escaping mass is equivalent to tightness of the positive parts, hence to $L^1$ convergence by local uniform convergence.
Fourier positivity gives $S\ge0$ and
$\|S\|_1\le\liminf h_c(0)/M[f_c]$. Since
$\mathscr L_y(2Q_\infty)=\mathscr L_y(S)-\mathscr L_y(H)
\le\mathscr L_y(S)\le\|S\|_1$ (by \ref{gt:3.1} applied to $S\in\mathcal G$ at $\zeta=iy$, $y\ge0$), this proves
\eqref{eq:ce-origin-floor}.

For feasibility, $H=0$ would give $S=2Q_\infty\ge0$ and hence $Q_\infty=0$
by $\int2Q_\infty\le0$, contrary to the negative mass bound. Conversely,
a weak witness $H_0$ gives $S=0$ and $H=H_0/(2\int(H_0)_+)$, $2Q_\infty=-H$, $P_\infty=-Q_\infty$. Indeed $\int(H_0)_+>0$ since $H_0\not\equiv0$ and $\int H_0\ge0$; the new normalization gives $\int_v^\infty(2Q_\infty)_-=1/2$ and $\|2Q_\infty\|_1\le1$. The equivalence is of the abstract limiting feasibility systems and does not assert that every such pair of profiles is realized by a finite-$c$ sequence.
If $H$ had no positive values above $U$, analyticity would give an interval
$[a,b]\subset(U,\infty)$ of strict negativity with $H\le-\epsilon<0$. The negative Laplace contribution there has modulus at least $\epsilon(b-a)e^{ya}$, whereas the entire positive contribution is at most $e^{yU}\|H\|_1$. The former dominates as $y\to\infty$. This contradicts Laplace nonnegativity.
\end{proof}

\section{Dual measures: window pairing and weight recovery}\label{ft:dual}

This appendix isolates the dual-measure recovery machinery (\ref{ft:H4b} and \ref{ft:C5c}), which concerns positive measures and the Airy class only; no specific instance enters here, and its applications lie in the modular bootstrap companion paper~\cite{ModularCompanion}. \ref{ft:WP} turns one-sided pairing inequalities into inequalities for the limit measure, and \ref{ft:WR} shows that one-sided inequalities for a small family of windows determine the quadrature weights by moving a zero to either side of a node or detaching a double zero.

\medskip
\noindent\textlabel{ft:H4b}{H4b}\textbf{H4b} (dual measures and one-sided windows).
Fix polynomial Hermite--Biehler data $(P,Q)$ as in \eqref{eq:hb-profile}, with $N=P\Ai+Q\Ai'$, terminal index $m$ and
zeros $t_1>t_2>\cdots$ (so $N=\Ai$, $m=1$, $t_n=a_n$ for $(P,Q)=(1,0)$). Let $G_N$ and the window family $\mathcal R_N$ be those of
\ref{ft:WR} with $z_i=t_i$, and $S_N:=\{t_1,\dots,t_{m-1}\}\cup(-\infty,t_m]$.
The \emph{rescaled dual measures at level $N$} are positive Radon measures $\mu_c$ on $\R$: the instance's extremal dual
(crossing) measures for the problem with prescribed levels $t_1,\dots,t_{m-1}$ (the plain extremal dual measures for $m=1$),
pushed forward to $u=u_c(x/\tilde c)$ with the instance's normalisation, the part outside the chart being discarded.
\begin{itemize}
\item[(a)] There is $B$ with $\operatorname{supp}\mu_c\subset(-\infty,B]$ for large $c$, and every finite limit of points of
$\operatorname{supp}\mu_c$ as $c\to\infty$ lies in $S_N$.
\item[(b)] A \emph{design} is a family of real continuous $U_c\in L^1(\R)$ with a limit $W\in L^1(\R)$ such that, for large $c$,
\textup{(D1)} $\limsup_{c\to\infty}(\int U_c\,d\mu_c-\int U_c\,du)\le0$ (in particular an exact one-sided pairing suffices); \textup{(D2)} $U_c\ge0$ on $(-\infty,b]$ for a fixed $b$;
\textup{(D3)} $U_c\to W$ locally uniformly; \textup{(D4)} $\limsup_c\int U_c\,du\le\int W\,du$.
(For a test $g$ with a Cardy-type normalisation, $U_c$ is its rescaled density, \textup{(D1)} is the duality identity between
$\mu_c$ and $g$ together with the sign of $g$ on the band outside the chart, \textup{(D2)} is the band positivity of $g$ up to
its last sign change there, \textup{(D3)} the Airy window limit and \textup{(D4)} the vacuum bound.)
There is a design whose limit $W$ is strictly positive on $S_N$, and for every $R\in\mathcal R_N$ a design with limit $RG_N$.
\end{itemize}
Part (a) is a hypothesis; it is not derived from \ref{ft:C2} or \ref{ft:C5d}, which concern competitors rather than dual measures.
In the modular instances of the companion paper~\cite{ModularCompanion} the comb families supply detuned windows, with finitely many displaced or detuned pairs, which converge to
$RG_N$ only after a further limit; a diagonal choice of approximants then gives genuine designs with limit $RG_N$ (in the Clark case using the Clark--Airy summation of \ref{gt:1.1}). This verification belongs to those instances and is not used in this paper.
Only one-sided windows are needed: each $RG_N$ is nonnegative on the band to the left of its first sign change, and need not be
signed at the prescribed levels.

\begin{result}[window pairing]{Lemma}\label{ft:WP}
Let $\mu_j$ be positive Radon measures on $\R$ with supports uniformly bounded above, such that whenever $j_k\to\infty$, $x_k\in\operatorname{supp}\mu_{j_k}$ and $x_k\to x\in\mathbb R$, one has $x\in S$, where $S$ is closed. For each of a family of designs let the real continuous functions $U_j\in L^1(\R)$ converge locally uniformly to
$W\in L^1(\R)$, with $U_j\ge0$ on $(-\infty,b]$ for a fixed $b$ depending on the design and all large $j$, and
\begin{equation}\label{ft:wp-pair}
 \limsup_j\left(\int U_j\,d\mu_j-\int U_j\,du\right)\le0,
 \qquad\limsup_j\int U_j\,du\le\int W\,du .
\end{equation}
If one such $W$ is strictly positive on $S$, the measures $\mu_j$ are locally bounded, and every vague limit $\mu$ is carried by $S$
and satisfies, for every design,
\begin{equation}\label{ft:wp-limit}
 \int W\,d\mu\le\int W\,du .
\end{equation}
If equality holds in \eqref{ft:wp-limit} for a design, then along any subsequence converging vaguely to $\mu$ both pairings converge:
\[
 \int U_j\,d\mu_j\longrightarrow\int W\,d\mu
 =\int W\,du,\qquad \int U_j\,du\longrightarrow\int W\,du.
\]
Moreover the positive pairing mass does not escape: $\limsup_j\int_{u<-R}U_j\,d\mu_j\to0$ as $R\to\infty$ (along that subsequence).
\end{result}
\begin{proof}
For each design write $\int U_j\,d\mu_j\le\int U_j\,du+\epsilon_j$ with $\epsilon_j\ge0$ and $\epsilon_j\to0$, which is equivalent to the first inequality in \eqref{ft:wp-pair} for all sufficiently large $j$. The negative part of $U_j$ on the support of $\mu_j$ lies in a fixed compact interval, so all the integrals against $\mu_j$ are well defined and finite for sufficiently large $j$ by that inequality.

\emph{Local boundedness.} Fix a design with $W>0$ on $S$, choose $B$ a common upper bound for
the supports, and choose $L$ large enough that $-L\le b$ and
$I=[-L,B]$ contains the part of the compact set of interest below $B$. For large $j$, $U_j$ is bounded below on $I\cap\operatorname{supp}\mu_j$ by a positive constant:
otherwise points $x_j\in I\cap\operatorname{supp}\mu_j$ with $U_j(x_j)\to0$ (or negative) would have a limit point $x\in S\cap I$ with
$W(x)\le0$. On $(-\infty,-L]$ the function $U_j$ is nonnegative, and $\mu_j$ has no mass above $B$. The two assumptions in
\eqref{ft:wp-pair} therefore bound $\mu_j(I)$ uniformly. A subsequence converges vaguely, and its limit is carried by $S$.

\emph{The limit inequality.} For a design and $R$ large take a continuous $0\le\chi_R\le1$ of compact support, increasing in $R$, with
$\chi_R=1$ on $[-R+1,B]$ and $\chi_R=0$ on $(-\infty,-R]$ and above $B+1$, where $R$ is so large that $-R+1<b$. Since $U_j\ge0$ below $b$ and $\mu_j$ has no mass above $B$, the discarded
part $\int(1-\chi_R)U_j\,d\mu_j$ is nonnegative, so by \eqref{ft:wp-pair}
$\int\chi_RU_j\,d\mu_j\le\int U_j\,du+\epsilon_j$. Local uniform and vague convergence give $\int\chi_RW\,d\mu\le\limsup_j\int U_j\,du\le\int W\,du$.
The negative part of $W$ on $S$ lies in a fixed compact set (as $W\ge0$ on $(-\infty,b]$), so monotone convergence as $R\to\infty$ gives
\eqref{ft:wp-limit}. Along a subsequence with vague limit $\mu$ the same cutoff gives
\begin{equation}
 0\le\limsup_j\int_{u<-R}U_j\,d\mu_j\le\limsup_j\Bigl(\int U_j\,du+\epsilon_j-\int\chi_RU_j\,d\mu_j\Bigr)\le\int W\,du-\int\chi_RW\,d\mu ,
\end{equation}
whose right side tends to $0$ as $R\to\infty$ when equality holds in \eqref{ft:wp-limit}. The same cutoff gives $\liminf_j\int U_j\,d\mu_j\ge\int\chi_RW\,d\mu$, since the discarded part is nonnegative. Letting $R\to\infty$ gives the matching lower bound; the upper bound and convergence of the Lebesgue pairing now follow from \eqref{ft:wp-pair}.
\end{proof}

\begin{result}[weight recovery]{Lemma}\label{ft:WR}
Let $N$ be a real entire function whose real zeros are exactly $z_1>z_2>\cdots$ (finitely or infinitely many, all simple). Let
$m\ge1$ with $z_m<0$ and put
\begin{equation}
 G(u):=\frac{(-1)^mN(u)^2}{\prod_{i=1}^m(u-z_i)},\qquad S:=\{z_1,\dots,z_{m-1}\}\cup(-\infty,z_m].
\end{equation}
Then $G$ has simple zeros at $z_i$ $(i\le m)$ and double zeros at $z_k$ $(k>m)$, and $G>0$ on $(-\infty,z_m)$ off the nodes, so
$G'(z_m)<0$ and $H_k:=G/(u-z_k)^2$ has $H_k(z_k)>0$ for $k>m$. Let $\omega_j>0$ and let $\mathcal R$ consist of $R=1$ and of
\begin{itemize}
\item[(i)] $R=(u-p)/(u-z_i)$ for $1\le i\le m$ and $0<|p-z_i|<\delta$ ($\delta>0$ small; $p<0$ if $i=m$);
\item[(ii)] $R=\dfrac{(u-b)^2}{(u-z_k)^2}\,\dfrac{u-q}{u-z_m}$ for $k>m$, $b<0$ with $b\ne z_k$, and $q<0$ with $q\ne z_m$, $q\ne z_k$ and
$q<z_{m-1}$ if $m\ge2$ ($q$ may lie on either side of $z_k$).
\end{itemize}
Suppose $RG\in L^1(\mathbb R)$ and $\int RG\,du=\sum_j\omega_j(RG)(z_j)$ for $R\in\mathcal R$, and let $\mu$ be a positive Radon measure carried by $S$ with
$\int RG\,d\mu\le\int RG\,du$ for $R\in\mathcal R$. Then $\mu=\sum_j\omega_j\delta_{z_j}$.

\emph{Hermite--Biehler levels.} Let $N=P\Ai+Q\Ai'$ be as in \eqref{eq:hb-profile} with terminal index $m$ and zeros $t_j=z_j$. Then
$G=G_N$ of \eqref{eq:hb-profile}, $RG\in\mathcal G$ for every $R\in\mathcal R$, and the quadrature hypothesis holds with
$\omega_j=1/w_j^*$.
\end{result}
\begin{proof}
For $R=1$ the right side is $\sum_j\omega_jG(z_j)=0$, and $G\ge0$ on $S$ vanishes only at the nodes, so
$\mu=\sum_jx_j\omega_j\delta_{z_j}$ with $x_j\in[0,\infty)$. (Every $R\in\mathcal R$ tends to $1$ at infinity, so $RG>0$ near $-\infty$ and the
integrals are defined.)

\emph{Simple nodes.} Fix $i\le m$ and $R$ of type (i). Then $RG$ vanishes at every node except $z_i$, where it equals $(z_i-p)G'(z_i)$.
The inequality reads $(x_i-1)\,\omega_i\,(z_i-p)\,G'(z_i)\le0$, with $G'(z_i)\ne0$ and $z_i-p$ of either sign. So $x_i=1$ for $i\le m$.

\emph{Paired nodes.} Fix $k>m$ and $R$ of type (ii). Then $RG$ vanishes at every node except $z_m$ and $z_k$. Since $x_m=1$, the sample at
$z_m$ cancels from both sides, and the inequality becomes
\begin{equation}
 (x_k-1)\,\omega_k\,H_k(z_k)\,(z_k-b)^2\,\frac{z_k-q}{z_k-z_m}\le0 .
\end{equation}
Here $H_k(z_k)>0$, $(z_k-b)^2>0$, $z_k-z_m<0$, and $z_k-q$ has either sign according as $q<z_k$ or $q>z_k$. So $x_k=1$.

Only $R=1$ and two detunings of opposite sign at each node are used, so a countable subfamily suffices.

\emph{Hermite--Biehler levels.} $G_N\in\mathcal G$ by \eqref{eq:hb-profile}. For $R\in\mathcal R$ the poles of $R$ are at nodes of $G$ of at least their
order, so $RG$ is real entire. $R$ is bounded outside small discs about its poles and tends to $1$ at infinity; on each such disc the
maximum principle bounds $RG$ by its values on the boundary circle, and $e$ is bounded above and below there. Hence $|RG|\le C(1+|u|)^{N_1}e$ on
$\C$, and $RG\in L^1(\R)$, so $RG\in\mathcal G$. The quadrature is \ref{gt:1.0pp}(3).
\end{proof}

\emph{Proof of \ref{ft:C5c}.} Apply \ref{ft:WP} to any sequence $c_j\to\infty$ with the designs of \ref{ft:H4b}(b): the design with $W>0$
on $S_N$ gives local boundedness and, by vague compactness, subsequential limits $\mu$ carried by $S_N$ (with \ref{ft:H4b}(a)); each design
with limit $RG_N$, $R\in\mathcal R_N$, gives $\int RG_N\,d\mu\le\int RG_N\,du$. By the Hermite--Biehler clause of \ref{ft:WR}, $\int RG_N\,du=\sum_jw_j^{*-1}(RG_N)(t_j)$
for $R\in\mathcal R_N$, so \ref{ft:WR} gives $\mu=\sum_jw_j^{*-1}\delta_{t_j}$. Every subsequential limit is this measure, so the whole family
converges vaguely. $\qed$


\begin{thebibliography}{10}

\bibitem{BCK2010}
J.~Bourgain, L.~Clozel, and J.-P. Kahane.
\newblock {Principe d'Heisenberg et fonctions positives}.
\newblock {\em Ann. Inst. Fourier (Grenoble)}, 60(4):1215--1232, 2010.

\bibitem{GOSS2017}
F.~Gon{\c{c}}alves, D.~{Oliveira e Silva}, and S.~Steinerberger.
\newblock {Hermite polynomials, linear flows on the torus, and an uncertainty
  principle for roots}.
\newblock {\em J. Math. Anal. Appl.}, 451(2):678--711, 2017.

\bibitem{GGTW2025}
B.~Georgiev, J.~G{\'o}mez-Serrano, T.~Tao, and A.~Z. Wagner.
\newblock {Mathematical exploration and discovery at scale}, 2025.
\newblock \href{https://arxiv.org/abs/2511.02864}{arXiv:2511.02864}.

\bibitem{CDW2026}
S.~Chung, W.~Du, and W.~J. Wesley.
\newblock {Autonomous mathematical discovery in an open-world multi-agent
  environment}, 2026.
\newblock \href{https://arxiv.org/abs/2608.23691}{arXiv:2608.23691}.

\bibitem{Tomar2026}
T.~S. Tomar.
\newblock {Bounds for the sign uncertainty constant in dimension one}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2611.00484v2}{hexagon:2611.00484v2}, 2026.

\bibitem{CG2019}
H.~Cohn and F.~Gon{\c{c}}alves.
\newblock {An optimal uncertainty principle in twelve dimensions via modular
  forms}.
\newblock {\em Invent. Math.}, 217(3):799--831, 2019.
\newblock \href{https://arxiv.org/abs/1712.04438}{arXiv:1712.04438}.

\bibitem{Lee2026}
S.~Lee.
\newblock {Positive quasimodular forms and the sign uncertainty principle},
  2026.
\newblock \href{https://arxiv.org/abs/2608.15415}{arXiv:2608.15415}.

\bibitem{GOR2021}
F.~Gon{\c{c}}alves, D.~{Oliveira e Silva}, and J.~P.~G. Ramos.
\newblock {On regularity and mass concentration phenomena for the sign
  uncertainty principle}.
\newblock {\em J. Geom. Anal.}, 31(6):6080--6101, 2021.
\newblock \href{https://arxiv.org/abs/2003.10765}{arXiv:2003.10765}.

\bibitem{GOR2023}
F.~Gon{\c{c}}alves, D.~{Oliveira e Silva}, and J.~P.~G. Ramos.
\newblock {New sign uncertainty principles}.
\newblock {\em Discrete Anal.}, 2023:Paper No.~9, 2023.
\newblock \href{https://arxiv.org/abs/2003.10771}{arXiv:2003.10771}.

\bibitem{Edwin2026}
R.~Edwin.
\newblock {Fourier inequalities and sign uncertainty}.
\newblock {\em Proc. Amer. Math. Soc.}, 154(8):3329--3338, 2026.
\newblock \href{https://arxiv.org/abs/2505.15994}{arXiv:2505.15994}.

\bibitem{CDG2024}
H.~Cohn, D.~Dong, and F.~Gon{\c{c}}alves.
\newblock {Sign uncertainty principles and low-degree polynomials}.
\newblock {\em Proc. Amer. Math. Soc. Ser. B}, 11:224--228, 2024.
\newblock \href{https://arxiv.org/abs/2210.01684}{arXiv:2210.01684}.

\bibitem{CE2003}
H.~Cohn and N.~Elkies.
\newblock {New upper bounds on sphere packings I}.
\newblock {\em Ann. of Math. (2)}, 157(2):689--714, 2003.
\newblock \href{https://arxiv.org/abs/math/0110009}{arXiv:math/0110009}.

\bibitem{Gorbachev2000}
D.~V. Gorbachev.
\newblock {Extremal problem for entire functions of exponential spherical type,
  connected with the Levenshtein bound on the sphere packing density in
  $\mathbb{R}^n$}.
\newblock {\em Izv. Tul. Gos. Univ. Ser. Mat. Mekh. Inform.}, 6:71--78, 2000.
\newblock In Russian.

\bibitem{Viazovska2017}
M.~Viazovska.
\newblock {The sphere packing problem in dimension 8}.
\newblock {\em Ann. of Math. (2)}, 185(3):991--1015, 2017.
\newblock \href{https://arxiv.org/abs/1603.04246}{arXiv:1603.04246}.

\bibitem{CKMRV2017}
H.~Cohn, A.~Kumar, S.~D. Miller, D.~Radchenko, and M.~Viazovska.
\newblock {The sphere packing problem in dimension 24}.
\newblock {\em Ann. of Math. (2)}, 185(3):1017--1033, 2017.
\newblock \href{https://arxiv.org/abs/1603.06518}{arXiv:1603.06518}.

\bibitem{Hales2026}
T.~Hales.
\newblock {A construction of the sphere-packing magic functions in dimensions 8
  and 24}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2610.00330v1}{hexagon:2610.00330v1}, 2026.

\bibitem{ACHLT2020}
N.~Afkhami-Jeddi, H.~Cohn, T.~Hartman, D.~de~Laat, and A.~Tajdini.
\newblock {High-dimensional sphere packing and the modular bootstrap}.
\newblock {\em J. High Energy Phys.}, 2020(12):066, 2020.
\newblock \href{https://arxiv.org/abs/2006.02560}{arXiv:2006.02560}.

\bibitem{OpenAI2026}
{OpenAI}.
\newblock {Ten Advances in Mathematics and Theoretical Computer Science}.
\newblock \url{https://cdn.openai.com/pdf/ten-proofs-oai.pdf}, August 2026.

\bibitem{KL1978}
G.~A. Kabatiansky and V.~I. Levenshtein.
\newblock {Bounds for packings on a sphere and in space}.
\newblock {\em Problems Inform. Transmission}, 14(1):1--17, 1978.

\bibitem{CohnZhao2014}
H.~Cohn and Y.~Zhao.
\newblock {Sphere packing bounds via spherical codes}.
\newblock {\em Duke Math. J.}, 163(10):1965--2002, 2014.

\bibitem{Salmon2026}
A.~Salmon.
\newblock {The half-rate linear programming bound for binary codes is
  $\frac12-\frac1\pi$}, 2026.
\newblock \href{https://arxiv.org/abs/2609.03736}{arXiv:2609.03736}.

\bibitem{LevinLubinsky2009}
E.~Levin and D.~S. Lubinsky.
\newblock {On the Airy reproducing kernel, sampling series, and quadrature
  formula}.
\newblock {\em Integral Equations Operator Theory}, 63(3):427--438, 2009.

\bibitem{deBranges1968}
L.~de~Branges.
\newblock {\em {Hilbert Spaces of Entire Functions}}.
\newblock Prentice-Hall, Englewood Cliffs, NJ, 1968.

\bibitem{CIR2024}
E.~Carneiro, T.~Ismoilov, and A.~P. Ramos.
\newblock {Sign uncertainty and de Branges spaces}, 2024.
\newblock \href{https://arxiv.org/abs/2408.01186}{arXiv:2408.01186}.

\bibitem{HoltVaaler1996}
J.~J. Holt and J.~D. Vaaler.
\newblock {The Beurling--Selberg extremal functions for a ball in Euclidean
  space}.
\newblock {\em Duke Math. J.}, 83(1):203--248, 1996.

\bibitem{ModularCompanion}
A.~Lewis.
\newblock {Spin does not close the gap: the Airy edge of the large-$c$ modular
  bootstrap}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.00849}{hexagon:2612.00849}, 2026.

\bibitem{SoftEdgeSupplement}
A.~Lewis.
\newblock {Supplement to Soft-edge extremal theory for Fourier sign uncertainty
  and the Cohn--Elkies bound}.
\newblock \url{https://github.com/cmbant/airy-edge-companion}, 2026.

\bibitem{clark}
D.~N. Clark.
\newblock {One dimensional perturbations of restricted shifts}.
\newblock {\em J. Analyse Math.}, 25(1):169--191, 1972.

\bibitem{Fox1961}
C.~Fox.
\newblock {The {$G$} and {$H$} functions as symmetrical {F}ourier kernels}.
\newblock {\em Trans. Amer. Math. Soc.}, 98(3):395--429, 1961.

\bibitem{DLMF}
F.~W.~J. Olver, A.~B. Olde~Daalhuis, D.~W. Lozier, B.~I. Schneider, R.~F.
  Boisvert, C.~W. Clark, B.~R. Miller, B.~V. Saunders, H.~S. Cohl, and M.~A.
  McClain, editors.
\newblock {\em {NIST Digital Library of Mathematical Functions}}.
\newblock National Institute of Standards and Technology, 2026.
\newblock \url{https://dlmf.nist.gov/}, Release 1.2.8 of 2026-09-15; print
  edition: F. W. J. Olver, D. W. Lozier, R. F. Boisvert and C. W. Clark, eds.,
  \emph{NIST Handbook of Mathematical Functions}, Cambridge University Press,
  2010.

\bibitem{Duren1970}
P.~L. Duren.
\newblock {\em {Theory of $H^p$ Spaces}}.
\newblock Academic Press, New York, 1970.

\bibitem{TracyWidom1994}
C.~A. Tracy and H.~Widom.
\newblock {Level-spacing distributions and the Airy kernel}.
\newblock {\em Commun. Math. Phys.}, 159(1):151--174, 1994.
\newblock \href{https://arxiv.org/abs/hep-th/9211141}{arXiv:hep-th/9211141}.

\bibitem{Tuan1998}
Vu~Kim Tuan.
\newblock {Airy integral transform and the Paley--Wiener theorem}.
\newblock In {\em Transform Methods and Special Functions, Varna '96}, pages
  523--531, Sofia, 1998. Institute of Mathematics and Informatics, Bulgarian
  Academy of Sciences.

\bibitem{Olver1974}
F.~W.~J. Olver.
\newblock {\em {Asymptotics and Special Functions}}.
\newblock Academic Press, New York, 1974.

\bibitem{CFU1957}
C.~Chester, B.~Friedman, and F.~Ursell.
\newblock {An extension of the method of steepest descents}.
\newblock {\em Proc. Cambridge Philos. Soc.}, 53(3):599--611, 1957.

\bibitem{Stein1993}
E.~M. Stein.
\newblock {\em {Harmonic Analysis: Real-Variable Methods, Orthogonality, and
  Oscillatory Integrals}}.
\newblock Princeton Univ. Press, Princeton, NJ, 1993.

\end{thebibliography}
\end{document}